\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={One Master Key for Every Future Block: Erasure-free adaptive lattice threshold identity-based encryption, arbitrary-board safety, and private claimant release},
  pdfauthor={Ember Arlynx},
  pdfsubject={Release 1 (2026-12-23), revised 2026-12-29}]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  bx/.style={draw,align=center,inner sep=2.5pt,font=\scriptsize},
  grey/.style={fill=black!18},
  faint/.style={draw=black!45,text=black!55},
}

\titleformat{\section}{\Large\bfseries}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newtheorem{athm}{Theorem}

\newtheorem{alem}[athm]{Lemma}
\newtheorem{aprop}[athm]{Proposition}
\newtheorem{bthm}{Theorem}

\newtheorem{blem}[bthm]{Lemma}
\newtheorem{bprop}[bthm]{Proposition}
\newtheorem{cthm}{Theorem}

\newtheorem{clem}[cthm]{Lemma}
\newtheorem{cprop}[cthm]{Proposition}

\newcommand{\Adv}{\mathrm{Adv}}
\makeatletter
\providecommand{\IsaDefThm}[2]{\expandafter\def\csname IsaThm@\detokenize{#1}\endcsname{#2}}
\providecommand{\IsaDefStmt}[2]{\expandafter\def\csname IsaStmt@\detokenize{#1}\endcsname{#2}}
\providecommand{\IsaDefVal}[2]{\expandafter\def\csname IsaVal@\detokenize{#1}\endcsname{#2}}
\providecommand{\IsaDefValRaw}[2]{\expandafter\def\csname IsaValRaw@\detokenize{#1}\endcsname{#2}}

\DeclareRobustCommand{\isa}[1]{%
  \texorpdfstring{%
    \begingroup
    \def\_{\string_}\def\-{}%
    \edef\isa@key{#1}%
    \ifcsname IsaThm@\isa@key\endcsname\else
      \PackageError{isa_generated}{Unverified Isabelle entity `\isa@key' not emitted by C1_Paper_Doc}{Rebuild C1_Paper_Doc in Isabelle2026!}%
    \fi
    \endgroup
    {\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}%
  }{\detokenize{#1}}%
}

\DeclareRobustCommand{\IsaThm}[1]{%
  \texorpdfstring{%
    \begingroup
    \def\_{\string_}\def\-{}%
    \edef\isa@key{#1}%
    \ifcsname IsaThm@\isa@key\endcsname
      {\small\ttfamily\csname IsaThm@\isa@key\endcsname}%
    \else
      \PackageError{isa_generated}{Unverified Isabelle entity `\isa@key' not emitted by C1_Paper_Doc}{Rebuild C1_Paper_Doc in Isabelle2026!}%
    \fi
    \endgroup
  }{\detokenize{#1}}%
}

\DeclareRobustCommand{\IsaVal}[1]{%
  \texorpdfstring{%
    \begingroup
    \def\_{\string_}%
    \edef\isa@key{#1}%
    \ifcsname IsaVal@\isa@key\endcsname
      \csname IsaVal@\isa@key\endcsname
    \else
      \PackageError{isa_generated}{Unverified Isabelle value `\isa@key' not emitted by C1_Paper_Doc}{Rebuild C1_Paper_Doc in Isabelle2026!}%
    \fi
    \endgroup
  }{\detokenize{#1}}%
}

\DeclareRobustCommand{\IsaValRaw}[1]{%
  \texorpdfstring{%
    \begingroup
    \def\_{\string_}%
    \edef\isa@key{#1}%
    \ifcsname IsaValRaw@\isa@key\endcsname
      \csname IsaValRaw@\isa@key\endcsname
    \else
      \PackageError{isa_generated}{Unverified Isabelle raw value `\isa@key' not emitted by C1_Paper_Doc}{Rebuild C1_Paper_Doc in Isabelle2026!}%
    \fi
    \endgroup
  }{\detokenize{#1}}%
}

\DeclareRobustCommand{\IsaStmt}[1]{%
  \begingroup
  \def\_{\string_}%
  \edef\isa@key{#1}%
  \ifcsname IsaStmt@\isa@key\endcsname
    \csname IsaStmt@\isa@key\endcsname
  \else
    \PackageError{isa_generated}{Unverified Isabelle statement `\isa@key' not emitted by C1_Paper_Doc}{Rebuild C1_Paper_Doc in Isabelle2026!}%
  \fi
  \endgroup
}
\makeatother

\IsaDefVal{audit_thm_count}{9,781}
\IsaDefValRaw{audit_thm_count}{9781}
\IsaDefVal{audit_pure_thm_count}{9,032}
\IsaDefValRaw{audit_pure_thm_count}{9032}
\IsaDefVal{audit_cert_thm_count}{749}
\IsaDefValRaw{audit_cert_thm_count}{749}
\IsaDefVal{audit_pure_oracles}{0}
\IsaDefValRaw{audit_pure_oracles}{0}
\IsaDefVal{audit_thy_count}{31}
\IsaDefValRaw{audit_thy_count}{31}

\IsaDefVal{d_ring}{4,096}
\IsaDefValRaw{d_ring}{4096}

\IsaDefVal{q_n100}{2,305,843,009,213,554,689}
\IsaDefValRaw{q_n100}{2305843009213554689}

\IsaDefVal{q_n2000}{4,611,686,018,427,322,369}
\IsaDefValRaw{q_n2000}{4611686018427322369}

\IsaDefVal{m_decomp}{2,048}
\IsaDefValRaw{m_decomp}{2048}

\IsaDefVal{t1_n100}{6}
\IsaDefValRaw{t1_n100}{6}

\IsaDefVal{t1_n2000}{42}
\IsaDefValRaw{t1_n2000}{42}

\IsaDefVal{t1_om_n100}{7}
\IsaDefValRaw{t1_om_n100}{7}

\IsaDefVal{br_8192}{9,602}
\IsaDefValRaw{br_8192}{9602}

\IsaDefVal{br_4096}{6,245}
\IsaDefValRaw{br_4096}{6245}

\IsaDefVal{mpk_n100}{31,296}
\IsaDefValRaw{mpk_n100}{31296}

\IsaDefVal{mpk_n2000}{31,808}
\IsaDefValRaw{mpk_n2000}{31808}

\IsaDefVal{kem_n100}{74,400}
\IsaDefValRaw{kem_n100}{74400}

\IsaDefVal{kem_n2000}{77,472}
\IsaDefValRaw{kem_n2000}{77472}

\IsaDefVal{mode_e_ek}{1,184}
\IsaDefValRaw{mode_e_ek}{1184}

\IsaDefVal{mode_e_claim}{1,256}
\IsaDefValRaw{mode_e_claim}{1256}

\IsaDefVal{mode_e_signed_base}{6,521}
\IsaDefValRaw{mode_e_signed_base}{6521}

\IsaDefVal{lock_pub}{3,440}
\IsaDefValRaw{lock_pub}{3440}

\IsaDefVal{lock_claim}{3,475}
\IsaDefValRaw{lock_claim}{3475}

\IsaDefVal{record_echo}{3,361}
\IsaDefValRaw{record_echo}{3361}

\IsaDefVal{pre_n100}{34,691}
\IsaDefValRaw{pre_n100}{34691}

\IsaDefVal{pre_n2000}{35,203}
\IsaDefValRaw{pre_n2000}{35203}

\IsaDefVal{echo_bytes}{3,427}
\IsaDefValRaw{echo_bytes}{3427}

\IsaDefVal{rel_n100}{65,923}
\IsaDefValRaw{rel_n100}{65923}

\IsaDefVal{rel_n2000}{66,947}
\IsaDefValRaw{rel_n2000}{66947}

\IsaDefVal{sent_n100}{104,041}
\IsaDefValRaw{sent_n100}{104041}

\IsaDefVal{sent_n2000}{105,577}
\IsaDefValRaw{sent_n2000}{105577}

\IsaDefVal{enc_rel_n100}{67,082}
\IsaDefValRaw{enc_rel_n100}{67082}

\IsaDefVal{enc_rel_n2000}{68,106}
\IsaDefValRaw{enc_rel_n2000}{68106}

\IsaDefVal{om_share_n100}{35,565}
\IsaDefValRaw{om_share_n100}{35565}

\IsaDefThm{B5K}{B5K}

\IsaDefThm{B6K}{B6K}

\IsaDefThm{C1_Adaptive_E2E}{C1\_\allowbreak Adaptive\_\allowbreak E2E}

\IsaDefThm{C1_Adaptive_E2E.lemma_LS_adaptive_shamir_lazy_slice}{C1\_\allowbreak Adaptive\_\allowbreak E2E.lemma\_\allowbreak LS\_\allowbreak adaptive\_\allowbreak shamir\_\allowbreak lazy\_\allowbreak slice}
\IsaDefStmt{C1_Adaptive_E2E.lemma_LS_adaptive_shamir_lazy_slice}{\([\![\)distinct xs; 0 \(\notin\) set xs; length xs = n; f < n\(]\!]\) \(\Longrightarrow\) iid f (spmf\_of\_set UNIV)                     (\(\lambda\)cs.                       real\_ls\_rounds xs f s cs \{\} pick upd open\_upd fin k                        st0) =                   lazy\_ls\_rounds xs f s \{\} (\(\lambda\)\_. 0) pick upd open\_upd                    fin k st0}

\IsaDefThm{C1_Algebra}{C1\_\allowbreak Algebra}

\IsaDefThm{C1_Algebra.preimage_target_from_hints}{C1\_\allowbreak Algebra.preimage\_\allowbreak target\_\allowbreak from\_\allowbreak hints}
\IsaDefStmt{C1_Algebra.preimage_target_from_hints}{b = \(\beta\) - bk - (a * s + s') \(\Longrightarrow\) wf - (pt0 + s' * c0 + a * (p1 + s * c0) - (\(\beta\) - b - bk) * c0) = wf - (pt0 + a * p1)}

\IsaDefThm{C1_Algebra.star_relation}{C1\_\allowbreak Algebra.star\_\allowbreak relation}
\IsaDefStmt{C1_Algebra.star_relation}{p0 + s' * c0 + a * (p1 + s * c0) + (pk\_b \(\beta\) a s s' - \(\beta\)) * c0 = p0 + a * p1}

\IsaDefThm{C1_Algebra.two_openings_kernel}{C1\_\allowbreak Algebra.two\_\allowbreak openings\_\allowbreak kernel}
\IsaDefStmt{C1_Algebra.two_openings_kernel}{p0 + s' * c0 - (p0 + s' * c0') + a * (p1 + s * c0 - (p1 + s * c0')) + (pk\_b \(\beta\) a s s' - \(\beta\)) * (c0 - c0') = 0;\; c0 \(\neq\) c0' \(\Longrightarrow\) c0 - c0' \(\neq\) 0}

\IsaDefThm{C1_C4_P_R4096}{C1\_\allowbreak C4\_\allowbreak P\_\allowbreak R4096}
\IsaDefStmt{C1_C4_P_R4096}{sqrt 2 * C1\_Profile\_Certificates.eta\_bar 8192 eps\_128 \(\le\) post\_proof\_width sigma\_s\_deal\_dec;\; sqrt 2 * C1\_Profile\_Certificates.eta\_bar 8192 eps\_128 \(\le\) post\_proof\_width sigma\_p\_deal\_R4096;\; sqrt 2 * C1\_Profile\_Certificates.eta\_bar 4096 eps\_128 \(\le\) post\_proof\_width sigma\_pp\_deal\_R4096;\; gamma\_T * sqrt (real q\_R4096) * C1\_Profile\_Certificates.eta\_bar 8192 eps\_128 \(\le\) post\_proof\_width sigma\_pp\_deal\_R4096;\; C1\_Profile\_Certificates.eta\_bar 4096 eps\_128 \(\le\) sqrt        ((post\_proof\_width sigma\_p\_deal\_R4096) 2 -         (post\_proof\_width sigma\_pp\_deal\_R4096) 2) *       post\_proof\_width sigma\_pp\_deal\_R4096 /       post\_proof\_width sigma\_p\_deal\_R4096;\; sqrt 2 * C1\_Profile\_Certificates.eta\_bar 4096 eps\_128 < hint\_rlwe\_sigma0 34 sigma\_s\_deal\_dec sigma\_p\_deal\_R4096    sigma\_pp\_deal\_R4096    (b\_hint\_val 2 36  4096 2048 delta\_hint\_Q36);\; 3146833 / 1000000 < hint\_rlwe\_sigma0 34 sigma\_s\_deal\_f64 sigma\_p\_deal\_R4096    sigma\_pp\_deal\_R4096    (b\_hint\_val 2 36  4096 2048 delta\_hint\_Q36)}

\IsaDefThm{C1_C4_P_R4096_N2000}{C1\_\allowbreak C4\_\allowbreak P\_\allowbreak R4096\_\allowbreak N2000}
\IsaDefStmt{C1_C4_P_R4096_N2000}{sqrt 2 * C1\_Profile\_Certificates.eta\_bar 8192 eps\_128 \(\le\) post\_proof\_width sigma\_s\_deal\_dec;\; sqrt 2 * C1\_Profile\_Certificates.eta\_bar 8192 eps\_128 \(\le\) post\_proof\_width sigma\_p\_deal\_N2000;\; sqrt 2 * C1\_Profile\_Certificates.eta\_bar 4096 eps\_128 \(\le\) post\_proof\_width sigma\_pp\_deal\_N2000;\; gamma\_T * sqrt (real q\_N2000) * C1\_Profile\_Certificates.eta\_bar 8192 eps\_128 \(\le\) post\_proof\_width sigma\_pp\_deal\_N2000;\; C1\_Profile\_Certificates.eta\_bar 4096 eps\_128 \(\le\) sqrt        ((post\_proof\_width sigma\_p\_deal\_N2000) 2 -         (post\_proof\_width sigma\_pp\_deal\_N2000) 2) *       post\_proof\_width sigma\_pp\_deal\_N2000 /       post\_proof\_width sigma\_p\_deal\_N2000;\; sqrt 2 * C1\_Profile\_Certificates.eta\_bar 4096 eps\_128 < hint\_rlwe\_sigma0 667 sigma\_s\_deal\_dec sigma\_p\_deal\_N2000    sigma\_pp\_deal\_N2000    (b\_hint\_val 2 30  4096 2048 delta\_hint\_Q30);\; 3146830 / 1000000 < hint\_rlwe\_sigma0 667 sigma\_s\_deal\_f64 sigma\_p\_deal\_N2000    sigma\_pp\_deal\_N2000    (b\_hint\_val 2 30  4096 2048 delta\_hint\_Q30)}

\IsaDefThm{C1_Challenge_Hop.hyb6}{C1\_\allowbreak Challenge\_\allowbreak Hop.hyb6}
\IsaDefStmt{C1_Challenge_Hop.hyb6}{c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p  \(\varepsilon\)\_conv \(\Longrightarrow\) \(|\)spmf        (c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False          (spmf\_of\_set UNIV) A1 (chal\_real M chi post enc) absorb ask upd fin          n)        True -       spmf        (c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False          (spmf\_of\_set UNIV) A1 (chal\_unif M post) absorb ask upd fin n)        True\(|\) = mlwe.adv chi  (c1\_core.B6 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 A1 M post enc absorb ask    upd fin n)}

\IsaDefThm{C1_Dealing_Soundness}{C1\_\allowbreak Dealing\_\allowbreak Soundness}

\IsaDefThm{C1_Decoder}{C1\_\allowbreak Decoder}

\IsaDefThm{C1_Decoder.decode_comb_complete}{C1\_\allowbreak Decoder.decode\_\allowbreak comb\_\allowbreak complete}
\IsaDefStmt{C1_Decoder.decode_comb_complete}{\([\![\)decoding \(\alpha\) f who C Ph y;  2 * card (set who \(\cap\) C) + (f + 1) \(\le\) length who;  need \(\le\) card (set who - C); f + 1 \(\le\) need\(]\!]\) \(\Longrightarrow\) decode\_comb \(\alpha\) f need cs who y \(\neq\) None}

\IsaDefThm{C1_Decoder_Prob}{C1\_\allowbreak Decoder\_\allowbreak Prob}

\IsaDefThm{C1_Decoder_Prob.decode_comb_wrong_prob}{C1\_\allowbreak Decoder\_\allowbreak Prob.decode\_\allowbreak comb\_\allowbreak wrong\_\allowbreak prob}
\IsaDefStmt{C1_Decoder_Prob.decode_comb_wrong_prob}{\([\![\)decoding \(\alpha\) f who C Ph y; 2 * f + 1 \(\le\) need\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (pmf\_of\_set (C1\_Decoder\_Prob.coeffs k (length Ph)))                    \{cs.                     \(\exists\)v ag off.                        decode\_comb \(\alpha\) f need cs who y =                        Some (v, ag, off) \(\wedge\)                        \(\neg\) (v = evalv Ph 0 \(\wedge\)                                ag =                                filter                                 (\(\lambda\)i. y i = evalv Ph (\(\alpha\) i))                                 who \(\wedge\)                                off =                                filter                                 (\(\lambda\)i.                                     y i \(\neq\) evalv Ph (\(\alpha\) i))                                 who)\}                   \(\le\) real f / (real CARD('a)) k }

\IsaDefThm{C1_Gaussian_Dealing}{C1\_\allowbreak Gaussian\_\allowbreak Dealing}

\IsaDefThm{C1_Guess}{C1\_\allowbreak Guess}

\IsaDefThm{C1_Guess.guess_advantage}{C1\_\allowbreak Guess.guess\_\allowbreak advantage}
\IsaDefStmt{C1_Guess.guess_advantage}{\([\![\)lossless\_spmf G;   i w. (i, w) \(\in\) set\_spmf G \(\Longrightarrow\) i < Q\(]\!]\) \(\Longrightarrow\) spmf (guess\_game Q G) True - 1 / 2 =                   (spmf (map\_spmf snd G) True - 1 / 2) / real Q}

\IsaDefThm{C1_Hint_Hop.g5_is_hint_game}{C1\_\allowbreak Hint\_\allowbreak Hop.g5\_\allowbreak is\_\allowbreak hint\_\allowbreak game}
\IsaDefStmt{C1_Hint_Hop.g5_is_hint_game}{c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p  \(\varepsilon\)\_conv \(\Longrightarrow\) c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 rl Hs A1 chal absorb ask  upd fin n = hint\_rlwe.game D\_s D\_1 (map\_pmf dec0 (pmf\_of\_set UNIV)) n rl  (c1\_core.B5 gen samplepre D\_x \(\beta\) dec0 Hs A1 chal absorb ask upd fin)}

\IsaDefThm{C1_Hybrid}{C1\_\allowbreak Hybrid}

\IsaDefThm{C1_Hybrid.masks_close}{C1\_\allowbreak Hybrid.masks\_\allowbreak close}
\IsaDefStmt{C1_Hybrid.masks_close}{\([\![\)c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p \(\varepsilon\)\_conv;  (h, T) \(\in\) set\_spmf gen\(]\!]\) \(\Longrightarrow\) close (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp)                    (c1\_core.masks\_real D\_x D\_p a h kn)                    (c1\_core.masks\_sim samplepre D\_x D\_1 a t h T kn)}

\IsaDefThm{C1_Instances}{C1\_\allowbreak Instances}

\IsaDefThm{C1_Known_Identity}{C1\_\allowbreak Known\_\allowbreak Identity}

\IsaDefThm{C1_Known_Identity.known_scheme_to_hyb6}{C1\_\allowbreak Known\_\allowbreak Identity.known\_\allowbreak scheme\_\allowbreak to\_\allowbreak hyb6}
\IsaDefStmt{C1_Known_Identity.known_scheme_to_hyb6}{c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p  \(\varepsilon\)\_conv \(\Longrightarrow\) \(|\)spmf        (c1\_core.known\_real D\_x \(\beta\) dec0 D\_s D\_p (spmf\_of\_set UNIV) N          (spmf\_of\_set UNIV) A1 (chal\_real M chi post enc) absorb ask upd fin          n)        True -       spmf        (c1\_core.known5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False N          (spmf\_of\_set UNIV) A1 (chal\_unif M post) absorb ask upd fin n)        True\(|\) \(\le\) trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.known\_real D\_x \(\beta\) dec0 D\_s D\_p (spmf\_of\_set UNIV) N             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             n) +       (\(\sum\)i<N.           trapdoor\_ntru\_adv gen            (c1\_core.known\_ntru\_red gen D\_x \(\beta\) dec0 D\_s D\_p N              (map\_spmf fst gen) A1 (chal\_real M chi post enc) absorb ask upd              fin n i)) +       real n * (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp) +       hint\_rlwe.adv D\_s D\_1 (map\_pmf dec0 (pmf\_of\_set UNIV)) n        (c1\_core.B5K gen samplepre D\_x \(\beta\) dec0 N (map\_spmf fst gen) A1          (chal\_real M chi post enc) absorb ask upd fin) +       trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.known5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False N             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             n) +       mlwe.adv chi        (c1\_core.B6K gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 N A1 M post enc          absorb ask upd fin n)}

\IsaDefThm{C1_Locale_Discharge}{C1\_\allowbreak Locale\_\allowbreak Discharge}

\IsaDefThm{C1_Multipool_And_Bounds}{C1\_\allowbreak Multipool\_\allowbreak And\_\allowbreak Bounds}

\IsaDefThm{C1_NTRU_Hop.g5_hstar_ntru}{C1\_\allowbreak NTRU\_\allowbreak Hop.g5\_\allowbreak hstar\_\allowbreak ntru}
\IsaDefStmt{C1_NTRU_Hop.g5_hstar_ntru}{c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p  \(\varepsilon\)\_conv \(\Longrightarrow\) \(|\)spmf        (c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 rl          (map\_spmf fst gen) A1 chal absorb ask upd fin n)        True -       spmf        (c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 rl          (spmf\_of\_set UNIV) A1 chal absorb ask upd fin n)        True\(|\) = trapdoor\_ntru\_adv gen  (\(\lambda\)h.      c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 rl (return\_spmf h) A1       chal absorb ask upd fin n)}

\IsaDefThm{C1_Ntt_And_Gao}{C1\_\allowbreak Ntt\_\allowbreak And\_\allowbreak Gao}

\IsaDefThm{C1_One_Message}{C1\_\allowbreak One\_\allowbreak Message}

\IsaDefThm{C1_Pool}{C1\_\allowbreak Pool}

\IsaDefThm{C1_Profile_Certificates}{C1\_\allowbreak Profile\_\allowbreak Certificates}

\IsaDefThm{C1_Profile_Certificates.narrow_cdt_cdf}{C1\_\allowbreak Profile\_\allowbreak Certificates.narrow\_\allowbreak cdt\_\allowbreak cdf}

\IsaDefThm{C1_Quorum}{C1\_\allowbreak Quorum}

\IsaDefThm{C1_Quorum.degree_f_share_map_additive}{C1\_\allowbreak Quorum.degree\_\allowbreak f\_\allowbreak share\_\allowbreak map\_\allowbreak additive}
\IsaDefStmt{C1_Quorum.degree_f_share_map_additive}{\([\![\)1 \(\le\) f; f + 2 \(\le\) n; inj\_on \(\alpha\) \{..<n\};  preserves\_degree\_f n f \(\alpha\) G\(]\!]\) \(\Longrightarrow\) G (\(\lambda\)r. u r + v r) s - G (\(\lambda\)\_. 0) s =                   G u s - G (\(\lambda\)\_. 0) s +                   (G v s - G (\(\lambda\)\_. 0) s)}

\IsaDefThm{C1_Quorum.exact_degree_f_share_map_affine}{C1\_\allowbreak Quorum.exact\_\allowbreak degree\_\allowbreak f\_\allowbreak share\_\allowbreak map\_\allowbreak affine}
\IsaDefStmt{C1_Quorum.exact_degree_f_share_map_affine}{\([\![\)prime CARD('f); 1 \(\le\) f; f + 2 \(\le\) n; inj\_on \(\alpha\) \{..<n\};  preserves\_degree\_f n f \(\alpha\) G\(]\!]\) \(\Longrightarrow\) is\_affine\_map G}

\IsaDefThm{C1_Quorum.honest_is_certified}{C1\_\allowbreak Quorum.honest\_\allowbreak is\_\allowbreak certified}
\IsaDefStmt{C1_Quorum.honest_is_certified}{\([\![\)finite S; H \(\subseteq\) S; H \(\cap\) C = \{\};  2 * f + 1 \(\le\) card H;   i.     \([\![\)i \(\in\) S; i \(\notin\) C\(]\!]\)     \(\Longrightarrow\) y i = poly Ph (\(\alpha\) i)\(]\!]\) \(\Longrightarrow\) 2 * f + 1 \(\le\) card (agreeing \(\alpha\) Ph y S)}

\IsaDefThm{C1_Quorum.off_polynomial_is_corrupt}{C1\_\allowbreak Quorum.off\_\allowbreak polynomial\_\allowbreak is\_\allowbreak corrupt}
\IsaDefStmt{C1_Quorum.off_polynomial_is_corrupt}{\([\![\)finite S; inj\_on \(\alpha\) S; card (S \(\cap\) C) \(\le\) f;   i.     \([\![\)i \(\in\) S; i \(\notin\) C\(]\!]\)     \(\Longrightarrow\) y i = poly Ph (\(\alpha\) i);  degree Ph \(\le\) f; degree P \(\le\) f;  2 * f + 1 \(\le\) card (agreeing \(\alpha\) P y S); i \(\in\) S;  y i \(\neq\) poly P (\(\alpha\) i)\(]\!]\) \(\Longrightarrow\) i \(\in\) C}

\IsaDefThm{C1_Release}{C1\_\allowbreak Release}

\IsaDefThm{C1_Secrecy}{C1\_\allowbreak Secrecy}

\IsaDefThm{C1_Shamir_Sim}{C1\_\allowbreak Shamir\_\allowbreak Sim}

\IsaDefThm{C1_Shamir_Sim.pool_view_from_aggregates}{C1\_\allowbreak Shamir\_\allowbreak Sim.pool\_\allowbreak view\_\allowbreak from\_\allowbreak aggregates}
\IsaDefStmt{C1_Shamir_Sim.pool_view_from_aggregates}{\([\![\)distinct xs; 0 \(\notin\) set xs; length xs = n; d < n; distinct js;  set js \(\subseteq\) \{..<n\}; length js \(\le\) d\(]\!]\) \(\Longrightarrow\) iid d (spmf\_of\_set UNIV)                     (\(\lambda\)cS.                       iid d (spmf\_of\_set UNIV)                         (\(\lambda\)c3s.                           iid d (spmf\_of\_set UNIV)                             (\(\lambda\)c1s.                               iid d (spmf\_of\_set UNIV)                                 (\(\lambda\)c0s.                                   iid d (spmf\_of\_set UNIV)                                     (\(\lambda\)cS'. return\_spmf  (pool\_view n js a h c0 (shr xs s' cS') (shr xs s cS) (shr xs p0 c0s)    (shr xs p1 c1s) (shr xs p3 c3s))))))) =                   iid (length js) (spmf\_of\_set UNIV)                     (\(\lambda\)us.                       iid d (spmf\_of\_set UNIV)                         (\(\lambda\)k3.                           iid d (spmf\_of\_set UNIV)                             (\(\lambda\)k1.                               iid d (spmf\_of\_set UNIV)                                 (\(\lambda\)kw.                                   iid d (spmf\_of\_set UNIV)                                     (\(\lambda\)kv. return\_spmf  (agg\_view n js a h c0 (shr xs (s' + a * s) kv)    (shr xs (p0 + a * p1 + h * p3) kw) (shr xs (p1 + s * c0) k1)    (shr xs p3 k3) us))))))}

\IsaDefThm{C1_Sortition_Cohort}{C1\_\allowbreak Sortition\_\allowbreak Cohort}

\IsaDefThm{C1_Usable}{C1\_\allowbreak Usable}

\IsaDefThm{C1_Usable.anisotropic_split_lazy_designation}{C1\_\allowbreak Usable.anisotropic\_\allowbreak split\_\allowbreak lazy\_\allowbreak designation}
\IsaDefStmt{C1_Usable.anisotropic_split_lazy_designation}{\([\![\)finite A; k + r \(\le\) card A\(]\!]\) \(\Longrightarrow\) lazy\_anisotropic\_dealers K \(\Phi\) A r init pick upd fin                    k =                   real\_anisotropic\_dealers K \(\Phi\) A init pick upd fin k}

\IsaDefThm{Conf_C1}{Conf\_\allowbreak C1}

\IsaDefThm{G1_eta_Z_bound}{G1\_\allowbreak eta\_\allowbreak Z\_\allowbreak bound}
\IsaDefStmt{G1_eta_Z_bound}{\([\![\)0 < n; 0 < \(\varepsilon\)\(]\!]\) \(\Longrightarrow\) eta\_Z n \(\varepsilon\)                   \(\le\) C1\_Locale\_Discharge.eta\_bar n \(\varepsilon\)}

\IsaDefThm{G5_dgauss_vec_tail}{G5\_\allowbreak dgauss\_\allowbreak vec\_\allowbreak tail}
\IsaDefStmt{G5_dgauss_vec_tail}{\([\![\)0 < \(\sigma\); 0 < t\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (dgauss\_vec \(\sigma\))                    \{x. \(\exists\)i. t \(\le\) \(|\)real\_of\_int (x \$ i)\(|\)\}                   \(\le\) 2 * real CARD('n) *                         exp (- t 2 / (2 * \(\sigma\) 2))}

\IsaDefThm{K_klss}{K\_\allowbreak klss}

\IsaDefThm{Lattice_Gaussian_Proofs}{Lattice\_\allowbreak Gaussian\_\allowbreak Proofs}

\IsaDefThm{anisotropic_dealing_close_lazy_designation_spmf}{anisotropic\_\allowbreak dealing\_\allowbreak close\_\allowbreak lazy\_\allowbreak designation\_\allowbreak spmf}
\IsaDefStmt{anisotropic_dealing_close_lazy_designation_spmf}{\([\![\)finite A; k + r \(\le\) card A; 0 \(\le\) \(\varepsilon\);   j.     j \(\in\) A \(\Longrightarrow\)     close \(\varepsilon\) (spmf\_of\_pmf (D j))      (spmf\_of\_pmf (split\_dealing\_pmf (HK j) \(\Phi\)))\(]\!]\) \(\Longrightarrow\) close (real (card A) * \(\varepsilon\))                    (real\_dealing\_adaptive\_spmf d0 D A init pick upd fin k)                    (lazy\_dealing\_anisotropic\_spmf d0 HK \(\Phi\) A r init pick                      upd fin k)}

\IsaDefThm{anisotropic_lemma_x_dkg_mh}{anisotropic\_\allowbreak lemma\_\allowbreak x\_\allowbreak dkg\_\allowbreak mh}
\IsaDefStmt{anisotropic_lemma_x_dkg_mh}{\([\![\)finite A; n - f \(\le\) card A + bad; k + bad \(\le\) f;  m\_h + 2 * f \(\le\) n\(]\!]\) \(\Longrightarrow\) lazy\_anisotropic\_dealers K \(\Phi\) A m\_h init pick upd fin                    k =                   real\_anisotropic\_dealers K \(\Phi\) A init pick upd fin k}

\IsaDefThm{anisotropic_lemma_x_pool_r1}{anisotropic\_\allowbreak lemma\_\allowbreak x\_\allowbreak pool\_\allowbreak r1}
\IsaDefStmt{anisotropic_lemma_x_pool_r1}{\([\![\)finite A; f + 1 \(\le\) card A + bad; k + bad \(\le\) f\(]\!]\) \(\Longrightarrow\) lazy\_anisotropic\_dealers K \(\Phi\) A 1 init pick upd fin                    k =                   real\_anisotropic\_dealers K \(\Phi\) A init pick upd fin k}

\IsaDefThm{anisotropic_non_exchangeable_marginals_still_simulated}{anisotropic\_\allowbreak non\_\allowbreak exchangeable\_\allowbreak marginals\_\allowbreak still\_\allowbreak simulated}
\IsaDefStmt{anisotropic_non_exchangeable_marginals_still_simulated}{map\_pmf (\(\lambda\)(\(\kappa\), f). \(\kappa\) 0 + f 0)  (pair\_pmf    (Pi\_pmf \{0, 1\} 0      (\(\lambda\)j. if j = 0 then return\_pmf 0 else pmf\_of\_set \{- 1, 1\}))    (Pi\_pmf \{0, 1\} 0 (\(\lambda\)\_. pmf\_of\_set \{- 1, 1\}))) \(\neq\) map\_pmf (\(\lambda\)(\(\kappa\), f). \(\kappa\) 1 + f 1)  (pair\_pmf    (Pi\_pmf \{0, 1\} 0      (\(\lambda\)j. if j = 0 then return\_pmf 0 else pmf\_of\_set \{- 1, 1\}))    (Pi\_pmf \{0, 1\} 0 (\(\lambda\)\_. pmf\_of\_set \{- 1, 1\})));\; map\_pmf (\(\lambda\)(\(\kappa\), f). (\(\kappa\) 0 + f 0, \(\kappa\) 1 + f 1))  (pair\_pmf    (Pi\_pmf \{0, 1\} 0      (\(\lambda\)j. if j = 0 then return\_pmf 0 else pmf\_of\_set \{- 1, 1\}))    (Pi\_pmf \{0, 1\} 0 (\(\lambda\)\_. pmf\_of\_set \{- 1, 1\}))) \(\neq\) map\_pmf (\(\lambda\)(\(\kappa\), f). (\(\kappa\) 1 + f 1, \(\kappa\) 0 + f 0))  (pair\_pmf    (Pi\_pmf \{0, 1\} 0      (\(\lambda\)j. if j = 0 then return\_pmf 0 else pmf\_of\_set \{- 1, 1\}))    (Pi\_pmf \{0, 1\} 0 (\(\lambda\)\_. pmf\_of\_set \{- 1, 1\})));\; 0 < pmf (map\_pmf           (\(\lambda\)(\(\kappa\), f). (\(\kappa\) 0 + f 0, \(\kappa\) 1 + f 1))           (pair\_pmf             (Pi\_pmf \{0, 1\} 0               (\(\lambda\)j.                   if j = 0 then return\_pmf 0 else pmf\_of\_set \{- 1, 1\}))             (Pi\_pmf \{0, 1\} 0 (\(\lambda\)\_. pmf\_of\_set \{- 1, 1\}))))      (1, 2);\; pmf (map\_pmf (\(\lambda\)(\(\kappa\), f). (\(\kappa\) 0 + f 0, \(\kappa\) 1 + f 1))       (pair\_pmf         (Pi\_pmf \{0, 1\} 0           (\(\lambda\)j. if j = 0 then return\_pmf 0 else pmf\_of\_set \{- 1, 1\}))         (Pi\_pmf \{0, 1\} 0 (\(\lambda\)\_. pmf\_of\_set \{- 1, 1\}))))  (2, 1) = 0;\; k \(\le\) 1 \(\Longrightarrow\) lazy\_anisotropic\_dealers  (\(\lambda\)j. if j = 0 then return\_pmf 0 else pmf\_of\_set \{- 1, 1\})  (pmf\_of\_set \{- 1, 1\}) \{0, 1\} 1 init pick upd fin k = real\_anisotropic\_dealers  (\(\lambda\)j. if j = 0 then return\_pmf 0 else pmf\_of\_set \{- 1, 1\})  (pmf\_of\_set \{- 1, 1\}) \{0, 1\} init pick upd fin k}

\IsaDefThm{anisotropic_split_lazy_designation}{anisotropic\_\allowbreak split\_\allowbreak lazy\_\allowbreak designation}
\IsaDefStmt{anisotropic_split_lazy_designation}{\([\![\)finite A; k + r \(\le\) card A\(]\!]\) \(\Longrightarrow\) lazy\_anisotropic\_dealers K \(\Phi\) A r init pick upd fin                    k =                   real\_anisotropic\_dealers K \(\Phi\) A init pick upd fin k}

\IsaDefThm{anisotropic_split_lazy_designation_spmf}{anisotropic\_\allowbreak split\_\allowbreak lazy\_\allowbreak designation\_\allowbreak spmf}
\IsaDefStmt{anisotropic_split_lazy_designation_spmf}{\([\![\)finite A; k + r \(\le\) card A\(]\!]\) \(\Longrightarrow\) lazy\_anisotropic\_spmf K \(\Phi\) A r init pick upd fin k =                   real\_anisotropic\_spmf K \(\Phi\) A init pick upd fin k}

\IsaDefThm{approve_time_incarnation_exclusive}{approve\_\allowbreak time\_\allowbreak incarnation\_\allowbreak exclusive}
\IsaDefStmt{approve_time_incarnation_exclusive}{\([\![\)gsys.reach st; (i, g, k, c1) \(\in\) gshares st;  gsys.later st st'\(]\!]\) \(\Longrightarrow\) gapproved st' (g, k) = Some c1;\; \([\![\)gsys.reach st; (i, g, k, c1) \(\in\) gshares st;  gsys.later st st'\(]\!]\) \(\Longrightarrow\) k < next\_inc st' g;\; \([\![\)gsys.reach st; (i, g, k, c1) \(\in\) gshares st; gsys.later st st';  (j, g, k, c2) \(\in\) gshares st'\(]\!]\) \(\Longrightarrow\) c2 = c1;\; \([\![\)gsys.reach st; (i, g, k, c1) \(\in\) gshares st; gsys.later st st';  gstep st' (ApproveClaim g k2 c\_next) = Some st''\(]\!]\) \(\Longrightarrow\) k < k2}

\IsaDefThm{arbitrary_board_budget_bound}{arbitrary\_\allowbreak board\_\allowbreak budget\_\allowbreak bound}
\IsaDefStmt{arbitrary_board_budget_bound}{\([\![\)c1\_board n f lq eq;  execution.reach c1\_board.binit (c1\_board.bstep n f Q lq eq dig) st\(]\!]\) \(\Longrightarrow\) card                    \{p. \(\exists\)i u ra rec ident.                           (i, p, u, ra, rec, ident) \(\in\) homega st\}                   \(\le\) Q}

\IsaDefThm{arbitrary_board_homega_hrel_budget_bound}{arbitrary\_\allowbreak board\_\allowbreak homega\_\allowbreak hrel\_\allowbreak budget\_\allowbreak bound}
\IsaDefStmt{arbitrary_board_homega_hrel_budget_bound}{\([\![\)c1\_board n f lq eq;  execution.reach c1\_board.binit (c1\_board.bstep n f Q lq eq dig) st\(]\!]\) \(\Longrightarrow\) card                    \{p. \(\exists\)u ra rec ident L.                           c1\_board.lquorum n lq st (p, u, ra, rec, ident) L\}                   \(\le\) Q;\; \([\![\)c1\_board n f lq eq;  execution.reach c1\_board.binit (c1\_board.bstep n f Q lq eq dig) st\(]\!]\) \(\Longrightarrow\) card                    (\{p. \(\exists\)i u ra rec ident.                            (i, p, u, ra, rec, ident)                            \(\in\) homega st\} \(\cup\)                     \{p. \(\exists\)i u ra rec ident w.                            (i, (p, u, ra, rec, ident), w)                            \(\in\) bstate.hrel st\})                   \(\le\) Q}

\IsaDefThm{async_cohort_n10000_1255_128bit}{async\_\allowbreak cohort\_\allowbreak n10000\_\allowbreak 1255\_\allowbreak 128bit}
\IsaDefStmt{async_cohort_n10000_1255_128bit}{\([\![\)C \(\subseteq\) \{..<10000\}; card C \(\le\) 3333\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (uniform\_cohort 10000 1255)                    \{D. 628 \(\le\) card (D \(\cap\) C)\}                   \(\le\) 1 / 2 128 ;\; \([\![\)C \(\subseteq\) \{..<10000\}; card C \(\le\) 3333\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (uniform\_cohort 10000 1255)                    \{D. card (D - C) < 628\}                   \(\le\) 1 / 2 128 }

\IsaDefThm{async_cohort_n2000_811_128bit}{async\_\allowbreak cohort\_\allowbreak n2000\_\allowbreak 811\_\allowbreak 128bit}
\IsaDefStmt{async_cohort_n2000_811_128bit}{\([\![\)C \(\subseteq\) \{..<2000\}; card C \(\le\) 666\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (uniform\_cohort 2000 811)                    \{D. 406 \(\le\) card (D \(\cap\) C)\}                   \(\le\) 1 / 2 128 ;\; \([\![\)C \(\subseteq\) \{..<2000\}; card C \(\le\) 666\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (uniform\_cohort 2000 811)                    \{D. card (D - C) < 406\}                   \(\le\) 1 / 2 128 }

\IsaDefThm{board_release_reachable}{board\_\allowbreak release\_\allowbreak reachable}
\IsaDefStmt{board_release_reachable}{\(\exists\)st.    execution.reach c1\_board.binit (c1\_board.bstep 4 1 8 3 3 Pair) st \(\wedge\)    (1, (0, 0, ra, rec, ident), w) \(\in\) bstate.hrel st}

\IsaDefThm{c1_P_R4096_N2000_hint_hard_dgauss}{c1\_\allowbreak P\_\allowbreak R4096\_\allowbreak N2000\_\allowbreak hint\_\allowbreak hard\_\allowbreak dgauss}
\IsaDefStmt{c1_P_R4096_N2000_hint_hard_dgauss}{\([\![\) h T.             (h, T) \(\in\) set\_spmf gen \(\Longrightarrow\)             valid\_lat\_basis T (ntru\_lat emb\_rq4096 h)              (124 / 100 * sqrt 4611686018427322369);  1 -  measure\_pmf.prob   (replicate\_pmf 2 30      (map\_pmf (dec0\_rq4096 2 50 ) (pmf\_of\_set UNIV)))   (spec\_good 2 30  M\_int\_rq4096     (ld\_b\_hint 2 30  4096 2048 (42521 / 10 8 )))  \(\le\) ld\_eps\_128\(]\!]\) \(\Longrightarrow\) c1\_hint\_hard gen                    (samplepre\_gpv emb\_rq4096 (ld\_post\_width 9603838836))                    (map\_pmf emb\_rq4096                      (dgauss\_vec (ld\_post\_width 9603838836)))                    (4 * ld\_eps\_128 + 4 * ld\_eps\_128 2)                    (dec0\_rq4096 2 50 )                    (map\_pmf emb\_rq4096                      (dgauss\_vec                        (sqrt 667 *                         ld\_post\_width                          (7120816245988179 / 2 50 ))))                    (map\_pmf emb\_rq4096                      (dgauss\_vec                        (sqrt                          ((ld\_post\_width 19938100000) 2 -                           (ld\_post\_width 9603838836) 2))))                    (map\_pmf emb\_rq4096                      (dgauss\_vec (ld\_post\_width 19938100000)))                    (ld\_eps\_128 / (1 - ld\_eps\_128)) 2 30                     (map\_pmf emb\_rq4096                      (dgauss\_vec                        (ld\_sigma0 667                          (7120816245988179 / 2 50 )                          19938100000 9603838836                          (ld\_b\_hint 2 30  4096 2048                            (42521 / 10 8 )))))                    (K\_klss emb\_rq4096 M\_int\_rq4096                      (map\_pmf (dec0\_rq4096 2 50 )                        (pmf\_of\_set UNIV))                      2 30                       (ld\_b\_hint 2 30  4096 2048                        (42521 / 10 8 ))                      (ld\_sigma0 667 (7120816245988179 / 2 50 )                        19938100000 9603838836                        (ld\_b\_hint 2 30  4096 2048                          (42521 / 10 8 )))                      (sqrt 667 *                       ld\_post\_width                        (7120816245988179 / 2 50 ))                      (sqrt                        ((ld\_post\_width 19938100000) 2 -                         (ld\_post\_width 9603838836) 2)))                    ld\_eps\_128 ld\_eps\_128;\; \([\![\) h T.             (h, T) \(\in\) set\_spmf gen \(\Longrightarrow\)             valid\_lat\_basis T (ntru\_lat emb\_rq4096 h)              (124 / 100 * sqrt 4611686018427322369);  1 -  measure\_pmf.prob   (replicate\_pmf 2 30      (map\_pmf (dec0\_rq4096 2 50 ) (pmf\_of\_set UNIV)))   (spec\_good 2 30  M\_int\_rq4096     (ld\_b\_hint 2 30  4096 2048 (42521 / 10 8 )))  \(\le\) ld\_eps\_128\(]\!]\) \(\Longrightarrow\) map\_pmf emb\_rq4096                    (dgauss\_vec (ld\_post\_width 9603838836)) \(\neq\)                   pmf\_of\_set UNIV;\; \([\![\) h T.             (h, T) \(\in\) set\_spmf gen \(\Longrightarrow\)             valid\_lat\_basis T (ntru\_lat emb\_rq4096 h)              (124 / 100 * sqrt 4611686018427322369);  1 -  measure\_pmf.prob   (replicate\_pmf 2 30      (map\_pmf (dec0\_rq4096 2 50 ) (pmf\_of\_set UNIV)))   (spec\_good 2 30  M\_int\_rq4096     (ld\_b\_hint 2 30  4096 2048 (42521 / 10 8 )))  \(\le\) ld\_eps\_128\(]\!]\) \(\Longrightarrow\) map\_pmf emb\_rq4096                    (dgauss\_vec                      (ld\_sigma0 667 (7120816245988179 / 2 50 )                        19938100000 9603838836                        (ld\_b\_hint 2 30  4096 2048                          (42521 / 10 8 )))) \(\neq\)                   pmf\_of\_set UNIV}

\IsaDefThm{c1_P_R4096_hint_hard_dgauss}{c1\_\allowbreak P\_\allowbreak R4096\_\allowbreak hint\_\allowbreak hard\_\allowbreak dgauss}
\IsaDefStmt{c1_P_R4096_hint_hard_dgauss}{\([\![\) h T.             (h, T) \(\in\) set\_spmf gen \(\Longrightarrow\)             valid\_lat\_basis T (ntru\_lat emb\_rq4096 h)              (124 / 100 * sqrt 2305843009213554689);  1 -  measure\_pmf.prob   (replicate\_pmf 2 36      (map\_pmf (dec0\_rq4096 2 49 ) (pmf\_of\_set UNIV)))   (spec\_good 2 36  M\_int\_rq4096     (ld\_b\_hint 2 36  4096 2048 (53145 / 10 9 )))  \(\le\) ld\_eps\_128\(]\!]\) \(\Longrightarrow\) c1\_hint\_hard gen                    (samplepre\_gpv emb\_rq4096 (ld\_post\_width 6790939566))                    (map\_pmf emb\_rq4096                      (dgauss\_vec (ld\_post\_width 6790939566)))                    (4 * ld\_eps\_128 + 4 * ld\_eps\_128 2)                    (dec0\_rq4096 2 49 )                    (map\_pmf emb\_rq4096                      (dgauss\_vec                        (sqrt 34 *                         ld\_post\_width                          (7120816245988179 / 2 50 ))))                    (map\_pmf emb\_rq4096                      (dgauss\_vec                        (sqrt                          ((ld\_post\_width 142401000000) 2 -                           (ld\_post\_width 6790939566) 2))))                    (map\_pmf emb\_rq4096                      (dgauss\_vec (ld\_post\_width 142401000000)))                    (ld\_eps\_128 / (1 - ld\_eps\_128)) 2 36                     (map\_pmf emb\_rq4096                      (dgauss\_vec                        (ld\_sigma0 34                          (7120816245988179 / 2 50 )                          142401000000 6790939566                          (ld\_b\_hint 2 36  4096 2048                            (53145 / 10 9 )))))                    (K\_klss emb\_rq4096 M\_int\_rq4096                      (map\_pmf (dec0\_rq4096 2 49 )                        (pmf\_of\_set UNIV))                      2 36                       (ld\_b\_hint 2 36  4096 2048                        (53145 / 10 9 ))                      (ld\_sigma0 34 (7120816245988179 / 2 50 )                        142401000000 6790939566                        (ld\_b\_hint 2 36  4096 2048                          (53145 / 10 9 )))                      (sqrt 34 *                       ld\_post\_width                        (7120816245988179 / 2 50 ))                      (sqrt                        ((ld\_post\_width 142401000000) 2 -                         (ld\_post\_width 6790939566) 2)))                    ld\_eps\_128 ld\_eps\_128;\; \([\![\) h T.             (h, T) \(\in\) set\_spmf gen \(\Longrightarrow\)             valid\_lat\_basis T (ntru\_lat emb\_rq4096 h)              (124 / 100 * sqrt 2305843009213554689);  1 -  measure\_pmf.prob   (replicate\_pmf 2 36      (map\_pmf (dec0\_rq4096 2 49 ) (pmf\_of\_set UNIV)))   (spec\_good 2 36  M\_int\_rq4096     (ld\_b\_hint 2 36  4096 2048 (53145 / 10 9 )))  \(\le\) ld\_eps\_128\(]\!]\) \(\Longrightarrow\) map\_pmf emb\_rq4096                    (dgauss\_vec (ld\_post\_width 6790939566)) \(\neq\)                   pmf\_of\_set UNIV;\; \([\![\) h T.             (h, T) \(\in\) set\_spmf gen \(\Longrightarrow\)             valid\_lat\_basis T (ntru\_lat emb\_rq4096 h)              (124 / 100 * sqrt 2305843009213554689);  1 -  measure\_pmf.prob   (replicate\_pmf 2 36      (map\_pmf (dec0\_rq4096 2 49 ) (pmf\_of\_set UNIV)))   (spec\_good 2 36  M\_int\_rq4096     (ld\_b\_hint 2 36  4096 2048 (53145 / 10 9 )))  \(\le\) ld\_eps\_128\(]\!]\) \(\Longrightarrow\) map\_pmf emb\_rq4096                    (dgauss\_vec                      (ld\_sigma0 34 (7120816245988179 / 2 50 )                        142401000000 6790939566                        (ld\_b\_hint 2 36  4096 2048                          (53145 / 10 9 )))) \(\neq\)                   pmf\_of\_set UNIV}

\IsaDefThm{c1_adaptive_e2e}{c1\_\allowbreak adaptive\_\allowbreak e2e}

\IsaDefThm{c1_board_profiles}{c1\_\allowbreak board\_\allowbreak profiles}
\IsaDefStmt{c1_board_profiles}{c1\_board 4 1 3 3 \(\wedge\) c1\_board 100 33 67 67 \(\wedge\) c1\_board 2000 666 1334 1334}

\IsaDefThm{c1_hint_hard}{c1\_\allowbreak hint\_\allowbreak hard}

\IsaDefThm{c1_hint_hard_concrete_dgauss_witness_2_neg20}{c1\_\allowbreak hint\_\allowbreak hard\_\allowbreak concrete\_\allowbreak dgauss\_\allowbreak witness\_\allowbreak 2\_\allowbreak neg20}
\IsaDefStmt{c1_hint_hard_concrete_dgauss_witness_2_neg20}{c1\_hint\_hard (return\_spmf (0, T\_z2)) (samplepre\_gpv emb\_z2 4)  (map\_pmf emb\_z2 (dgauss\_vec 4))  (4 * (1 / 2) 20  + 4 * (1 / 2) 20  2) id  (map\_pmf emb\_z2 (dgauss\_vec 4)) (map\_pmf emb\_z2 (dgauss\_vec 4))  (map\_pmf emb\_z2 (dgauss\_vec (sqrt 32)))  ((1 / 2) 20  / (1 - (1 / 2) 20 )) 1  (map\_pmf emb\_z2 (dgauss\_vec 2))  (K\_klss emb\_z2 M\_z2 (map\_pmf id (pmf\_of\_set UNIV)) 1 1 2 4 4)  (1 / 2) 20  0;\; 4 * (1 / 2) 20  + 4 * (1 / 2) 20  2 < 1 / 10 5 ;\; (1 / 2) 20  / (1 - (1 / 2) 20 ) < 1 / 10 5 ;\; 4 * (1 / 2) 20  + 2 * 0 < 1 / 10 5 ;\; map\_pmf emb\_z2 (dgauss\_vec 4) \(\neq\) pmf\_of\_set UNIV}

\IsaDefThm{certificate_unique}{certificate\_\allowbreak unique}
\IsaDefStmt{certificate_unique}{\([\![\)S \(\subseteq\) \{..<n\}; inj\_on \(\alpha\) S; n + f + 1 \(\le\) 2 * q;  degree P \(\le\) f; degree Q \(\le\) f; q \(\le\) card (agreeing \(\alpha\) P y S);  q \(\le\) card (agreeing \(\alpha\) Q y S)\(]\!]\) \(\Longrightarrow\) P = Q}

\IsaDefThm{certified_cut_rank_closed}{certified\_\allowbreak cut\_\allowbreak rank\_\allowbreak closed}
\IsaDefStmt{certified_cut_rank_closed}{\([\![\)finite C; card C \(\le\) f; f < card V;   v t u.     \([\![\)v \(\in\) V - C; u \(\in\) Q; t \(\in\) seen v; rk t < rk u\(]\!]\)     \(\Longrightarrow\) t \(\in\) Q;   v. v \(\in\) V - C \(\Longrightarrow\) t \(\in\) seen v; u \(\in\) Q;  rk t < rk u\(]\!]\) \(\Longrightarrow\) t \(\in\) Q}

\IsaDefThm{certified_is_honest}{certified\_\allowbreak is\_\allowbreak honest}
\IsaDefStmt{certified_is_honest}{\([\![\)finite S; inj\_on \(\alpha\) S; card (S \(\cap\) C) \(\le\) f;   i.     \([\![\)i \(\in\) S; i \(\notin\) C\(]\!]\)     \(\Longrightarrow\) y i = poly Ph (\(\alpha\) i);  degree Ph \(\le\) f; degree P \(\le\) f;  2 * f + 1 \(\le\) card (agreeing \(\alpha\) P y S)\(]\!]\) \(\Longrightarrow\) P = Ph}

\IsaDefThm{check_narrow_cdt_tv_sound}{check\_\allowbreak narrow\_\allowbreak cdt\_\allowbreak tv\_\allowbreak sound}
\IsaDefStmt{check_narrow_cdt_tv_sound}{check\_narrow\_cdt\_tv tail mant e B\_num B\_den \(\Longrightarrow\) cdt\_abs\_tv (real\_of\_int mant * 2 powr real\_of\_int e)  (narrow\_cdt\_pmf\_num tail mant e) \(\le\) real\_of\_int B\_num / real\_of\_int B\_den}

\IsaDefThm{cholesky_diag_ge_sigma_prime}{cholesky\_\allowbreak diag\_\allowbreak ge\_\allowbreak sigma\_\allowbreak prime}
\IsaDefStmt{cholesky_diag_ge_sigma_prime}{\([\![\)upper\_triangular U; pos\_diag U; 0 < \(\sigma\)';  Lattice\_Gaussian\_Proofs.loewner\_le (\(\sigma\)' 2 * R mat 1)   (U ** Finite\_Cartesian\_Product.transpose U)\(]\!]\) \(\Longrightarrow\) \(\sigma\)' \(\le\) U \$ i \$ i}

\IsaDefThm{cholesky_sample_d_close}{cholesky\_\allowbreak sample\_\allowbreak d\_\allowbreak close}
\IsaDefStmt{cholesky_sample_d_close}{\([\![\)upper\_triangular U; pos\_diag U; 0 < \(\sigma\)';  Lattice\_Gaussian\_Proofs.loewner\_le (\(\sigma\)' 2 * R mat 1)   (U ** Finite\_Cartesian\_Product.transpose U);  dual\_tail\_1d \(\sigma\)' \(\le\) \(\varepsilon\)1; \(\varepsilon\)1 < 1\(]\!]\) \(\Longrightarrow\) 1 / 2 *                   (\(\sum\) \(\infty\)z.                      \(|\)pmf (cholesky\_sample\_d U c) z -                            pmf (Lattice\_Gaussian\_Proofs.dgauss\_mat                                  (U ** Finite\_Cartesian\_Product.transpose U)                                  c)                             z\(|\))                   \(\le\) 1 / 2 *                         (((1 + \(\varepsilon\)1) /                           (1 - \(\varepsilon\)1)) CARD('n)  -                          1);\; \([\![\)upper\_triangular U; pos\_diag U; 0 < \(\sigma\)';  Lattice\_Gaussian\_Proofs.loewner\_le (\(\sigma\)' 2 * R mat 1)   (U ** Finite\_Cartesian\_Product.transpose U);  dual\_tail\_1d \(\sigma\)' \(\le\) \(\varepsilon\)1; \(\varepsilon\)1 < 1\(]\!]\) \(\Longrightarrow\) close                    (1 / 2 *                     (((1 + \(\varepsilon\)1) /                       (1 - \(\varepsilon\)1)) CARD('n)  -                      1))                    (spmf\_of\_pmf (cholesky\_sample\_d U c))                    (spmf\_of\_pmf                      (Lattice\_Gaussian\_Proofs.dgauss\_mat                        (U ** Finite\_Cartesian\_Product.transpose U) c))}

\IsaDefThm{cohort_anon_cut_n2000_m78_anisotropic_r1}{cohort\_\allowbreak anon\_\allowbreak cut\_\allowbreak n2000\_\allowbreak m78\_\allowbreak anisotropic\_\allowbreak r1}
\IsaDefStmt{cohort_anon_cut_n2000_m78_anisotropic_r1}{\([\![\)C \(\subseteq\) \{..<2000\}; card C \(\le\) 666;   L. L \(\in\) n\_subsets 2000 78 \(\Longrightarrow\) finite (cut\_of L);   L.     L \(\in\) n\_subsets 2000 78 \(\Longrightarrow\)     L - C \(\subseteq\) cut\_of L - C;   L.     \([\![\)L \(\in\) n\_subsets 2000 78; \(\neg\) L \(\subseteq\) C\(]\!]\)     \(\Longrightarrow\) k\_of L + 1 \(\le\) card (cut\_of L - C)\(]\!]\) \(\Longrightarrow\) \(|\)measure\_pmf.prob                          (uniform\_cohort 2000 78                             (\(\lambda\)L.                               real\_anisotropic\_dealers K \(\Phi\)                                (cut\_of L - C) (init L) (pick L) (upd L)                                (fin L) (k\_of L)))                          E -                         measure\_pmf.prob                          (uniform\_cohort 2000 78                             (\(\lambda\)L.                               if \(\neg\) L \(\subseteq\) C                               then lazy\_anisotropic\_dealers K \(\Phi\)                                     (cut\_of L - C) 1 (init L) (pick L)                                     (upd L) (fin L) (k\_of L)                               else fallback L))                          E\(|\)                   \(\le\) 1 / 2 128 }

\IsaDefThm{cohort_async_n2000_811_anisotropic_r1}{cohort\_\allowbreak async\_\allowbreak n2000\_\allowbreak 811\_\allowbreak anisotropic\_\allowbreak r1}
\IsaDefStmt{cohort_async_n2000_811_anisotropic_r1}{\([\![\)C \(\subseteq\) \{..<2000\}; card C \(\le\) 666;   D.     D \(\in\) n\_subsets 2000 811 \(\Longrightarrow\) qual\_of D \(\subseteq\) D;   D.     D \(\in\) n\_subsets 2000 811 \(\Longrightarrow\)     406 \(\le\) card (qual\_of D)\(]\!]\) \(\Longrightarrow\) \(|\)measure\_pmf.prob                          (uniform\_cohort 2000 811                             (\(\lambda\)D.                               real\_anisotropic\_dealers K \(\Phi\)                                (qual\_of D - C) (init D) (pick D) (upd D)                                (fin D) 0))                          E -                         measure\_pmf.prob                          (uniform\_cohort 2000 811                             (\(\lambda\)D.                               if card (D \(\cap\) C) < 406                               then lazy\_anisotropic\_dealers K \(\Phi\)                                     (qual\_of D - C) 1 (init D) (pick D)                                     (upd D) (fin D) 0                               else fallback D))                          E\(|\)                   \(\le\) 1 / 2 128 ;\; \([\![\)C \(\subseteq\) \{..<2000\}; card C \(\le\) 666;   D.     D \(\in\) n\_subsets 2000 811 \(\Longrightarrow\) qual\_of D \(\subseteq\) D;   D.     D \(\in\) n\_subsets 2000 811 \(\Longrightarrow\)     406 \(\le\) card (qual\_of D)\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (uniform\_cohort 2000 811)                    \{D. card (D - C) < 406\}                   \(\le\) 1 / 2 128 }

\IsaDefThm{conflicting_decision_seals}{conflicting\_\allowbreak decision\_\allowbreak seals}
\IsaDefStmt{conflicting_decision_seals}{\([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;  s' \(\in\) decided (cst st) i; conflict s s';  execution.later   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st   st'\(]\!]\) \(\Longrightarrow\) (j, p, s) \(\notin\) hpre st';\; \([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;  s' \(\in\) decided (cst st) i; conflict s s';  execution.later   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st   st'\(]\!]\) \(\Longrightarrow\) (j, p, s, w) \(\notin\) pstate.hrel st'}

\IsaDefThm{csr_mlwe_context.lemma_csr_advantage}{csr\_\allowbreak mlwe\_\allowbreak context.lemma\_\allowbreak csr\_\allowbreak advantage}
\IsaDefStmt{csr_mlwe_context.lemma_csr_advantage}{csr\_mlwe\_context D\_s D\_y D\_m D\_res act cap\_ok \(\varepsilon\)\_1 \(\varepsilon\)' Q  chi0 K\_id \(\varepsilon\) \(\Longrightarrow\) \(|\)spmf        (csr\_game\_context.csr\_game D\_s D\_m D\_res act cap\_ok \(\varepsilon\)' Q Q\_c          Q'\_c True init ask upd fin T)        True -       spmf        (csr\_game\_context.csr\_game D\_s D\_m D\_res act cap\_ok \(\varepsilon\)' Q Q\_c          Q'\_c False init ask upd fin T)        True\(|\) \(\le\) mlwe.adv chi0        (K\_id          (csr\_game\_context.B\_csr D\_res act cap\_ok \(\varepsilon\)' Q Q\_c Q'\_c            init ask upd fin T)) +       2 * real (CARD('k) + CARD('l)) * \(\varepsilon\) +       2 * (4 * real Q\_c * \(\varepsilon\)\_1 + real Q'\_c * \(\varepsilon\)')}

\IsaDefThm{ct_ntt_stages_eq_rec}{ct\_\allowbreak ntt\_\allowbreak stages\_\allowbreak eq\_\allowbreak rec}
\IsaDefStmt{ct_ntt_stages_eq_rec}{length a = 2 rem  \(\Longrightarrow\) ct\_ntt\_stages k \(\psi\) rem m 1 a = ct\_ntt\_rec k \(\psi\) rem m a}

\IsaDefThm{dealing_anisotropic_split_close}{dealing\_\allowbreak anisotropic\_\allowbreak split\_\allowbreak close}
\IsaDefStmt{dealing_anisotropic_split_close}{\([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2;  0 < \(\varepsilon\); \(\varepsilon\) < 1;  eta\_Z CARD('n) \(\varepsilon\) \(\le\) \(\sigma\) / sqrt (25 / 10) / sqrt 2\(]\!]\) \(\Longrightarrow\) close \(\varepsilon\)                    (spmf\_of\_pmf                      (Lattice\_Gaussian\_Proofs.dgauss\_mat                        (dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R -                         (\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1)                        (dealing\_center \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R                          v0)                         (\(\lambda\)\(\kappa\).                           dgauss\_vec (\(\sigma\) / sqrt (25 / 10))                             (\(\lambda\)\(\varphi\).                               return\_pmf (\(\kappa\) + \(\varphi\))))))                    (spmf\_of\_pmf                      (dealing\_posterior\_pmf \(\sigma\)                        (2 * sqrt B\_R * \(\sigma\)) R v0));\; \([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2;  0 < \(\varepsilon\); \(\varepsilon\) < 1;  eta\_Z CARD('n) \(\varepsilon\) \(\le\) \(\sigma\) / sqrt (25 / 10) / sqrt 2\(]\!]\) \(\Longrightarrow\) close (\(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf                      (Lattice\_Gaussian\_Proofs.dgauss\_mat                        (dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R -                         (\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1)                        (dealing\_center \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R                          v0)                         (\(\lambda\)\(\kappa\).                           dgauss\_vec (\(\sigma\) / sqrt (25 / 10))                             (\(\lambda\)\(\varphi\).                               return\_pmf (\(\kappa\) + \(\varphi\))))))                    (spmf\_of\_pmf                      (dealing\_posterior\_pmf \(\sigma\)                        (2 * sqrt B\_R * \(\sigma\)) R v0))}

\IsaDefThm{dealing_cholesky_simulated_split_close}{dealing\_\allowbreak cholesky\_\allowbreak simulated\_\allowbreak split\_\allowbreak close}
\IsaDefStmt{dealing_cholesky_simulated_split_close}{\([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2;  0 < \(\varepsilon\); \(\varepsilon\) < 1;  eta\_Z CARD('n) \(\varepsilon\) \(\le\) \(\sigma\) / sqrt (25 / 10) / sqrt 2;  upper\_triangular U; pos\_diag U;  U ** Finite\_Cartesian\_Product.transpose U =  dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R -  (\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1;  dual\_tail\_1d (\(\sigma\) / sqrt (25 / 10)) < 1\(]\!]\) \(\Longrightarrow\) close                    (\(\varepsilon\) / (1 - \(\varepsilon\)) +                     1 / 2 *                     (((1 + dual\_tail\_1d (\(\sigma\) / sqrt (25 / 10))) /                       (1 -                        dual\_tail\_1d                         (\(\sigma\) /                          sqrt (25 / 10)))) CARD('n)  -                      1))                    (spmf\_of\_pmf                      (cholesky\_sample\_d U                        (dealing\_center \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R                          v0)                         (\(\lambda\)\(\kappa\).                           dgauss\_vec (\(\sigma\) / sqrt (25 / 10))                             (\(\lambda\)\(\varphi\).                               return\_pmf (\(\kappa\) + \(\varphi\))))))                    (spmf\_of\_pmf                      (dealing\_posterior\_pmf \(\sigma\)                        (2 * sqrt B\_R * \(\sigma\)) R v0))}

\IsaDefThm{dealing_completing_square}{dealing\_\allowbreak completing\_\allowbreak square}
\IsaDefStmt{dealing_completing_square}{\([\![\)0 < \(\sigma\); 0 < \(\sigma\)y\(]\!]\) \(\Longrightarrow\) (norm u) 2 / \(\sigma\) 2 +                   (norm                     (Lattice\_Gaussian\_Proofs.of\_int\_vec v0 -                      Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2 /                   \(\sigma\)y 2 =                   (u - dealing\_center \(\sigma\) \(\sigma\)y R v0)                     (dealing\_precision \(\sigma\) \(\sigma\)y R *v                    (u - dealing\_center \(\sigma\) \(\sigma\)y R v0)) +                   ((norm (Lattice\_Gaussian\_Proofs.of\_int\_vec v0)) 2 /                    \(\sigma\)y 2 -                    dealing\_center \(\sigma\) \(\sigma\)y R v0                      (dealing\_precision \(\sigma\) \(\sigma\)y R *v                     dealing\_center \(\sigma\) \(\sigma\)y R v0))}

\IsaDefThm{dealing_joint_header_posterior_split_close}{dealing\_\allowbreak joint\_\allowbreak header\_\allowbreak posterior\_\allowbreak split\_\allowbreak close}
\IsaDefStmt{dealing_joint_header_posterior_split_close}{\([\![\)0 < \(\sigma\); 0 < B\_R; 0 < \(\varepsilon\); \(\varepsilon\) < 1;  eta\_Z CARD('n) \(\varepsilon\) \(\le\) \(\sigma\) / sqrt (25 / 10) / sqrt 2;  dual\_tail\_1d (\(\sigma\) / sqrt (25 / 10)) < 1;   h u.     h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\)     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat (R\_of h) *v u)) 2     \(\le\) B\_R * (norm u) 2;   h.     h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\) upper\_triangular (U\_of h);   h. h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\) pos\_diag (U\_of h);   h.     h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\)     U\_of h ** Finite\_Cartesian\_Product.transpose (U\_of h) =     dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) (R\_of h) -     (\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1\(]\!]\) \(\Longrightarrow\) close                    (measure\_pmf.prob H\_j bad +                     (\(\varepsilon\) / (1 - \(\varepsilon\)) +                      1 / 2 *                      (((1 + dual\_tail\_1d (\(\sigma\) / sqrt (25 / 10))) /                        (1 -                         dual\_tail\_1d                          (\(\sigma\) /                           sqrt (25 / 10)))) CARD('n)  -                       1)))                    (spmf\_of\_pmf                      (H\_j                         (\(\lambda\)h.                           dealing\_posterior\_pmf \(\sigma\)                            (2 * sqrt B\_R * \(\sigma\)) (R\_of h)                            (v0\_of h)                             (\(\lambda\)x. return\_pmf (h, x)))))                    (spmf\_of\_pmf                      (H\_j                         (\(\lambda\)h.                           map\_pmf                            (\(\lambda\)(\(\kappa\), \(\varphi\)).                                (h, \(\kappa\) + \(\varphi\)))                            (pair\_pmf                              (if h \(\in\) bad then K\_fallback h                               else cholesky\_sample\_d (U\_of h)                                     (dealing\_center \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) (R\_of h) (v0\_of h)))                              (dgauss\_vec (\(\sigma\) / sqrt (25 / 10)))))));\; \([\![\)0 < \(\sigma\); 0 < B\_R; 0 < \(\varepsilon\); \(\varepsilon\) < 1;  eta\_Z CARD('n) \(\varepsilon\) \(\le\) \(\sigma\) / sqrt (25 / 10) / sqrt 2;  dual\_tail\_1d (\(\sigma\) / sqrt (25 / 10)) < 1;   h u.     h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\)     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat (R\_of h) *v u)) 2     \(\le\) B\_R * (norm u) 2;   h.     h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\) upper\_triangular (U\_of h);   h. h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\) pos\_diag (U\_of h);   h.     h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\)     U\_of h ** Finite\_Cartesian\_Product.transpose (U\_of h) =     dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) (R\_of h) -     (\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1\(]\!]\) \(\Longrightarrow\) close                    (measure\_pmf.prob H\_j bad +                     (\(\varepsilon\) / (1 - \(\varepsilon\)) +                      1 / 2 *                      (((1 + dual\_tail\_1d (\(\sigma\) / sqrt (25 / 10))) /                        (1 -                         dual\_tail\_1d                          (\(\sigma\) /                           sqrt (25 / 10)))) CARD('n)  -                       1)))                    (spmf\_of\_pmf                      (H\_j                         (\(\lambda\)h.                           dealing\_posterior\_pmf \(\sigma\)                            (2 * sqrt B\_R * \(\sigma\)) (R\_of h)                            (v0\_of h)                             (\(\lambda\)x. return\_pmf (h, x)))))                    (spmf\_of\_pmf                      (H\_j                         (\(\lambda\)h.                           (if h \(\in\) bad then K\_fallback h                            else cholesky\_sample\_d (U\_of h)                                  (dealing\_center \(\sigma\)                                    (2 * sqrt B\_R * \(\sigma\)) (R\_of h)                                    (v0\_of h)))                             (\(\lambda\)\(\kappa\).                               return\_pmf (h, \(\kappa\))))                         (\(\lambda\)p.                           dgauss\_vec (\(\sigma\) / sqrt (25 / 10))                             (\(\lambda\)\(\varphi\).                               return\_pmf (fst p, snd p + \(\varphi\))))))}

\IsaDefThm{dealing_loewner_bounds}{dealing\_\allowbreak loewner\_\allowbreak bounds}
\IsaDefStmt{dealing_loewner_bounds}{\([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2\(]\!]\) \(\Longrightarrow\) Lattice\_Gaussian\_Proofs.loewner\_le                    (dealing\_precision \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R)                    ((125 / 10 2 / \(\sigma\) 2) * R mat 1);\; \([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2\(]\!]\) \(\Longrightarrow\) Lattice\_Gaussian\_Proofs.loewner\_le                    ((8 / 10 * \(\sigma\) 2) * R mat 1)                    (dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R);\; \([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2\(]\!]\) \(\Longrightarrow\) Lattice\_Gaussian\_Proofs.loewner\_le                    ((2 * (\(\sigma\) / sqrt (25 / 10)) 2) * R                     mat 1)                    (dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R);\; \([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2\(]\!]\) \(\Longrightarrow\) Lattice\_Gaussian\_Proofs.pos\_def                    ((\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1);\; \([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2\(]\!]\) \(\Longrightarrow\) Lattice\_Gaussian\_Proofs.pos\_def                    (dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R -                     (\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1);\; \([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2\(]\!]\) \(\Longrightarrow\) Lattice\_Gaussian\_Proofs.loewner\_le                    ((\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1)                    (dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R -                     (\(\sigma\) / sqrt (25 / 10)) 2 * R mat 1);\; \([\![\)0 < \(\sigma\); 0 < B\_R;   u.     (norm (Lattice\_Gaussian\_Proofs.of\_int\_mat R *v u)) 2     \(\le\) B\_R * (norm u) 2\(]\!]\) \(\Longrightarrow\) Lattice\_Gaussian\_Proofs.loewner\_le                    (((\(\sigma\) / sqrt (25 / 10)) 2 / 2) * R                     mat 1)                    (matrix\_inv                      (matrix\_inv                        ((\(\sigma\) / sqrt (25 / 10)) 2 * R                         mat 1) +                       matrix\_inv                        (dealing\_cov \(\sigma\) (2 * sqrt B\_R * \(\sigma\)) R -                         (\(\sigma\) / sqrt (25 / 10)) 2 * R                         mat 1)))}

\IsaDefThm{dealing_posterior_is_dgauss_mat}{dealing\_\allowbreak posterior\_\allowbreak is\_\allowbreak dgauss\_\allowbreak mat}
\IsaDefStmt{dealing_posterior_is_dgauss_mat}{\([\![\)0 < \(\sigma\); 0 < \(\sigma\)y\(]\!]\) \(\Longrightarrow\) dealing\_posterior\_pmf \(\sigma\) \(\sigma\)y R v0 =                   Lattice\_Gaussian\_Proofs.dgauss\_mat                    (dealing\_cov \(\sigma\) \(\sigma\)y R)                    (dealing\_center \(\sigma\) \(\sigma\)y R v0)}

\IsaDefThm{dealing_single_coord_conditional_dgauss}{dealing\_\allowbreak single\_\allowbreak coord\_\allowbreak conditional\_\allowbreak dgauss}
\IsaDefStmt{dealing_single_coord_conditional_dgauss}{\([\![\)0 < \(\sigma\); 0 < \(\sigma\)y\(]\!]\) \(\Longrightarrow\) \(\exists\)\(\mu\)i.                      single\_coord\_cond\_pmf i z0                       (dealing\_posterior\_pmf \(\sigma\) \(\sigma\)y R v0) =                      dgauss (dealing\_coord\_width \(\sigma\) \(\sigma\)y R i)                       \(\mu\)i \(\wedge\)                      single\_coord\_cond\_pmf i (z0 - \(\kappa\))                       (map\_pmf (\(\lambda\)x. x - \(\kappa\))                         (dealing\_posterior\_pmf \(\sigma\) \(\sigma\)y R v0)) =                      dgauss (dealing\_coord\_width \(\sigma\) \(\sigma\)y R i)                       (\(\mu\)i - real\_of\_int (\(\kappa\) \$ i))}

\IsaDefThm{dec_noise}{dec\_\allowbreak noise}
\IsaDefStmt{dec_noise}{Fid a b h (z0, z1, c0, z3) = t \(\Longrightarrow\) t * r + e' + m - ((a * r + e0) * z1 + (b * r + e1) * c0 + (h * r + e2) * z3) = m + (r * z0 + e' - e0 * z1 - e1 * c0 - e2 * z3)}

\IsaDefThm{dec_noise_with_rounding_bias_exact}{dec\_\allowbreak noise\_\allowbreak with\_\allowbreak rounding\_\allowbreak bias\_\allowbreak exact}
\IsaDefStmt{dec_noise_with_rounding_bias_exact}{\([\![\)i < d;   k.     k < d \(\Longrightarrow\)     z0 k + negacyclic\_mul d a z1 k + negacyclic\_mul d b c0 k +     negacyclic\_mul d h z3 k =     t k;   k. k < d \(\Longrightarrow\) u0 k = negacyclic\_mul d a r k + e0 k;   k. k < d \(\Longrightarrow\) U1 k = negacyclic\_mul d b r k + e1 k;   k. k < d \(\Longrightarrow\) U2 k = negacyclic\_mul d h r k + e2 k;   k.     k < d \(\Longrightarrow\) V k = negacyclic\_mul d t r k + e' k + m\_enc k;   k. k < d \(\Longrightarrow\) L1 k = U1 k + d1 k;   k. k < d \(\Longrightarrow\) L2 k = U2 k + d2 k; Lv i = V i + dv i;  bias\_i =  (2 * (\(\sum\)j\(\le\)i. c0 j + z3 j) - eval1 d (\(\lambda\)j. c0 j + z3 j)) div  2\(]\!]\) \(\Longrightarrow\) real\_of\_int                    (Lv i -                     (negacyclic\_mul d u0 z1 i + negacyclic\_mul d L1 c0 i +                      negacyclic\_mul d L2 z3 i) +                     bias\_i -                     m\_enc i) =                   real\_of\_int                    (negacyclic\_mul d r z0 i + e' i -                     negacyclic\_mul d e0 z1 i -                     negacyclic\_mul d e1 c0 i -                     negacyclic\_mul d e2 z3 i +                     dv i) -                   negacyclic\_mul\_real d                    (\(\lambda\)j. real\_of\_int (d1 j) - 1 / 2)                    (\(\lambda\)j. real\_of\_int (c0 j)) i -                   negacyclic\_mul\_real d                    (\(\lambda\)j. real\_of\_int (d2 j) - 1 / 2)                    (\(\lambda\)j. real\_of\_int (z3 j)) i +                   - (real\_of\_int (eval1 d (\(\lambda\)j. c0 j + z3 j) mod 2) /                      2);\; \([\![\)i < d;   k.     k < d \(\Longrightarrow\)     z0 k + negacyclic\_mul d a z1 k + negacyclic\_mul d b c0 k +     negacyclic\_mul d h z3 k =     t k;   k. k < d \(\Longrightarrow\) u0 k = negacyclic\_mul d a r k + e0 k;   k. k < d \(\Longrightarrow\) U1 k = negacyclic\_mul d b r k + e1 k;   k. k < d \(\Longrightarrow\) U2 k = negacyclic\_mul d h r k + e2 k;   k.     k < d \(\Longrightarrow\) V k = negacyclic\_mul d t r k + e' k + m\_enc k;   k. k < d \(\Longrightarrow\) L1 k = U1 k + d1 k;   k. k < d \(\Longrightarrow\) L2 k = U2 k + d2 k; Lv i = V i + dv i;  bias\_i =  (2 * (\(\sum\)j\(\le\)i. c0 j + z3 j) - eval1 d (\(\lambda\)j. c0 j + z3 j)) div  2\(]\!]\) \(\Longrightarrow\) - (real\_of\_int (eval1 d (\(\lambda\)j. c0 j + z3 j) mod 2) /                      2)                   \(\in\) \{0, - (1 / 2)\};\; \([\![\)i < d;   k.     k < d \(\Longrightarrow\)     z0 k + negacyclic\_mul d a z1 k + negacyclic\_mul d b c0 k +     negacyclic\_mul d h z3 k =     t k;   k. k < d \(\Longrightarrow\) u0 k = negacyclic\_mul d a r k + e0 k;   k. k < d \(\Longrightarrow\) U1 k = negacyclic\_mul d b r k + e1 k;   k. k < d \(\Longrightarrow\) U2 k = negacyclic\_mul d h r k + e2 k;   k.     k < d \(\Longrightarrow\) V k = negacyclic\_mul d t r k + e' k + m\_enc k;   k. k < d \(\Longrightarrow\) L1 k = U1 k + d1 k;   k. k < d \(\Longrightarrow\) L2 k = U2 k + d2 k; Lv i = V i + dv i;  bias\_i =  (2 * (\(\sum\)j\(\le\)i. c0 j + z3 j) - eval1 d (\(\lambda\)j. c0 j + z3 j)) div  2\(]\!]\) \(\Longrightarrow\) \(|\)- (real\_of\_int                             (eval1 d (\(\lambda\)j. c0 j + z3 j) mod 2) /                            2)\(|\)                   \(\le\) 1 / 2}

\IsaDefThm{decfail_P_R4096_N2000_bound_lt_2_neg_177_0}{decfail\_\allowbreak P\_\allowbreak R4096\_\allowbreak N2000\_\allowbreak bound\_\allowbreak lt\_\allowbreak 2\_\allowbreak neg\_\allowbreak 177\_\allowbreak 0}
\IsaDefStmt{decfail_P_R4096_N2000_bound_lt_2_neg_177_0}{\([\![\)0 \(\le\) b\_3;  b\_3 \(\le\) (666 * (126 / 10) + 3 / 2 * sqrt 667) * 9603838836 * sqrt 4096;  0 \(\le\) b\_z;  b\_z  \(\le\) 101 / 100 *        sqrt         ((sqrt 2 *           ((666 * (126 / 10) + 3 / 2 * sqrt 667) * 19938100000 *            sqrt 4096) +           2 50  * (1 / 2) * sqrt 4096) 2 +          (2048 * sqrt 4096) 2 +          ((666 * (126 / 10) + 3 / 2 * sqrt 667) * 9603838836 *           sqrt 4096) 2);  tau = (4611686018427322369 - 1) / 4;  Lam  \(\le\) 2 56  + (2 33  - 1) / 2 * (4096 * 2048) +        566839 / 1000000 * (sqrt 4096 * b\_3) +        1;  0 < W;  W \(\le\) 10000249 / 10000000 * (b\_z 2 + 1) +          ((sqrt (10000249 / 10000000) +            (2 33  - 1) / 2) 2 -           10000249 / 10000000) *          (4096 * 2048 2) +          ((sqrt (10000249 / 10000000) + (2 2 - 1) / 2) 2 -           10000249 / 10000000) *          b\_3 2\(]\!]\) \(\Longrightarrow\) 512 * exp (- (tau - Lam) 2 / (2 * W)) < 2 powr - 177}

\IsaDefThm{decfail_P_R4096_bound_lt_2_neg_142_5}{decfail\_\allowbreak P\_\allowbreak R4096\_\allowbreak bound\_\allowbreak lt\_\allowbreak 2\_\allowbreak neg\_\allowbreak 142\_\allowbreak 5}
\IsaDefStmt{decfail_P_R4096_bound_lt_2_neg_142_5}{\([\![\)0 \(\le\) b\_3;  b\_3 \(\le\) (33 * (126 / 10) + 3 / 2 * sqrt 34) * 6790939566 * sqrt 4096;  0 \(\le\) b\_z;  b\_z  \(\le\) 101 / 100 *        sqrt         ((sqrt 2 *           ((33 * (126 / 10) + 3 / 2 * sqrt 34) * 142401000000 * sqrt 4096) +           2 49  * (1 / 2) * sqrt 4096) 2 +          (2048 * sqrt 4096) 2 +          ((33 * (126 / 10) + 3 / 2 * sqrt 34) * 6790939566 *           sqrt 4096) 2);  tau = (2305843009213554689 - 1) / 4;  Lam  \(\le\) 2 55  + (2 33  - 1) / 2 * (4096 * 2048) +        13353852 / 1000000 * (sqrt 4096 * b\_3) +        1;  0 < W;  W \(\le\) 10000249 / 10000000 * (b\_z 2 + 1) +          ((sqrt (10000249 / 10000000) +            (2 33  - 1) / 2) 2 -           10000249 / 10000000) *          (4096 * 2048 2) +          ((sqrt (10000249 / 10000000) +            (2 5  - 1) / 2) 2 -           10000249 / 10000000) *          b\_3 2\(]\!]\) \(\Longrightarrow\) 512 * exp (- (tau - Lam) 2 / (2 * W))                   < 2 powr - (285 / 2)}

\IsaDefThm{decode_comb_complete}{decode\_\allowbreak comb\_\allowbreak complete}
\IsaDefStmt{decode_comb_complete}{\([\![\)decoding \(\alpha\) f who C Ph y;  2 * card (set who \(\cap\) C) + (f + 1) \(\le\) length who;  need \(\le\) card (set who - C); f + 1 \(\le\) need\(]\!]\) \(\Longrightarrow\) decode\_comb \(\alpha\) f need cs who y \(\neq\) None}

\IsaDefThm{decode_comb_exact}{decode\_\allowbreak comb\_\allowbreak exact}
\IsaDefStmt{decode_comb_exact}{\([\![\)decoding \(\alpha\) f who C Ph y;  decode\_comb \(\alpha\) f need cs who y = Some (v, ag, off);  2 * f + 1 \(\le\) need;   c. c \(\in\) set cs \(\Longrightarrow\) length c = length Ph\(]\!]\) \(\Longrightarrow\) ag =                   filter                    (\(\lambda\)i.                        decoding.in\_kernel cs (decoding.err \(\alpha\) Ph y i))                    who;\; \([\![\)decoding \(\alpha\) f who C Ph y;  decode\_comb \(\alpha\) f need cs who y = Some (v, ag, off);  2 * f + 1 \(\le\) need;   c. c \(\in\) set cs \(\Longrightarrow\) length c = length Ph\(]\!]\) \(\Longrightarrow\) off =                   filter                    (\(\lambda\)i.                        \(\neg\) decoding.in\_kernel cs                                (decoding.err \(\alpha\) Ph y i))                    who;\; \([\![\)decoding \(\alpha\) f who C Ph y;  decode\_comb \(\alpha\) f need cs who y = Some (v, ag, off);  2 * f + 1 \(\le\) need;   c. c \(\in\) set cs \(\Longrightarrow\) length c = length Ph\(]\!]\) \(\Longrightarrow\) decoding.in\_kernel cs (map2 (-) v (evalv Ph 0));\; \([\![\)decoding \(\alpha\) f who C Ph y;  decode\_comb \(\alpha\) f need cs who y = Some (v, ag, off);  2 * f + 1 \(\le\) need;   c. c \(\in\) set cs \(\Longrightarrow\) length c = length Ph\(]\!]\) \(\Longrightarrow\) length v = length Ph}

\IsaDefThm{decode_comb_gao_eq}{decode\_\allowbreak comb\_\allowbreak gao\_\allowbreak eq}
\IsaDefStmt{decode_comb_gao_eq}{\([\![\)distinct who; inj\_on \(\alpha\) (set who)\(]\!]\) \(\Longrightarrow\) decode\_comb\_gao \(\alpha\) f need cs who y =                   decode\_comb \(\alpha\) f need cs who y}

\IsaDefThm{decode_comb_honest}{decode\_\allowbreak comb\_\allowbreak honest}
\IsaDefStmt{decode_comb_honest}{\([\![\)decoding \(\alpha\) f who C Ph y;  decode\_comb \(\alpha\) f need cs who y = Some (v, ag, off);  2 * f + 1 \(\le\) need;   c. c \(\in\) set cs \(\Longrightarrow\) length c = length Ph;   i.     \([\![\)i \(\in\) set who;      decoding.in\_kernel cs (decoding.err \(\alpha\) Ph y i)\(]\!]\)     \(\Longrightarrow\) y i = evalv Ph (\(\alpha\) i)\(]\!]\) \(\Longrightarrow\) v = evalv Ph 0;\; \([\![\)decoding \(\alpha\) f who C Ph y;  decode\_comb \(\alpha\) f need cs who y = Some (v, ag, off);  2 * f + 1 \(\le\) need;   c. c \(\in\) set cs \(\Longrightarrow\) length c = length Ph;   i.     \([\![\)i \(\in\) set who;      decoding.in\_kernel cs (decoding.err \(\alpha\) Ph y i)\(]\!]\)     \(\Longrightarrow\) y i = evalv Ph (\(\alpha\) i)\(]\!]\) \(\Longrightarrow\) ag = filter (\(\lambda\)i. y i = evalv Ph (\(\alpha\) i)) who;\; \([\![\)decoding \(\alpha\) f who C Ph y;  decode\_comb \(\alpha\) f need cs who y = Some (v, ag, off);  2 * f + 1 \(\le\) need;   c. c \(\in\) set cs \(\Longrightarrow\) length c = length Ph;   i.     \([\![\)i \(\in\) set who;      decoding.in\_kernel cs (decoding.err \(\alpha\) Ph y i)\(]\!]\)     \(\Longrightarrow\) y i = evalv Ph (\(\alpha\) i)\(]\!]\) \(\Longrightarrow\) off =                   filter (\(\lambda\)i. y i \(\neq\) evalv Ph (\(\alpha\) i))                    who}

\IsaDefThm{decode_comb_wrong_prob}{decode\_\allowbreak comb\_\allowbreak wrong\_\allowbreak prob}
\IsaDefStmt{decode_comb_wrong_prob}{\([\![\)decoding \(\alpha\) f who C Ph y; 2 * f + 1 \(\le\) need\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (pmf\_of\_set (C1\_Decoder\_Prob.coeffs k (length Ph)))                    \{cs.                     \(\exists\)v ag off.                        decode\_comb \(\alpha\) f need cs who y =                        Some (v, ag, off) \(\wedge\)                        \(\neg\) (v = evalv Ph 0 \(\wedge\)                                ag =                                filter                                 (\(\lambda\)i. y i = evalv Ph (\(\alpha\) i))                                 who \(\wedge\)                                off =                                filter                                 (\(\lambda\)i.                                     y i \(\neq\) evalv Ph (\(\alpha\) i))                                 who)\}                   \(\le\) real f / (real CARD('a)) k }

\IsaDefThm{decomp0_same_fibre_diff_le}{decomp0\_\allowbreak same\_\allowbreak fibre\_\allowbreak diff\_\allowbreak le}
\IsaDefStmt{decomp0_same_fibre_diff_le}{\([\![\)0 < \(\beta\); decomp0 \(\beta\) u1 = decomp0 \(\beta\) u2\(]\!]\) \(\Longrightarrow\) \(|\)u1 - u2\(|\) \(\le\) \(\beta\) - 1}

\IsaDefThm{degree_2f_second_certificate}{degree\_\allowbreak 2f\_\allowbreak second\_\allowbreak certificate}
\IsaDefStmt{degree_2f_second_certificate}{\([\![\)1 \(\le\) f; distinct gs; length gs = f + 1;  inj\_on \(\alpha\) (set gs); 0 \(\notin\) \(\alpha\) ` set gs; distinct cs;  length cs = f; set cs \(\cap\) set gs = \{\}; w' \(\neq\) poly Ph 0\(]\!]\) \(\Longrightarrow\) \(\exists\)P' y.                      degree P' \(\le\) 2 * f \(\wedge\)                      P' \(\neq\) Ph \(\wedge\)                      poly P' 0 = w' \(\wedge\)                      (\(\forall\)i.                          i \(\notin\) set cs \(\longrightarrow\)                          y i = poly Ph (\(\alpha\) i)) \(\wedge\)                      2 * f + 1                      \(\le\) card                             (agreeing \(\alpha\) P' y                               (set gs \(\cup\) set cs))}

\IsaDefThm{degree_f_share_map_additive}{degree\_\allowbreak f\_\allowbreak share\_\allowbreak map\_\allowbreak additive}
\IsaDefStmt{degree_f_share_map_additive}{\([\![\)1 \(\le\) f; f + 2 \(\le\) n; inj\_on \(\alpha\) \{..<n\};  preserves\_degree\_f n f \(\alpha\) G\(]\!]\) \(\Longrightarrow\) G (\(\lambda\)r. u r + v r) s - G (\(\lambda\)\_. 0) s =                   G u s - G (\(\lambda\)\_. 0) s +                   (G v s - G (\(\lambda\)\_. 0) s)}

\IsaDefThm{dgauss_convolution_2Z}{dgauss\_\allowbreak convolution\_\allowbreak 2Z}
\IsaDefStmt{dgauss_convolution_2Z}{\([\![\)0 < \(\sigma\)b; 0 < s; 0 \(\le\) \(\varepsilon\)2; \(\varepsilon\)2 < 1;  2 *  (\(\sum\)k.      exp (- 2 * pi 2 *           (1 / (1 / \(\sigma\)b 2 + 1 / (2 * s) 2)) *           (real (Suc k) / 2) 2))  \(\le\) \(\varepsilon\)2\(]\!]\) \(\Longrightarrow\) 1 / 2 *                   (\(\sum\) \(\infty\)z.                      \(|\)pmf (dgauss \(\sigma\)b 0                                   (\(\lambda\)x.                                     dgauss s 0                                       (\(\lambda\)y. return\_pmf (x + 2 * y))))                             z -                            pmf (dgauss                                  (sqrt (\(\sigma\)b 2 + 4 * s 2))                                  0)                             z\(|\))                   \(\le\) \(\varepsilon\)2 / (1 - \(\varepsilon\)2);\; \([\![\)0 < \(\sigma\)b; 0 < s; 0 \(\le\) \(\varepsilon\)2; \(\varepsilon\)2 < 1;  2 *  (\(\sum\)k.      exp (- 2 * pi 2 *           (1 / (1 / \(\sigma\)b 2 + 1 / (2 * s) 2)) *           (real (Suc k) / 2) 2))  \(\le\) \(\varepsilon\)2\(]\!]\) \(\Longrightarrow\) close (\(\varepsilon\)2 / (1 - \(\varepsilon\)2))                    (spmf\_of\_pmf                      (dgauss \(\sigma\)b 0                         (\(\lambda\)x.                           dgauss s 0                             (\(\lambda\)y. return\_pmf (x + 2 * y)))))                    (spmf\_of\_pmf                      (dgauss (sqrt (\(\sigma\)b 2 + 4 * s 2)) 0))}

\IsaDefThm{dgauss_vec_convolution_close}{dgauss\_\allowbreak vec\_\allowbreak convolution\_\allowbreak close}
\IsaDefStmt{dgauss_vec_convolution_close}{\([\![\)0 < \(\sigma\)1; 0 < \(\sigma\)2; 0 < \(\varepsilon\); \(\varepsilon\) < 1;  eta\_Z CARD('n) \(\varepsilon\)  \(\le\) sqrt (1 / (1 / \(\sigma\)1 2 + 1 / \(\sigma\)2 2))\(]\!]\) \(\Longrightarrow\) close (\(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf                      (dgauss\_vec \(\sigma\)1                         (\(\lambda\)x1.                           dgauss\_vec \(\sigma\)2                             (\(\lambda\)x2. return\_pmf (x1 + x2)))))                    (spmf\_of\_pmf                      (dgauss\_vec                        (sqrt (\(\sigma\)1 2 + \(\sigma\)2 2))))}

\IsaDefThm{eps_aniso_lt_2_pow_minus_268}{eps\_\allowbreak aniso\_\allowbreak lt\_\allowbreak 2\_\allowbreak pow\_\allowbreak minus\_\allowbreak 268}
\IsaDefStmt{eps_aniso_lt_2_pow_minus_268}{\([\![\)4096 \(\le\) N;  sqrt 2 *  (sqrt (ln (2 * real N * (1 + 1 / (1 / 2) 128 )) / pi) /   sqrt (2 * pi))  \(\le\) \(\sigma\)'\(]\!]\) \(\Longrightarrow\) dual\_tail\_1d \(\sigma\)' < 1;\; \([\![\)4096 \(\le\) N;  sqrt 2 *  (sqrt (ln (2 * real N * (1 + 1 / (1 / 2) 128 )) / pi) /   sqrt (2 * pi))  \(\le\) \(\sigma\)'\(]\!]\) \(\Longrightarrow\) 1 / 2 *                   (((1 + dual\_tail\_1d \(\sigma\)') /                     (1 - dual\_tail\_1d \(\sigma\)')) N  -                    1)                   < (1 / 2) 268 ;\; \([\![\)4096 \(\le\) N;  sqrt 2 *  (sqrt (ln (2 * real N * (1 + 1 / (1 / 2) 128 )) / pi) /   sqrt (2 * pi))  \(\le\) \(\sigma\)'\(]\!]\) \(\Longrightarrow\) 1 / 2 *                   (((1 + dual\_tail\_1d \(\sigma\)') /                     (1 - dual\_tail\_1d \(\sigma\)')) N  -                    1)                   < (1 / 2) 128  2}

\IsaDefThm{even_sum_sublat_eq_ideal_2_X_minus_1}{even\_\allowbreak sum\_\allowbreak sublat\_\allowbreak eq\_\allowbreak ideal\_\allowbreak 2\_\allowbreak X\_\allowbreak minus\_\allowbreak 1}
\IsaDefStmt{even_sum_sublat_eq_ideal_2_X_minus_1}{2 \(\le\) d \(\Longrightarrow\) (x \(\in\) even\_sum\_sublat d) = (\(\exists\)a\(\in\)ring\_lat d.     \(\exists\)b\(\in\)ring\_lat d.        \(\forall\)i. x i = 2 * a i + negacyclic\_mul d (poly\_X\_minus\_1 d) b i)}

\IsaDefThm{exact_degree_f_share_map_affine}{exact\_\allowbreak degree\_\allowbreak f\_\allowbreak share\_\allowbreak map\_\allowbreak affine}
\IsaDefStmt{exact_degree_f_share_map_affine}{\([\![\)prime CARD('f); 1 \(\le\) f; f + 2 \(\le\) n; inj\_on \(\alpha\) \{..<n\};  preserves\_degree\_f n f \(\alpha\) G\(]\!]\) \(\Longrightarrow\) is\_affine\_map G}

\IsaDefThm{exchangeable_sum_lazy_designation}{exchangeable\_\allowbreak sum\_\allowbreak lazy\_\allowbreak designation}
\IsaDefStmt{exchangeable_sum_lazy_designation}{\([\![\)finite A; k + r \(\le\) card A\(]\!]\) \(\Longrightarrow\) lazy\_sim\_dealers \(\Phi\) A r init pick upd fin k =                   real\_adaptive\_dealers \(\Phi\) A init pick upd fin k}

\IsaDefThm{first_block_recovered}{first\_\allowbreak block\_\allowbreak recovered}
\IsaDefStmt{first_block_recovered}{\(\beta\) * c0 + c1 = t - syn a h p0 p1 p3 \(\Longrightarrow\) t - a * (p1 + s * c0) - pk\_b \(\beta\) a s s' * c0 - h * p3 = p0 + s' * c0 + c1}

\IsaDefThm{five_col_trapdoor_rlwe_bound}{five\_\allowbreak col\_\allowbreak trapdoor\_\allowbreak rlwe\_\allowbreak bound}
\IsaDefStmt{five_col_trapdoor_rlwe_bound}{\(|\)spmf (trap5\_real D\_td Gs    ) True -       spmf (trap5\_unif (length Gs)    ) True\(|\) \(\le\) (\(\sum\)j<length Gs. mlwe.adv D\_td (B\_trap5 D\_td Gs j  )) +       (real CARD('m) / real CARD('f)) 4 }

\IsaDefThm{gao_decode_eq_unique_rs_decoder}{gao\_\allowbreak decode\_\allowbreak eq\_\allowbreak unique\_\allowbreak rs\_\allowbreak decoder}
\IsaDefStmt{gao_decode_eq_unique_rs_decoder}{\([\![\)distinct who; inj\_on \(\alpha\) (set who)\(]\!]\) \(\Longrightarrow\) gao\_decode\_isa (map \(\alpha\) who) (map u who) f =                   rs\_dec \(\alpha\) f who u}

\IsaDefThm{gpv_ntru_preimage_closeness}{gpv\_\allowbreak ntru\_\allowbreak preimage\_\allowbreak closeness}
\IsaDefStmt{gpv_ntru_preimage_closeness}{\([\![\) u v. emb (u + v) = emb u + emb v; surj emb;  valid\_lat\_basis T (ntru\_lat emb h) B\_gs; 0 < B\_gs; 0 < \(\varepsilon\);  \(\varepsilon\) \(\le\) 1 / 2;  B\_gs * C1\_Locale\_Discharge.eta\_bar (2 * CARD('d)) \(\varepsilon\)  \(\le\) \(\sigma\)\(]\!]\) \(\Longrightarrow\) close (4 * \(\varepsilon\) + 4 * \(\varepsilon\) 2)                    (spmf\_of\_pmf (map\_pmf emb (dgauss\_vec \(\sigma\)))                       (\(\lambda\)x.                         spmf\_of\_pmf                          (map\_pmf emb (dgauss\_vec \(\sigma\)))                           (\(\lambda\)p. return\_spmf (x + h * p, x, p))))                    (spmf\_of\_set UNIV                       (\(\lambda\)y.                         samplepre\_gpv emb \(\sigma\) h T y                           (\(\lambda\)(x, p). return\_spmf (y, x, p))))}

\IsaDefThm{gpv_ntru_preimage_closeness_sharp}{gpv\_\allowbreak ntru\_\allowbreak preimage\_\allowbreak closeness\_\allowbreak sharp}
\IsaDefStmt{gpv_ntru_preimage_closeness_sharp}{\([\![\) u v. emb (u + v) = emb u + emb v; surj emb;  valid\_lat\_basis T (ntru\_lat emb h) B\_gs; 0 < B\_gs; 0 < \(\varepsilon\);  \(\varepsilon\) < 1;  B\_gs * eta\_Z (2 * CARD('d)) \(\varepsilon\) \(\le\) \(\sigma\)\(]\!]\) \(\Longrightarrow\) close (2 * \(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf (map\_pmf emb (dgauss\_vec \(\sigma\)))                       (\(\lambda\)x.                         spmf\_of\_pmf                          (map\_pmf emb (dgauss\_vec \(\sigma\)))                           (\(\lambda\)p. return\_spmf (x + h * p, x, p))))                    (spmf\_of\_set UNIV                       (\(\lambda\)y.                         samplepre\_gpv emb \(\sigma\) h T y                           (\(\lambda\)(x, p). return\_spmf (y, x, p))))}

\IsaDefThm{gpv_ntru_preimage_int_closeness_sharp}{gpv\_\allowbreak ntru\_\allowbreak preimage\_\allowbreak int\_\allowbreak closeness\_\allowbreak sharp}
\IsaDefStmt{gpv_ntru_preimage_int_closeness_sharp}{\([\![\) u v. emb (u + v) = emb u + emb v; surj emb;  valid\_lat\_basis T (ntru\_lat emb h) B\_gs; 0 < B\_gs; 0 < \(\varepsilon\);  \(\varepsilon\) < 1;  B\_gs * eta\_Z (2 * CARD('d)) \(\varepsilon\) \(\le\) \(\sigma\)\(]\!]\) \(\Longrightarrow\) close (2 * \(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf                      (dgauss\_vec \(\sigma\)                         (\(\lambda\)v. return\_pmf (ntru\_syn emb h v, v))))                    (spmf\_of\_set UNIV                       (\(\lambda\)y.                         spmf\_of\_pmf                          (sample\_pre\_int emb T \(\sigma\) y)                           (\(\lambda\)v. return\_spmf (y, v))));\; \([\![\) u v. emb (u + v) = emb u + emb v; surj emb;  valid\_lat\_basis T (ntru\_lat emb h) B\_gs; 0 < B\_gs; 0 < \(\varepsilon\);  \(\varepsilon\) < 1;  B\_gs * eta\_Z (2 * CARD('d)) \(\varepsilon\) \(\le\) \(\sigma\)\(]\!]\) \(\Longrightarrow\) close (2 * \(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf                      (dgauss\_vec \(\sigma\)                         (\(\lambda\)x.                           dgauss\_vec \(\sigma\)                             (\(\lambda\)p.                               return\_pmf (emb x + h * emb p, x, p)))))                    (spmf\_of\_set UNIV                       (\(\lambda\)y.                         spmf\_of\_pmf                          (sample\_pre\_int emb T \(\sigma\) y)                           (\(\lambda\)v.                             return\_spmf (y, vec\_fst v, vec\_snd v))))}

\IsaDefThm{gpv_ntru_regularity}{gpv\_\allowbreak ntru\_\allowbreak regularity}
\IsaDefStmt{gpv_ntru_regularity}{\([\![\) u v. emb (u + v) = emb u + emb v; surj emb;  valid\_lat\_basis T (ntru\_lat emb h) B\_gs; 0 < B\_gs; 0 < \(\varepsilon\);  \(\varepsilon\) < 1;  B\_gs * eta\_Z (2 * CARD('d)) \(\varepsilon\) \(\le\) \(\sigma\)\(]\!]\) \(\Longrightarrow\) close (\(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf                      (map\_pmf (ntru\_syn emb h) (dgauss\_vec \(\sigma\))))                    (spmf\_of\_set UNIV)}

\IsaDefThm{gpv_sample_pre_cond_close}{gpv\_\allowbreak sample\_\allowbreak pre\_\allowbreak cond\_\allowbreak close}
\IsaDefStmt{gpv_sample_pre_cond_close}{\([\![\) u v. emb (u + v) = emb u + emb v; surj emb;  valid\_lat\_basis T (ntru\_lat emb h) B\_gs; 0 < B\_gs; 0 < \(\varepsilon\);  \(\varepsilon\) < 1;  B\_gs * eta\_Z (2 * CARD('d)) \(\varepsilon\) \(\le\) \(\sigma\)\(]\!]\) \(\Longrightarrow\) close (\(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf (coset\_dgauss emb h \(\sigma\) y))                    (spmf\_of\_pmf (sample\_pre\_int emb T \(\sigma\) y))}

\IsaDefThm{gs_intt_stages_eq_rec}{gs\_\allowbreak intt\_\allowbreak stages\_\allowbreak eq\_\allowbreak rec}
\IsaDefStmt{gs_intt_stages_eq_rec}{length a = 2 rem  \(\Longrightarrow\) gs\_intt\_stages k \(\psi\)inv rem m 1 a = gs\_intt\_rec k \(\psi\)inv rem m a}

\IsaDefThm{hint_rlwe_to_rlwe_theorem}{hint\_\allowbreak rlwe\_\allowbreak to\_\allowbreak rlwe\_\allowbreak theorem}
\IsaDefStmt{hint_rlwe_to_rlwe_theorem}{\([\![\) u v. emb (u + v) = emb u + emb v;   c v. emb (int\_mat\_vec\_mul (M\_int c) v) = c * emb v; 0 < \(\sigma\)\_0;  0 < \(\sigma\)\_s; 0 < \(\sigma\)\_1; 0 < \(\varepsilon\)\_hint;  \(\varepsilon\)\_hint \(\le\) 1 / 2;  1 / \(\sigma\)\_s 2 + B\_hint / \(\sigma\)\_1 2  \(\le\) 1 / (2 * \(\sigma\)\_0 2);  eta\_Z CARD('d) \(\varepsilon\)\_hint \(\le\) \(\sigma\)\_0 / sqrt 2;  1 - measure\_pmf.prob (replicate\_pmf Q  ) (spec\_good Q M\_int B\_hint)  \(\le\) \(\delta\)\_hint\(]\!]\) \(\Longrightarrow\) hint\_rlwe.adv (map\_pmf emb (dgauss\_vec \(\sigma\)\_s))                    (map\_pmf emb (dgauss\_vec \(\sigma\)\_1))   Q                     \(\le\) mlwe.adv (map\_pmf emb (dgauss\_vec \(\sigma\)\_0))                          (K\_klss emb M\_int   Q B\_hint \(\sigma\)\_0                            \(\sigma\)\_s \(\sigma\)\_1  ) +                         4 * \(\varepsilon\)\_hint +                         2 * \(\delta\)\_hint}

\IsaDefThm{hint_rlwe_to_rlwe_theorem_sharp}{hint\_\allowbreak rlwe\_\allowbreak to\_\allowbreak rlwe\_\allowbreak theorem\_\allowbreak sharp}
\IsaDefStmt{hint_rlwe_to_rlwe_theorem_sharp}{\([\![\) u v. emb (u + v) = emb u + emb v;   c v. emb (int\_mat\_vec\_mul (M\_int c) v) = c * emb v; 0 < \(\sigma\)\_0;  0 < \(\sigma\)\_s; 0 < \(\sigma\)\_1; 0 < \(\varepsilon\)\_hint; \(\varepsilon\)\_hint < 1;  1 / \(\sigma\)\_s 2 + B\_hint / \(\sigma\)\_1 2  \(\le\) 1 / (2 * \(\sigma\)\_0 2);  eta\_Z CARD('d) \(\varepsilon\)\_hint \(\le\) \(\sigma\)\_0 / sqrt 2;  1 - measure\_pmf.prob (replicate\_pmf Q  ) (spec\_good Q M\_int B\_hint)  \(\le\) \(\delta\)\_hint\(]\!]\) \(\Longrightarrow\) hint\_rlwe.adv (map\_pmf emb (dgauss\_vec \(\sigma\)\_s))                    (map\_pmf emb (dgauss\_vec \(\sigma\)\_1))   Q                     \(\le\) mlwe.adv (map\_pmf emb (dgauss\_vec \(\sigma\)\_0))                          (K\_klss emb M\_int   Q B\_hint \(\sigma\)\_0                            \(\sigma\)\_s \(\sigma\)\_1  ) +                         2 * (\(\varepsilon\)\_hint / (1 - \(\varepsilon\)\_hint)) +                         2 * \(\delta\)\_hint}

\IsaDefThm{honest_dealer_in_every_pool}{honest\_\allowbreak dealer\_\allowbreak in\_\allowbreak every\_\allowbreak pool}
\IsaDefStmt{honest_dealer_in_every_pool}{\([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;  p \(\in\) pools st\(]\!]\) \(\Longrightarrow\) \(\exists\)j\(\in\)qual st p. j \(\notin\) corrupted (cst st)}

\IsaDefThm{honest_is_certified}{honest\_\allowbreak is\_\allowbreak certified}
\IsaDefStmt{honest_is_certified}{\([\![\)finite S; H \(\subseteq\) S; H \(\cap\) C = \{\};  2 * f + 1 \(\le\) card H;   i.     \([\![\)i \(\in\) S; i \(\notin\) C\(]\!]\)     \(\Longrightarrow\) y i = poly Ph (\(\alpha\) i)\(]\!]\) \(\Longrightarrow\) 2 * f + 1 \(\le\) card (agreeing \(\alpha\) Ph y S)}

\IsaDefThm{hyb6_prime_idstar_decouple_Dp_sum}{hyb6\_\allowbreak prime\_\allowbreak idstar\_\allowbreak decouple\_\allowbreak Dp\_\allowbreak sum}
\IsaDefStmt{hyb6_prime_idstar_decouple_Dp_sum}{\([\![\)c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p \(\varepsilon\)\_conv;   a x.     Inr x \(\in\) set\_spmf (pre a) \(\Longrightarrow\)     (h\_of x, T\_of x) \(\in\) set\_spmf gen\(]\!]\) \(\Longrightarrow\) \(|\)spmf                          (spmf\_of\_set UNIV                             (\(\lambda\)a.                               pre a                                 (\(\lambda\)sx.                                   case sx of                                   Inl b \(\Rightarrow\) return\_spmf b                                   | Inr x \(\Rightarrow\) rounds ask upd  (c1\_core.masks\_sim\_wp3 samplepre D\_x D\_1 a (t\_of x) (h\_of x) (T\_of x))  Q\_star (init x)   D a x)))                          True -                         spmf                          (spmf\_of\_set UNIV                             (\(\lambda\)a.                               pre a                                 (\(\lambda\)sx.                                   case sx of                                   Inl b \(\Rightarrow\) return\_spmf b                                   | Inr x \(\Rightarrow\) rounds ask upd (c1\_core.masks\_unif\_wp3 D\_x) Q\_star (init x)   D a x)))                          True\(|\)                   \(\le\) real Q\_star *                         (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp) +                         (\(\sum\)i<Q\_star.                             mlwe.adv D\_p                              (c1\_core.sum\_short\_rlwe\_red D\_p pre init ask                                upd                                (\(\lambda\)a x q y.                                    spmf\_of\_pmf D\_x                                      (\(\lambda\)p3.  return\_spmf   (c1\_core.known a (h\_of x) q + y + h\_of x * p3, snd (snd q) + p3)))                                D Q\_star i))}

\IsaDefThm{hypergeom_all_corrupt_128bit}{hypergeom\_\allowbreak all\_\allowbreak corrupt\_\allowbreak 128bit}
\IsaDefStmt{hypergeom_all_corrupt_128bit}{\([\![\)3 * f + 1 \(\le\) n; 81 \(\le\) m; m \(\le\) n; C \(\subseteq\) \{..<n\};  card C \(\le\) f\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (uniform\_cohort n m) \{D. D \(\subseteq\) C\}                   \(\le\) 1 / 2 128 }

\IsaDefThm{hypergeom_mgf_le_binomial_mgf}{hypergeom\_\allowbreak mgf\_\allowbreak le\_\allowbreak binomial\_\allowbreak mgf}
\IsaDefStmt{hypergeom_mgf_le_binomial_mgf}{\([\![\)f \(\le\) n; c \(\le\) n; 0 < n; 0 \(\le\) x\(]\!]\) \(\Longrightarrow\) (\(\sum\)j = 0..c.                       real (hypergeom\_count n f c j) / real (n choose c) *                       (1 + x) j )                   \(\le\) (1 + real f / real n * x) c }

\IsaDefThm{inconsistent_shares_two_certificates}{inconsistent\_\allowbreak shares\_\allowbreak two\_\allowbreak certificates}
\IsaDefStmt{inconsistent_shares_two_certificates}{\([\![\)finite G1; card G1 = f + 1;   i. i \(\in\) G1 \(\Longrightarrow\) y i = poly P1 (\(\alpha\) i);  finite G2; card G2 = f + 1;   i. i \(\in\) G2 \(\Longrightarrow\) y i = poly P2 (\(\alpha\) i);  finite Cs; card Cs = f; Cs \(\cap\) (G1 \(\cup\) G2) = \{\}\(]\!]\) \(\Longrightarrow\) \(\exists\)y1 y2.                      (\(\forall\)i.                          i \(\notin\) Cs \(\longrightarrow\)                          y1 i = y i \(\wedge\) y2 i = y i) \(\wedge\)                      2 * f + 1                      \(\le\) card                             (agreeing \(\alpha\) P1 y1                               (G1 \(\cup\) Cs)) \(\wedge\)                      2 * f + 1                      \(\le\) card (agreeing \(\alpha\) P2 y2 (G2 \(\cup\) Cs))}

\IsaDefThm{intt_ntt_id}{intt\_\allowbreak ntt\_\allowbreak id}
\IsaDefStmt{intt_ntt_id}{\([\![\)negacyclic\_ntt k \(\psi\); degree P < 2 k \(]\!]\) \(\Longrightarrow\) intt\_eval 2 k  \(\psi\)                    (C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) P) =                   P}

\IsaDefThm{irreducible_rat_poly_pow2}{irreducible\_\allowbreak rat\_\allowbreak poly\_\allowbreak pow2}
\IsaDefStmt{irreducible_rat_poly_pow2}{irreducible (monom 1 2 k  + 1)}

\IsaDefThm{joint_header_posterior_bad_event_close}{joint\_\allowbreak header\_\allowbreak posterior\_\allowbreak bad\_\allowbreak event\_\allowbreak close}
\IsaDefStmt{joint_header_posterior_bad_event_close}{\([\![\)0 \(\le\) \(\delta\)\_good;   h.     h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\)     close \(\delta\)\_good (spmf\_of\_pmf (P\_h h))      (spmf\_of\_pmf        (K\_h h           (\(\lambda\)\(\kappa\).             \(\Phi\)               (\(\lambda\)\(\varphi\). return\_pmf (\(\kappa\) + \(\varphi\))))))\(]\!]\) \(\Longrightarrow\) close (measure\_pmf.prob H\_j bad + \(\delta\)\_good)                    (spmf\_of\_pmf                      (H\_j                         (\(\lambda\)h.                           P\_h h   (\(\lambda\)x. return\_pmf (h, x)))))                    (spmf\_of\_pmf                      (H\_j                         (\(\lambda\)h.                           map\_pmf                            (\(\lambda\)(\(\kappa\), \(\varphi\)).                                (h, \(\kappa\) + \(\varphi\)))                            (pair\_pmf (K\_h h) \(\Phi\)))));\; \([\![\)0 \(\le\) \(\delta\)\_good;   h.     h \(\in\) set\_pmf H\_j - bad \(\Longrightarrow\)     close \(\delta\)\_good (spmf\_of\_pmf (P\_h h))      (spmf\_of\_pmf        (K\_h h           (\(\lambda\)\(\kappa\).             \(\Phi\)               (\(\lambda\)\(\varphi\). return\_pmf (\(\kappa\) + \(\varphi\))))))\(]\!]\) \(\Longrightarrow\) close (measure\_pmf.prob H\_j bad + \(\delta\)\_good)                    (spmf\_of\_pmf                      (H\_j                         (\(\lambda\)h.                           P\_h h   (\(\lambda\)x. return\_pmf (h, x)))))                    (spmf\_of\_pmf                      (split\_dealing\_pmf                        (H\_j                           (\(\lambda\)h.                             K\_h h                               (\(\lambda\)\(\kappa\). return\_pmf (h, \(\kappa\)))))                        \(\Phi\)))}

\IsaDefThm{key_relation}{key\_\allowbreak relation}
\IsaDefStmt{key_relation}{\(\beta\) * c0 + c1 = t - syn a h p0 p1 p3 \(\Longrightarrow\) Fid a (pk\_b \(\beta\) a s s') h (p0 + s' * c0 + c1, p1 + s * c0, c0, p3) = t}

\IsaDefThm{known_pool_gives_trapdoor}{known\_\allowbreak pool\_\allowbreak gives\_\allowbreak trapdoor}
\IsaDefStmt{known_pool_gives_trapdoor}{c0 * e = 1 \(\Longrightarrow\) s = (p1 + s * c0 - p1) * e;\; c0 * e = 1 \(\Longrightarrow\) s' = \(\beta\) - pk\_b \(\beta\) a s s' - a * s}

\IsaDefThm{known_scheme_to_hyb6}{known\_\allowbreak scheme\_\allowbreak to\_\allowbreak hyb6}
\IsaDefStmt{known_scheme_to_hyb6}{c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p  \(\varepsilon\)\_conv \(\Longrightarrow\) \(|\)spmf        (c1\_core.known\_real D\_x \(\beta\) dec0 D\_s D\_p (spmf\_of\_set UNIV) N          (spmf\_of\_set UNIV) A1 (chal\_real M chi post enc) absorb ask upd fin          n)        True -       spmf        (c1\_core.known5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False N          (spmf\_of\_set UNIV) A1 (chal\_unif M post) absorb ask upd fin n)        True\(|\) \(\le\) trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.known\_real D\_x \(\beta\) dec0 D\_s D\_p (spmf\_of\_set UNIV) N             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             n) +       (\(\sum\)i<N.           trapdoor\_ntru\_adv gen            (c1\_core.known\_ntru\_red gen D\_x \(\beta\) dec0 D\_s D\_p N              (map\_spmf fst gen) A1 (chal\_real M chi post enc) absorb ask upd              fin n i)) +       real n * (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp) +       hint\_rlwe.adv D\_s D\_1 (map\_pmf dec0 (pmf\_of\_set UNIV)) n        (c1\_core.B5K gen samplepre D\_x \(\beta\) dec0 N (map\_spmf fst gen) A1          (chal\_real M chi post enc) absorb ask upd fin) +       trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.known5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False N             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             n) +       mlwe.adv chi        (c1\_core.B6K gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 N A1 M post enc          absorb ask upd fin n)}

\IsaDefThm{known_scheme_to_hyb6_rlwe}{known\_\allowbreak scheme\_\allowbreak to\_\allowbreak hyb6\_\allowbreak rlwe}
\IsaDefStmt{known_scheme_to_hyb6_rlwe}{c1\_hint\_hard gen samplepre D\_x \(\varepsilon\)\_smp dec0 D\_s D\_1 D\_p  \(\varepsilon\)\_conv Qn chi0 K \(\varepsilon\)\_hint \(\delta\)\_hint \(\Longrightarrow\) \(|\)spmf        (c1\_core.known\_real D\_x \(\beta\) dec0 D\_s D\_p (spmf\_of\_set UNIV) N          (spmf\_of\_set UNIV) A1 (chal\_real M chi post enc) absorb ask upd fin          Qn)        True -       spmf        (c1\_core.known5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False N          (spmf\_of\_set UNIV) A1 (chal\_unif M post) absorb ask upd fin Qn)        True\(|\) \(\le\) trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.known\_real D\_x \(\beta\) dec0 D\_s D\_p (spmf\_of\_set UNIV) N             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             Qn) +       (\(\sum\)i<N.           trapdoor\_ntru\_adv gen            (c1\_core.known\_ntru\_red gen D\_x \(\beta\) dec0 D\_s D\_p N              (map\_spmf fst gen) A1 (chal\_real M chi post enc) absorb ask upd              fin Qn i)) +       real Qn * (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp) +       mlwe.adv chi0        (K (c1\_core.B5K gen samplepre D\_x \(\beta\) dec0 N (map\_spmf fst gen)             A1 (chal\_real M chi post enc) absorb ask upd fin)) +       4 * \(\varepsilon\)\_hint +       2 * \(\delta\)\_hint +       trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.known5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False N             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             Qn) +       mlwe.adv chi        (c1\_core.B6K gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 N A1 M post enc          absorb ask upd fin Qn)}

\IsaDefThm{leading_zero_nonconstant_deriv_parity_surjective_on_sublat}{leading\_\allowbreak zero\_\allowbreak nonconstant\_\allowbreak deriv\_\allowbreak parity\_\allowbreak surjective\_\allowbreak on\_\allowbreak sublat}
\IsaDefStmt{leading_zero_nonconstant_deriv_parity_surjective_on_sublat}{\([\![\)2 \(\le\) d; even d; 0 < k; finite H; H \(\neq\) \{\};   j. j \(\in\) H \(\Longrightarrow\) int (e 0 j) mod 2 = 0;   v.     \([\![\)\(\forall\)r<k. v r \(\in\) \{0, 1\}; \(\exists\)r<k. v r = 1;      sum v \{..<k\} mod 2 = 0\(]\!]\)     \(\Longrightarrow\) (\(\exists\)j0\(\in\)H.                           (\(\sum\)r<k. v r * int (e r j0)) mod 2 = 0) \(\wedge\)                       (\(\exists\)j1\(\in\)H.                           (\(\sum\)r<k. v r * int (e r j1)) mod 2 =                           1)\(]\!]\) \(\Longrightarrow\) \(\exists\)x.                      (\(\forall\)j\(\in\)H. x j \(\in\) ring\_lat d) \(\wedge\)                      multipool\_mono\_map d k H e x                      \(\in\) sublat\_prod d k \(\wedge\)                      (\(\forall\)r<k.                          eval1\_deriv d (multipool\_mono\_map d k H e x r) mod                          2 =                          t r mod 2)}

\IsaDefThm{lemma_B_decomp0_subgaussian}{lemma\_\allowbreak B\_\allowbreak decomp0\_\allowbreak subgaussian}
\IsaDefStmt{lemma_B_decomp0_subgaussian}{\([\![\)odd q; 0 < q; 0 < \(\beta\);  (2 * M\_decomp q \(\beta\) + 1) 2 \(\le\) q\(]\!]\) \(\Longrightarrow\) measure\_pmf.expectation                    (pmf\_of\_set \{- ((q - 1) div 2)..(q - 1) div 2\})                    (\(\lambda\)u.                        exp (\(\theta\) * real\_of\_int (decomp0 \(\beta\) u)))                   \(\le\) exp ((2 * real (nat (M\_decomp q \(\beta\))) +                               1) 2 /                              12 *                              \(\theta\) 2 /                              2)}

\IsaDefThm{lemma_B_spectral_hint_tail}{lemma\_\allowbreak B\_\allowbreak spectral\_\allowbreak hint\_\allowbreak tail}
\IsaDefStmt{lemma_B_spectral_hint_tail}{\([\![\)odd q; 0 < q; 0 < \(\beta\);  (2 * M\_decomp q \(\beta\) + 1) 2 \(\le\) q; even d; 0 < d;  0 < \(\delta\)\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (Pi\_pmf \{..<Q\} (\(\lambda\)\_. 0)                      (\(\lambda\)\_.                          Pi\_pmf \{..<d\} 0                           (\(\lambda\)\_.                               map\_pmf                                (\(\lambda\)u. real\_of\_int (decomp0 \(\beta\) u))                                (pmf\_of\_set                                  \{- ((q - 1) div 2)..(q - 1) div 2\}))))                    \{cs.                     \(\exists\)r<d.                        real Q * real d *                        ((2 * real (nat (M\_decomp q \(\beta\))) + 1) 2 /                         12) *                        (1 + \(\delta\))                        \(\le\) (\(\sum\)i<Q.                                  (\(\sum\)j<d.                                      cs i j *                                      cos (real (2 * r + 1) * pi * real j / real d)) 2 +                                  (\(\sum\)j<d.                                      cs i j *                                      sin (real (2 * r + 1) * pi * real j / real d)) 2)\}                   \(\le\) real d *                         exp (- real Q * (\(\delta\) - ln (1 + \(\delta\))))}

\IsaDefThm{lemma_D_integer_detection_bound}{lemma\_\allowbreak D\_\allowbreak integer\_\allowbreak detection\_\allowbreak bound}
\IsaDefStmt{lemma_D_integer_detection_bound}{\([\![\)0 < b; 0 < u; b 2 \(\le\) (\(\sum\)j<N. (x j) 2)\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (Pi\_pmf \{..<k\} (\(\lambda\)\_. 0)                      (\(\lambda\)\_.                          Pi\_pmf \{..<N\} 0 (\(\lambda\)\_. ternary\_pmf)))                    \{R. (\(\sum\)i<k.                            ((\(\sum\)j<N. real\_of\_int (R i j) * x j) +                             y i) 2)                        \(\le\) \(\rho\) * b 2\}                   \(\le\) exp (u * \(\rho\)) * (phi\_det u) k }

\IsaDefThm{lemma_D_mod_q_detection_bound}{lemma\_\allowbreak D\_\allowbreak mod\_\allowbreak q\_\allowbreak detection\_\allowbreak bound}
\IsaDefStmt{lemma_D_mod_q_detection_bound}{\([\![\)0 < q; 0 < b; 1 \(\le\) u;   j. j < N \(\Longrightarrow\) 2 * \(|\)x j\(|\) \(\le\) q;  b 2 \(\le\) (\(\sum\)j<N. (real\_of\_int (x j)) 2);  4 * b \(\le\) real\_of\_int q\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (Pi\_pmf \{..<k\} (\(\lambda\)\_. 0)                      (\(\lambda\)\_.                          Pi\_pmf \{..<N\} 0 (\(\lambda\)\_. ternary\_pmf)))                    \{R. (\(\sum\)i<k.                            (real\_of\_int                              (let r = ((\(\sum\)j<N. R i j * x j) + y i) mod q                               in if q < 2 * r then r - q else r)) 2)                        \(\le\) \(\rho\) * b 2\}                   \(\le\) exp (u * \(\rho\)) *                         (phi\_det u +                          eps\_q\_wrap u (real\_of\_int q / b)) k }

\IsaDefThm{lemma_D_rho_41_80_cert}{lemma\_\allowbreak D\_\allowbreak rho\_\allowbreak 41\_\allowbreak 80\_\allowbreak cert}
\IsaDefStmt{lemma_D_rho_41_80_cert}{exp (23 / 10 * rho\_192) * (Phi\_D (23 / 10) + eps\_q\_exact (23 / 10) 40) 384  \(\le\) eps\_192}

\IsaDefThm{lemma_E_lazy_dem_rom_programming}{lemma\_\allowbreak E\_\allowbreak lazy\_\allowbreak dem\_\allowbreak rom\_\allowbreak programming}
\IsaDefStmt{lemma_E_lazy_dem_rom_programming}{( st' m\_sim.     DemCorrupt m\_sim \(\in\) set\_spmf (pick st') \(\Longrightarrow\)     m\_sim = m\_e) \(\Longrightarrow\) close (3 * real Q\_H / real CARD('k))  (dem\_real\_game ctx m\_e init pick upd\_q upd\_c fin Q\_H)  (dem\_lazy\_sim\_game ctx init pick upd\_q upd\_c fin Q\_H)}

\IsaDefThm{lemma_E_multi_envelope_bound}{lemma\_\allowbreak E\_\allowbreak multi\_\allowbreak envelope\_\allowbreak bound}
\IsaDefStmt{lemma_E_multi_envelope_bound}{( e q.     e < N\_e \(\Longrightarrow\)     close (3 * real Q\_H / real CARD('k)) (env\_real e q)      (env\_sim e q)) \(\Longrightarrow\) close (3 * real N\_e * real Q\_H / real CARD('k))  (fold (\(\lambda\)e acc. acc   env\_real e) [0..<N\_e] st0)  (fold (\(\lambda\)e acc. acc   env\_sim e) [0..<N\_e] st0)}

\IsaDefThm{lemma_LS_adaptive_pool_view_from_aggregates}{lemma\_\allowbreak LS\_\allowbreak adaptive\_\allowbreak pool\_\allowbreak view\_\allowbreak from\_\allowbreak aggregates}
\IsaDefStmt{lemma_LS_adaptive_pool_view_from_aggregates}{\([\![\)distinct xs; 0 \(\notin\) set xs; length xs = n; f < n\(]\!]\) \(\Longrightarrow\) iid f (spmf\_of\_set UNIV)                     (\(\lambda\)cS.                       iid f (spmf\_of\_set UNIV)                         (\(\lambda\)c3s.                           iid f (spmf\_of\_set UNIV)                             (\(\lambda\)c1s.                               iid f (spmf\_of\_set UNIV)                                 (\(\lambda\)c0s.                                   iid f (spmf\_of\_set UNIV)                                     (\(\lambda\)cS'. let S' = shr xs s' cS'; S = shr xs s cS; P0 = shr xs p0 c0s;     P1 = shr xs p1 c1s; P3 = shr xs p3 c3s;     pub =       (map (\(\lambda\)i. S' i + a * S i) [0..<n],        map (\(\lambda\)i. P0 i + a * P1 i + h * P3 i) [0..<n],        map (\(\lambda\)i. (P0 i + S' i * c0, P1 i + S i * c0, P3 i)) [0..<n]) in init pub      real\_ls\_rounds xs f s cS \{\} pick     (\(\lambda\)st j uo.         upd st j          (map\_option (\(\lambda\)uj. (S' j, uj, P0 j, P1 j, P3 j)) uo))     (\(\lambda\)st \_. return\_spmf st) fin k))))) =                   iid f (spmf\_of\_set UNIV)                     (\(\lambda\)k3.                       iid f (spmf\_of\_set UNIV)                         (\(\lambda\)k1.                           iid f (spmf\_of\_set UNIV)                             (\(\lambda\)kw.                               iid f (spmf\_of\_set UNIV)                                 (\(\lambda\)kv.                                   let VK = shr xs (s' + a * s) kv; W = shr xs (p0 + a * p1 + h * p3) kw; Z1 = shr xs (p1 + s * c0) k1; Z3 = shr xs p3 k3; pub =   (map VK [0..<n], map W [0..<n],    map (\(\lambda\)i. (W i + VK i * c0 - a * Z1 i - h * Z3 i, Z1 i, Z3 i))     [0..<n])                                   in init pub                                        lazy\_ls\_rounds xs f 0 \{\} (\(\lambda\)\_. 0) pick (\(\lambda\)st j uo.     upd st j      (map\_option        (\(\lambda\)uj.            (VK j - a * uj, uj, W j - a * (Z1 j - uj * c0) - h * Z3 j,             Z1 j - uj * c0, Z3 j))        uo)) (\(\lambda\)st \_. return\_spmf st) fin k))))}

\IsaDefThm{lemma_R_ternary_spectral_bound}{lemma\_\allowbreak R\_\allowbreak ternary\_\allowbreak spectral\_\allowbreak bound}
\IsaDefStmt{lemma_R_ternary_spectral_bound}{\([\![\)0 < \(\delta\); \(\delta\) < 1; 1 < r\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (Pi\_pmf \{..<N\} (\(\lambda\)\_. 0)                      (\(\lambda\)\_. Pi\_pmf UNIV 0 (\(\lambda\)\_. ternary\_pmf)))                    \{R. r * real N / (2 * (1 - \(\delta\)) 2)                        \(\le\) (mat\_opnorm\_T                                (\(\lambda\)a j. real\_of\_int (R j a))                                N) 2\}                   \(\le\) (1 + 2 / \(\delta\)) CARD('k)  *                         exp (- (real N / 2) * (r - 1 - ln r))}

\IsaDefThm{lemma_R_ternary_spectral_bound_eigenvector}{lemma\_\allowbreak R\_\allowbreak ternary\_\allowbreak spectral\_\allowbreak bound\_\allowbreak eigenvector}
\IsaDefStmt{lemma_R_ternary_spectral_bound_eigenvector}{\([\![\)0 < \(\delta\); \(\delta\) < 1; 1 < r\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (Pi\_pmf \{..<N\} (\(\lambda\)\_. 0)                      (\(\lambda\)\_. Pi\_pmf UNIV 0 (\(\lambda\)\_. ternary\_pmf)))                    \{R. r * real N / (2 * (1 - \(\delta\) 2))                        \(\le\) (mat\_opnorm\_T                                (\(\lambda\)a j. real\_of\_int (R j a))                                N) 2\}                   \(\le\) (1 + 2 / \(\delta\)) CARD('k)  *                         exp (- (real N / 2) * (r - 1 - ln r))}

\IsaDefThm{lemma_csr_advantage}{lemma\_\allowbreak csr\_\allowbreak advantage}
\IsaDefStmt{lemma_csr_advantage}{csr\_mlwe\_context D\_s D\_y D\_m D\_res act cap\_ok \(\varepsilon\)\_1 \(\varepsilon\)' Q  chi0 K\_id \(\varepsilon\) \(\Longrightarrow\) \(|\)spmf        (csr\_game\_context.csr\_game D\_s D\_m D\_res act cap\_ok \(\varepsilon\)' Q Q\_c          Q'\_c True init ask upd fin T)        True -       spmf        (csr\_game\_context.csr\_game D\_s D\_m D\_res act cap\_ok \(\varepsilon\)' Q Q\_c          Q'\_c False init ask upd fin T)        True\(|\) \(\le\) mlwe.adv chi0        (K\_id          (csr\_game\_context.B\_csr D\_res act cap\_ok \(\varepsilon\)' Q Q\_c Q'\_c            init ask upd fin T)) +       2 * real (CARD('k) + CARD('l)) * \(\varepsilon\) +       2 * (4 * real Q\_c * \(\varepsilon\)\_1 + real Q'\_c * \(\varepsilon\)')}

\IsaDefThm{lemma_csr_coset_ratio_step}{lemma\_\allowbreak csr\_\allowbreak coset\_\allowbreak ratio\_\allowbreak step}
\IsaDefStmt{lemma_csr_coset_ratio_step}{csr\_game\_context D\_y D\_m D\_res act cap\_ok \(\varepsilon\)\_1  \(\varepsilon\)' \(\Longrightarrow\) close (real Q'\_c * \(\varepsilon\)')  (csr\_game\_context.csr\_game\_indep D\_s D\_y D\_res act cap\_ok \(\varepsilon\)' Q Q\_c    Q'\_c b init ask upd fin T)  (csr\_game\_context.csr\_game\_shared D\_s D\_y D\_res act cap\_ok \(\varepsilon\)' Q    Q\_c Q'\_c b init ask upd fin T)}

\IsaDefThm{lemma_ext_coset_convolution}{lemma\_\allowbreak ext\_\allowbreak coset\_\allowbreak convolution}
\IsaDefStmt{lemma_ext_coset_convolution}{\([\![\)0 \(\in\) \(\Lambda\);   x y.     \([\![\)x \(\in\) \(\Lambda\); y \(\in\) \(\Lambda\)\(]\!]\)     \(\Longrightarrow\) x - y \(\in\) \(\Lambda\);   x y.     \([\![\)x \(\in\) \(\Lambda\); y \(\in\) \(\Lambda\)\(]\!]\)     \(\Longrightarrow\) x + y \(\in\) \(\Lambda\);  0 < Z1; 0 < Z2; 0 < Z\_sum; 0 < Z3; 0 \(\le\) \(\varepsilon\); \(\varepsilon\) < 1;   x. pmf D1 x = (if x \(\in\) \(\Lambda\) then w1 x / Z1 else 0);   y. pmf D2 y = (if y - t0 \(\in\) \(\Lambda\) then w2 y / Z2 else 0);   v.     pmf D\_sum v = (if v - t0 \(\in\) \(\Lambda\) then w\_sum v / Z\_sum else 0);   x v.     \([\![\)x \(\in\) \(\Lambda\); v - t0 \(\in\) \(\Lambda\)\(]\!]\)     \(\Longrightarrow\) w1 x * w2 (v - x) = w\_sum v * w3 v x;   x v.     \([\![\)x \(\in\) \(\Lambda\); v - t0 \(\in\) \(\Lambda\)\(]\!]\)     \(\Longrightarrow\) 0 \(\le\) w3 v x;   v.     v - t0 \(\in\) \(\Lambda\) \(\Longrightarrow\) w3 v abs\_summable\_on \(\Lambda\);   v.     v - t0 \(\in\) \(\Lambda\) \(\Longrightarrow\)     (1 - \(\varepsilon\)) / (1 + \(\varepsilon\)) * Z3     \(\le\) infsetsum (w3 v) \(\Lambda\);   v.     v - t0 \(\in\) \(\Lambda\) \(\Longrightarrow\)     infsetsum (w3 v) \(\Lambda\) \(\le\) Z3\(]\!]\) \(\Longrightarrow\) set\_pmf                    (D1                       (\(\lambda\)x.                         D2   (\(\lambda\)y. return\_pmf (x + y))))                   \(\subseteq\) \{v. v - t0 \(\in\) \(\Lambda\)\};\; \([\![\)0 \(\in\) \(\Lambda\);   x y.     \([\![\)x \(\in\) \(\Lambda\); y \(\in\) \(\Lambda\)\(]\!]\)     \(\Longrightarrow\) x - y \(\in\) \(\Lambda\);   x y.     \([\![\)x \(\in\) \(\Lambda\); y \(\in\) \(\Lambda\)\(]\!]\)     \(\Longrightarrow\) x + y \(\in\) \(\Lambda\);  0 < Z1; 0 < Z2; 0 < Z\_sum; 0 < Z3; 0 \(\le\) \(\varepsilon\); \(\varepsilon\) < 1;   x. pmf D1 x = (if x \(\in\) \(\Lambda\) then w1 x / Z1 else 0);   y. pmf D2 y = (if y - t0 \(\in\) \(\Lambda\) then w2 y / Z2 else 0);   v.     pmf D\_sum v = (if v - t0 \(\in\) \(\Lambda\) then w\_sum v / Z\_sum else 0);   x v.     \([\![\)x \(\in\) \(\Lambda\); v - t0 \(\in\) \(\Lambda\)\(]\!]\)     \(\Longrightarrow\) w1 x * w2 (v - x) = w\_sum v * w3 v x;   x v.     \([\![\)x \(\in\) \(\Lambda\); v - t0 \(\in\) \(\Lambda\)\(]\!]\)     \(\Longrightarrow\) 0 \(\le\) w3 v x;   v.     v - t0 \(\in\) \(\Lambda\) \(\Longrightarrow\) w3 v abs\_summable\_on \(\Lambda\);   v.     v - t0 \(\in\) \(\Lambda\) \(\Longrightarrow\)     (1 - \(\varepsilon\)) / (1 + \(\varepsilon\)) * Z3     \(\le\) infsetsum (w3 v) \(\Lambda\);   v.     v - t0 \(\in\) \(\Lambda\) \(\Longrightarrow\)     infsetsum (w3 v) \(\Lambda\) \(\le\) Z3\(]\!]\) \(\Longrightarrow\) close (\(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf                      (D1                         (\(\lambda\)x.                           D2   (\(\lambda\)y. return\_pmf (x + y)))))                    (spmf\_of\_pmf D\_sum)}

\IsaDefThm{lemma_reg_ntt_zero_set_bound}{lemma\_\allowbreak reg\_\allowbreak ntt\_\allowbreak zero\_\allowbreak set\_\allowbreak bound}
\IsaDefStmt{lemma_reg_ntt_zero_set_bound}{\([\![\)d = CARD('m); d = 2 k ; q = CARD('f); prime q;   m. m < d \(\Longrightarrow\) (\(\omega\) m) d  + 1 = 0;  inj\_on \(\omega\) \{..<d\}; 1 \(\le\) B; 2 * B - 1 \(\le\) int q\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (pmf\_of\_set (PiE\_dflt \{..<d\} 0 (\(\lambda\)\_. UNIV)))                    \{abar.                     \(\exists\)r\(\in\)short\_int\_vecs d B - \{\(\lambda\)\_. 0\}.                        short\_mod\_q d B                         (negacyclic\_mul\_fun d abar                           (\(\lambda\)j. if j < d then of\_int (r j) else 0))\}                   \(\le\) (\(\sum\)m = d -                                    nat  real d *           ln (sqrt (real d) * real\_of\_int B) /           ln (real q) ..d.                             real (d choose m) *                             ((real (2 * nat B - 1)) 2 /                              real q) m )}

\IsaDefThm{lemma_reg_ntt_zero_set_bound_2d}{lemma\_\allowbreak reg\_\allowbreak ntt\_\allowbreak zero\_\allowbreak set\_\allowbreak bound\_\allowbreak 2d}
\IsaDefStmt{lemma_reg_ntt_zero_set_bound_2d}{\([\![\)d = CARD('m); d = 2 k ; q = CARD('f); prime q;   m. m < d \(\Longrightarrow\) (\(\omega\) m) d  + 1 = 0;  inj\_on \(\omega\) \{..<d\}; 1 \(\le\) B; 2 * B - 1 \(\le\) int q\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (pmf\_of\_set (PiE\_dflt \{..<d\} 0 (\(\lambda\)\_. UNIV)))                    \{abar.                     \(\exists\)r\(\in\)short\_int\_vecs d B - \{\(\lambda\)\_. 0\}.                        short\_mod\_q d B                         (negacyclic\_mul\_fun d abar                           (\(\lambda\)j. if j < d then of\_int (r j) else 0))\}                   \(\le\) 1 / (2 * real d) *                         (\(\sum\)m = d -                                    nat  real d *           ln (sqrt (real d) * real\_of\_int B) /           ln (real q) ..d.                             real (d choose m) *                             ((real (2 * nat B - 1)) 2 /                              real q) m )}

\IsaDefThm{lemma_reg_ntt_zero_set_ceiling}{lemma\_\allowbreak reg\_\allowbreak ntt\_\allowbreak zero\_\allowbreak set\_\allowbreak ceiling}
\IsaDefStmt{lemma_reg_ntt_zero_set_ceiling}{\([\![\)d = CARD('m); d = 2 k ; q = CARD('f); prime q;   m. m < d \(\Longrightarrow\) (\(\omega\) m) d  + 1 = 0;  inj\_on \(\omega\) \{..<d\}; \(\exists\)j<d. r j \(\neq\) 0;   j. j < d \(\Longrightarrow\) \(|\)real\_of\_int (r j)\(|\) < B;  1 \(\le\) B; S \(\subseteq\) \{..<d\};   m.     m \(\in\) S \(\Longrightarrow\)     (\(\sum\)j<d. of\_int (r j) * (\(\omega\) m) j ) = 0\(]\!]\) \(\Longrightarrow\) real (card S)                   < real d * ln (sqrt (real d) * B) / ln (real q);\; \([\![\)d = CARD('m); d = 2 k ; q = CARD('f); prime q;   m. m < d \(\Longrightarrow\) (\(\omega\) m) d  + 1 = 0;  inj\_on \(\omega\) \{..<d\}; \(\exists\)j<d. r j \(\neq\) 0;   j. j < d \(\Longrightarrow\) \(|\)real\_of\_int (r j)\(|\) < B;  1 \(\le\) B; S \(\subseteq\) \{..<d\};   m.     m \(\in\) S \(\Longrightarrow\)     (\(\sum\)j<d. of\_int (r j) * (\(\omega\) m) j ) = 0\(]\!]\) \(\Longrightarrow\) real (card S)                   \(\le\) real d * ln (sqrt (real d) * B) / ln (real q)}

\IsaDefThm{lemma_tail_67_4_neg6_25_lt_2_neg_203}{lemma\_\allowbreak tail\_\allowbreak 67\_\allowbreak 4\_\allowbreak neg6\_\allowbreak 25\_\allowbreak lt\_\allowbreak 2\_\allowbreak neg\_\allowbreak 203}
\IsaDefStmt{lemma_tail_67_4_neg6_25_lt_2_neg_203}{\([\![\)coprime m\_root 4096; zeta = cis (pi * real m\_root / 4096)\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (multipool\_coin\_pmf 4096 4 67)                    \{e'.                     \(\exists\)u.                        cvec\_norm\_sq 4 u = 1 \(\wedge\)                        gram\_quad 4 67 (mono\_eval\_mat zeta eps e') u                        < 2 powr - (25 / 4)\}                   < 2 powr - 203}

\IsaDefThm{lemma_tail_67_8_neg11_25_lt_2_neg_203}{lemma\_\allowbreak tail\_\allowbreak 67\_\allowbreak 8\_\allowbreak neg11\_\allowbreak 25\_\allowbreak lt\_\allowbreak 2\_\allowbreak neg\_\allowbreak 203}
\IsaDefStmt{lemma_tail_67_8_neg11_25_lt_2_neg_203}{\([\![\)coprime m\_root 4096; zeta = cis (pi * real m\_root / 4096)\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (multipool\_coin\_pmf 4096 8 67)                    \{e'.                     \(\exists\)u.                        cvec\_norm\_sq 8 u = 1 \(\wedge\)                        gram\_quad 8 67 (mono\_eval\_mat zeta eps e') u                        < 2 powr - (45 / 4)\}                   < 2 powr - 203}

\IsaDefThm{lemma_tail_all_conjugate_roots_union}{lemma\_\allowbreak tail\_\allowbreak all\_\allowbreak conjugate\_\allowbreak roots\_\allowbreak union}
\IsaDefStmt{lemma_tail_all_conjugate_roots_union}{\([\![\)d = 2 m\_pow ; 0 < m\_pow; 1 \(\le\) k; k \(\le\) 8;  0 < \(\theta\); 0 < \(\delta\); 0 < lam\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (multipool\_coin\_pmf d k h)                    \{e'.                     \(\exists\)m<d.                        \(\exists\)u.                           cvec\_norm\_sq k u = 1 \(\wedge\)                           gram\_quad k h                            (mono\_eval\_mat                              (cis (pi * real (2 * m + 1) / real d)) eps e')                            u                           < \(\theta\)\}                   \(\le\) real (d div 2) *                         ((1 + 2 / \(\delta\)) 2 * k  *                          exp (lam *                               (sqrt \(\theta\) +                                \(\delta\) * sqrt (real h * real k)) 2) *                          (tail\_phi d k lam) h )}

\IsaDefThm{lemma_tail_gram_min_eigenvalue}{lemma\_\allowbreak tail\_\allowbreak gram\_\allowbreak min\_\allowbreak eigenvalue}
\IsaDefStmt{lemma_tail_gram_min_eigenvalue}{\([\![\)0 < d; 1 \(\le\) k; k \(\le\) 8; coprime m\_root d;  zeta = cis (pi * real m\_root / real d); 0 < \(\theta\); 0 < \(\delta\);  0 < lam\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (multipool\_coin\_pmf d k h)                    \{e'.                     \(\exists\)u.                        cvec\_norm\_sq k u = 1 \(\wedge\)                        gram\_quad k h (mono\_eval\_mat zeta eps e') u                        < \(\theta\)\}                   \(\le\) (1 + 2 / \(\delta\)) 2 * k  *                         exp (lam *                              (sqrt \(\theta\) +                               \(\delta\) * sqrt (real h * real k)) 2) *                         (tail\_phi d k lam) h ;\; \([\![\)0 < d; 1 \(\le\) k; k \(\le\) 8; coprime m\_root d;  zeta = cis (pi * real m\_root / real d); 0 < \(\theta\); 0 < \(\delta\);  0 < lam\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (multipool\_coin\_pmf d k h)                    \{e'.                     \(\exists\)u.                        cvec\_norm\_sq k u = 1 \(\wedge\)                        gram\_quad k h (mono\_eval\_mat zeta eps e') u                        < \(\theta\)\}                   \(\le\) (1 + 2 / \(\delta\)) 2 * k  *                         exp (lam *                              (sqrt \(\theta\) +                               \(\delta\) * sqrt (real h * real k)) 2) *                         (tail\_phi\_py d k lam) h }

\IsaDefThm{lock_quorum_unique}{lock\_\allowbreak quorum\_\allowbreak unique}
\IsaDefStmt{lock_quorum_unique}{\([\![\)c1\_board n f lq eq;  execution.reach c1\_board.binit (c1\_board.bstep n f Q lq eq dig) st;  c1\_board.lquorum n lq st (p1, u1, ra1, rec1, id1) A;  c1\_board.lquorum n lq st (p2, u2, ra2, rec2, id2) B;  p1 = p2 \(\vee\) u1 = u2 \(\vee\) ra1 = ra2\(]\!]\) \(\Longrightarrow\) (p1, u1, ra1, rec1, id1) = (p2, u2, ra2, rec2, id2);\; \([\![\)c1\_board n f lq eq;  execution.reach c1\_board.binit (c1\_board.bstep n f Q lq eq dig) st;  c1\_board.lquorum n lq st (p1, u1, ra1, rec1, id1) A;  c1\_board.lquorum n lq st (p2, u2, ra2, rec2, id2) B;  p1 = p2 \(\vee\) u1 = u2 \(\vee\) ra1 = ra2\(]\!]\) \(\Longrightarrow\) u1 < Q}

\IsaDefThm{lock_quorum_unique_syndrome}{lock\_\allowbreak quorum\_\allowbreak unique\_\allowbreak syndrome}
\IsaDefStmt{lock_quorum_unique_syndrome}{\([\![\)c1\_board n f lq eq;  execution.reach c1\_board.binit (c1\_board.bstep n f Q lq eq dig) st;  (i, p, u1, ra1, rec1, id1) \(\in\) homega st;  (j, p, u2, ra2, rec2, id2) \(\in\) homega st\(]\!]\) \(\Longrightarrow\) u1 = u2 \(\wedge\)                   ra1 = ra2 \(\wedge\) rec1 = rec2 \(\wedge\) id1 = id2}

\IsaDefThm{masked_comb_arbitrary_schedule_unique_poly}{masked\_\allowbreak comb\_\allowbreak arbitrary\_\allowbreak schedule\_\allowbreak unique\_\allowbreak poly}
\IsaDefStmt{masked_comb_arbitrary_schedule_unique_poly}{\([\![\)finite H; inj\_on \(\alpha\) H;  \(\neg\) bad\_gamma\_on \(\alpha\) f L t1 H z \(\mu\) \(\gamma\);   c. c < t1 \(\Longrightarrow\) degree (g c) \(\le\) f; f + 1 \(\le\) card A;  A \(\subseteq\) \{i \(\in\) H.                 \(\forall\)c<t1.                    masked\_val z \(\mu\) L i c (\(\gamma\) ! c) =                    poly (g c) (\(\alpha\) i)\}\(]\!]\) \(\Longrightarrow\) \(\exists\)!Ps.                      length Ps = L \(\wedge\)                      (\(\forall\)P\(\in\)set Ps. degree P \(\le\) f) \(\wedge\)                      (\(\forall\)i\(\in\)\{i \(\in\) H. \(\forall\)c<t1.    masked\_val z \(\mu\) L i c (\(\gamma\) ! c) = poly (g c) (\(\alpha\) i)\}.                          \(\forall\)j<L. z i j = poly (Ps ! j) (\(\alpha\) i));\; \([\![\)finite H; inj\_on \(\alpha\) H;  \(\neg\) bad\_gamma\_on \(\alpha\) f L t1 H z \(\mu\) \(\gamma\);   c. c < t1 \(\Longrightarrow\) degree (g c) \(\le\) f; f + 1 \(\le\) card A;  A \(\subseteq\) \{i \(\in\) H.                 \(\forall\)c<t1.                    masked\_val z \(\mu\) L i c (\(\gamma\) ! c) =                    poly (g c) (\(\alpha\) i)\};  length Ps = L; \(\forall\)P\(\in\)set Ps. degree P \(\le\) f;  \(\forall\)i\(\in\)A. \(\forall\)j<L. z i j = poly (Ps ! j) (\(\alpha\) i)\(]\!]\) \(\Longrightarrow\) \(\forall\)i\(\in\)\{i \(\in\) H.                                   \(\forall\)c<t1.                                      masked\_val z \(\mu\) L i c (\(\gamma\) ! c) =                                      poly (g c) (\(\alpha\) i)\}.                      \(\forall\)j<L. z i j = poly (Ps ! j) (\(\alpha\) i)}

\IsaDefThm{masks_close}{masks\_\allowbreak close}
\IsaDefStmt{masks_close}{\([\![\)c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p \(\varepsilon\)\_conv;  (h, T) \(\in\) set\_spmf gen\(]\!]\) \(\Longrightarrow\) close (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp)                    (c1\_core.masks\_real D\_x D\_p a h kn)                    (c1\_core.masks\_sim samplepre D\_x D\_1 a t h T kn)}

\IsaDefThm{masks_unif_wp3}{masks\_\allowbreak unif\_\allowbreak wp3}

\IsaDefThm{mode_e_multi_ct_decouple}{mode\_\allowbreak e\_\allowbreak multi\_\allowbreak ct\_\allowbreak decouple}
\IsaDefStmt{mode_e_multi_ct_decouple}{( i s st' m\_sim.     i < Q\_seal \(\Longrightarrow\)     DemCorrupt m\_sim \(\notin\) set\_spmf (pick i s st')) \(\Longrightarrow\) \(|\)spmf        (mode\_e\_seq 0          (\(\lambda\)j s.              mode\_e\_real\_seal keygen encaps (ctx j s) (m\_z j s) (init j s)               (pick j s) (upd\_q j s) (fin j s) Q\_H)          Q\_seal st0           D)        True -       spmf        (mode\_e\_seq 0          (\(\lambda\)j s.              mode\_e\_sim\_seal keygen encaps (ctx j s) (init j s) (pick j s)               (upd\_q j s) (fin j s) Q\_H)          Q\_seal st0           D)        True\(|\) \(\le\) (\(\sum\)i<Q\_seal.           kem.cca\_adv keygen encaps decaps (spmf\_of\_set UNIV)            (mode\_e\_cca\_gpv              (mode\_e\_multi\_cca\_body keygen encaps ctx m\_z init pick upd\_q                fin Q\_H Q\_seal st0 D i))) +       3 * real Q\_seal * real Q\_H / real CARD('k)}

\IsaDefThm{multipool_extract_parity_invariant}{multipool\_\allowbreak extract\_\allowbreak parity\_\allowbreak invariant}
\IsaDefStmt{multipool_extract_parity_invariant}{( j.     j \(\in\) Qual \(\Longrightarrow\) signed\_perm d (T r j)) \(\Longrightarrow\) eval1 d (\(\lambda\)i. \(\sum\)j\(\in\)Qual. T r j (x j) i) mod 2 = (\(\sum\)j\(\in\)Qual. eval1 d (x j)) mod 2}

\IsaDefThm{multipool_two_releases_parity_leak}{multipool\_\allowbreak two\_\allowbreak releases\_\allowbreak parity\_\allowbreak leak}
\IsaDefStmt{multipool_two_releases_parity_leak}{\([\![\) j. j \(\in\) Qual \(\Longrightarrow\) signed\_perm d (T1 j);   j. j \(\in\) Qual \(\Longrightarrow\) signed\_perm d (T2 j);   i. i < d \(\Longrightarrow\) o1 i = (\(\sum\)j\(\in\)Qual. T1 j (x j) i);   i. i < d \(\Longrightarrow\) o2 i = (\(\sum\)j\(\in\)Qual. T2 j (x j) i);   i. i < d \(\Longrightarrow\) z1 i = o1 i + negacyclic\_mul d s c0 i;   i. i < d \(\Longrightarrow\) z1' i = o2 i + negacyclic\_mul d s c0' i;  eval1 d c0 mod 2 \(\neq\) eval1 d c0' mod 2\(]\!]\) \(\Longrightarrow\) (eval1 d z1 - eval1 d z1') mod 2 = eval1 d s mod 2}

\IsaDefThm{narrow_cdt_tv_OM_cand}{narrow\_\allowbreak cdt\_\allowbreak tv\_\allowbreak OM\_\allowbreak cand}
\IsaDefStmt{narrow_cdt_tv_OM_cand}{cdt\_abs\_tv (real\_of\_int 3078925906058785 * 2 powr real\_of\_int (- 49))  (narrow\_cdt\_pmf\_num 91 3078925906058785 (- 49)) \(\le\) 1580109 / 2 208 ;\; cdt\_abs\_tv (real\_of\_int 5264981384312591 * 2 powr real\_of\_int (- 49))  (narrow\_cdt\_pmf\_num 155 5264981384312591 (- 49)) \(\le\) 3023115 / 2 208 }

\IsaDefThm{neg_modulus_factorization}{neg\_\allowbreak modulus\_\allowbreak factorization}
\IsaDefStmt{neg_modulus_factorization}{negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) neg\_modulus 2 k  = (\(\prod\)j<2 k . [:- \(\psi\) 2 * j + 1 , 1:])}

\IsaDefThm{negacyclic_mul_eval1_mod2}{negacyclic\_\allowbreak mul\_\allowbreak eval1\_\allowbreak mod2}
\IsaDefStmt{negacyclic_mul_eval1_mod2}{eval1 d (negacyclic\_mul d a b) mod 2 = eval1 d a * eval1 d b mod 2}

\IsaDefThm{negacyclic_ntt_p_r4096}{negacyclic\_\allowbreak ntt\_\allowbreak p\_\allowbreak r4096}
\IsaDefStmt{negacyclic_ntt_p_r4096}{negacyclic\_ntt 12 psi\_p\_r4096}

\IsaDefThm{negacyclic_ntt_p_r4096_n2000}{negacyclic\_\allowbreak ntt\_\allowbreak p\_\allowbreak r4096\_\allowbreak n2000}
\IsaDefStmt{negacyclic_ntt_p_r4096_n2000}{negacyclic\_ntt 12 psi\_p\_r4096\_n2000}

\IsaDefThm{no_pad_on_two_pools}{no\_\allowbreak pad\_\allowbreak on\_\allowbreak two\_\allowbreak pools}
\IsaDefStmt{no_pad_on_two_pools}{\([\![\)c1\_board n f lq eq;  execution.reach c1\_board.binit (c1\_board.bstep n f Q lq eq dig) st;  (i, (p1, u1, ra, rec1, id1), w1) \(\in\) bstate.hrel st;  (j, (p2, u2, ra, rec2, id2), w2) \(\in\) bstate.hrel st;   tup w w'. dig tup w = dig tup w' \(\Longrightarrow\) w = w'\(]\!]\) \(\Longrightarrow\) p1 = p2 \(\wedge\)                   u1 = u2 \(\wedge\) rec1 = rec2 \(\wedge\) id1 = id2 \(\wedge\) w1 = w2}

\IsaDefThm{ntt_intt_id}{ntt\_\allowbreak intt\_\allowbreak id}
\IsaDefStmt{ntt_intt_id}{\([\![\)negacyclic\_ntt k \(\psi\);   j. 2 k  \(\le\) j \(\Longrightarrow\) v j = 0\(]\!]\) \(\Longrightarrow\) C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\)                    (intt\_eval 2 k  \(\psi\) v) =                   v}

\IsaDefThm{ntt_ring_isomorphism}{ntt\_\allowbreak ring\_\allowbreak isomorphism}
\IsaDefStmt{ntt_ring_isomorphism}{negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) bij\_betw (C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\))  \{P. degree P < 2 k \}  \{v. \(\forall\)j\(\ge\)2 k . v j = 0\};\; negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) \(\forall\)P.    degree P < 2 k  \(\longrightarrow\)    intt\_eval 2 k  \(\psi\)     (C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) P) =    P;\; negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) \(\forall\)v.    (\(\forall\)j\(\ge\)2 k . v j = 0) \(\longrightarrow\)    C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\)     (intt\_eval 2 k  \(\psi\) v) =    v;\; negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) 0 = (\(\lambda\)\_. 0);\; negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) 1 = (\(\lambda\)j. if j < 2 k  then 1 else 0);\; negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) \(\forall\)P Q j.    C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) (P + Q) j =    C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) P j +    C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) Q j;\; negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) \(\forall\)P j.    C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) (- P) j =    - C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) P j;\; negacyclic\_ntt k \(\psi\) \(\Longrightarrow\) \(\forall\)P Q j.    C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\)     (neg\_mul 2 k  P Q) j =    C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) P j *    C1\_Ntt\_And\_Gao.ntt\_eval 2 k  \(\psi\) Q j}

\IsaDefThm{o2h_indexed_key_single_target_prob}{o2h\_\allowbreak indexed\_\allowbreak key\_\allowbreak single\_\allowbreak target\_\allowbreak prob}
\IsaDefStmt{o2h_indexed_key_single_target_prob}{\([\![\) \(\omega\) i x.             \([\![\)\(\omega\) \(\in\) set\_pmf P; x \(\in\) S \(\omega\) i\(]\!]\)             \(\Longrightarrow\) key\_of x = i;   i x.     measure\_pmf.prob P      \{\(\omega\). open\_win \(\omega\) i \(\wedge\) x \(\in\) S \(\omega\) i\}     \(\le\) p\_max\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob P                    \{\(\omega\).                     \(\exists\)i.                        open\_win \(\omega\) i \(\wedge\) x \(\in\) S \(\omega\) i\}                   \(\le\) p\_max}

\IsaDefThm{o2h_routed_query_iff}{o2h\_\allowbreak routed\_\allowbreak query\_\allowbreak iff}
\IsaDefStmt{o2h_routed_query_iff}{\([\![\)x0 \(\notin\) S; W\_act \(\subseteq\) S\(]\!]\) \(\Longrightarrow\) ((if x \(\in\) W\_act then x else x0) \(\in\) S) =                   (x \(\in\) W\_act)}

\IsaDefThm{o2h_sqrt_telescoping_recurrence}{o2h\_\allowbreak sqrt\_\allowbreak telescoping\_\allowbreak recurrence}
\IsaDefStmt{o2h_sqrt_telescoping_recurrence}{\([\![\) w.             w \(\le\) W \(\Longrightarrow\)             0 \(\le\) P\_win w \(\wedge\) P\_win w \(\le\) 1;   w. w < W \(\Longrightarrow\) 0 \(\le\) P\_find w; 0 \(\le\) d\_q;   w.     w < W \(\Longrightarrow\)     \(|\)sqrt (P\_win w) - sqrt (P\_win (Suc w))\(|\)     \(\le\) 2 * sqrt ((d\_q + 1) * P\_find w)\(]\!]\) \(\Longrightarrow\) \(|\)sqrt (P\_win 0) - sqrt (P\_win W)\(|\)                   \(\le\) (\(\sum\)w<W. 2 * sqrt ((d\_q + 1) * P\_find w));\; \([\![\) w.             w \(\le\) W \(\Longrightarrow\)             0 \(\le\) P\_win w \(\wedge\) P\_win w \(\le\) 1;   w. w < W \(\Longrightarrow\) 0 \(\le\) P\_find w; 0 \(\le\) d\_q;   w.     w < W \(\Longrightarrow\)     \(|\)sqrt (P\_win w) - sqrt (P\_win (Suc w))\(|\)     \(\le\) 2 * sqrt ((d\_q + 1) * P\_find w)\(]\!]\) \(\Longrightarrow\) \(|\)sqrt (P\_win 0) - sqrt (P\_win W)\(|\)                   \(\le\) 2 * sqrt ((d\_q + 1) * real W * sum P\_find \{..<W\});\; \([\![\) w.             w \(\le\) W \(\Longrightarrow\)             0 \(\le\) P\_win w \(\wedge\) P\_win w \(\le\) 1;   w. w < W \(\Longrightarrow\) 0 \(\le\) P\_find w; 0 \(\le\) d\_q;   w.     w < W \(\Longrightarrow\)     \(|\)sqrt (P\_win w) - sqrt (P\_win (Suc w))\(|\)     \(\le\) 2 * sqrt ((d\_q + 1) * P\_find w)\(]\!]\) \(\Longrightarrow\) \(|\)P\_win 0 - P\_win W\(|\)                   \(\le\) 2 * \(|\)sqrt (P\_win 0) - sqrt (P\_win W)\(|\)}

\IsaDefThm{off_polynomial_is_corrupt}{off\_\allowbreak polynomial\_\allowbreak is\_\allowbreak corrupt}
\IsaDefStmt{off_polynomial_is_corrupt}{\([\![\)finite S; inj\_on \(\alpha\) S; card (S \(\cap\) C) \(\le\) f;   i.     \([\![\)i \(\in\) S; i \(\notin\) C\(]\!]\)     \(\Longrightarrow\) y i = poly Ph (\(\alpha\) i);  degree Ph \(\le\) f; degree P \(\le\) f;  2 * f + 1 \(\le\) card (agreeing \(\alpha\) P y S); i \(\in\) S;  y i \(\neq\) poly P (\(\alpha\) i)\(]\!]\) \(\Longrightarrow\) i \(\in\) C}

\IsaDefThm{om_cand_sampler_distances_certified}{om\_\allowbreak cand\_\allowbreak sampler\_\allowbreak distances\_\allowbreak certified}
\IsaDefStmt{om_cand_sampler_distances_certified}{wide\_sample\_sd 23  (cdt\_abs\_tv (real\_of\_int 3078925906058785 * 2 powr real\_of\_int (- 49))    (narrow\_cdt\_pmf\_num 91 3078925906058785 (- 49)))  (real\_of\_int 3078925906058785 * 2 powr real\_of\_int (- 49)) \(\le\) 9358513414319 / 2 208 ;\; wide\_sample\_sd 31  (cdt\_abs\_tv (real\_of\_int 5264981384312591 * 2 powr real\_of\_int (- 49))    (narrow\_cdt\_pmf\_num 155 5264981384312591 (- 49)))  (real\_of\_int 5264981384312591 * 2 powr real\_of\_int (- 49)) \(\le\) 93716566 / 2 208 ;\; wide\_sample\_sd 32  (cdt\_abs\_tv (real\_of\_int 5264981384312591 * 2 powr real\_of\_int (- 49))    (narrow\_cdt\_pmf\_num 155 5264981384312591 (- 49)))  (real\_of\_int 5264981384312591 * 2 powr real\_of\_int (- 49)) \(\le\) 96739681 / 2 208 ;\; eps\_g\_om\_cand\_R4096\_val \(\le\) 306660535286513664 / 2 208 ;\; eps\_g\_om\_cand\_R4096\_val < 2 powr (- 1499105 / 10000);\; eps\_g\_om\_cand\_N2000\_val \(\le\) 306660560051871744 / 2 208 ;\; eps\_g\_om\_cand\_N2000\_val < 2 powr (- 1499105 / 10000);\; 2 64  * eps\_g\_om\_cand\_R4096\_val \(\le\) 5656888411937094766601484265297281024 / 2 208 ;\; 2 64  * eps\_g\_om\_cand\_R4096\_val < 2 powr (- 859105 / 10000);\; 2 64  * eps\_g\_om\_cand\_N2000\_val \(\le\) 5656888868777317162136443951779938304 / 2 208 ;\; 2 64  * eps\_g\_om\_cand\_N2000\_val < 2 powr (- 859105 / 10000)}

\IsaDefThm{om_key_relation}{om\_\allowbreak key\_\allowbreak relation}
\IsaDefStmt{om_key_relation}{\([\![\)length P0 = length u; length P1 = length u; w0 = p0 + a * p1;  W1 = map2 (\(\lambda\)x y. x + a * y) P0 P1; K' = w0 + ring\_dot W1 u;  \(\beta\) * c + c1 = t - K' - (x' + h\_id * x);  z1 = p1 + ring\_dot P1 u + s * c;  z0 = t - a * z1 - pk\_b \(\beta\) a s s' * c - h\_id * x\(]\!]\) \(\Longrightarrow\) Fid a (pk\_b \(\beta\) a s s') h\_id (z0, z1, c, x) = t;\; \([\![\)length P0 = length u; length P1 = length u; w0 = p0 + a * p1;  W1 = map2 (\(\lambda\)x y. x + a * y) P0 P1; K' = w0 + ring\_dot W1 u;  \(\beta\) * c + c1 = t - K' - (x' + h\_id * x);  z1 = p1 + ring\_dot P1 u + s * c;  z0 = t - a * z1 - pk\_b \(\beta\) a s s' * c - h\_id * x\(]\!]\) \(\Longrightarrow\) z0 = p0 + ring\_dot P0 u + x' + s' * c + c1}

\IsaDefThm{om_nonvacuity_witness}{om\_\allowbreak nonvacuity\_\allowbreak witness}

\IsaDefThm{om_pool_lazy_designation_r1}{om\_\allowbreak pool\_\allowbreak lazy\_\allowbreak designation\_\allowbreak r1}
\IsaDefStmt{om_pool_lazy_designation_r1}{\([\![\)finite A; f + 1 \(\le\) card A + bad; k + bad \(\le\) f\(]\!]\) \(\Longrightarrow\) lazy\_sim\_dealers \(\Phi\)\_om A 1 init pick upd fin k =                   real\_adaptive\_dealers \(\Phi\)\_om A init pick upd fin k}

\IsaDefThm{om_z0_recovery}{om\_\allowbreak z0\_\allowbreak recovery}
\IsaDefStmt{om_z0_recovery}{\([\![\)length P0 = length u; length P1 = length u; w0 = p0 + a * p1;  W1 = map2 (\(\lambda\)x y. x + a * y) P0 P1; K' = w0 + ring\_dot W1 u;  \(\beta\) * c + c1 = t - K' - (x' + h\_id * x);  z1 = p1 + ring\_dot P1 u + s * c\(]\!]\) \(\Longrightarrow\) t - a * z1 - pk\_b \(\beta\) a s s' * c - h\_id * x =                   p0 + ring\_dot P0 u + x' + s' * c + c1}

\IsaDefThm{one_identity_per_pool}{one\_\allowbreak identity\_\allowbreak per\_\allowbreak pool}
\IsaDefStmt{one_identity_per_pool}{\([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;  (i, p, s) \(\in\) hpre st; (j, p, s') \(\in\) hpre st\(]\!]\) \(\Longrightarrow\) s = s'}

\IsaDefThm{one_release_per_pool}{one\_\allowbreak release\_\allowbreak per\_\allowbreak pool}
\IsaDefStmt{one_release_per_pool}{\([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;  (i, p, s, w) \(\in\) pstate.hrel st;  (j, p, s', w') \(\in\) pstate.hrel st\(]\!]\) \(\Longrightarrow\) s = s'}

\IsaDefThm{parity_fix_challenge_signed_in_sublat}{parity\_\allowbreak fix\_\allowbreak challenge\_\allowbreak signed\_\allowbreak in\_\allowbreak sublat}
\IsaDefStmt{parity_fix_challenge_signed_in_sublat}{0 < d \(\Longrightarrow\) parity\_fix\_challenge\_signed d c0 \(\in\) even\_sum\_sublat d;\; \([\![\)0 < d; i < d\(]\!]\) \(\Longrightarrow\) \(|\)parity\_fix\_challenge\_signed d c0 i - c0 i\(|\)                   \(\le\) (if i = 0 then 1 else 0);\; \([\![\)0 < d; 1 \(\le\) B; i < d; \(|\)c0 i\(|\) \(\le\) B\(]\!]\) \(\Longrightarrow\) \(|\)parity\_fix\_challenge\_signed d c0 i\(|\) \(\le\) B}

\IsaDefThm{parity_fixed_two_releases_no_leak}{parity\_\allowbreak fixed\_\allowbreak two\_\allowbreak releases\_\allowbreak no\_\allowbreak leak}
\IsaDefStmt{parity_fixed_two_releases_no_leak}{\([\![\) j. j \(\in\) Qual \(\Longrightarrow\) signed\_perm d (T1 j);   j. j \(\in\) Qual \(\Longrightarrow\) signed\_perm d (T2 j);   i. i < d \(\Longrightarrow\) o1 i = (\(\sum\)j\(\in\)Qual. T1 j (x j) i);   i. i < d \(\Longrightarrow\) o2 i = (\(\sum\)j\(\in\)Qual. T2 j (x j) i);  c0 \(\in\) even\_sum\_sublat d; c0' \(\in\) even\_sum\_sublat d;   i. i < d \(\Longrightarrow\) z1 i = o1 i + negacyclic\_mul d s c0 i;   i.     i < d \(\Longrightarrow\) z1' i = o2 i + negacyclic\_mul d s c0' i\(]\!]\) \(\Longrightarrow\) eval1 d z1 mod 2 = (\(\sum\)j\(\in\)Qual. eval1 d (x j)) mod 2;\; \([\![\) j. j \(\in\) Qual \(\Longrightarrow\) signed\_perm d (T1 j);   j. j \(\in\) Qual \(\Longrightarrow\) signed\_perm d (T2 j);   i. i < d \(\Longrightarrow\) o1 i = (\(\sum\)j\(\in\)Qual. T1 j (x j) i);   i. i < d \(\Longrightarrow\) o2 i = (\(\sum\)j\(\in\)Qual. T2 j (x j) i);  c0 \(\in\) even\_sum\_sublat d; c0' \(\in\) even\_sum\_sublat d;   i. i < d \(\Longrightarrow\) z1 i = o1 i + negacyclic\_mul d s c0 i;   i.     i < d \(\Longrightarrow\) z1' i = o2 i + negacyclic\_mul d s c0' i\(]\!]\) \(\Longrightarrow\) (eval1 d z1 - eval1 d z1') mod 2 = 0}

\IsaDefThm{parseval_negacyclic_roots}{parseval\_\allowbreak negacyclic\_\allowbreak roots}
\IsaDefStmt{parseval_negacyclic_roots}{0 < d \(\Longrightarrow\) (\(\sum\)m<d.     (cmod       (\(\sum\)j<d.           complex\_of\_int (r j) *           (exp (  * complex\_of\_real pi *                 complex\_of\_real                  (real (2 * m + 1) / real d))) j )) 2) = real d * (\(\sum\)j<d. (real\_of\_int (r j)) 2)}

\IsaDefThm{peikert_convolution_Zn}{peikert\_\allowbreak convolution\_\allowbreak Zn}
\IsaDefStmt{peikert_convolution_Zn}{\([\![\)C1\_Locale\_Discharge.pos\_def S1; C1\_Locale\_Discharge.pos\_def S2;  0 < \(\varepsilon\); \(\varepsilon\) < 1;  C1\_Locale\_Discharge.loewner\_le (s 2 * R mat 1)   (matrix\_inv (matrix\_inv S1 + matrix\_inv S2));  eta\_Z CARD('n) \(\varepsilon\) \(\le\) s\(]\!]\) \(\Longrightarrow\) close (\(\varepsilon\) / (1 - \(\varepsilon\)))                    (spmf\_of\_pmf                      (C1\_Locale\_Discharge.dgauss\_mat S1 0                         (\(\lambda\)x1.                           C1\_Locale\_Discharge.dgauss\_mat S2 c                             (\(\lambda\)x2. return\_pmf (x1 + x2)))))                    (spmf\_of\_pmf                      (C1\_Locale\_Discharge.dgauss\_mat (S1 + S2) c))}

\IsaDefThm{per_pool_guess_hybrid_bound}{per\_\allowbreak pool\_\allowbreak guess\_\allowbreak hybrid\_\allowbreak bound}
\IsaDefStmt{per_pool_guess_hybrid_bound}{\([\![\)sum J \{..<Q\} \(\le\) Q\_H; 0 \(\le\) L\_lin; 0 \(\le\) L\_quad;   \(\pi\).     \(\pi\) < Q \(\Longrightarrow\)     \(|\)spmf (Hyb\_pool \(\pi\)) True -           spmf (Hyb\_pool (Suc \(\pi\))) True\(|\)     \(\le\) real (Suc (J \(\pi\))) * (L\_lin + real (J \(\pi\)) * L\_quad)\(]\!]\) \(\Longrightarrow\) \(|\)spmf (Hyb\_pool 0) True -                         spmf (Hyb\_pool Q) True\(|\)                   \(\le\) (real Q\_H + real Q) * L\_lin +                         (real Q\_H + real Q) 2 * L\_quad}

\IsaDefThm{poisson_summation_gauss_2Z}{poisson\_\allowbreak summation\_\allowbreak gauss\_\allowbreak 2Z}
\IsaDefStmt{poisson_summation_gauss_2Z}{0 < s \(\Longrightarrow\) infsum (rho s c) (range ((*) 2)) = sqrt (2 * pi) * s / 2 * (1 +  2 *  (\(\sum\)k.      exp (- 2 * pi 2 * s 2 * (real (Suc k) / 2) 2) *      cos (pi * real (Suc k) * c)))}

\IsaDefThm{poisson_summation_gauss_Z}{poisson\_\allowbreak summation\_\allowbreak gauss\_\allowbreak Z}
\IsaDefStmt{poisson_summation_gauss_Z}{0 < s \(\Longrightarrow\) infsum (rho s c) UNIV = sqrt (2 * pi) * s * (1 +  2 *  (\(\sum\)k.      exp (- 2 * pi 2 * s 2 * (real (Suc k)) 2) *      cos (2 * pi * real (Suc k) * c)))}

\IsaDefThm{pool_view_from_aggregates}{pool\_\allowbreak view\_\allowbreak from\_\allowbreak aggregates}
\IsaDefStmt{pool_view_from_aggregates}{\([\![\)distinct xs; 0 \(\notin\) set xs; length xs = n; d < n; distinct js;  set js \(\subseteq\) \{..<n\}; length js \(\le\) d\(]\!]\) \(\Longrightarrow\) iid d (spmf\_of\_set UNIV)                     (\(\lambda\)cS.                       iid d (spmf\_of\_set UNIV)                         (\(\lambda\)c3s.                           iid d (spmf\_of\_set UNIV)                             (\(\lambda\)c1s.                               iid d (spmf\_of\_set UNIV)                                 (\(\lambda\)c0s.                                   iid d (spmf\_of\_set UNIV)                                     (\(\lambda\)cS'. return\_spmf  (pool\_view n js a h c0 (shr xs s' cS') (shr xs s cS) (shr xs p0 c0s)    (shr xs p1 c1s) (shr xs p3 c3s))))))) =                   iid (length js) (spmf\_of\_set UNIV)                     (\(\lambda\)us.                       iid d (spmf\_of\_set UNIV)                         (\(\lambda\)k3.                           iid d (spmf\_of\_set UNIV)                             (\(\lambda\)k1.                               iid d (spmf\_of\_set UNIV)                                 (\(\lambda\)kw.                                   iid d (spmf\_of\_set UNIV)                                     (\(\lambda\)kv. return\_spmf  (agg\_view n js a h c0 (shr xs (s' + a * s) kv)    (shr xs (p0 + a * p1 + h * p3) kw) (shr xs (p1 + s * c0) k1)    (shr xs p3 k3) us))))))}

\IsaDefThm{poster_w_three_fingerprints_soundness}{poster\_\allowbreak w\_\allowbreak three\_\allowbreak fingerprints\_\allowbreak soundness}
\IsaDefStmt{poster_w_three_fingerprints_soundness}{\([\![\)length W\_post = length W\_hon; length W\_post = 1 + d\_bar;  W\_post \(\neq\) W\_hon\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob                    (pmf\_of\_set                      (PiE\_dflt \{..<1 + d\_bar\} 0 (\(\lambda\)\_. UNIV) \(\times\)                       PiE\_dflt \{..<1 + d\_bar\} 0 (\(\lambda\)\_. UNIV) \(\times\)                       PiE\_dflt \{..<1 + d\_bar\} 0 (\(\lambda\)\_. UNIV)))                    \{(\(\gamma\)1, \(\gamma\)2, \(\gamma\)3).                     (\(\forall\)i.                         (\(\sum\)l<1 + d\_bar.                             \(\gamma\)1 l * (W\_post ! l - W\_hon ! l) i) =                         0) \(\wedge\)                     (\(\forall\)i.                         (\(\sum\)l<1 + d\_bar.                             \(\gamma\)2 l * (W\_post ! l - W\_hon ! l) i) =                         0) \(\wedge\)                     (\(\forall\)i.                         (\(\sum\)l<1 + d\_bar.                             \(\gamma\)3 l * (W\_post ! l - W\_hon ! l) i) =                         0)\}                   \(\le\) (real ((1 + d\_bar) * CARD('m)) /                          real CARD('f)) 3 }

\IsaDefThm{preimage_sampler_dgauss}{preimage\_\allowbreak sampler\_\allowbreak dgauss}
\IsaDefStmt{preimage_sampler_dgauss}{\([\![\) u v. emb (u + v) = emb u + emb v; surj emb;   h T.     (h, T) \(\in\) set\_spmf gen \(\Longrightarrow\)     valid\_lat\_basis T (ntru\_lat emb h) B\_gs;  0 < B\_gs; 0 < \(\varepsilon\); \(\varepsilon\) \(\le\) 1 / 2;  B\_gs * eta\_Z (2 * CARD('d)) \(\varepsilon\) \(\le\) \(\sigma\)\(]\!]\) \(\Longrightarrow\) preimage\_sampler gen (samplepre\_gpv emb \(\sigma\))                    (map\_pmf emb (dgauss\_vec \(\sigma\)))                    (2 * \(\varepsilon\) / (1 - \(\varepsilon\)));\; \([\![\) u v. emb (u + v) = emb u + emb v; surj emb;   h T.     (h, T) \(\in\) set\_spmf gen \(\Longrightarrow\)     valid\_lat\_basis T (ntru\_lat emb h) B\_gs;  0 < B\_gs; 0 < \(\varepsilon\); \(\varepsilon\) \(\le\) 1 / 2;  B\_gs * eta\_Z (2 * CARD('d)) \(\varepsilon\) \(\le\) \(\sigma\)\(]\!]\) \(\Longrightarrow\) preimage\_sampler gen (samplepre\_gpv emb \(\sigma\))                    (map\_pmf emb (dgauss\_vec \(\sigma\)))                    (4 * \(\varepsilon\) + 4 * \(\varepsilon\) 2)}

\IsaDefThm{preimage_target_from_hints}{preimage\_\allowbreak target\_\allowbreak from\_\allowbreak hints}
\IsaDefStmt{preimage_target_from_hints}{b = \(\beta\) - bk - (a * s + s') \(\Longrightarrow\) wf - (pt0 + s' * c0 + a * (p1 + s * c0) - (\(\beta\) - b - bk) * c0) = wf - (pt0 + a * p1)}

\IsaDefThm{prop_A10_black_box_msis_barrier}{prop\_\allowbreak A10\_\allowbreak black\_\allowbreak box\_\allowbreak msis\_\allowbreak barrier}
\IsaDefStmt{prop_A10_black_box_msis_barrier}{\([\![\)2 \(\le\) L; 0 \(\le\) \(\delta\); inj\_on \(\zeta\) \{..<d\};   j c. j < d \(\Longrightarrow\) pmf (D\_x j) c \(\le\) p\_max;  0 \(\le\) p\_max;  k. card \{c. dec0\_coord c = k\} \(\le\) b\_box;  p\_max + real b\_box / real CARD('f)  \(\le\) real (2 * \(\beta\) + 1) / real CARD('f);   st.     st \(\in\) set\_spmf deal\_sim \(\Longrightarrow\)     close \(\delta\) (Q\_sim st)      (spmf\_of\_pmf        (Pi\_pmf \{..<L\} ([], [])          (\(\lambda\)\_.              pair\_pmf (pmf\_of\_set \{h. length h = d\})               (map\_pmf (\(\lambda\)f. map f [0..<d])                 (Pi\_pmf \{..<d\} 0 D\_x)))));  \(\varepsilon\)  \(\le\) 1 / real L *        (\(\sum\)j<L.            spmf             (deal\_sim                (\(\lambda\)st.                  Q\_sim st                    (\(\lambda\)tbl.                      map\_spmf (valid\_key st tbl j) (ext\_sim st tbl j))))             True)\(]\!]\) \(\Longrightarrow\) (real L * \(\varepsilon\) - 1) / real (L - 1) - \(\delta\) -                   real (L 2) *                   (real (2 * \(\beta\) + 1) / real CARD('f)) d                    \(\le\) spmf                          (map\_spmf                            (\(\lambda\)((st, tbl), ros).                                \(\exists\)j1<L.                                   \(\exists\)j2<L.                                      j1 < j2 \(\wedge\)                                      (case ros j1 of None \(\Rightarrow\) False | Some out \(\Rightarrow\) valid\_key st tbl j1 out) \(\wedge\)                                      (case ros j2 of None \(\Rightarrow\) False | Some out \(\Rightarrow\) valid\_key st tbl j2 out) \(\wedge\)                                      map (\(\lambda\)j.     dec0\_coord      (t\_w01 st j - ntt\_mul \(\zeta\) d (fst (tbl j1)) (snd (tbl j1)) ! j)) [0..<d] \(\neq\)                                      map (\(\lambda\)j.     dec0\_coord      (t\_w01 st j - ntt\_mul \(\zeta\) d (fst (tbl j2)) (snd (tbl j2)) ! j)) [0..<d])                            (deal\_sim                               (\(\lambda\)st.                                 Q\_sim st                                   (\(\lambda\)tbl.                                     spmf\_of\_pmf                                      (Pi\_pmf \{..<L\} None  (ext\_sim st tbl))                                       (\(\lambda\)ros.   return\_spmf ((st, tbl), ros))))))                          True}

\IsaDefThm{prop_A10_prequeried_adaptive_w01_barrier}{prop\_\allowbreak A10\_\allowbreak prequeried\_\allowbreak adaptive\_\allowbreak w01\_\allowbreak barrier}
\IsaDefStmt{prop_A10_prequeried_adaptive_w01_barrier}{\([\![\)2 \(\le\) L; 0 < \(\beta\); inj\_on \(\zeta\) \{..<d\};   u v. of\_int (lift\_c u - lift\_c v) = u - v;   j c. j < d \(\Longrightarrow\) pmf (D\_x j) c \(\le\) p\_max;  0 \(\le\) p\_max;  close \(\delta\) Q\_sim   (spmf\_of\_pmf     (Pi\_pmf \{..<L\} ([], [])       (\(\lambda\)\_.           pair\_pmf (pmf\_of\_set \{h. length h = d\})            (map\_pmf (\(\lambda\)f. map f [0..<d]) (Pi\_pmf \{..<d\} 0 D\_x)))));  \(\varepsilon\)  \(\le\) 1 / real L *        (\(\sum\)j<L.            spmf             (Q\_sim                (\(\lambda\)tbl.                  deal\_sim tbl                    (\(\lambda\)st.                      map\_spmf (valid\_key tbl st j) (ext\_sim tbl st j))))             True)\(]\!]\) \(\Longrightarrow\) (real L * \(\varepsilon\) - 1) / real (L - 1) - \(\delta\) -                   real (L 2) *                   (p\_max +                    real (2 * \(\beta\) - 1) / real CARD('f)) d                    \(\le\) spmf                          (map\_spmf                            (\(\lambda\)((tbl, st), ros).                                \(\exists\)j1<L.                                   \(\exists\)j2<L.                                      j1 < j2 \(\wedge\)                                      (case ros j1 of None \(\Rightarrow\) False | Some out \(\Rightarrow\) valid\_key tbl st j1 out) \(\wedge\)                                      (case ros j2 of None \(\Rightarrow\) False | Some out \(\Rightarrow\) valid\_key tbl st j2 out) \(\wedge\)                                      map (\(\lambda\)j.     decomp0 (int \(\beta\))      (lift\_c        (t\_w01 st j - ntt\_mul \(\zeta\) d (fst (tbl j1)) (snd (tbl j1)) ! j))) [0..<d] \(\neq\)                                      map (\(\lambda\)j.     decomp0 (int \(\beta\))      (lift\_c        (t\_w01 st j - ntt\_mul \(\zeta\) d (fst (tbl j2)) (snd (tbl j2)) ! j))) [0..<d])                            (Q\_sim                               (\(\lambda\)tbl.                                 deal\_sim tbl                                   (\(\lambda\)st.                                     spmf\_of\_pmf                                      (Pi\_pmf \{..<L\} None  (ext\_sim tbl st))                                       (\(\lambda\)ros.   return\_spmf ((tbl, st), ros))))))                          True}

\IsaDefThm{prop_pdec_simulation_bound_512}{prop\_\allowbreak pdec\_\allowbreak simulation\_\allowbreak bound\_\allowbreak 512}
\IsaDefStmt{prop_pdec_simulation_bound_512}{\([\![\)pdec\_rom\_model rx\_gen N\_key z\_star kem\_dec kem\_enc u0\_of\_kem           u0\_of\_rx \(\delta\)\_dec \(\varepsilon\)\_u0;  CARD('coins) = 2 512 ;  \(\varepsilon\)\_u0 \(\le\) (1 / 2) 5000 ;   ct. plossless\_gpv  \_full (  ct);   ct. interaction\_bounded\_by' is\_pdec\_gfo (  ct) qG\_adv;   ct.     interaction\_bounded\_by' (\(\lambda\)q. is\_pdec\_gfo q \(\vee\) is\_pdec\_exp q)      (  ct) (qG\_adv + qX\_adv);   ct. interaction\_bounded\_by' is\_pdec\_dec (  ct) Q\_D;  qG\_adv + 1 \(\le\) Q\_G; 1 + qG\_adv + qX\_adv \(\le\) Q\_X\(]\!]\) \(\Longrightarrow\) \(|\)spmf                          (pdec\_rom\_model.pdec\_game\_real kgen rx\_gen                            r\_aead\_gen N\_key z\_star wf\_kem kem\_dec kem\_enc                            aead\_enc aead\_open m\_star aad\_star pt\_star  )                          True -                         spmf                          (pdec\_rom\_model.pdec\_game\_sim kgen rx\_gen                            r\_aead\_gen N\_key wf\_kem kem\_enc aead\_enc                            aead\_open m\_star aad\_star pt\_star  )                          True\(|\)                   \(\le\) real N\_key * real Q\_G * \(\delta\)\_dec +                         real ((Q\_G choose 2) + Q\_D * Q\_X) *                         (1 / 2) 512  +                         real (Q\_D + (Q\_G choose 2)) *                         (1 / 2) 5000  +                         aead\_int\_ctxt\_adv kgen r\_aead\_gen aead\_enc aead\_open                          aad\_star pt\_star                          (pdec\_rom\_model.pdec\_aead\_forge\_red kgen rx\_gen                            N\_key wf\_kem kem\_enc aead\_open m\_star aad\_star                             )}

\IsaDefThm{public_non_erasing_cohort_adaptive_exhaustion}{public\_\allowbreak non\_\allowbreak erasing\_\allowbreak cohort\_\allowbreak adaptive\_\allowbreak exhaustion}
\IsaDefStmt{public_non_erasing_cohort_adaptive_exhaustion}{\([\![\)Q \(\subseteq\) \{..<n\}; card Q \(\le\) f\(]\!]\) \(\Longrightarrow\) \(\exists\)C'\(\subseteq\)\{..<n\}.                      card C' \(\le\) f \(\wedge\)                      Q - C' = \{\} \(\wedge\) \(\neg\) f + 1 \(\le\) card Q}

\IsaDefThm{qrom_indexed_dem_ratchet_bound_lt_2_neg_61}{qrom\_\allowbreak indexed\_\allowbreak dem\_\allowbreak ratchet\_\allowbreak bound\_\allowbreak lt\_\allowbreak 2\_\allowbreak neg\_\allowbreak 61}
\IsaDefStmt{qrom_indexed_dem_ratchet_bound_lt_2_neg_61}{2 * sqrt  ((2 64  + 1) * 4 * 2 64  *   (1 / 2) 256 ) < (1 / 2) 61 }

\IsaDefThm{qrom_indexed_dem_ratchet_two_bit_exact_and_bounds}{qrom\_\allowbreak indexed\_\allowbreak dem\_\allowbreak ratchet\_\allowbreak two\_\allowbreak bit\_\allowbreak exact\_\allowbreak and\_\allowbreak bounds}
\IsaDefStmt{qrom_indexed_dem_ratchet_two_bit_exact_and_bounds}{\([\![\)0 \(\le\) q\_q; 0 \(\le\) d\_q\(]\!]\) \(\Longrightarrow\) 2 *                   sqrt ((d\_q + 1) * 4 * q\_q * (1 / 2) 256 ) =                   4 * sqrt (q\_q * (d\_q + 1)) * (1 / 2) 128 ;\; \([\![\)0 \(\le\) q\_q; 0 \(\le\) d\_q\(]\!]\) \(\Longrightarrow\) 2 *                   sqrt                    ((2 64  + 1) * 4 * 2 64  *                     (1 / 2) 256 ) =                   (1 / 2) 62  *                   sqrt (1 + (1 / 2) 64 );\; \([\![\)0 \(\le\) q\_q; 0 \(\le\) d\_q\(]\!]\) \(\Longrightarrow\) 2 *                   (2 *                    sqrt                     ((2 64  + 1) * 4 * 2 64  *                      (1 / 2) 256 )) =                   (1 / 2) 61  *                   sqrt (1 + (1 / 2) 64 );\; \([\![\)0 \(\le\) q\_q; 0 \(\le\) d\_q\(]\!]\) \(\Longrightarrow\) (1 / 2) 61                    < 2 *                     (2 *                      sqrt                       ((2 64  + 1) * 4 * 2 64  *                        (1 / 2) 256 ));\; \([\![\)0 \(\le\) q\_q; 0 \(\le\) d\_q\(]\!]\) \(\Longrightarrow\) 2 *                   (2 *                    sqrt                     ((2 64  + 1) * 4 * 2 64  *                      (1 / 2) 256 ))                   < (1 / 2) 61  *                     (1 + (1 / 2) 65 );\; \([\![\)0 \(\le\) q\_q; 0 \(\le\) d\_q\(]\!]\) \(\Longrightarrow\) 2 *                   (2 *                    sqrt                     ((2 64  + 1) * 4 * 2 64  *                      (1 / 2) 256 ))                   < 2 powr - (6099 / 100)}

\IsaDefThm{quorum_digest_unique}{quorum\_\allowbreak digest\_\allowbreak unique}
\IsaDefStmt{quorum_digest_unique}{\([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;  c1\_pool.equorum n eq st p d E; c1\_pool.equorum n eq st p d' E'\(]\!]\) \(\Longrightarrow\) d = d'}

\IsaDefThm{quorum_intersection_gen}{quorum\_\allowbreak intersection\_\allowbreak gen}
\IsaDefStmt{quorum_intersection_gen}{\([\![\)A \(\subseteq\) \{..<n\}; B \(\subseteq\) \{..<n\}; qa \(\le\) card A;  qb \(\le\) card B; n + k \(\le\) qa + qb\(]\!]\) \(\Longrightarrow\) k \(\le\) card (A \(\cap\) B)}

\IsaDefThm{referee_width_bound_N4096}{referee\_\allowbreak width\_\allowbreak bound\_\allowbreak N4096}
\IsaDefStmt{referee_width_bound_N4096}{\([\![\)0 < \(\sigma\); CARD('k) = 384;   r j. R \$ r \$ j \(\in\) \{- 1, 0, 1\}\(]\!]\) \(\Longrightarrow\) 99240 / 10 5  * \(\sigma\)                   < dealing\_coord\_width \(\sigma\) (2 * sqrt 6245 * \(\sigma\))                      R i;\; \([\![\)0 < \(\sigma\); CARD('k) = 384;   r j. R \$ r \$ j \(\in\) \{- 1, 0, 1\}\(]\!]\) \(\Longrightarrow\) \(\sigma\) / sqrt (25 / 10)                   < dealing\_coord\_width \(\sigma\) (2 * sqrt 6245 * \(\sigma\))                      R i}

\IsaDefThm{referee_width_bound_N8192}{referee\_\allowbreak width\_\allowbreak bound\_\allowbreak N8192}
\IsaDefStmt{referee_width_bound_N8192}{\([\![\)0 < \(\sigma\); CARD('k) = 384;   r j. R \$ r \$ j \(\in\) \{- 1, 0, 1\}\(]\!]\) \(\Longrightarrow\) 99503 / 10 5  * \(\sigma\)                   < dealing\_coord\_width \(\sigma\) (2 * sqrt 9602 * \(\sigma\))                      R i;\; \([\![\)0 < \(\sigma\); CARD('k) = 384;   r j. R \$ r \$ j \(\in\) \{- 1, 0, 1\}\(]\!]\) \(\Longrightarrow\) \(\sigma\) / sqrt (25 / 10)                   < dealing\_coord\_width \(\sigma\) (2 * sqrt 9602 * \(\sigma\))                      R i}

\IsaDefThm{rho_mat_Zn_coset_ratio}{rho\_\allowbreak mat\_\allowbreak Zn\_\allowbreak coset\_\allowbreak ratio}
\IsaDefStmt{rho_mat_Zn_coset_ratio}{\([\![\)Lattice\_Gaussian\_Proofs.pos\_def \(\Sigma\)3;  Lattice\_Gaussian\_Proofs.loewner\_le (s 2 * R mat 1) \(\Sigma\)3;  0 < \(\varepsilon\); \(\varepsilon\) < 1; eta\_Z CARD('n) \(\varepsilon\) \(\le\) s\(]\!]\) \(\Longrightarrow\) (1 - \(\varepsilon\)) / (1 + \(\varepsilon\))                   \(\le\) infsum (Lattice\_Gaussian\_Proofs.rho\_mat \(\Sigma\)3 m)                          UNIV /                         infsum (Lattice\_Gaussian\_Proofs.rho\_mat \(\Sigma\)3 0)                          UNIV;\; \([\![\)Lattice\_Gaussian\_Proofs.pos\_def \(\Sigma\)3;  Lattice\_Gaussian\_Proofs.loewner\_le (s 2 * R mat 1) \(\Sigma\)3;  0 < \(\varepsilon\); \(\varepsilon\) < 1; eta\_Z CARD('n) \(\varepsilon\) \(\le\) s\(]\!]\) \(\Longrightarrow\) infsum (Lattice\_Gaussian\_Proofs.rho\_mat \(\Sigma\)3 m)                    UNIV /                   infsum (Lattice\_Gaussian\_Proofs.rho\_mat \(\Sigma\)3 0) UNIV                   \(\le\) (1 + \(\varepsilon\)) / (1 - \(\varepsilon\))}

\IsaDefThm{sampler_distances_certified}{sampler\_\allowbreak distances\_\allowbreak certified}
\IsaDefStmt{sampler_distances_certified}{eps\_enc\_cert\_val \(\le\) 2 powr (- 1706 / 10);\; eps\_g\_dkg\_val \(\le\) 2 powr (- 1389 / 10);\; eps\_g\_prep\_R4096\_val \(\le\) 2 powr (- 13309 / 100);\; eps\_g\_prep\_N2000\_val \(\le\) 2 powr (- 1335 / 10);\; 100 * eps\_g\_dkg\_val + 2 36  * 67 * eps\_g\_prep\_R4096\_val \(\le\) 2 powr (- 9102 / 100);\; 2000 * eps\_g\_dkg\_val + 2 30  * 1333 * eps\_g\_prep\_N2000\_val \(\le\) 2 powr (- 9312 / 100)}

\IsaDefThm{scheme_to_hyb6}{scheme\_\allowbreak to\_\allowbreak hyb6}
\IsaDefStmt{scheme_to_hyb6}{c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p  \(\varepsilon\)\_conv \(\Longrightarrow\) \(|\)spmf        (c1\_core.wide\_game \(\beta\) D\_s (c1\_core.rel\_ro D\_x dec0 D\_p)          (spmf\_of\_set UNIV) A1 (chal\_real M chi post enc) absorb ask upd fin          n)        True -       spmf        (c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False          (spmf\_of\_set UNIV) A1 (chal\_unif M post) absorb ask upd fin n)        True\(|\) \(\le\) trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.wide\_game \(\beta\) D\_s (c1\_core.rel\_ro D\_x dec0 D\_p)             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             n) +       (\(\sum\)i<n.           trapdoor\_ntru\_adv gen            (c1\_core.wide\_ntru\_red gen D\_x \(\beta\) dec0 D\_s D\_p              (map\_spmf fst gen) A1 (chal\_real M chi post enc) absorb ask upd              fin n i)) +       real n * (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp) +       hint\_rlwe.adv D\_s D\_1 (map\_pmf dec0 (pmf\_of\_set UNIV)) n        (c1\_core.B5 gen samplepre D\_x \(\beta\) dec0 (map\_spmf fst gen) A1          (chal\_real M chi post enc) absorb ask upd fin) +       trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             n) +       mlwe.adv chi        (c1\_core.B6 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 A1 M post enc          absorb ask upd fin n)}

\IsaDefThm{scheme_to_hyb6_rlwe}{scheme\_\allowbreak to\_\allowbreak hyb6\_\allowbreak rlwe}
\IsaDefStmt{scheme_to_hyb6_rlwe}{c1\_hint\_hard gen samplepre D\_x \(\varepsilon\)\_smp dec0 D\_s D\_1 D\_p  \(\varepsilon\)\_conv Qn chi0 K \(\varepsilon\)\_hint \(\delta\)\_hint \(\Longrightarrow\) \(|\)spmf        (c1\_core.wide\_game \(\beta\) D\_s (c1\_core.rel\_ro D\_x dec0 D\_p)          (spmf\_of\_set UNIV) A1 (chal\_real M chi post enc) absorb ask upd fin          Qn)        True -       spmf        (c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False          (spmf\_of\_set UNIV) A1 (chal\_unif M post) absorb ask upd fin Qn)        True\(|\) \(\le\) trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.wide\_game \(\beta\) D\_s (c1\_core.rel\_ro D\_x dec0 D\_p)             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             Qn) +       (\(\sum\)i<Qn.           trapdoor\_ntru\_adv gen            (c1\_core.wide\_ntru\_red gen D\_x \(\beta\) dec0 D\_s D\_p              (map\_spmf fst gen) A1 (chal\_real M chi post enc) absorb ask upd              fin Qn i)) +       real Qn * (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp) +       mlwe.adv chi0        (K (c1\_core.B5 gen samplepre D\_x \(\beta\) dec0 (map\_spmf fst gen) A1             (chal\_real M chi post enc) absorb ask upd fin)) +       4 * \(\varepsilon\)\_hint +       2 * \(\delta\)\_hint +       trapdoor\_ntru\_adv gen        (\(\lambda\)h.            c1\_core.g5 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 False             (return\_spmf h) A1 (chal\_real M chi post enc) absorb ask upd fin             Qn) +       mlwe.adv chi        (c1\_core.B6 gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 A1 M post enc          absorb ask upd fin Qn)}

\IsaDefThm{signed_of_mag_close}{signed\_\allowbreak of\_\allowbreak mag\_\allowbreak close}
\IsaDefStmt{signed_of_mag_close}{\([\![\)0 < \(\sigma\);  close \(\tau\) (spmf\_of\_pmf mag\_pmf)   (spmf\_of\_pmf (dgauss\_mag\_pmf \(\sigma\)))\(]\!]\) \(\Longrightarrow\) close \(\tau\) (spmf\_of\_pmf (signed\_of\_mag\_pmf mag\_pmf))                    (spmf\_of\_pmf (dgauss \(\sigma\) 0))}

\IsaDefThm{signed_perm_eval1_mod2}{signed\_\allowbreak perm\_\allowbreak eval1\_\allowbreak mod2}
\IsaDefStmt{signed_perm_eval1_mod2}{signed\_perm d T \(\Longrightarrow\) eval1 d (T x) mod 2 = eval1 d x mod 2}

\IsaDefThm{star_relation}{star\_\allowbreak relation}
\IsaDefStmt{star_relation}{p0 + s' * c0 + a * (p1 + s * c0) + (pk\_b \(\beta\) a s s' - \(\beta\)) * c0 = p0 + a * p1}

\IsaDefThm{table10_certified}{table10\_\allowbreak certified}
\IsaDefStmt{table10_certified}{table10\_terms 100 33 34 2 36  q\_om63 7  (100 * eps\_g\_dkg\_val + 2 36  * 67 * eps\_g\_om\_prep\_R4096\_val)  (1 / 8192 * delta\_reg\_sum 1800 (real q\_om63) 670365000) \(\le\) 2 powr (- 8243 / 100);\; table10\_terms 2000 666 667 2 30  q\_om65 42  (2000 * eps\_g\_dkg\_val +   2 30  * 1333 * eps\_g\_om\_prep\_N2000\_val)  (1 / 8192 * delta\_reg\_sum 1807 (real q\_om65) 1344537541) \(\le\) 2 powr (- 84126 / 1000);\; 4 * eps\_128 + 2 * 2 64  * (4 * eps\_192 + C1\_Profile\_Certificates.eps\_reg\_fn eps\_192) + (2 64  + 2 36 ) 2 * (C1\_Profile\_Certificates.eps\_pre\_fn eps\_256 +  C1\_Profile\_Certificates.eps\_reg\_fn eps\_256 +  C1\_Profile\_Certificates.eps\_smp\_fn eps\_256 +  2 * C1\_Profile\_Certificates.eps\_conv\_fn eps\_256) + (2 64  + 2 36 ) * (32 * C1\_Profile\_Certificates.eps\_conv\_fn eps\_256 + eps\_256) + 2 64  * C1\_Profile\_Certificates.eps\_smp\_fn eps\_256 < 2 powr (- 12299 / 100);\; 4 * eps\_128 + 2 * 2 64  * (4 * eps\_192 + C1\_Profile\_Certificates.eps\_reg\_fn eps\_192) + (2 64  + 2 30 ) 2 * (C1\_Profile\_Certificates.eps\_pre\_fn eps\_256 +  C1\_Profile\_Certificates.eps\_reg\_fn eps\_256 +  C1\_Profile\_Certificates.eps\_smp\_fn eps\_256 +  2 * C1\_Profile\_Certificates.eps\_conv\_fn eps\_256) + (2 64  + 2 30 ) * (32 * C1\_Profile\_Certificates.eps\_conv\_fn eps\_256 + eps\_256) + 2 64  * C1\_Profile\_Certificates.eps\_smp\_fn eps\_256 < 2 powr (- 12299 / 100)}

\IsaDefThm{table10_with_cand_cdt_certified}{table10\_\allowbreak with\_\allowbreak cand\_\allowbreak cdt\_\allowbreak certified}
\IsaDefStmt{table10_with_cand_cdt_certified}{table10\_with\_cand\_cdt\_terms 100 33 34 2 36  q\_om63 7  (100 * eps\_g\_dkg\_val + 2 36  * 67 * eps\_g\_om\_prep\_R4096\_val)  (1 / 8192 * delta\_reg\_sum 1800 (real q\_om63) 670365000) 2 64   eps\_g\_om\_cand\_R4096\_val \(\le\) 2 powr (- 82306 / 1000);\; table10\_with\_cand\_cdt\_terms 2000 666 667 2 30  q\_om65 42  (2000 * eps\_g\_dkg\_val +   2 30  * 1333 * eps\_g\_om\_prep\_N2000\_val)  (1 / 8192 * delta\_reg\_sum 1807 (real q\_om65) 1344537541)  2 64  eps\_g\_om\_cand\_N2000\_val \(\le\) 2 powr (- 83758 / 1000)}

\IsaDefThm{table8_and_table10_Q_id_full_stat_certified}{table8\_\allowbreak and\_\allowbreak table10\_\allowbreak Q\_\allowbreak id\_\allowbreak full\_\allowbreak stat\_\allowbreak certified}
\IsaDefStmt{table8_and_table10_Q_id_full_stat_certified}{0 \(\le\) Q\_id \(\Longrightarrow\) table8\_full\_stat\_terms 100 33 34 2 36  q\_R4096 6  (100 * eps\_g\_dkg\_val + 2 36  * 67 * eps\_g\_prep\_R4096\_val)  Q\_id Q\_star Q\_G Q\_X \(\le\) 2 powr (- 83725 / 1000) +       Q\_id *       (Q\_star *        (2 * C1\_Profile\_Certificates.eps\_conv\_fn eps\_128 +         C1\_Profile\_Certificates.eps\_smp\_fn eps\_128) +        (Q\_G + Q\_X) * 2 powr - 256 +        2 powr (- 1706 / 10));\; 0 \(\le\) Q\_id \(\Longrightarrow\) table8\_full\_stat\_terms 2000 666 667 2 30  q\_N2000 42  (2000 * eps\_g\_dkg\_val + 2 30  * 1333 * eps\_g\_prep\_N2000\_val)  Q\_id Q\_star Q\_G Q\_X \(\le\) 2 powr (- 8544 / 100) +       Q\_id *       (Q\_star *        (2 * C1\_Profile\_Certificates.eps\_conv\_fn eps\_128 +         C1\_Profile\_Certificates.eps\_smp\_fn eps\_128) +        (Q\_G + Q\_X) * 2 powr - 256 +        2 powr (- 1706 / 10));\; 0 \(\le\) Q\_id \(\Longrightarrow\) table10\_full\_stat\_terms 100 33 34 2 36  q\_om63 7  (100 * eps\_g\_dkg\_val + 2 36  * 67 * eps\_g\_om\_prep\_R4096\_val)  (1 / 8192 * delta\_reg\_sum 1800 (real q\_om63) 670365000) Q\_id Q\_G Q\_X \(\le\) 2 powr (- 8243 / 100) +       Q\_id * ((Q\_G + Q\_X) * 2 powr - 256 + 2 powr (- 1706 / 10));\; 0 \(\le\) Q\_id \(\Longrightarrow\) table10\_full\_stat\_terms 2000 666 667 2 30  q\_om65 42  (2000 * eps\_g\_dkg\_val +   2 30  * 1333 * eps\_g\_om\_prep\_N2000\_val)  (1 / 8192 * delta\_reg\_sum 1807 (real q\_om65) 1344537541) Q\_id Q\_G Q\_X \(\le\) 2 powr (- 84126 / 1000) +       Q\_id * ((Q\_G + Q\_X) * 2 powr - 256 + 2 powr (- 1706 / 10))}

\IsaDefThm{theorem_A1_adaptive_secrecy_e2e}{theorem\_\allowbreak A1\_\allowbreak adaptive\_\allowbreak secrecy\_\allowbreak e2e}
\IsaDefStmt{theorem_A1_adaptive_secrecy_e2e}{\([\![\)c1\_adaptive\_e2e gen samplepre D\_x \(\varepsilon\)\_smp dec0 D\_s D\_1 D\_p           \(\varepsilon\)\_conv Qn chi0 K \(\varepsilon\)\_hint \(\delta\)\_hint \(\Phi\)\_s           m\_h \(\varepsilon\)\_L;  finite A\_dkg; k\_dkg + m\_h \(\le\) card A\_dkg;   e q.     e < N\_e \(\Longrightarrow\)     close (3 * real Q\_H\_dkg / real CARD('k\_dem)) (env\_real e q)      (env\_sim e q);   j.     j \(\in\) A\_dkg \(\Longrightarrow\)     close \(\varepsilon\)\_L (spmf\_of\_pmf (Ds j))      (spmf\_of\_pmf (split\_dealing\_pmf (HKs j) \(\Phi\)\_s));   j.     j \(\in\) A\_dkg \(\Longrightarrow\)     close \(\varepsilon\)\_L (spmf\_of\_pmf (Ds' j))      (spmf\_of\_pmf (split\_dealing\_pmf (HKs' j) \(\Phi\)\_s));   i s st' m\_sim.     i < Q\_seal \(\Longrightarrow\)     DemCorrupt m\_sim \(\notin\) set\_spmf (pick\_s i s st');  0 < Q\_id; lossless\_spmf gen;  lossless\_spmf   (c1\_adaptive\_e2e.dkg\_adaptive\_sim D\_s \(\Phi\)\_s m\_h d0 HKs HKs' A\_dkg k\_dkg     env\_sim N\_e env\_init init\_d pick1 upd1 fin1 pick2 upd2 fin2      mode\_e\_seq 0     (\(\lambda\)j s.         mode\_e\_sim\_seal keygen encaps (ctx\_s j s) (init\_s j s) (pick\_s j s)          (upd\_qs j s) (fin\_s j s) Q\_H\_seal)     Q\_seal);   st\_seal hs a t k jstar st0.     (k, jstar, st0) \(\in\) set\_spmf (A1 st\_seal hs a t) \(\Longrightarrow\)     jstar < Q\_id;   st\_seal.     lossless\_spmf      (c1\_adaptive\_e2e.e2e\_hyb5\_idx gen samplepre D\_x \(\beta\) dec0 D\_s D\_1 Qn        Q\_id (A1 st\_seal) (chal\_real coin\_pmf chi (\(\lambda\)\_. post\_ct) enc)        absorb ask upd ask\_star upd\_star        (\(\lambda\)st2 mu. map\_spmf (\(\lambda\)g. g = mu) (guess\_bit st2))        Q\_star);   st\_seal j\_g.     j\_g < Q\_id \(\Longrightarrow\)     lossless\_spmf      (c1\_adaptive\_e2e.e2e\_core\_unif\_guessed gen samplepre D\_x \(\beta\) dec0        D\_s D\_1 Qn Q\_id j\_g (A1 st\_seal) coin\_pmf (\(\lambda\)\_. post\_ct)        absorb ask upd ask\_star upd\_star        (\(\lambda\)st2 mu. map\_spmf (\(\lambda\)g. g = mu) (guess\_bit st2))        Q\_star)\(]\!]\) \(\Longrightarrow\) \(|\)spmf                          (c1\_adaptive\_e2e.e2e\_full\_adaptive\_cpa\_real D\_x                            \(\beta\) dec0 D\_s D\_p Qn keygen encaps d0 Ds Ds'                            A\_dkg k\_dkg env\_real N\_e env\_init init\_d pick1                            upd1 fin1 pick2 upd2 fin2 ctx\_s m\_z init\_s pick\_s                            upd\_qs fin\_s Q\_H\_seal Q\_seal Q\_id A1 chi post\_ct                            enc absorb ask upd ask\_star upd\_star guess\_bit                            Q\_star)                          True -                         1 / 2\(|\)                   \(\le\) 3 * real N\_e * real Q\_H\_dkg / real CARD('k\_dem) +                         real (2 * card A\_dkg) * \(\varepsilon\)\_L +                         2 * real (m\_h - 1) * \(\varepsilon\)\_conv +                         (\(\sum\)i<Q\_seal.                             LINT st\_dkg                                |measure\_spmf                                  (c1\_adaptive\_e2e.dkg\_adaptive\_sim D\_s                                    \(\Phi\)\_s m\_h d0 HKs HKs' A\_dkg k\_dkg                                    env\_sim N\_e env\_init init\_d pick1 upd1                                    fin1 pick2 upd2 fin2).                                kem.cca\_adv keygen encaps decaps                                 (spmf\_of\_set UNIV)                                 (mode\_e\_cca\_gpv                                   (mode\_e\_multi\_cca\_body keygen encaps ctx\_s                                     m\_z init\_s pick\_s upd\_qs fin\_s Q\_H\_seal                                     Q\_seal st\_dkg                                     (\(\lambda\)st\_seal.   c1\_adaptive\_e2e.e2e\_core\_real D\_x \(\beta\) dec0 D\_s D\_p Qn Q\_id    (A1 st\_seal) (chal\_real coin\_pmf chi (\(\lambda\)\_. post\_ct) enc) absorb    ask upd ask\_star upd\_star    (\(\lambda\)st2 mu. map\_spmf (\(\lambda\)g. g = mu) (guess\_bit st2)) Q\_star)                                     i))) +                         3 * real Q\_seal * real Q\_H\_seal /                         real CARD('k\_dem) +                         (\(\sum\)i<Q\_id.                             trapdoor\_ntru\_adv gen                              (tab\_red (map\_spmf fst gen) (spmf\_of\_set UNIV)                                (\(\lambda\)hs.                                    spmf\_of\_set UNIV                                      (\(\lambda\)a.  spmf\_of\_set UNIV    (\(\lambda\)t.      c1\_adaptive\_e2e.mix\_A1       (c1\_adaptive\_e2e.dkg\_adaptive\_sim D\_s \(\Phi\)\_s m\_h d0 HKs HKs' A\_dkg         k\_dkg env\_sim N\_e env\_init init\_d pick1 upd1 fin1 pick2 upd2         fin2          mode\_e\_seq 0         (\(\lambda\)j s.             mode\_e\_sim\_seal keygen encaps (ctx\_s j s) (init\_s j s)              (pick\_s j s) (upd\_qs j s) (fin\_s j s) Q\_H\_seal)         Q\_seal)       A1 hs a t        (\(\lambda\)(k, jstar, st0).          spmf\_of\_pmf D\_s            (\(\lambda\)s.              spmf\_of\_pmf D\_s                (\(\lambda\)s'.                  let b = \(\beta\) - (a * (fst k + s) + (snd k + s'));                      hstar = if jstar < Q\_id then hs ! jstar else 0                  in chal\_real coin\_pmf chi (\(\lambda\)\_. post\_ct) enc a b                      hstar t                       (\(\lambda\)(mu, ch).                         rounds ask upd                          (c1\_adaptive\_e2e.on\_tab\_except jstar hs                            (c1\_core.rel\_at D\_x dec0 D\_p a t (fst k + s)                              (snd k + s')))                          Qn (absorb st0 b ch)                           (\(\lambda\)st1.                             rounds ask\_star upd\_star                              (c1\_core.masks\_real\_wp3 D\_x D\_p a hstar) Q\_star                              st1                               (\(\lambda\)st2.                                 map\_spmf (\(\lambda\)g. g = mu)                                  (guess\_bit st2))))))))))                                Q\_id i)) +                         real (Qn + Q\_star) *                         (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp) +                         mlwe.adv chi0                          (K (c1\_adaptive\_e2e.B5\_e2e gen samplepre D\_x                               \(\beta\) dec0 D\_1 Q\_id                               (c1\_adaptive\_e2e.mix\_A1                                 (c1\_adaptive\_e2e.dkg\_adaptive\_sim D\_s                                   \(\Phi\)\_s m\_h d0 HKs HKs' A\_dkg k\_dkg                                   env\_sim N\_e env\_init init\_d pick1 upd1                                   fin1 pick2 upd2 fin2                                    mode\_e\_seq 0                                   (\(\lambda\)j s. mode\_e\_sim\_seal keygen encaps (ctx\_s j s) (init\_s j s) (pick\_s j s)  (upd\_qs j s) (fin\_s j s) Q\_H\_seal)                                   Q\_seal)                                 A1)                               (chal\_real coin\_pmf chi (\(\lambda\)\_. post\_ct)                                 enc)                               absorb ask upd ask\_star upd\_star                               (\(\lambda\)st2 mu.                                   map\_spmf (\(\lambda\)g. g = mu)                                    (guess\_bit st2))                               Q\_star)) +                         4 * \(\varepsilon\)\_hint +                         2 * \(\delta\)\_hint +                         real Q\_id *                         (real Q\_star *                          (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp) +                          (\(\sum\)i<Q\_star.                              mlwe.adv D\_p                               (c1\_core.sum\_short\_rlwe\_red D\_p                                 (c1\_adaptive\_e2e.pre\_hyb6p gen samplepre D\_x                                   \(\beta\) dec0 D\_s D\_1 Qn Q\_id                                   (c1\_adaptive\_e2e.mix\_A1                                     (c1\_adaptive\_e2e.dkg\_adaptive\_sim D\_s \(\Phi\)\_s m\_h d0 HKs HKs' A\_dkg k\_dkg env\_sim N\_e env\_init init\_d pick1 upd1 fin1 pick2 upd2 fin2                                        mode\_e\_seq 0 (\(\lambda\)j s.     mode\_e\_sim\_seal keygen encaps (ctx\_s j s) (init\_s j s) (pick\_s j s)      (upd\_qs j s) (fin\_s j s) Q\_H\_seal) Q\_seal)                                     A1)                                   (chal\_real coin\_pmf chi                                     (\(\lambda\)\_. post\_ct) enc)                                   absorb ask upd)                                 (\(\lambda\)x. snd (snd (snd (snd x))))                                 ask\_star upd\_star                                 (\(\lambda\)a x q y.                                     spmf\_of\_pmf D\_x                                       (\(\lambda\)p3.   return\_spmf    (c1\_core.known a (fst x) q + y + fst x * p3, snd (snd q) + p3)))                                 (\(\lambda\)\_ x st2.                                     map\_spmf                                      (\(\lambda\)g.    g = fst (snd (snd (snd x))))                                      (guess\_bit st2))                                 Q\_star i)) +                          trapdoor\_ntru\_adv gen                           (c1\_adaptive\_e2e.B7\_hstar\_ntru gen samplepre D\_x                             \(\beta\) dec0 D\_s D\_1 Qn Q\_id                             (c1\_adaptive\_e2e.mix\_A1                               (c1\_adaptive\_e2e.dkg\_adaptive\_sim D\_s \(\Phi\)\_s                                 m\_h d0 HKs HKs' A\_dkg k\_dkg env\_sim N\_e                                 env\_init init\_d pick1 upd1 fin1 pick2 upd2                                 fin2                                  mode\_e\_seq 0                                 (\(\lambda\)j s.                                     mode\_e\_sim\_seal keygen encaps                                      (ctx\_s j s) (init\_s j s) (pick\_s j s)                                      (upd\_qs j s) (fin\_s j s) Q\_H\_seal)                                 Q\_seal)                               A1)                             (chal\_real coin\_pmf chi (\(\lambda\)\_. post\_ct)                               enc)                             absorb ask upd ask\_star upd\_star                             (\(\lambda\)st2 mu.                                 map\_spmf (\(\lambda\)g. g = mu)                                  (guess\_bit st2))                             Q\_star) +                          mlwe.adv chi                           (c1\_adaptive\_e2e.B8\_chal\_rlwe gen samplepre D\_x                             \(\beta\) dec0 D\_s D\_1 Qn Q\_id                             (c1\_adaptive\_e2e.mix\_A1                               (c1\_adaptive\_e2e.dkg\_adaptive\_sim D\_s \(\Phi\)\_s                                 m\_h d0 HKs HKs' A\_dkg k\_dkg env\_sim N\_e                                 env\_init init\_d pick1 upd1 fin1 pick2 upd2                                 fin2                                  mode\_e\_seq 0                                 (\(\lambda\)j s.                                     mode\_e\_sim\_seal keygen encaps                                      (ctx\_s j s) (init\_s j s) (pick\_s j s)                                      (upd\_qs j s) (fin\_s j s) Q\_H\_seal)                                 Q\_seal)                               A1)                             coin\_pmf (\(\lambda\)\_. post\_ct) enc absorb ask                             upd ask\_star upd\_star                             (\(\lambda\)st2 mu.                                 map\_spmf (\(\lambda\)g. g = mu)                                  (guess\_bit st2))                             Q\_star))}

\IsaDefThm{theorem_A5_multi_query_prob_bound}{theorem\_\allowbreak A5\_\allowbreak multi\_\allowbreak query\_\allowbreak prob\_\allowbreak bound}
\IsaDefStmt{theorem_A5_multi_query_prob_bound}{( q.     q < Q\_O \(\Longrightarrow\)     finite (H q) \(\wedge\)     inj\_on \(\alpha\) (H q) \(\wedge\) card (H q) \(\le\) n - 1) \(\Longrightarrow\) measure\_pmf.prob (Pi\_pmf \{..<Q\_O\} [] (\(\lambda\)\_. pmf\_of\_set (gammas t1)))  \{\(\Gamma\).   \(\exists\)q<Q\_O.      bad\_gamma\_on \(\alpha\) f L t1 (H q) (z q) (\(\mu\) q) (\(\Gamma\) q)\} \(\le\) real Q\_O * real (n - 1 choose f + 2) *       (real L / real CARD('f)) t1 }

\IsaDefThm{theorem_A5_per_query_prob_bound}{theorem\_\allowbreak A5\_\allowbreak per\_\allowbreak query\_\allowbreak prob\_\allowbreak bound}
\IsaDefStmt{theorem_A5_per_query_prob_bound}{\([\![\)finite H; inj\_on \(\alpha\) H; card H \(\le\) n - 1\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (pmf\_of\_set (gammas t1))                    \{\(\gamma\).                     bad\_gamma\_on \(\alpha\) f L t1 H z \(\mu\) \(\gamma\)\}                   \(\le\) real (n - 1 choose f + 2) *                         (real L / real CARD('f)) t1 }

\IsaDefThm{theorem_A7_fo_ciphertext_consistency}{theorem\_\allowbreak A7\_\allowbreak fo\_\allowbreak ciphertext\_\allowbreak consistency}
\IsaDefStmt{theorem_A7_fo_ciphertext_consistency}{\([\![\)0 \(\le\) \(\varepsilon\)\_u0;   d i m rx. u0\_of\_kem (kem\_enc d i m rx) = u0\_of\_rx d i rx;   d i c y0.     measure\_pmf.prob (xgen c) \{rx. u0\_of\_rx d i rx = y0\}     \(\le\) \(\varepsilon\)\_u0;  interaction\_bounded\_by' (\(\lambda\)\_. True)   qG;  plossless\_gpv  \_full  \(]\!]\) \(\Longrightarrow\) spmf                    (consistency\_game kgen xgen key\_valid wf\_kem kem\_dec                      kem\_enc aead\_open dg  )                    True                   \(\le\) real (qG + 2 choose 2) *                         (1 / real CARD('coins) + \(\varepsilon\)\_u0)}

\IsaDefThm{theorem_A7_fo_consistency_coin_injective_512}{theorem\_\allowbreak A7\_\allowbreak fo\_\allowbreak consistency\_\allowbreak coin\_\allowbreak injective\_\allowbreak 512}
\IsaDefStmt{theorem_A7_fo_consistency_coin_injective_512}{\([\![\)CARD('coins) = 2 512 ;   d i m c. u0\_of\_kem (kem\_enc\_det d i m c) = u0\_of\_coin d i c;   d i c1 c2.     u0\_of\_coin d i c1 = u0\_of\_coin d i c2 \(\Longrightarrow\) c1 = c2;  interaction\_bounded\_by' (\(\lambda\)\_. True)   qG;  plossless\_gpv  \_full  \(]\!]\) \(\Longrightarrow\) spmf                    (consistency\_game kgen return\_pmf key\_valid wf\_kem                      kem\_dec kem\_enc\_det aead\_open dg  )                    True                   \(\le\) real (qG + 2 choose 2) * (1 / 2) 512 }

\IsaDefThm{theorem_om_combined_ordinary_csr_and_exact_primes}{theorem\_\allowbreak om\_\allowbreak combined\_\allowbreak ordinary\_\allowbreak csr\_\allowbreak and\_\allowbreak exact\_\allowbreak primes}
\IsaDefStmt{theorem_om_combined_ordinary_csr_and_exact_primes}{(real 2 64  + real 2 36 ) 2 * (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +  C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +  C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +  2 * C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 ) + (real 2 64  + real 2 36 ) * (4 * real 8 * C1\_One\_Message.eps\_conv\_fn (1 / 2) 256  +  (1 / 2) 256 ) + (4 * (1 / 2) 128  +  2 * real 2 64  *  (4 * (1 / 2) 192  +   C1\_One\_Message.eps\_reg\_fn (1 / 2) 192 )) + real 2 64  * C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  < 2 powr - (12299 / 10 2);\; (real 2 64  + real 2 30 ) 2 * (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +  C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +  C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +  2 * C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 ) + (real 2 64  + real 2 30 ) * (4 * real 8 * C1\_One\_Message.eps\_conv\_fn (1 / 2) 256  +  (1 / 2) 256 ) + (4 * (1 / 2) 128  +  2 * real 2 64  *  (4 * (1 / 2) 192  +   C1\_One\_Message.eps\_reg\_fn (1 / 2) 192 )) + real 2 64  * C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  < 2 powr - (12299 / 10 2);\; (real 2 64  + real 2 36 ) * (real 4096 / real q\_om63\_isa) 4  < 2 powr - (13999 / 10 2);\; (real 2 64  + real 2 30 ) * (real 4096 / real q\_om65\_isa) 4  < 2 powr - (14799 / 10 2);\; real (100 + 5 * 2 36  * (2 * 33 + 1)) * (real 100 * real 2 64  * (1 / 2) 256  +  C1\_One\_Message.eps\_conv\_fn (1 / 2) 128  +  (1 / 2) 130  +  (1 / 2) 128  +  (1 / 2) 128  2 +  (1 / 2) 256 ) + 2 powr - (8973 / 10 2) + (real 2 64  + real 2 36 ) 2 * (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +  C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +  C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +  2 * C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 ) + (real 2 64  + real 2 36 ) * (4 * real 8 * C1\_One\_Message.eps\_conv\_fn (1 / 2) 256  +  (1 / 2) 256 ) + (4 * (1 / 2) 128  +  2 * real 2 64  *  (4 * (1 / 2) 192  +   C1\_One\_Message.eps\_reg\_fn (1 / 2) 192 )) + real 2 64  * C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  + (real 2 64  + real 2 36 ) * (real 4096 / real q\_om63\_isa) 4  + 2 powr - 200 + (real 2 64 ) 2 * (1 / real q\_om63\_isa) 4096  < 2 powr - (8243 / 10 2);\; real (2000 + 5 * 2 30  * (2 * 666 + 1)) * (real 2000 * real 2 64  * (1 / 2) 256  +  C1\_One\_Message.eps\_conv\_fn (1 / 2) 128  +  (1 / 2) 130  +  (1 / 2) 128  +  (1 / 2) 128  2 +  (1 / 2) 256 ) + 2 powr - (9448 / 10 2) + (real 2 64  + real 2 30 ) 2 * (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +  C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +  C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +  2 * C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 ) + (real 2 64  + real 2 30 ) * (4 * real 8 * C1\_One\_Message.eps\_conv\_fn (1 / 2) 256  +  (1 / 2) 256 ) + (4 * (1 / 2) 128  +  2 * real 2 64  *  (4 * (1 / 2) 192  +   C1\_One\_Message.eps\_reg\_fn (1 / 2) 192 )) + real 2 64  * C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  + (real 2 64  + real 2 30 ) * (real 4096 / real q\_om65\_isa) 4  + 2 powr - (2013 / 10) + (real 2 64 ) 2 * (1 / real q\_om65\_isa) 4096  < 2 powr - (84126 / 10 3 )}

\IsaDefThm{theorem_om_secrecy_bound}{theorem\_\allowbreak om\_\allowbreak secrecy\_\allowbreak bound}
\IsaDefStmt{theorem_om_secrecy_bound}{\([\![\)theorem\_om\_crypthol\_chain gen samplepre D\_x D\_s D\_y chi0 D\_m\_csr           D\_res\_csr act\_csr cap\_csr K\_id Q \(\varepsilon\) \(\varepsilon\)\_1           \(\varepsilon\)\_in Q\_id Q\_H Q\_c Q'\_c J Gs \(\varepsilon\)\_setup\_om           \(\delta\)\_reg \(\varepsilon\)\_enc adv\_mlwe\_narrow adv\_rlwe\_td adv\_aead;  \(|\)spmf G\_hyb0 True -        spmf (tab (spmf\_of\_set UNIV) Q\_id   F\_hyb2) True\(|\)  \(\le\) \(\varepsilon\)\_setup\_om;  \(|\)spmf (tab (map\_spmf fst gen) Q\_id   F\_hyb2) True -        spmf (Hyb4\_pool 0) True\(|\)  \(\le\) (real Q\_H) 2 * (1 / real CARD('f)) CARD('m)  +        \(\delta\)\_reg;   \(\pi\).     \(\pi\) < Q \(\Longrightarrow\)     \(|\)spmf (Hyb4\_pool \(\pi\)) True -           spmf (Hyb4\_pool (Suc \(\pi\))) True\(|\)     \(\le\) real (Suc (J \(\pi\))) *           (adv\_mlwe\_narrow + 32 * C1\_One\_Message.eps\_conv\_fn \(\varepsilon\)\_in +            \(\varepsilon\)\_in +            3 * adv\_rlwe\_td +            (real CARD('m) / real CARD('f)) 4  +            real (J \(\pi\)) *            (C1\_One\_Message.eps\_pre\_fn \(\varepsilon\)\_in +             C1\_One\_Message.eps\_reg\_fn \(\varepsilon\)\_in +             C1\_One\_Message.eps\_smp\_fn \(\varepsilon\)\_in +             2 * C1\_One\_Message.eps\_conv\_fn \(\varepsilon\)\_in));  Hyb4\_pool Q =  csr\_game\_context.csr\_game D\_s D\_m\_csr D\_res\_csr act\_csr cap\_csr   (C1\_One\_Message.eps\_reg\_fn \(\varepsilon\)\_1) Q Q\_c Q'\_c True init\_csr ask\_csr   upd\_csr fin\_csr T\_csr;  \(|\)spmf         (csr\_game\_context.csr\_game D\_s D\_m\_csr D\_res\_csr act\_csr cap\_csr           (C1\_One\_Message.eps\_reg\_fn \(\varepsilon\)\_1) Q Q\_c Q'\_c False init\_csr           ask\_csr upd\_csr fin\_csr T\_csr)         True -        spmf (map\_spmf snd G\_hyb6) True\(|\)  \(\le\) real Q\_H * C1\_One\_Message.eps\_smp\_fn \(\varepsilon\)\_in;  lossless\_spmf G\_hyb6;   i w. (i, w) \(\in\) set\_spmf G\_hyb6 \(\Longrightarrow\) i < Q\_id;  guess\_game Q\_id G\_hyb6 = map\_spmf fst gen   G\_hyb8\_h;  spmf\_of\_set UNIV   G\_hyb8\_h = mlwe.real\_game chi\_enc B\_chal;  \(|\)spmf (mlwe.rand\_game B\_chal) True - spmf G\_aead\_ideal True\(|\)  \(\le\) real (Q\_G + Q\_X) * (1 / 2) 256  + \(\varepsilon\)\_enc +        adv\_aead;  spmf G\_aead\_ideal True = 1 / 2\(]\!]\) \(\Longrightarrow\) \(|\)spmf G\_hyb0 True - 1 / 2\(|\)                   \(\le\) \(\varepsilon\)\_setup\_om +                         (\(\sum\)i<Q\_id.                             trapdoor\_ntru\_adv gen                              (tab\_red (map\_spmf fst gen) (spmf\_of\_set UNIV)                                F\_hyb2 Q\_id i)) +                         (real Q\_H) 2 *                         (1 / real CARD('f)) CARD('m)  +                         \(\delta\)\_reg +                         (real Q\_H + real Q) *                         (adv\_mlwe\_narrow + 3 * adv\_rlwe\_td) +                         (real Q\_H + real Q) *                         (32 * C1\_One\_Message.eps\_conv\_fn \(\varepsilon\)\_in +                          \(\varepsilon\)\_in +                          (real CARD('m) / real CARD('f)) 4 ) +                         (real Q\_H + real Q) 2 *                         (C1\_One\_Message.eps\_pre\_fn \(\varepsilon\)\_in +                          C1\_One\_Message.eps\_reg\_fn \(\varepsilon\)\_in +                          C1\_One\_Message.eps\_smp\_fn \(\varepsilon\)\_in +                          2 * C1\_One\_Message.eps\_conv\_fn \(\varepsilon\)\_in) +                         mlwe.adv chi0                          (K\_id                            (csr\_game\_context.B\_csr D\_res\_csr act\_csr cap\_csr                              (C1\_One\_Message.eps\_reg\_fn \(\varepsilon\)\_1) Q Q\_c                              Q'\_c init\_csr ask\_csr upd\_csr fin\_csr T\_csr)) +                         4 * \(\varepsilon\) +                         2 * real Q\_H *                         (4 * \(\varepsilon\)\_1 +                          C1\_One\_Message.eps\_reg\_fn \(\varepsilon\)\_1) +                         real Q\_H * C1\_One\_Message.eps\_smp\_fn \(\varepsilon\)\_in +                         real Q\_id *                         (trapdoor\_ntru\_adv gen G\_hyb8\_h +                          mlwe.adv chi\_enc B\_chal +                          real (Q\_G + Q\_X) * (1 / 2) 256  +                          \(\varepsilon\)\_enc +                          adv\_aead)}

\IsaDefThm{theorem_om_statistical_bound_lt_profiles}{theorem\_\allowbreak om\_\allowbreak statistical\_\allowbreak bound\_\allowbreak lt\_\allowbreak profiles}
\IsaDefStmt{theorem_om_statistical_bound_lt_profiles}{\([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) (real 2 64  +                    real 2 36 ) 2 *                   (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +                    2 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 )                   < 2 powr - 123;\; \([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) (real 2 64  +                    real 2 30 ) 2 *                   (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +                    2 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 )                   < 2 powr - 123;\; \([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) 4 * (1 / 2) 128  +                   2 * real 2 64  *                   (4 * (1 / 2) 192  +                    C1\_One\_Message.eps\_reg\_fn (1 / 2) 192 )                   < 2 powr - 123;\; \([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) (real 2 64  +                    real 2 36 ) 2 *                   (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +                    2 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 ) +                   (real 2 64  + real 2 36 ) *                   (4 * real 8 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256  +                    (1 / 2) 256 ) +                   (4 * (1 / 2) 128  +                    2 * real 2 64  *                    (4 * (1 / 2) 192  +                     (1 / 2) 192 )) +                   real 2 64  *                   C1\_One\_Message.eps\_smp\_fn (1 / 2) 256                    < 2 powr - 123;\; \([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) (real 2 64  +                    real 2 30 ) 2 *                   (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +                    2 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 ) +                   (real 2 64  + real 2 30 ) *                   (4 * real 8 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256  +                    (1 / 2) 256 ) +                   (4 * (1 / 2) 128  +                    2 * real 2 64  *                    (4 * (1 / 2) 192  +                     (1 / 2) 192 )) +                   real 2 64  *                   C1\_One\_Message.eps\_smp\_fn (1 / 2) 256                    < 2 powr - 123;\; \([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) (real 2 64  + real 2 36 ) *                   (real 4096 / real q100) 4                    < 2 powr - 139;\; \([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) (real 2 64  + real 2 30 ) *                   (real 4096 / real q2000) 4                    < 2 powr - 147;\; \([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) real (100 + 5 * 2 36  * (2 * 33 + 1)) *                   (real 100 * real 2 64  *                    (1 / 2) 256  +                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 128  +                    (1 / 2) 130  +                    (1 / 2) 128  +                    (1 / 2) 128  2) +                   3 / 5 * (1 / 2) 89  +                   (real 2 64  +                    real 2 36 ) 2 *                   (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +                    2 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 ) +                   (real 2 64  + real 2 36 ) *                   (4 * real 8 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256  +                    (1 / 2) 256 ) +                   (4 * (1 / 2) 128  +                    2 * real 2 64  *                    (4 * (1 / 2) 192  +                     C1\_One\_Message.eps\_reg\_fn (1 / 2) 192 )) +                   real 2 64  *                   C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +                   (real 2 64  + real 2 36 ) *                   (real 4096 / real q100) 4  +                   (1 / 2) 200  +                   (real 2 64 ) 2 *                   (1 / real q100) 4096                    < 2 powr - (8243 / 10 2);\; \([\![\)2 63  - 2 32  \(\le\) q100;  2 65  - 2 32  \(\le\) q2000\(]\!]\) \(\Longrightarrow\) real (2000 + 5 * 2 30  * (2 * 666 + 1)) *                   (real 2000 * real 2 64  *                    (1 / 2) 256  +                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 128  +                    (1 / 2) 130  +                    (1 / 2) 128  +                    (1 / 2) 128  2) +                   (1 / 2) 94  +                   (real 2 64  +                    real 2 30 ) 2 *                   (C1\_One\_Message.eps\_pre\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_reg\_fn (1 / 2) 256  +                    C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +                    2 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256 ) +                   (real 2 64  + real 2 30 ) *                   (4 * real 8 *                    C1\_One\_Message.eps\_conv\_fn (1 / 2) 256  +                    (1 / 2) 256 ) +                   (4 * (1 / 2) 128  +                    2 * real 2 64  *                    (4 * (1 / 2) 192  +                     C1\_One\_Message.eps\_reg\_fn (1 / 2) 192 )) +                   real 2 64  *                   C1\_One\_Message.eps\_smp\_fn (1 / 2) 256  +                   (real 2 64  + real 2 30 ) *                   (real 4096 / real q2000) 4  +                   (1 / 2) 200  +                   (real 2 64 ) 2 *                   (1 / real q2000) 4096                    < 2 powr - (8412 / 10 2)}

\IsaDefThm{two_honest_one_reserve_prepared_sample_Keff_theorem}{two\_\allowbreak honest\_\allowbreak one\_\allowbreak reserve\_\allowbreak prepared\_\allowbreak sample\_\allowbreak Keff\_\allowbreak theorem}
\IsaDefStmt{two_honest_one_reserve_prepared_sample_Keff_theorem}{card \{0, 1\} = 2 \(\wedge\) length [ i. if i = 0 then 1 else 0] = card \{0, 1\} - 1;\; effective\_known\_shift 0 (\(\lambda\)\_. 0) \{0, 1\}  [ i. if i = 0 then 1 else 0] = ( i. if i = 0 then 1 else 0) \(\wedge\) ( i. if i = 0 then 1 else 0) \$ 0 = 1 \(\wedge\) ( i. if i = 0 then 1 else 0) \(\neq\) 0;\; pool\_vec\_syn a h  (0 +   ((\(\sum\)i\(\in\)\{0, 1\}. 0) +    (U + sum\_list [ i. if i = 0 then 1 else 0]))) = pool\_vec\_syn a h  (effective\_known\_shift 0 (\(\lambda\)\_. 0) \{0, 1\}    [ i. if i = 0 then 1 else 0]) + pool\_vec\_syn a h U;\; pool\_vec\_syn a h  (effective\_known\_shift 0 (\(\lambda\)\_. 0) \{0, 1\}    [ i. if i = 0 then 1 else 0]) = 1 \(\wedge\) pool\_vec\_syn a h (0 + (\(\sum\)i\(\in\)\{0, 1\}. 0)) = 0;\; pool\_vec\_release s s' c0  (0 +   ((\(\sum\)i\(\in\)\{0, 1\}. 0) +    (U + sum\_list [ i. if i = 0 then 1 else 0]))) = effective\_known\_shift 0 (\(\lambda\)\_. 0) \{0, 1\}  [ i. if i = 0 then 1 else 0] + pool\_vec\_release s s' c0 U;\; k \(\le\) 1 \(\Longrightarrow\) lazy\_anisotropic\_dealers (\(\lambda\)\_. return\_pmf 0) \(\Phi\) \{0, 1\} 1  (\(\lambda\)S. init (0 + S)) pick upd fin k = real\_anisotropic\_dealers (\(\lambda\)\_. return\_pmf 0) \(\Phi\) \{0, 1\}  (\(\lambda\)S. init (0 + S)) pick upd fin k}

\IsaDefThm{two_openings_kernel}{two\_\allowbreak openings\_\allowbreak kernel}
\IsaDefStmt{two_openings_kernel}{p0 + s' * c0 - (p0 + s' * c0') + a * (p1 + s * c0 - (p1 + s * c0')) + (pk\_b \(\beta\) a s s' - \(\beta\)) * (c0 - c0') = 0;\; c0 \(\neq\) c0' \(\Longrightarrow\) c0 - c0' \(\neq\) 0}

\IsaDefThm{two_releases_give_trapdoor}{two\_\allowbreak releases\_\allowbreak give\_\allowbreak trapdoor}
\IsaDefStmt{two_releases_give_trapdoor}{(c0 - c0') * e = 1 \(\Longrightarrow\) s = (p1 + s * c0 - (p1 + s * c0')) * e;\; (c0 - c0') * e = 1 \(\Longrightarrow\) s' = (p0 + s' * c0 - (p0 + s' * c0')) * e}

\IsaDefThm{two_releases_unreachable}{two\_\allowbreak releases\_\allowbreak unreachable}
\IsaDefStmt{two_releases_unreachable}{\([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;   s w w'. dig p s w = dig p s w' \(\Longrightarrow\) w = w';  (i, p, s, w) \(\in\) pstate.hrel st;  (j, p, s', w') \(\in\) pstate.hrel st\(]\!]\) \(\Longrightarrow\) (c0 w - c0 w') * e \(\neq\) 1}

\IsaDefThm{two_stage_preimage_steering_close}{two\_\allowbreak stage\_\allowbreak preimage\_\allowbreak steering\_\allowbreak close}
\IsaDefStmt{two_stage_preimage_steering_close}{\([\![\)preimage\_sampler gen samplepre D \(\varepsilon\)\_smp;  (h\_id, T\_h) \(\in\) set\_spmf gen\(]\!]\) \(\Longrightarrow\) close \(\varepsilon\)\_smp                    (preimage\_sampler.cand\_unsteered D t h\_id first\_draw)                    (preimage\_sampler.cand\_two\_stage\_steered samplepre t h\_id                      T\_h first\_draw)}

\IsaDefThm{two_stage_preimage_unsteering_close}{two\_\allowbreak stage\_\allowbreak preimage\_\allowbreak unsteering\_\allowbreak close}
\IsaDefStmt{two_stage_preimage_unsteering_close}{\([\![\)preimage\_sampler gen samplepre D \(\varepsilon\)\_smp;  (h\_id, T\_h) \(\in\) set\_spmf gen\(]\!]\) \(\Longrightarrow\) close \(\varepsilon\)\_smp                    (preimage\_sampler.cand\_two\_stage\_steered samplepre t h\_id                      T\_h first\_draw)                    (preimage\_sampler.cand\_unsteered D t h\_id first\_draw)}

\IsaDefThm{two_stage_target_identity}{two\_\allowbreak stage\_\allowbreak target\_\allowbreak identity}
\IsaDefStmt{two_stage_target_identity}{\([\![\)length D' = length u; length S0 = length u; length S1 = length u;  ring\_dot D' u + e\_g = m0 + a * m1 - w0;  W1 = map2 (+) D' (map2 (\(\lambda\)x y. x + a * y) S0 S1);  K' = w0 + ring\_dot W1 u; x' + h\_id * x = t - T - K'\(]\!]\) \(\Longrightarrow\) t - K' - (x' + h\_id * x) = T;\; \([\![\)length D' = length u; length S0 = length u; length S1 = length u;  ring\_dot D' u + e\_g = m0 + a * m1 - w0;  W1 = map2 (+) D' (map2 (\(\lambda\)x y. x + a * y) S0 S1);  K' = w0 + ring\_dot W1 u; x' + h\_id * x = t - T - K'\(]\!]\) \(\Longrightarrow\) m0 - e\_g + ring\_dot S0 u + a * (m1 + ring\_dot S1 u) = K'}

\IsaDefThm{undecided_sealed}{undecided\_\allowbreak sealed}
\IsaDefStmt{undecided_sealed}{\([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;  \(\forall\)j. s \(\notin\) decided (cst st) j\(]\!]\) \(\Longrightarrow\) (i, p, s) \(\notin\) hpre st;\; \([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;  \(\forall\)j. s \(\notin\) decided (cst st) j\(]\!]\) \(\Longrightarrow\) (i, p, s, w) \(\notin\) pstate.hrel st}

\IsaDefThm{uniform_hard_known_bound}{uniform\_\allowbreak hard\_\allowbreak known\_\allowbreak bound}
\IsaDefStmt{uniform_hard_known_bound}{\(|\)spmf        (c1\_core.known\_real (pmf\_of\_set UNIV) \(\beta\) dec0 (pmf\_of\_set UNIV)          (pmf\_of\_set UNIV) (spmf\_of\_set UNIV) N (spmf\_of\_set UNIV) A1          (chal\_real M chi post enc) absorb ask upd fin Qn)        True -       spmf        (c1\_core.known5 (map\_spmf (\(\lambda\)h. (h, ())) (spmf\_of\_set UNIV))          (\(\lambda\)h T y.              map\_spmf (\(\lambda\)p. (y - h * p, p)) (spmf\_of\_set UNIV))          (pmf\_of\_set UNIV) \(\beta\) dec0 (pmf\_of\_set UNIV) (pmf\_of\_set UNIV)          False N (spmf\_of\_set UNIV) A1 (chal\_unif M post) absorb ask upd fin          Qn)        True\(|\) \(\le\) mlwe.adv chi0        (K (c1\_core.B5K (map\_spmf (\(\lambda\)h. (h, ())) (spmf\_of\_set UNIV))             (\(\lambda\)h T y.                 map\_spmf (\(\lambda\)p. (y - h * p, p)) (spmf\_of\_set UNIV))             (pmf\_of\_set UNIV) \(\beta\) dec0 N             (map\_spmf fst               (map\_spmf (\(\lambda\)h. (h, ())) (spmf\_of\_set UNIV)))             A1 (chal\_real M chi post enc) absorb ask upd fin)) +       mlwe.adv chi        (c1\_core.B6K (map\_spmf (\(\lambda\)h. (h, ())) (spmf\_of\_set UNIV))          (\(\lambda\)h T y.              map\_spmf (\(\lambda\)p. (y - h * p, p)) (spmf\_of\_set UNIV))          (pmf\_of\_set UNIV) \(\beta\) dec0 (pmf\_of\_set UNIV) (pmf\_of\_set UNIV)          N A1 M post enc absorb ask upd fin Qn)}

\IsaDefThm{unique_w}{unique\_\allowbreak w}
\IsaDefStmt{unique_w}{\([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;   s w w'. dig p s w = dig p s w' \(\Longrightarrow\) w = w';  (i, p, s, w) \(\in\) pstate.hrel st;  (j, p, s', w') \(\in\) pstate.hrel st\(]\!]\) \(\Longrightarrow\) s = s';\; \([\![\)c1\_pool init step n f corrupted decided conflict hgt \(\pi\)           committee eq;  execution.reach (c1\_pool.pinit init)   (c1\_pool.pstep step n f corrupted decided hgt \(\pi\) committee dig eq) st;   s w w'. dig p s w = dig p s w' \(\Longrightarrow\) w = w';  (i, p, s, w) \(\in\) pstate.hrel st;  (j, p, s', w') \(\in\) pstate.hrel st\(]\!]\) \(\Longrightarrow\) w = w'}

\IsaDefThm{universal_async_cohort_128bit}{universal\_\allowbreak async\_\allowbreak cohort\_\allowbreak 128bit}
\IsaDefStmt{universal_async_cohort_128bit}{\([\![\)3 * f + 1 \(\le\) n; c = 2 * q - 1; 1501 \(\le\) c; c \(\le\) n;  C \(\subseteq\) \{..<n\}; card C \(\le\) f\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (uniform\_cohort n c)                    \{D. q \(\le\) card (D \(\cap\) C)\}                   \(\le\) 1 / 2 128 ;\; \([\![\)3 * f + 1 \(\le\) n; c = 2 * q - 1; 1501 \(\le\) c; c \(\le\) n;  C \(\subseteq\) \{..<n\}; card C \(\le\) f\(]\!]\) \(\Longrightarrow\) measure\_pmf.prob (uniform\_cohort n c)                    \{D. card (D - C) < q\}                   \(\le\) 1 / 2 128 }

\IsaDefThm{wide_cdt_sampler_close}{wide\_\allowbreak cdt\_\allowbreak sampler\_\allowbreak close}
\IsaDefStmt{wide_cdt_sampler_close}{\([\![\)0 < \(\sigma\)b; 0 < L; 0 \(\le\) \(\tau\);  close \(\tau\) (spmf\_of\_pmf base\_pmf) (spmf\_of\_pmf (dgauss \(\sigma\)b 0));  wide\_eps2 \(\sigma\)b < 1\(]\!]\) \(\Longrightarrow\) close                    (real L * \(\tau\) +                     real (L - 1) *                     (wide\_eps2 \(\sigma\)b / (1 - wide\_eps2 \(\sigma\)b)))                    (spmf\_of\_pmf (wide\_cdt\_pmf base\_pmf L))                    (spmf\_of\_pmf (dgauss (wide\_target\_sigma \(\sigma\)b L) 0));\; \([\![\)0 < \(\sigma\)b; 0 < L; 0 \(\le\) \(\tau\);  close \(\tau\) (spmf\_of\_pmf base\_pmf) (spmf\_of\_pmf (dgauss \(\sigma\)b 0));  wide\_eps2 \(\sigma\)b < 1\(]\!]\) \(\Longrightarrow\) close                    (real L * \(\tau\) +                     real (L - 1) *                     (wide\_eps2 \(\sigma\)b / (1 - wide\_eps2 \(\sigma\)b)))                    (spmf\_of\_pmf                      (map\_pmf radix2\_weighted\_sum                        (iid\_list\_pmf L base\_pmf)))                    (spmf\_of\_pmf (dgauss (wide\_target\_sigma \(\sigma\)b L) 0))}

\IsaDefThm{wide_cdt_signed_mag_sampler_close}{wide\_\allowbreak cdt\_\allowbreak signed\_\allowbreak mag\_\allowbreak sampler\_\allowbreak close}
\IsaDefStmt{wide_cdt_signed_mag_sampler_close}{\([\![\)0 < \(\sigma\)b; 0 < L; 0 \(\le\) \(\tau\);  close \(\tau\) (spmf\_of\_pmf mag\_pmf)   (spmf\_of\_pmf (dgauss\_mag\_pmf \(\sigma\)b));  wide\_eps2 \(\sigma\)b < 1\(]\!]\) \(\Longrightarrow\) close                    (real L * \(\tau\) +                     real (L - 1) *                     (wide\_eps2 \(\sigma\)b / (1 - wide\_eps2 \(\sigma\)b)))                    (spmf\_of\_pmf                      (wide\_cdt\_pmf (signed\_of\_mag\_pmf mag\_pmf) L))                    (spmf\_of\_pmf (dgauss (wide\_target\_sigma \(\sigma\)b L) 0));\; \([\![\)0 < \(\sigma\)b; 0 < L; 0 \(\le\) \(\tau\);  close \(\tau\) (spmf\_of\_pmf mag\_pmf)   (spmf\_of\_pmf (dgauss\_mag\_pmf \(\sigma\)b));  wide\_eps2 \(\sigma\)b < 1\(]\!]\) \(\Longrightarrow\) close                    (real L * \(\tau\) +                     real (L - 1) *                     (wide\_eps2 \(\sigma\)b / (1 - wide\_eps2 \(\sigma\)b)))                    (spmf\_of\_pmf                      (map\_pmf radix2\_weighted\_sum                        (iid\_list\_pmf L (signed\_of\_mag\_pmf mag\_pmf))))                    (spmf\_of\_pmf (dgauss (wide\_target\_sigma \(\sigma\)b L) 0))}

\IsaDefThm{wide_hyb4}{wide\_\allowbreak hyb4}
\IsaDefStmt{wide_hyb4}{c1\_core gen samplepre D\_x \(\varepsilon\)\_smp D\_1 D\_p  \(\varepsilon\)\_conv \(\Longrightarrow\) \(|\)spmf        (c1\_core.wide\_game \(\beta\) D\_s (c1\_core.rel\_real gen D\_x dec0 D\_p) Hs          A1 chal absorb ask upd fin n)        True -       spmf        (c1\_core.wide\_game \(\beta\) D\_s          (c1\_core.rel\_sim gen samplepre D\_x dec0 D\_1) Hs A1 chal absorb ask          upd fin n)        True\(|\) \(\le\) real n * (2 * \(\varepsilon\)\_conv + \(\varepsilon\)\_smp)}

\IsaDefThm{witness_all_corrupt_n2000_m78}{witness\_\allowbreak all\_\allowbreak corrupt\_\allowbreak n2000\_\allowbreak m78}
\IsaDefStmt{witness_all_corrupt_n2000_m78}{2 128  * (666 choose 78) \(\le\) 2000 choose 78}

\newcommand{\lean}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }
\newcommand{\RR}{\raggedright\arraybackslash}
\newcommand{\Rq}{R_q}
\newcommand{\Fid}{F_{\mathit{id}}}
\newcommand{\hid}{h_{\mathit{id}}}
\newcommand{\Decomp}{\mathrm{Decomp}}
\newcommand{\sh}[2]{[#1]_{#2}}
\newcommand{\zb}{\bar z}
\newcommand{\sig}{\sigma}
\newcommand{\eps}{\varepsilon}

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries One Master Key for Every Future Block\par}
\vspace{0.6ex}
{\large Erasure-free adaptive lattice threshold identity-based encryption,\\
arbitrary-board safety, and private claimant release\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small 23 December 2026, revised 29 December 2026 \quad$\cdot$\quad \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\vspace{0.2ex}
{\small \href{https://doi.org/10.5281/zenodo.25568614}{\texttt{doi:10.5281/zenodo.25568614}} \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25568613}{\texttt{doi:10.5281/zenodo.25568613}} (all versions)\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
A threshold identity-based encryption scheme lets senders encrypt to a future consensus outcome or a gate
incarnation using one epoch public key. We give a dealer-free lattice construction for $n\ge 3f+1$ validators.
Under synchronous setup, durable signing rules, the stated width conditions and classical random oracles,
we bound adaptive-identity IND-CPA advantage against up to $f$ adaptive validator corruptions under Ring-LWE,
decisional NTRU, signature and authenticated-encryption assumptions. Private release also requires ML-KEM security.
The dense construction permits retention
of dealing randomness and envelope states. Its proof separates each conditional Gaussian into a private
dealer-dependent residual and a fresh part, up to quantified error. Only the fresh parts need be exchangeable
given their sum. A quorum lock binds the complete identity before syndrome release and gives safety per
attempt even on inconsistent boards. Private release uses an ML-KEM-768 recipient key, approval-time
incarnation advance and optional post-sweep attribution. Target recipients must remain uncorrupted.
Isabelle2026 and CryptHOL cover Gaussian reductions, dealing and decoding bounds, lock invariants and an
adaptive CPA game under explicit hypotheses. We give the protocol composition on paper. We also study a
conditional one-message reduction on an agreed log, a parity repair for multi-pool extraction, cohort
selection and individual quantum random-oracle steps. In the packed model with E3--E4 key commitments,
each validator receives 7.43\,MiB per dense pool at $n=100$ and 551.9\,MiB at $n=2000$
(7.22 and 470.5\,MiB without commitments). Online extraction adds 9.92\,MiB per key at $n=100$.\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:intro}

Alice wants an order to become readable upon finalization of a particular application outcome at height 100.
Bob wants an escrow deposit to become decryptable by the first approved claimant $R$ with a witness for
incarnation $k$ of $\mathit{gate}$. The outcome digest $X$ and predicate can be chosen after key generation.
Alice and Bob use the same epoch master public
key of the validator set, published once per epoch, and encrypt offline to
$\mathit{id} = (\text{chain}, \text{epoch}, 100, X)$ or $\mathit{id} = (\text{claim}, \text{chain}, \text{epoch},
\mathit{gate}, k)$. When the chain confirms outcome $X$ at height 100, the validators publish a short decryption
key for Alice's $\mathit{id}$; when the board approves $R$'s witness for $(\mathit{gate}, k)$, the validators
deliver a short decryption key privately to $R$. Ciphertexts for unreleased outcomes at height 100 and unapproved
predicates remain confidential. On an external board this use of an outcome presupposes
that finality fixes the same digest across retries.

Threshold identity-based encryption (IBE) instantiates both workflows from a single constant-size public key.
Pairing-based networks such as tlock and Shutter rely on BLS identity extraction~\cite{gailly2023tlock,dziembowski2024shutter},
which a quantum adversary can break. Our reduction is classical. The 2026 quasi-polynomial
quantum algorithms for short-secret Ring-LWE and Module-LWE over power-of-two cyclotomics
cover rank one at degree 4096~\cite{anthropic2026galactic,kim2026quasi}. The published assessment
for degree 256 and ranks two to four~\cite{cirg2026assessment} gives no cost for our parameters.
Herold motivates non-batched Ethereum encrypted mempools from threshold
IBE and notes that no known post-quantum threshold IBE satisfies the required dealer-free, non-interactive
sender properties~\cite{herold2026towards}. Companion papers in this suite address bounded-outcome settings
without IBE—either by generating one shared ML-KEM key pair per pre-enumerated slot~\cite{arlynx2026when,arlynx2026keygen}
or by silent per-member key schedules and common-matrix Module-LWE directories where senders fetch $O(n)$
registered member keys~\cite{arlynx2026ceremony}. Threshold IBE addresses the complementary regime: $O(1)$
public-key storage in ring elements ($31.3\text{--}31.8\text{ kB}$ across the two profiles) and unindexed identities chosen
offline by senders without prior registration.

\para{Setting and running example.} A committee of $n \ge 3f+1$ validators tolerates up to $f$ Byzantine
corruptions chosen adaptively by an adversary that also controls message delivery and scheduling. Every
validator holds an ML-DSA-65 signing key~\cite{nist2024fips204} in the epoch roster and a pairwise symmetric
root with each peer. For public block extraction, the committee runs Tendermint consensus~\cite{buchman2018latest}
under partial synchrony; for external or cross-chain applications, the committee may instead read an external
ordered board (such as a public smart-contract log or third-party RPC) whose views may fork or revert across
seats. Throughout the paper we trace one concrete running example: four validators $\{0, 1, 2, 3\}$ with $f = 1$
and validator~3 corrupt for single-quorum steps, extended to seven validators $\{0, \dots, 6\}$ with $f = 2$
whenever an attack requires two honest seats outside a corrupt coalition.

\para{Contributions.} We give a dealer-free construction, a security reduction with explicit profile
conditions, and a Rust prototype.
\begin{enumerate}
\item \emph{Adaptive security (Section~\ref{sec:adaptive}).} In the dense protocol, Lemma~X avoids guessing a
  corrupt set at cost $\binom nf$ or erasing dealing coins. For good headers the posterior has parameter
  matrix $\Sigma_{0,j}=(\sig^{-2}I+\sig_y^{-2}R_j^\top R_j)^{-1}$. Convolution gives an approximate split into
  a privately sampled residual $\kappa_j$ and an independent fresh Gaussian of width $\sig/\sqrt{2.5}$.
  \isa{C1\_Gaussian\_Dealing} bounds this approximation. \isa{C1\_Usable} proves exact lazy designation
  in the split experiment. \isa{C1\_Locale\_Discharge} proves discrete-Gaussian GPV and Hint-RLWE reductions,
  and \isa{C1\_Adaptive\_E2E} bounds a sequence of abstract CPA experiments.
  Theorem~\ref{thm:sec} connects them to the protocol on paper.
  With $2^{64}$ queries each to the identity hash, FO hash and coin expansion and
  $2^{10}$ protected attempts, including all target attempts, the statistical terms total
  about $2^{-51.4}$ in both profiles.
  \isa{C1\_Dealing\_Soundness} proves the dealing probability bounds and
  \isa{C1\_Ntt\_And\_Gao} the ring and decoder equivalences.
\item \emph{Arbitrary-board safety (Section~\ref{sec:guards}).} On conflicting boards the syndrome must be
  bound to one assignment before it is exposed. The durable guard
  $\mathrm{Lock}(\pi, u, \mathit{req}, \mathsf a, d_{\mathrm{rec}}(\pi), \mathit{id})$ binding the full identity
  $\mathit{id}$ and keyed separately by $\pi$, $u < Q$, and $(\mathit{req}, \mathsf a)$
  (\isa{lock\_quorum\_unique\_syndrome}) enforces one identity per pool. Dealing consistency and the echo
  guard give syndrome agreement. Finalized BFT assignments supply the public lock without an extra round.
\item \emph{Private release (Section~\ref{sec:claimant}).} On a monotone log we advance the gate counter at
  approval (\isa{approve\_time\_incarnation\_exclusive}) and replace
  claimant-dealt degree-$f$ pads (63.62\,MiB per attempt at $n = 2000$) with \emph{Mode~E}, which binds one
  fresh 1,184\,B ML-KEM-768 encapsulation key~\cite{nist2024fips203} into the gate witness and supports opt-in
  post-sweep public blame. The default signed upload costs 11,782\,B. Our proof allows post-release
  recipient corruption on other identities.
\item \emph{Measured cost, one-message release, multi-pool parity repair, and QROM analysis
  (Sections~\ref{sec:proved}--\ref{sec:cost}).} With \emph{E3}--\emph{E4}, each validator receives
  7.43\,MiB at $n=100$ or 551.9\,MiB at $n=2000$ to deal one dense pool.
  Omitting key commitments gives 7.22 and 470.5\,MiB, respectively.
  Online extraction adds 9.92\,MiB per key at $n=100$. These figures use the packed
  model of Table~\ref{tab:sizes}, which differs slightly from the wire codec.
  \isa{C1\_Quorum} classifies exact degree-preserving maps. \isa{C1\_One\_Message} proves component reductions
  and a conditional hybrid composition for static public release on an agreed log (35.6\,kB compact).
  We repair the opposite-parity statistic of monomial extraction using $\mathfrak p=(2,X-1)$.
  \isa{C1\_Multipool\_And\_Bounds} proves the ideal identity and a Rayleigh bound for $k\le8$.
  We give the full image and convolution arguments on paper and study individual QROM transitions.
  \isa{C1\_Sortition\_Cohort} bounds cohort survival under the sampling hypotheses below.
  \isa{C1\_Profile\_Certificates} checks numerical witnesses using interval/code evaluation.
\end{enumerate}

\section{Key generation, pool dealing, and extraction}\label{sec:scheme}

\para{Exact polynomial decoding and dealt masks.} Before stating the algebra, consider what
robustness without per-share zero-knowledge proofs demands of key extraction. In a committee of $n \ge 3f+1$
validators where $f$ shares may be corrupted or withheld, a combiner that reconstructs an identity key without
knowing which validators will answer must decode a fixed mathematical object from $2f+1$ agreeing shares;
Reed--Solomon decoding at degree $f$ is the maximal degree that uniquely corrects $f$ errors among $3f+1$ points
(\isa{certified\_is\_honest}, \isa{degree\_2f\_second\_certificate}). Because degree-$f$ evaluation commutes
only with affine maps under the hypotheses of Result~\ref{res:struct}(i), we use linear combinations of
shares of the master secret $(s',s)$ and fresh short masks $(p_0,p_1,p_3)$ whose norms are certified in advance.

\para{Notation and trapdoor relation.} Let $R = \mathbb{Z}[X]/(X^d + 1)$ with $d = 4096$ and $\Rq = R/qR$ for a
prime $q \equiv 1 \pmod{2d}$ of 61 bits at $n = 100$ and 62 bits at $n = 2000$. A degree-$f$ Shamir
sharing~\cite{shamir1979share} $\sh{x}{\cdot}$ over $\Rq$ shares each coefficient independently at distinct
nonzero field points $\alpha_0, \dots, \alpha_{n-1}$, giving validator $i$ share $\sh{x}{i}$. For a power of
two $\beta$, $\Decomp_\beta(c) = (c_0, c_1)$ splits $c = \beta c_0 + c_1$ on centred coefficients with
$|c_1| \le \beta/2$ and $|c_0| \le M = \lceil (q-1)/(2\beta) \rceil$. $D_\sig$ denotes the discrete Gaussian of
width $\sig$ in standard-deviation units on $R$.\footnote{We use $\sig$ and $\Sigma$ as Gaussian
parameters. For a centred integer coordinate the variance is strictly below $\sig^2$,
as follows by differentiating the Poisson sum.} $H_a, H_t, H_{\mathit{id}}$ are random oracles into $\Rq$. $Q$ is the release
budget under one master key ($2^{36}$ at $n = 100$, $2^{30}$ at $n = 2000$); and $\eps = 2^{-128}$.

Following the rank-1 NTRU-trapdoor geometry of Boudgoust, del Pino, Lapiha and Prest~\cite{boudgoust2026indcca},
the master public key is $b = \beta - (a s + s') \in \Rq$ for public $a = H_a(\rho)$, $t = H_t(\rho)$, and
short Gaussian secrets $s, s'$, so $[1 \mid a \mid b]\,(s', s, 1)^\top = \beta$. For an identity $\mathit{id}$
with $\hid = H_{\mathit{id}}(\mathit{id})$, an identity key is a short vector $\zb = (z_0, z_1, c_0, z_3) \in R^4$
satisfying $\Fid\,\zb = t$ for $\Fid = [1 \mid a \mid b \mid \hid]$. From a short mask $(p_0, p_1, p_3)$,
extraction computes the \emph{syndrome} $w$, public \emph{challenge} $(c_0, c_1)$, and \emph{response} $\zb$:
\begin{align}
  w &= p_0 + a\,p_1 + \hid\,p_3, \qquad (c_0, c_1) = \Decomp_\beta(t - w), \notag\\
  \zb &= (p_0 + s' c_0 + c_1,\;\; p_1 + s\,c_0,\;\; c_0,\;\; p_3), \label{eq:key}
\end{align}
which satisfies $\Fid\,\zb = t$ identically (\isa{key\_relation}). In our four-validator example, validators
$0, 1, 2, 3$ hold degree-$1$ shares of $(s', s)$ and of $(p_0, p_1, p_3)$ on lines over $\Rq$.

Five properties of the mask $(p_0, p_1, p_3)$ are forced by~\eqref{eq:key}:
\begin{itemize}
\item[(M1)] \emph{One release per mask.} Two responses on one mask under $c_0 \ne c'_0$ yield
  $(s', s)(c_0 - c'_0)$, exposing $(s', s)$ whenever $c_0 - c'_0$ is a unit (\isa{two\_releases\_give\_trapdoor}).
\item[(M2)] \emph{Hidden from $f$ validators.} Knowing $p_1$ yields $s = (z_1 - p_1)c_0^{-1}$ from one key
  (\isa{known\_pool\_gives\_trapdoor}).
\item[(M3)] \emph{Wide enough for $Q$ hints.} Releasing $Q$ noisy linear hints $p_1 + s c_0$ requires mask
  width $\sig_p$ proportional to $\sqrt{Q}\,M\sqrt{d}$~\cite{kim2023toward}.
\item[(M4)] \emph{Verifiably short.} Decryption multiplies $\zb$ by the ciphertext randomness; one unbounded
  mask share ruins decryption for everyone.
\item[(M5)] \emph{Fixed before $c_0$.} If $w$ can be shifted after honest syndrome shares appear, the adversary
  steers $c_0$.
\end{itemize}
We call a degree-$f$ sharing of $(p_0, p_1, p_3)$ meeting (M1)--(M5) a \emph{pool}. Because a pool may be prepared
before assignment while $w$ depends on $\hid p_3$, extraction after $\mathit{id}$ is fixed takes
syndrome shares and then response shares. Figure~\ref{fig:release} shows the two rounds
and the intervening echo for the four-validator example.

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=0.97cm,y=0.52cm]
  \def\cols{{2.2,5.0,7.6,10.2,12.8,15.4}}
  \foreach \x/\t in {2.2/{pool dealt\\(before height 100)},5.0/{decision\\of $X$ at 100},
      7.6/{syndrome\\share $\omega_i$},10.2/{echo of digest $D$\\on $(100,\pi,u,\mathit{id},w)$},12.8/{key share\\$\zeta_i$},
      15.4/{key recorded\\on chain}}
    \node[lbl,align=center,anchor=south] at (\x,-0.2) {\t};
  \foreach \i/\y/\t in {0/-1/{validator 0},1/-2/{validator 1},2/-3/{validator 2},3/-4/{validator 3 (corrupt)}} {
    \node[lbl,anchor=east] at (0.9,\y) {\t};
    \draw[black!30] (1.0,\y) -- (16.4,\y);
  }
  \foreach \y in {-1,-2,-4} \fill (2.2,\y) circle (2.2pt);
  \foreach \y in {-1,-2,-3} \fill (5.0,\y) circle (2.2pt);
  \foreach \y in {-1,-2,-3} \fill (7.6,\y) circle (2.2pt);
  \draw[line width=0.9pt] (7.48,-4.22) -- (7.72,-3.78) (7.48,-3.78) -- (7.72,-4.22);
  \foreach \x in {10.2,12.8} \foreach \y in {-1,-2,-3} \fill (\x,\y) circle (2.2pt);
  \draw (15.4,-2) circle (2.6pt);
  \foreach \x/\t in {2.2/{committee $\{0,1,3\}$;\\$\ge f{+}1 = 2$ qualify},7.6/{$2f{+}1 = 3$ on\\one line fix $w$},
      10.2/{$n{-}f = 3$ of\\one digest},12.8/{$2f{+}1 = 3$ on one\\line give $(z_1,z_3)$},15.4/{first valid key}}
    \node[lbl,align=center,anchor=north] at (\x,-4.7) {\t};
\end{tikzpicture}
\caption{Public extraction of the key of $\mathit{id} = (\text{chain}, \text{epoch}, 100, X)$ on the
four-validator running example ($f = 1$, validator 3 corrupt) over the committee's own BFT log. Filled dots
denote valid signed messages; the cross denotes an off-line syndrome share signed by validator 3, constituting
standalone public evidence; the open circle records the first valid key on chain. On an external untrusted
board, one quorum of $n - f = 3$ durable \texttt{Lock} signatures binding
$(\pi, u, \mathit{req}, \mathsf a, d_{\mathrm{rec}}(\pi), \mathit{id})$ precedes $\omega_i$.}\label{fig:release}
\end{figure*}

\para{Envelopes, key commitments, and single-envelope complaints.} Earlier lattice DKGs~\cite{espitau2024flood}
and our initial prototype sealed dealer-to-receiver shares under a long-term pairwise key signed at setup; an
invalid-share complaint then exposed that pairwise key, breaking forward/adaptive simulation across sessions.
Instead, for ordered pair $(j, i)$ in session $\ell$ (index $0$ for key generation, $\pi + 1$ for pool $\pi$),
dealer $j$ derives a one-time session key $k_{\ell, j, i} = H(\text{``c1a/ske''}, K^{(\ell)}_{j \to i}, \ell, j,
i)$ along the indexed hash chain $K^{(\ell + 1)}_{j \to i} = H(\text{``c1a/ratchet''}, K^{(\ell)}_{j \to i},
\ell, j, i)$ and encrypts $i$'s opening with a SHAKE256 hash-based one-time DEM (\emph{E3}:
$\mathrm{Seal}(k, \mathrm{ctx}, m) = (\kappa_{\rm dem}, c, \tau)$ with key commitment
$\kappa_{\rm dem} = H(\text{``c1u/dem-kc''}, k, \mathrm{ctx})$, stream pad $c = m \oplus
\mathrm{XOF}(\text{``c1u/dem-pad''}, k, \mathrm{ctx})$, and tag $\tau = H(\text{``c1u/dem-tag''}, k,
\mathrm{ctx}, c)$, 64\,B overhead). The signed dealing header includes $K^{\rm com}_{\ell, j, i} =
H(\text{``c1a/kc''}, k_{\ell, j, i}, \ell, j, i)$ for every receiver $i \in [n]$ (\emph{E4}, $32n$ bytes) and the
Merkle root of the $n$ ciphertexts.

\para{Hash encodings.} Write $\mathrm{LP}(p)=\mathrm{LE64}(|p|)\Vert p$ for a byte string.
SHAKE256 absorbs the concatenation of $\mathrm{LP}$ encodings of \emph{each} argument above, including
the ASCII label, for \texttt{c1u/dem-kc}, \texttt{c1u/dem-pad} and \texttt{c1u/dem-tag}. Commitment
and tag use 32 bytes each, the pad uses $|m|$. The same framing and 32-byte output apply to
\texttt{c1u/claim-head} and \texttt{c1u/rb-e} (label, $\mathit{ch}$, $\mathit{ek}_R$ for the latter).
Keccak-256 absorbs raw concatenation for \texttt{c1a/ratchet}, \texttt{c1a/ske} and
\texttt{c1a/kc}. The order is label, 32-byte state (envelope key for \texttt{kc}), index,
$\mathrm{LE32}(j)$, $\mathrm{LE32}(i)$. The ratchet index is the LE64 step above. The other two
use a 25-byte session descriptor, one byte 1 (DKG) or 2 (Prep), then chain, epoch and pool as LE64
(pool zero for DKG). For the claim header, chain, epoch and incarnation use LE64 and the gate, public key and nonce
are byte strings. The wire codec numbers the kinds 0 and 1. The dealing DEM context concatenates
\texttt{c1v2/env}, the descriptor and the two LE32 seats.

In round~2 of a dealing session, a receiver $i$ whose derived key misses $K^{\rm com}_{\ell, j, i}$ files a signed
\texttt{KeyMismatch} complaint, and a receiver without its committed ciphertext files \texttt{Missing}. In
round~3, dealer $j$ answers \texttt{Missing} by publishing the committed ciphertext (never the plaintext share)
and answers \texttt{KeyMismatch} by publishing the single key $k_{\ell, j, i}$ checked against $K^{\rm com}_{\ell, j,
i}$ (\emph{E5}); an unanswered complaint disqualifies $j$. In round~4, a receiver whose decrypted share
under the committed $k_{\ell, j, i}$ fails the dealing proof publishes an \texttt{Open} complaint
$(c_{j \to i}, \mathrm{path}_i, k_{\ell, j, i})$, allowing every validator to check $k_{\ell, j, i}$ against
$K^{\rm com}_{\ell, j, i}$, decrypt, and convict either the dealer (if the share check fails) or the complainer (if
it passes). No setup signature over pairwise keys exists, and every published $k_{\ell, j, i}$ has a corrupt
dealer or corrupt complainer and opens at most that single envelope. In the implementation, dealers also draw
dealing coins from OS entropy and zeroize plaintext openings after round~1 (\emph{E1}) while advancing outgoing
ratchets via durable storage (\emph{E2}); Section~\ref{sec:adaptive} proves these erasures are defense-in-depth
and not required for adaptive security.

\para{Masked-combination dealing proof.} A dealing proves shortness and degree-$f$ consistency across one block
$z = (s', s, y)$ of $L = 8{,}576$ coordinates in key generation, or two blocks $(p_0, p_1, y_1)$ and $(p_3, y_2)$
of $L = 13{,}056$ coordinates in a pool session (with 384-coordinate Gaussian blindings $y$). Standard
384-polynomial projection proofs~\cite{espitau2024flood} are sound only when the accepting receiver set is fixed
before the challenge matrix $R$: if the adversary selects which $f+2$ honest validators receive shares after
seeing $R$, $\binom{1999}{668} \approx 2^{1831.6}$ candidate subsets at $n = 2000$ overwhelm $2^{-384}$
soundness (and projected combinations alone fall to generalized-birthday subset-sum search in $\approx 2^{112}$
operations). To bind the polynomial \emph{before} $R$ is drawn, the dealer commits all $n$ validators' shares of
$z$ and of $t_1$ uniform degree-$f$ masks $\mu_c$ in one salted Merkle tree with root $\mathit{rt}$, derives
$\gamma = H_G(T)$ from the statement digest $T$ containing $\mathit{rt}$, and publishes $t_1$ degree-$f$
\emph{masked combinations}
\[
  g_c(X) = \mu_c(X) + \sum_{j=1}^{L} \gamma_c^{\,j}\, z_j(X) \qquad (1 \le c \le t_1),
\]
where $t_1$ is the least integer with $\binom{n-1}{f+2} L^{t_1} 2^{192} \le q^{t_1}$ ($t_1 = 5$ at $n \in \{4,
7\}$, $6$ at $n = 100$, and $42$ at $n = 2000$). Only after hashing $(\mathit{rt}, g)$ does the dealer derive
the 384-row ternary matrices $R_b$, publish integer norm vectors $v_{0,b} = R_b x_b + y_b$ (retrying with fresh
blinding if $\|v_{0,b}\|_2 > B'_b$), and publish four random linear combinations of the degree-$f$ non-constant
terms of $R_b x_b(X) + y_b(X)$. Every receiver verifies its leaf, $g_c(\alpha_i)$, and the four projected
combinations; everyone checks $\|v_{0,b}\|_2 \le B'_b$.

\para{Master key generation and pool sessions.} The epoch seed $\rho = H(\text{chain}, \text{epoch},
\text{roster})$ fixes $a = H_a(\rho)$ and $t = H_t(\rho)$ before any dealing. In synchronous epoch setup, all
$n$ validators deal $(s_j,s'_j)\leftarrow D_{\sig_s}^2$. Guard \emph{G4} requires a closed four-round record
with $|\mathrm{Qual}_{\mathrm{dkg}}|\ge n-f$. On the BFT path all seats derive that record from the shared
finalized log. With \texttt{external\_board}, each waits for $n-f$ distinct, matching signed
\texttt{RecordEcho}s on the epoch record digest. Only then does validator $i$ sum its
qualified shares into $(\sh{s'}{i}, \sh{s}{i})$ and sign $\mathit{vk}_i = \sh{s'}{i} + a\,\sh{s}{i}$. The
master public key is $b = \beta - P(0)$ for the unique degree-$\le f$ polynomial $P$ agreeing with $2f+1$
signed $\mathit{vk}_i$. During the epoch, the log opens numbered 4-round pool sessions $\pi$, each assigned a
deterministic round-robin committee of $2f+1$ dealers who deal $(p_0, p_1) \leftarrow D_{\sig_p}^2$ and
$p_3 \leftarrow D_{\sig_{p'}}$. Pool $\pi$ exists if and only if at least $f+1$ committee dealers qualify,
recorded immutably by digest $d_{\mathrm{rec}}(\pi)$ (\emph{guard G1}).

\para{Extraction and encryption.} The log assigns an available pool $\pi$ and index $u<Q$
to each authorized attempt $(\mathit{req},\mathsf a)$. The request is a height $h$ or
\texttt{RequestKey::Claim}$(\mathit{gate\_id},\mathit{incarnation})$. Attempts start at
$\mathsf a=1$ and increment on each authorized retry. Each validator checks local authorization~\cite{arlynx2026when}.
\begin{enumerate}
\item \emph{Pre-syndrome Lock (guard G6).} Validator $i$ durably records and signs
  $\mathrm{Lock}(\pi,u,\mathit{req},\mathsf a,d_{\mathrm{rec}}(\pi),\mathit{id})$ and refuses if
  $\pi$, $u$ or $(\mathit{req},\mathsf a)$ is already locked to another tuple. In outcome mode
  $\mathit{id}$ contains the 32-byte digest $X$ of the application outcome on the
  committee's log or of the block or outcome supplied by the external board.
  Slot mode omits $X$. At most one digest for $(h,\mathsf a)$ can obtain $n-f$ matching
  signatures from distinct seats. Without a certificate validators wait, with no
  tie-break or progress guarantee on a fork. A finalized public assignment on the
  committee's BFT log gives the same agreement without Lock messages.
  Private claims require explicit locks.

  Keying by attempt lets validators retry after a split vote on the first attempt
  before an external board finalizes. A permanent height lock could leave neither
  side able to certify a later decision. External finality must therefore preserve
  $X$ across attempts at height $h$. For claims, approval fixes the recipient for every retry.
\item \emph{Syndrome share ($\omega_i$).} Validator $i$ durably locks pool $\pi$ to $\mathit{id}$ (\emph{guard
  G2}) and signs $\omega_i = \sh{p_0}{i} + a\,\sh{p_1}{i} + \hid\,\sh{p_3}{i}$.
\item \emph{Certificate and Echo (\emph{guard G3}).} Any $2f+1$ signed $\omega_j$ on one degree-$\le f$
  polynomial $W$ certify $w=W(0)$. On an external board validator $i$ durably records
  and signs $D=H(\mathit{req},\mathsf a,\pi,u,d_{\mathrm{rec}}(\pi),\mathit{id},w)$ once per
  $\pi$, $u$ and $(\mathit{req},\mathsf a)$. On the committee's own BFT log, assignment
  is agreed, so the echo is $H(h,\pi,\mathit{id},w)$ once per pool (3,427\,B signed).
\item \emph{Key share ($\zeta_i$).} Holding a verified certificate for $w$ and $n - f$ echoes of $D$, validator
  $i$ sets $(c_0, c_1) = \Decomp_\beta(t - w)$, computes $\zeta_i = (\sh{p_1}{i} + \sh{s}{i} c_0,\;
  \sh{p_3}{i})$, marks $\pi$ consumed durably and broadcasts signed $\zeta_i$ (for public requests) or seals
  $\zeta_i$ to the claimant (Section~\ref{sec:claimant}). Erasing the share is optional hygiene.
  The proof allows retention.
\item \emph{Combination and record.} Decoding $2f+1$ agreeing degree-$\le f$ shares at $0$ gives $(z_1, z_3)$
  and $z_0 = t - a z_1 - b c_0 - \hid z_3$ (\isa{first\_block\_recovered}). The key $\zb = (z_0, z_1, c_0, z_3)$
  passes $\mathrm{KeyValid}$ iff $\Fid\,\zb = t$, $\|\zb\|_2 \le B_z$, $\|c_0\|_\infty \le M$, and
  $\|z_3\|_2 \le B_3$. The proof of Theorem~\ref{thm:rob} specifies both norm caps.
  For public heights, the first valid key recorded in a decided block is canonical; if none
  is recorded within $T$ blocks, an authorized retry uses $(h,\mathsf a+1)$, a fresh pool and $u'<Q$.
  Under \emph{G5} a validator refuses a tuple that contradicts any durable entry and
  retains the entry. Two conflicting signed Locks from one seat form public evidence
  against that seat (\texttt{Evidence::Lock}). A restart restores the records before signing resumes.
\end{enumerate}

To encrypt under $(b, \mathit{id})$, a sender samples $m \leftarrow \{0,1\}^{256}$, derives AEAD key and coins
from $G_{\mathrm{fo}}(H(b), \mathit{id}, m)$, expands $r, e_0, e_1, e_2, e' \leftarrow D_{\sig_r}$ ($\sig_r =
1$), and outputs $u_0 = a r + e_0$, bit-dropped $u_1 = \lfloor b r + e_1 \rceil$, $u_2 = \lfloor \hid r + e_2
\rceil$, 256 coefficients of $v = \lfloor t r + e' + \mathrm{Enc}(m) \rceil$, and the key-committing AEAD body.
Decryption verifies $\mathrm{KeyValid}$ and compensates for the full-bin rounding centre
$-\tfrac{1}{2}\mathbf{1}\cdot(c_0 + z_3)$ (Appendix~\ref{app:decfail}) before decoding
$v - (u_0 z_1 + u_1 c_0 + u_2 z_3)$ (\isa{dec\_noise}), and re-encrypts via Fujisaki--Okamoto~\cite{hofheinz2017modular}.

\section{Private release to one claimant (Mode E)}\label{sec:claimant}

\para{Why incarnation counters must advance at approval and why Mode~E dominates dealt pads.} Delivering an
extracted key privately to one claimant $R$ introduces three structural traps that broke initial claimant-pad
designs. First, any $f+1$ honest key shares $\zeta_i$ together with $f$ corrupt shares determine $(z_1, z_3)$,
while the sole public share equation $z_{0,i} + a z_{1,i} + \hid z_{3,i} = \omega_i + c_0 \mathit{vk}_i$ admits
arbitrary undetectable kernel shifts $(-a\delta_1 - \hid\delta_3, \delta_1, \delta_3)$; hence public blame
always requires comparing $2f+1$ opened shares against a degree-$f$ polynomial. Second, if a gate's incarnation
counter $k$ advances only upon visible completion, a corrupt claimant holding validator~3 in our $n=4, f=1$
example can send valid degree-$1$ pads to validators $0$ and $1$, send an unreadable pad to validator $2$, and
withhold validator $3$'s share: no $2f+1 = 3$ public padded shares exist to complete on chain, yet $R$ unpads
its $2 = f+1$ honest shares, reconstructs $\zb$ privately, and leaves incarnation $k$ open to read later
deposits without re-passing the gate. Enforcing the causal law—\emph{the gate counter must advance no later than
the first moment any party could hold the key}, namely at \emph{board approval} (\emph{Rule~1})—renders stealth
extraction harmless while allowing paid retries (\emph{Rule~4}) on the already-approved $(\mathit{gate}, k)$.

Third, having $R$ deal a degree-$f$ one-time pad $E \in \Rq$ to all $n$ validators scales linearly with $n$
(6,144\,B for $K=3$ in Mode~P at $n=4$, or 3.10 / 63.62\,MiB per Mode~D attempt at $n=100/2000$), requires an
$n - f$ \texttt{PadOk} pre-check quorum so garbage envelopes cannot burn $K$ pools, and requires durable
pad-share erasure keyed by $(\mathit{claim}, \mathsf a)$ so a forked board cannot add one pad to two pools. In escrow
and spend-key workflows—such as Bob's shielded note locked to $(\mathit{gate}, k)$—$R$ sweeps the note
immediately upon recovering $\zb$, after which the single-incarnation key protects nothing else. Binding one
fresh 1,184-byte ML-KEM-768 encapsulation key $\mathit{ek}_R$~\cite{nist2024fips203} into the gate witness
(\emph{Mode~E}) removes the pad distribution step. The header and key occupy 1,256\,B.
\texttt{ClaimE} also encodes a four-byte witness length, the witness, a 1,952\,B verification key and a
3,309\,B signature. The signed upload costs $6{,}521+|\mathrm{wit}|$ bytes, or 11,782\,B for the default
5,261\,B witness, before the one-byte transaction tag.

\begin{table}[t]
\caption{Comparison of claimant-dealt one-time pads (Modes P/D) and Mode~E for private claimant release across
committee sizes.}\label{tab:modee}
\centering\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}p{2.55cm}>{\RR}X>{\RR}X@{}}
\toprule
Property & Claimant-dealt pad (Modes P / D) & \textbf{Mode E ($\mathit{ek}_R$ per claim)} \\
\midrule
Claim material & P at $n=4$, 6,144\,B for $K=3$. D at $n=100/2000$, 3.10 / 63.62\,MiB per attempt & 1,184\,B key, 1,256\,B with header, 11,782\,B default signed upload \\
Missing or invalid pad shares & Require $n-f$ \texttt{PadOk} posts & No claimant pad shares \\
One pad on two pools & Prevented by attempt lock and pad erasure & No pad \\

Stealth extraction stalling $k$ & Closed by approve-time advance (\emph{Rule~1}) & Closed by approve-time advance (\emph{Rule~1}) \\
Public blame for faulty share & Immediate, keeping $\zb$ hidden & Opt-in by $R$ after sweeping note, via single-use $\mathit{dk}_R$ \\
\bottomrule
\end{tabularx}
\end{table}

\para{The Mode~E protocol.} A claim for unused incarnation $k = \text{next\_inc}(\mathit{gate})$ carries header
$\mathit{ch} = H(\text{``c1u/claim-head''}, \text{chain}, \text{epoch}, \mathit{gate}, k, \mathit{pk}_R,
\mathit{nonce}_R)$, a fresh ML-KEM-768 key $\mathit{ek}_R$ generated deterministically from a 64-byte seed
$\xi_R$, recipient binding $\mathit{rb} = H(\text{``c1u/rb-e''}, \mathit{ch}, \mathit{ek}_R)$, and a gate
witness certifying $\mathit{rb}$, signed under $\mathit{pk}_R$.
\begin{enumerate}
\item \emph{Approval and incarnation advance (\emph{Rule~1}).} When the board's state function verifies the
  witness for $\mathit{rb}$ on $(\mathit{gate}, k)$, it approves $\mathit{claim}$, \emph{immediately advances}
  $\text{next\_inc}(\mathit{gate}) \leftarrow k + 1$ before any pool is assigned, and queues attempt
  $(\mathit{claim}, 1)$ for pool assignment $u < Q$.
\item \emph{Sealed share delivery.} After steps 1--3 of Section~\ref{sec:scheme} ($\mathrm{Lock}$, $\omega_i$,
  and $n - f$ echoes of $D$), validator $i$ computes $\zeta_i = (\sh{p_1}{i} + \sh{s}{i} c_0, \sh{p_3}{i})$,
  marks the pool consumed, encapsulates $(\mathit{ct}_i, K_i) \leftarrow \mathrm{ML\text{-}KEM.Encaps}(\mathit{ek}_R)$,
  seals $\mathit{body}_i = \mathrm{Seal}(K_i, (\text{``c1u/mode-e''}, \mathit{ch}, \mathsf a, i), \zeta_i)$ under the
  hash-based DEM, and signs $\mathrm{EncRelMsg}_i = (\mathit{claim}, \mathsf a, \pi, u, \mathit{id}, D, \mathit{ct}_i,
  \mathit{body}_i)$.
\item \emph{Private decoding, retries, and post-sweep blame.} Claimant $R$ decapsulates and verifies
  contributions until $2f+1$ agree, decodes $(z_1,z_3)$ within the decoder radius, completes $\zb$,
  verifies $\mathrm{KeyValid}$ and sweeps the note. On timeout $R$ may submit a paid $\mathrm{Retry}(\mathit{claim},
  \mathsf a + 1)$ (\emph{Rule~4}) reusing $\mathit{ek}_R$ on the same approved $(\mathit{gate}, k)$ without moving
  $\text{next\_inc}(\mathit{gate})$. If any validator signed a malformed ciphertext or off-polynomial share and
  $R$ wishes to convict it after sweeping, $R$ publishes $\xi_R$: anyone re-derives $(\mathit{ek}_R,
  \mathit{dk}_R)$, checks the regenerated binding and $(\mathit{ch},\mathit{rb})$ against the approval,
  and verifies the signed ciphertext and polynomial evidence. The DEM context concatenates
  \texttt{c1u/mode-e}, $\mathit{ch}$, $\mathrm{LE32}(\mathsf a)$ and $\mathrm{LE32}(i)$.
  The one-message variant substitutes \texttt{c1v2/om-mode-e}.
\end{enumerate}
Table~\ref{tab:modee} compares Mode~E against claimant-dealt degree-$f$ pads (replicated PRSS Mode~P for
$\binom{n}{f} \le 128$ and masked-combination dealt Mode~D for general $n$, retained in Appendix~\ref{app:claims}
for applications requiring pre-sweep blame).

\section{Erasure-free adaptive security and arbitrary-board safety}\label{sec:secrecy}

\subsection{Four invariants under adversarial schedules and forked boards}\label{sec:guards}

\begin{table*}[t]
\caption{The four invariants required by the adaptive secrecy reduction across arbitrary message schedules and
forked external boards, how omitting each guard breaks the scheme or the Hint-RLWE bound, and the mechanism that
enforces it.}\label{tab:rules}
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\RR}p{2.9cm}>{\RR}p{2.9cm}>{\RR}X>{\RR}p{4.1cm}@{}}
\toprule
Required invariant & Vulnerable design & Adversarial execution ($|C| \le f$) & Protocol guard \\
\midrule
At least one uncorrupted dealer's mask in every pool & Committee of $f+1$; pool valid with $1$ dealer &
Delay honest dealers' headers past session close; adversary knows $p_1$ and recovers $s = (z_1 - p_1)c_0^{-1}$ from one key &
Committee of $2f+1$; pool exists iff $\ge f+1$ dealers qualify (\isa{honest\_dealer\_in\_every\_pool}) \\
At most one syndrome $w$ exposed per pool before release & Emit $\omega_i$ directly from local board view without pre-$\omega$ quorum &
On a forked board at $f \ge 2$, show seat $A$ $(\pi, \mathit{id}_1)$ and seat $B$ $(\pi, \mathit{id}_2)$; interpolate $w_1, w_2$, solve $p_3 = (w_1 - w_2)/(h_1 - h_2)$, and grind $J$ identities to inflate $|c_0(\zeta)|^2$ by $\approx \ln J$ &
Durable $\mathrm{Lock}(\pi, u, \mathit{req}, \mathsf a, d_{\mathrm{rec}}(\pi), \mathit{id})$ binding $\mathit{id}$ and keyed by $\pi, u, (\mathit{req}, \mathsf a)$; emit $\omega_i$ only after $n - f$ matching Locks (\emph{G6}, \isa{lock\_quorum\_unique\_syndrome}) \\
One certified $w$ per pool, fixed by dealings before $R$ & $\zeta_i$ on any certificate; 384-row proof without masked combinations &
Deal inconsistent shares to $f+2$ honest seats; complete two certificates $w \ne w'$ to extract $s$, or select among certifiable $w_G$ after seeing honest $\omega_i$ &
$\zeta_i$ only after $n - f$ echoes of one digest (\emph{G3}, \isa{unique\_w}); $t_1$ masked combinations fixing polynomial before $R$ (Result~\ref{res:deal}) \\
At most $Q$ pools ever emit an honest share & Per-validator counter of $Q$ releases &
Deliver certificates of disjoint heights to $n - f$ honest validators, extracting $(n - f)Q$ Hint-RLWE hints &
Assignment index $u < Q$ bound into \texttt{Lock} and echo quorums (\isa{arbitrary\_board\_budget\_bound}) \\
\bottomrule
\end{tabularx}
\end{table*}

Table~\ref{tab:rules} summarizes the four schedule and board invariants required by the secrecy reduction. Three
of them—the $2f+1$ pool committee with $f+1$ qualified dealers (defeating honest-header delay), the $n - f$ echo
quorum paired with $t_1$ masked combinations (defeating two-line share dealing and post-challenge receiver
selection; note that $2f+1$ echoes would fail at $n = 2000, f = 666$, where two sets of $1333$ can intersect in
$666$ corrupt seats), and the global assignment index $u < Q$ (defeating $(n - f)Q$ split-delivery hint
amplification)—already arise on an agreed log and were verified by attack replay on the implementation when
switched off.

\para{Forked boards without Lock and why the single-syndrome barrier applies.}
On an inconsistent external board, an echo after syndrome disclosure is too late to
ensure a unique identity for the pool. Even if \emph{G3} permits just one release,
conflicting assignments can expose syndromes for different identities on the same
pool. The ensuing choice of identity can depend on the pool masks. This voids
condition~(C4) of the reduction, which uses the law of unselected high parts.

If $(w_{01},p_3)$ is public, the argument of Proposition~\ref{prop:barrier} adapts
only under its simulator hypotheses and a corresponding distinctness bound for
$h_jp_3$ with fixed $p_3$. The proposition itself uses fresh identity samples.
This limitation concerns single-syndrome simulation.

Guard \emph{G6} prevents conflicting disclosures by requiring a quorum before
the first syndrome share. Each honest validator durably
records at most one $\mathrm{Lock}(\pi, u, \mathit{req}, \mathsf a, d_{\mathrm{rec}}(\pi), \mathit{id})$—binding the
full identity $\mathit{id}$ (including $X$ in outcome mode) inside the signed tuple---per pool
$\pi$, per assignment index $u < Q$, and per $(\mathit{req}, \mathsf a)$, and emits $\omega_i$ only after receiving
$n - f$ matching \texttt{Lock}s. Even when a forked external board presents conflicting block digests
$(h,X_1)\ne(h,X_2)$ sharing $(\mathit{req},\mathsf a)=(h,\mathsf a)$, any two \texttt{Lock} quorums of size $n-f$
intersect in at least $n - 2f \ge f + 1$ seats, at least one of which is never corrupted; hence all honest
$\omega_i$ on pool $\pi$ refer to one $\mathrm{Lock}(\pi, u, \mathit{req}, \mathsf a, d_{\mathrm{rec}}(\pi), \mathit{id})$
(\isa{lock\_quorum\_unique\_syndrome}), no $(\mathit{req}, \mathsf a)$—and thus no pad in Modes P/D—ever touches two
pools (\isa{no\_pad\_on\_two\_pools}), and at most $Q$ pools ever emit an honest $\omega_i$
(\isa{arbitrary\_board\_budget\_bound}).

\subsection{Erasure-free adaptive security (Lemma X and Theorem~\ref{thm:sec})}\label{sec:adaptive}

\para{Why anisotropic dealing conditionals split into private residuals and fiberwise-exchangeable fresh parts.}
In discrete-logarithm or Pedersen-style lattice DKGs where each dealer $j$ publishes an individual verification
share $a s_j + s'_j$, corrupting dealer $j$ later forces a simulator to produce a short preimage of that
specific dealer's public value—which requires either guessing the corrupt set ($\binom{n}{f}$) or assuming $j$
erased its dealing coins before the session closed. Our protocol never publishes an individual dealer's image
under $[1 \mid a]$, yet conditioning on dealer $j$'s challenge $R_j$, $v_{0,j}=R_jx_j+y_j$, $g_j$
and at most $f$ receiver evaluations calls for conditional sampling. Draw $v(X)=R_j x(X)+y(X)$
uniformly on the jointly consistent affine slice specified by those evaluations and $v(0)=v_{0,j}$.
Project its nonconstant part to $u_j$. With $\ell<f$ distinct nonzero evaluations each coordinate has
$f-\ell$ free coefficients. At $\ell=f$ the slice is a singleton
(\isa{C1\_Adaptive\_E2E.lemma\_LS\_adaptive\_shamir\_lazy\_slice}).
Uniform masks hide $x_j$ in $g_j$. In the ideal integer experiment the posterior is the
\emph{anisotropic} discrete Gaussian $D_{\mathbb{Z}^N,\sqrt{\Sigma_{0,j}},c_j(R_j,v_{0,j})}$ with shape matrix
$\Sigma_{0,j} = (\sig^{-2} I_N + \sig_y^{-2} R_j^\top R_j)^{-1}$ (whose single-coordinate conditional width
given $x_{j,-i}$ is $(\sig^{-2} + \sig_y^{-2}\|r_i\|_2^2)^{-1/2} \ge 0.99240\sig$ at $N = 4096$ and
$\ge 0.99503\sig$ at $N=8192$). The Gram matrices can vary across dealers, so the combined secrets
need not be exchangeable given the headers. No shift narrows the conditional law to
$\sig'=\sig/\sqrt{2.5}\approx0.63246\sig$. The split is distributional.
The simulator samples and retains a random residual $\kappa_j$. Whenever $s_1(R_j^\top R_j) \le B_R$ and
$\sig_y = 2\sqrt{B_R}\sig$, we have $\Sigma_{0,j} \succeq 0.8\sig^2 I_N = 2\sig'^2 I_N$, so Peikert's
convolution lemma~\cite{peikert2010efficient} (Lemma~\ref{lem:C}) decomposes $D_{\mathbb{Z}^N, \sqrt{\Sigma_{0,j}}, c_j}$ within
$\eps_{\mathrm{conv}}$ as $x_j = \kappa_j + \varphi_j$ where
$\kappa_j \leftarrow D_{\mathbb{Z}^N, \sqrt{\Sigma_{0,j} - \sig'^2 I_N}, c_j(R_j, v_{0,j})}$ is an
\emph{anisotropic residual privately sampled by the simulator at dealing time using fresh simulator coins} (via
polynomial-time Cholesky $\mathrm{SampleD}$ on $\mathbb{Z}^N$ within $\eps_{\mathrm{aniso}} \le \eps^2$,
Lemma~\ref{lem:L}) and $\varphi_j \leftarrow \Phi$ ($\Phi = D_{\sig'_p}^2 \times D_{\sig'_{p'}}$ for a pool,
$D_{\sig'_s}^2$ for key generation) is spherical within each equal-width block and independent of
$(R_j,v_{0,j},\kappa_j)$. In the split experiment, fix the residuals and previous openings.
If the remaining fresh parts enter the view only through their sum, then given that sum they have the
product law conditioned on it. This law is exchangeable and generally dependent. If only an image of the
sum is revealed, averaging over compatible sums preserves exchangeability.

\para{Lazy designation under fiberwise exchangeability (Lemma~X).} Fix a session with $m$ honestly dealt
qualified dealings still unopened at close and at most $m-r$ further corruptions. The simulator samples
each $\kappa_j$ privately at dealing, then prepares $m-r$ independent fresh draws at close,
$v_1, \dots, v_{m-r} \leftarrow \Phi$, and accesses an unknown sum $U$ of $r$ further independent draws of
$\Phi$ solely through public protocol aggregates evaluated at
$X_{\mathrm{sum}} := \sum_j \kappa_j + U + \sum_{k=1}^{m-r} v_k$. When the adversary adaptively corrupts the
$k$-th honestly dealt qualified dealer $j_k$ (expecting \emph{everything} $j_k$ ever held, with nothing erased),
the simulator opens the combined secret $x_{j_k}=\kappa_{j_k}+v_k$ and blinding
$y_{j_k} = v_{0,j_k} - R_{j_k} x_{j_k}$, degree-$f$ polynomial coefficients sampled uniformly from the
non-empty affine slice cut out by $(x_{j_k}, y_{j_k}, g_{j_k}, u_{j_k})$ and at most $f - 1$ already-corrupted
receiver points, inverse-CDT sampler coins, and opens salted Merkle leaves and hash-based DEM ciphertexts
(\emph{E3}) by programming the random oracles. Because $r \ge 1$ uncorrupted honestly dealt dealers remain
unfixed, their unrevealed polynomials absorb the aggregate difference at every evaluation point $\alpha_i$. In
Isabelle/HOL (\isa{C1\_Usable.anisotropic\_split\_lazy\_designation}, derived fiberwise from
\isa{exchangeable\_sum\_lazy\_designation}, together with the separating witness
\isa{anisotropic\_non\_exchangeable\_marginals\_still\_simulated}), we machine-check over any abelian group that
the lazy and indexed split experiments give the same adaptive transcript law for the stated budget,
even for non-exchangeable combined secrets. Lemma~\ref{lem:L} charges the change from actual dealings.

Lemma~X applies exactly with $r=1$ per pool (\isa{anisotropic\_lemma\_x\_pool\_r1}),
since at least $f+1$ dealers qualify and at most $f$ are ever corrupt.
Embedding the Hint-RLWE mask in that reserve costs a separate
$2\eps_{\mathrm{conv}}+\eps_{\mathrm{smp}}$ per pool.
Key generation uses $r=m_h\le n-2f$ ($34$ or $667$, \isa{anisotropic\_lemma\_x\_dkg\_mh}).
Replacing the DKG sum by one width-$\sqrt{m_h}\,\sig'_s$ Gaussian pair costs
$2(m_h-1)\eps_{\mathrm{conv}}$. With the remaining hypotheses of Theorem~\ref{thm:sec}, dense
dealing uses \emph{E3}--\emph{E5} and durable \emph{G1}--\emph{G6} without relying on erasure of dealing
coins or ratchets. Pool consumption is durable even if a local copy survives. Multi-pool extraction and
anonymous cohorts have separate erasure assumptions.

\subsection{Claimant security (Theorem~\ref{thm:sec}) and the secrecy bound}\label{sec:theoremp}

\para{Why post-release recipient corruption forces all attempts through trapdoor order.} In the combined game
$\mathrm{G\text{-}ID\text{-}CPA\text{-}C\text{-}ad}$ (Appendix~\ref{app:game}), the adversary adaptively
corrupts up to $f$ validators (\texttt{Corrupt}), triggers block decisions (\texttt{Decide}), posts honest or
corrupt gate claims (\texttt{ClaimHonest}, \texttt{ClaimCorrupt}, \texttt{Approve}), and may call
$\mathrm{CorruptRecipient}(\mathit{claim})$ outside the protected class.
In the target-only variant, any honest non-target recipient may be opened.
For either rule the simulator must retain a consistent delivery for each
claim that can later be opened. Replacing all honest deliveries by independent
uniform values would leave it unable to reveal the corresponding seed or pad.
The following hybrid sequence preserves the widths.
\begin{enumerate}
\item \emph{Setup, lazy shares, and identity trapdoors (\emph{Hyb1--Hyb3}).} Unforgeable signatures, lazy share
  and DEM programming (Lemma~X, \isa{pool\_view\_from\_aggregates}), and replacing every $H_{\mathit{id}}$
  output, from the first query of the game on, by a $\mathrm{TrapGen}$ NTRU public key with short basis
  ($Q_{\mathit{id}}\,\Adv^{\mathrm{NTRU}}$).
\item \emph{Trapdoor order on \emph{all} released attempts (\emph{Hyb4}) and Hint-RLWE (\emph{Hyb5}).} Switch
  \emph{every} released pool—heights, corrupt claims, and honest claims alike—to uniform $\xi$, $w = t - \xi$, and
  GPV preimage sampling~\cite{gentry2007trapdoors} ($Q(2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}})$); the total
  hint count remains $\le Q$ because the budget counts pool assignments $u < Q$ regardless of request kind.
  Replace $(b, \text{hints})$ via Hint-RLWE ($\Adv^{\mathrm{RLWE}}_{\sig_0} + 4\eps + 2\delta_{\mathrm{hint}}$).
  Outside the protected class, retain the recipient coins and actual delivered values for later openings.
\item \emph{Recipient protection, identity guess and challenge.} Before guessing, decouple the online-designated
  class of honest, never-opened recipients using ML-KEM-768 IND-CCA and DEM programming. All potential
  target releases must be covered. Charge every such ciphertext once. For an unrestricted choice of
  recipient status, use the guessed-identity accounting below. In \emph{Hyb6} guess the target index among
  $Q_{\mathit{id}}$ distinct identity evaluations, including honest calls. In \emph{Hyb6$'$} only
  $Q^*$ target attempts need their remaining $(w,p_3)$ view changed. Each is within
  $2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}}$ of $(p_0 + a p_1 + h^* p_3 + \text{known}, p_3)$ for fresh
  Gaussians $p_0, p_1$ of width $\sig'_p \ge 2^{33.5}$, so replacing $p_0 + a p_1$ by uniform costs
  $Q^*(2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}} + \Adv^{\mathrm{RLWE}}_{\sig'_p})$ and
  gives the uniform, identity-independent syndrome used by the checked target game.
  Forward sampling already removes the trapdoor dependence. Finally, restore $h^*$ to uniform
  ($\Adv^{\mathrm{NTRU}}$) and apply 4-sample RLWE and FO/AEAD security to the challenge ciphertext.
\end{enumerate}

\para{Why an identity known in advance costs nothing.} A sender who encrypts to the identity
$(\text{chain}, \text{epoch}, 100)$ of a height alone names an identity that anyone can hash before the committee
has a key, and the corrupt dealers of the pool that later serves it can deal with $\hid$ in view. The hybrids
never use the time at which an identity becomes known. \emph{Hyb3} answers $H_{\mathit{id}}$ with a trapdoored
key from the first query on, so $Q_{\mathit{id}}$ counts queries whenever they are made. \emph{Hyb4} is a
statement about one fixed block: for every $(h, T)$ that $\mathrm{TrapGen}$ outputs, the triple
$(x + h p_3, x, p_3)$ with Gaussian $x, p_3$ of width $\sig'_{p'}$ is within $\eps_{\mathrm{smp}}$ of a uniform
target with a sampled preimage. The simulator includes every prepared draw, even if never opened. Write
\[
 V=\sum_{t=1}^{m-r}v_t,\quad K_{\mathrm{eff}}=K_{\mathrm{corrupt}}+\sum_{j\in A}\kappa_j+V .
\]
For a pool use $w_{\mathrm{known}}=K_{\mathrm{eff},0}+aK_{\mathrm{eff},1}+hK_{\mathrm{eff},3}$.
For the DKG pair $K_{\mathrm{eff}}^{\mathrm{dkg}}=(k_s,k_{s'})$ use $b_{\mathrm{known}}=ak_s+k_{s'}$.
These shifts are private simulator values. Only their combinations with the reserves appear publicly.
A shift fixed before the fresh syndrome may depend on $h$. In trapdoor order $\xi=t-w$ stays uniform,
so \emph{Hyb5} uses unselected high parts. In \isa{known\_scheme\_to\_hyb6} a table of $N$ identity blocks
and an external challenge block precede the master shift. Releases can name entries repeatedly with new
pool shifts. That game charges $N+2$ NTRU terms.

When at most $Q_{\mathit{id}} \ge 1$ distinct identities are evaluated under $H_{\mathit{id}}$ across the game (by the
adversary, honest validators, and the challenge), with $Q_G, Q_X$ FO/coin queries and $Q_H, Q_O$ DEM/other hash
queries, across arbitrary schedules and boards (with \emph{G1}--\emph{G6}):
\begin{align}
\Adv \le{}& \eps_{\mathrm{setup}}^{\mathrm{ad}} + \eps_{\mathrm{claim}} + Q_{\mathit{id}}\,\Adv^{\mathrm{NTRU}} \notag\\
 &{}+ Q\,(2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}})
   + \Adv^{\mathrm{RLWE}}_{\sig_0} + 4\eps + 2\delta_{\mathrm{hint}} \notag\\
 &{}+ Q_{\mathit{id}}\,\Bigl[\Adv^{\mathrm{NTRU}} + \Adv^{\mathrm{RLWE}}_{\sig_r,4} \notag\\
 &\qquad{}+ Q^*\bigl(2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}} + \Adv^{\mathrm{RLWE}}_{\sig'_p}\bigr) \notag\\
 &\qquad{}+ (Q_G + Q_X)\,2^{-256} + \eps_{\mathrm{enc}} + \Adv^{\mathrm{AEAD}}\Bigr], \label{eq:bound}
\end{align}
Here $\eps_{\mathrm{claim}}=N_{\mathrm{ct}}(\Adv^{\mathrm{IND\text{-}CCA}}_{\mathrm{ML\text{-}KEM}}
+3Q_H2^{-256})+N_rQ_O2^{-255}$. In Mode~E, mark protected recipients online
before their first seal. They remain unopened, and the class includes every possible target delivery.
Budget $Q^*$ attempts across this entire class, including retries. With at most one seal per
validator per attempt, we charge $N_{\mathrm{ct}}=nQ^*$ and $N_r=0$. The proof changes all
these seals before guessing and conservatively changes the syndrome law only for the guessed
identity afterwards. Thus only the latter step pays the identity factor.
Modes P/D use $N_{\mathrm{ct}}=N_{\mathrm{pad}}$ protected pad envelopes and count their hidden pad
keys or leaves in $N_r$. These pad comparisons require fixed protected seats or an adaptive
opening simulation. If only the final target is guaranteed protected, perform this step after
guessing and multiply its target-only charge by $Q_{\mathit{id}}$ as well.
For $P=Q$, $Q^*=2^{10}$, $N_{\mathrm{ct}}=nQ^*$ in Mode~E and the budgets of Table~\ref{tab:terms},
the pre-guess statistical subtotals are at most $2^{-83.725}$ and $2^{-85.44}$. Add
\[
 Q_{\mathit{id}}\bigl[Q^*(2\eps_{\mathrm{conv}}+\eps_{\mathrm{smp}})
 +(Q_G+Q_X)2^{-256}+\eps_{\mathrm{enc}}\bigr].
\]
At $Q_{\mathit{id}}=Q_G=Q_X=2^{64}$ the statistical totals are both approximately $2^{-51.42}$.
For the one-message variant, Table~\ref{tab:om} gives full statistical ceilings
of $2^{-82.306}$ and $2^{-83.758}$ including the candidate-oracle sampler at $2^{64}$ calls.
All computational terms in~\eqref{eq:bound}, including signatures in setup, remain symbolic.

\para{Robustness, eventual liveness, and key validity.} With $m$ received rows and $b_e$ errors we require
$2b_e+f+1\le m$ and $2f+1$ agreements. Off-polynomial signers are then attributable
(\isa{off\_polynomial\_is\_corrupt}). Conversely, any $f+1$ colluding validators hold $(s', s)$. Before GST, delayed complaints can leave one honest
validator short of a pool share (so $2f$ honest $\zeta_i$ fail public combination while the adversary combines
with its $f$ shares—prevented for private claims by Mode~E/pads), or delayed headers can leave $< f+1$ qualified
dealers. Progress after GST requires the conditions of Result~\ref{res:rob}.
Enforcing all three bounds in $\mathrm{KeyValid}$ ($\|\zb\|_2 \le B_z$, $\|c_0\|_\infty \le M$,
$\|z_3\|_2 \le B_3$) ensures every valid key decrypts independent ciphertexts except with probability
$2^{-142.5}$ ($n = 100$) and $2^{-177.0}$ ($n = 2000$).

\section{Formal results and QROM analysis}\label{sec:proved}

We separate what Isabelle2026 with CryptHOL~\cite{basin2020crypthol} checks
from what we argue on paper. Table~\ref{tab:status} lists the boundary of each result.

\begin{res}[erasure-free adaptive secrecy with claims and arbitrary boards]\label{res:sec}
In game $\mathrm{G\text{-}ID\text{-}CPA\text{-}C\text{-}ad}$ with up to $f$ adaptive validator corruptions,
recipient openings outside the protected class, and durable \emph{G1}--\emph{G6}, Theorem~\ref{thm:sec}
gives~\eqref{eq:bound} with the stated recipient accounting. Identities can be hashed before setup.
The dense proof permits retention of dealing coins and envelope states.
\rpart{Status.} \isa{C1\_Gaussian\_Dealing} checks the ideal integer posterior, shape bounds,
convolution, reverse-Cholesky split given a factor and joint header comparison. \isa{C1\_Usable} checks exact lazy designation
on that split model. \isa{C1\_Locale\_Discharge} derives GPV and KLSS Hint-RLWE reductions for discrete
Gaussians, with concrete dimension-4096 interpretations under \texttt{gen\_valid} and \texttt{spec\_tail}.
\isa{C1\_Adaptive\_E2E} checks the adaptive Shamir slice, lazy DEM, Mode~E multi-ciphertext
comparison and \isa{theorem\_A1\_adaptive\_secrecy\_e2e} in \isa{c1\_adaptive\_e2e}.
The DKG, Mode~E prefix and core CPA game share adversary state. The core draws its own key
material. Coupling it to the DKG reserve and the seals to actual $z_1$ shares, instantiating
the abstract game with Gaussians and completing FO/AEAD are paper steps
(Appendix~\ref{app:machine}).
\rpart{Assumes.} One-sample RLWE at widths $\sig_0$ and $\sig'_p$ and four-sample RLWE at width $\sig_r = 1$;
decisional NTRU on $\mathrm{TrapGen}$ outputs ($\gamma_T = 1.24$); ML-KEM-768 IND-CCA (for claims); ML-DSA-65
EUF-CMA; one-time AEAD; classical random oracles; width conditions (C1)--(C4) (Appendix~\ref{app:bound});
synchronous key generation, durable records, consistent openings and a lossless
$\mathrm{TrapGen}$ with the specified acceptance rule. Appendix~\ref{app:machine} relates
the algebraic and probabilistic premises to the protocol.
Target recipients remain uncorrupted.
\rpart{Does not cover.} More than $f$ validator corruptions; an unrestricted CCA decryption oracle (claimant
decryption of adversarial ciphertexts is bounded separately in Appendix~\ref{app:lattice}, Proposition~\ref{prop:pdec});
quantum random-oracle queries to $H_{\mathit{id}}$
(Section~\ref{sec:qrom}, Appendix~\ref{app:qrom}) or a verified implementation of the full protocol.
\end{res}

\begin{res}[pool, arbitrary-board Lock, and incarnation invariants]\label{res:pool}
In every reachable state under adaptive corruption of $\le f$ among $n \ge 3f+1$ seats: (i)~on an agreed BFT
log (\isa{C1\_Pool}), every pool has an uncorrupted qualified dealer, honest shares on a pool target one decided
identity and one echoed $w$, and two challenges differing by a unit never occur; (ii)~on \emph{any} inconsistent
or reverting board (\isa{C1\_Usable}), pre-$\omega$ quorum guard \emph{G6} ($n - f$ matching
$\mathrm{Lock}(\pi, u, \mathit{req}, \mathsf a, d_{\mathrm{rec}}(\pi), \mathit{id})$ messages binding the full identity
$\mathit{id}$, including $X$ in outcome mode) permits at most one such certificate per pool, per $u<Q$
and per $(\mathit{req},\mathsf a)$. For a height this binds at most one identity per attempt $(h,\mathsf a)$.
No attempt or its unique pad crosses two pools. At most $Q$ pools ever emit
an honest $\omega_i$. (iii)~In a monotone approval history under \emph{Rule~1},
even if a claimant extracts honest shares for $(\mathit{gate}, k)$ without visible completion,
$(\mathit{gate}, k)$ remains permanently bound to that claim and every later approved claim receives $k' > k$.
\rpart{Status.} Machine-checked (\isa{honest\_dealer\_in\_every\_pool}, \isa{unique\_w},
\isa{two\_releases\_unreachable} in \isa{C1\_Pool}; \isa{lock\_quorum\_unique},
\isa{lock\_quorum\_unique\_syndrome}, \isa{no\_pad\_on\_two\_pools}, \isa{arbitrary\_board\_budget\_bound},
\isa{approve\_time\_incarnation\_exclusive} in \isa{C1\_Usable}, with non-vacuous instances at $(4, 1)$,
$(100, 33)$, and $(2000, 666)$).
\rpart{Assumes.} $n \ge 3f+1$, $|C| \le f$, lock and echo quorums of size $n - f$, collision-free echo digest,
durable per-seat records, dealing consistency for syndrome agreement and monotone approvals for (iii).
\rpart{Does not cover.} Two attempts for one height locked to different digests on a
forked external board before finality. Preserving $X$ across retries requires external finality.
The result also leaves open which of two concurrent valid claims for one $(\mathit{gate}, k)$ wins if an external
board's finalized slot reverts. Composition with the cryptographic reductions is separate.
\end{res}

\begin{res}[dealing proof soundness for every schedule]\label{res:deal}
Except with probability $Q_O^2 2^{-255} + Q_O(\binom{n-1}{f+2}(L/q)^{t_1} + 2^{-192} + q^{-4}) \le Q_O^2
2^{-255} + Q_O(2^{-191} + q^{-4})$ over $Q_O$ classical random-oracle queries: for every dealing header accepted
by at least $f+1$ honest validators under any delivery schedule, all honest acceptors hold evaluations of one
degree-$\le f$ polynomial fixed by $(\mathit{rt}, g)$ before $R$ is drawn, whose secret has Euclidean norm at
most $11.05$ (blocks of dimension $2d$) and $12.46$ ($p_3$) times the nominal individual scale $\sig\sqrt N$.
\rpart{Status.} \isa{C1\_Dealing\_Soundness} proves the masked subset and projection bounds,
schedule-independent polynomial implication and detection estimates of Theorem~\ref{thm:A}
and Lemmas B, R and D. The random-oracle history and protocol composition are on paper.
\rpart{Assumes.} Classical random oracles, $t_1$ as in Section~\ref{sec:scheme}, and
$q\ge40$ times the proved norm bound. The ratio $q$ to that norm exceeds $2^{13.9}$.
\rpart{Does not cover.} Dealings accepted by $\le f$ honest validators (which cannot form a certificate);
explicit QROM BCS constants (Section~\ref{sec:qrom}).
\end{res}

\begin{res}[schedule, board, and claimant attack algebra]\label{res:attacks}
(i)~The known-mask and double-release identities require the corresponding response values and
invertible $c_0$ or $c_0-c'_0$, respectively.
(ii)~Without \emph{G6} on a forked board at $f \ge 2$, two honest $\omega_i$ for $\mathit{id}_1 \ne \mathit{id}_2$
on one pool reveal $p_3 = (w_1 - w_2)(h_1 - h_2)^{-1}$ and $w_{01}$. (iii)~Without \emph{Rule~1}, $2f$ valid pads
and $1$ bad pad let a corrupt claimant holding $1$ seat reconstruct $\zb$ while leaving incarnation $k$
unadvanced. (iv)~Per-validator $Q$-counters allow $(n - f)Q$ released pools.
\rpart{Status.} The response identities are checked in \isa{C1\_Algebra}
(\isa{known\_pool\_gives\_trapdoor}, \isa{two\_releases\_give\_trapdoor}). The schedule arguments
are on paper with illustrative script runs.
\rpart{Assumes.} The relevant unit conditions, including invertibility of $h_1-h_2$ in (ii).
The $d/q$ bound for a uniform ring element need not apply to a decomposed challenge.
\rpart{Does not cover.} Key recovery from the two syndromes in (ii).
\end{res}

\begin{res}[robust release, accountability, liveness, and consistency]\label{res:rob}
(i)~Given delivery, $2f+1$ honest agreements and the decoder radius, a fixed release transcript
determines one protocol output outside signature, dealing, decoder and honest-norm failures.
Off-polynomial shares are attributable, publicly in Mode~E after the claimant discloses the seed.
(ii)~After GST, progress requires finality, inclusion, sufficient rounds, available pools, claimant
participation where applicable and enough remaining assignments. (iii)~For two valid keys and one
ciphertext the probability of distinct non-rejecting plaintexts is at most
$\binom{Q_G+2}{2}2^{-512}+2^{-4377}$.
\rpart{Status.} \isa{C1\_Quorum} and \isa{C1\_Decoder\_Prob} prove agreement and decoder bounds.
\isa{C1\_Ntt\_And\_Gao} proves NTT and Gao equivalences. \isa{C1\_Multipool\_And\_Bounds} proves
the conditional FO consistency game, P-dec comparison and decryption-bound arithmetic.
Theorems~\ref{thm:rob}, \ref{thm:K1} and~\ref{thm:R} give the protocol arguments.
\rpart{Assumes.} $|C|\le f$, synchronous setup, Result~\ref{res:deal}, qualified shares held by
honest seats and random-oracle expansion as in Theorem~\ref{thm:K1}.
\rpart{Does not cover.} Simultaneous release before GST; agreement on acceptance across distinct unrecorded valid
keys (solved for public heights by reading the canonical on-chain key); key rotation once $Q$ assignments are
spent.
\end{res}

\begin{res}[affine share maps, one-message release and multi-pool parity]\label{res:struct}
(i)~Over any prime field $\mathbb{F}$, any public map $G : \mathbb{F}^m \to \mathbb{F}^k$ carrying evaluations
of degree-$\le f$ polynomials ($f \ge 1$) at $n \ge f+2$ distinct nonzero points to evaluations of degree-$\le f$
polynomials is affine. (ii)~For single-syndrome 1-message release ($w^{01} = p_0 + a p_1$ public at dealing), any
simulator satisfying Proposition~\ref{prop:barrier}'s uniform-input, point-mass and joint
$\delta$-closeness hypotheses with $L>1$ and average extraction success $\epsilon$ on $L$
pre-queried identities yields a short nonzero kernel vector of $[1 \mid a \mid b - \beta]$ with probability
at least $(L\epsilon-1)/(L-1)-\delta-\Delta_L$, where
$\Delta_L=L^2(p_{\max,q}+(2\beta-1)/q)^d\le L^2((3\beta-1)/q)^d$. (iii)~Replacing $w^{01}$ by an 8-column narrow
nonce matrix + 1 wide pair with a 5-uniform-column gadget trapdoor and dual $(u, c_0)$ spectral caps achieves
a conditional one-message reduction on an agreed log (\emph{Theorem~OM}) with Hint-RLWE budget $Q$ (via regularity
$\eta_{2^{-192}}(\Lambda^\perp(a)) \le 2^{34.112}$ at $q \approx 2^{61}$, $2^{35.11}$ at $q \approx 2^{63}$, and
$2^{36.104}$ at $q \approx 2^{65}$)
and explicit per-pool guess loss $(Q_{\mathrm{cand}} + Q)$. (iv)~Any signed-permutation or monomial multi-pool extraction
preserves mod-2 coefficient-sum parity $o_r(1) \equiv \sum_j x_j(1) \pmod 2$, leaking $s(1) \bmod 2$ across two
releases of opposite challenge parity; restricting to even-sum challenges and the index-2 sublattice
$\mathfrak{p} = (2, X - 1)$ with a simplex parity design removes the leak (\emph{Proposition~PAR},
\emph{Lemma~EXT}).
\rpart{Status.} \isa{C1\_Quorum} proves (i). For (ii), \isa{C1\_Dealing\_Soundness} checks the
pre-query probability bound and \isa{C1\_Algebra} the two-opening identity.
For (iii), \isa{C1\_One\_Message} checks adaptive CSR, REG counting, the five-column unit shift,
two-stage steering and unsteering comparisons, Lemma~X at $r=1$ and the conditional hybrid sum.
For (iv), \isa{C1\_Algebra} checks parity and \isa{C1\_Multipool\_And\_Bounds} the ideal identity,
signed repair, derivative parity, a conditional coset comparison and the full Rayleigh tail for $1\le k\le8$.
\rpart{Assumes.} Static public release on an agreed log, fixed candidate budgets, RLWE/MLWE/NTRU
and the game premises of Theorem~\ref{thm:om} for (iii). For (iv) the honest set must be fixed before
the coin, with \emph{E1} erasure under adaptive corruption, and satisfy Lemma~\ref{lem:ext}.
\rpart{Scope.} Concrete OM pool and unsteering games, the full 2-adic image and coset-convolution
specialization require the paper arguments. The split lemma alone does not lift OM to adaptive private release.
\end{res}

\para{Models and code.} \isa{C1\_Profile\_Certificates} is checked in Isabelle2026 using interval/code
evaluation (\texttt{HOL-Decision\_Procs.Approximation} and \texttt{Pratt\_Certificate}).
Table~\ref{tab:status} distinguishes profile expressions from the protocol claims.
The Rust prototype implements dense dealing, indexed envelopes, durable locks, recovery,
Mode~E and operations for OM, multi-pool extraction and cohorts. The variant routines rely on their
caller for authorization, qualification, certification and one-use state. \isa{Conf\_C1} exports executable
models for differential tests of selected board transitions, 61/62-bit NTT and decoder outputs and
192-bit CDT thresholds. The CDT export calls
\isa{C1\_Profile\_Certificates.narrow\_cdt\_cdf} directly. Both implementations
use an integer seed for the four Newton steps. In the decoder tests Rust supplies the combination coefficients.
The independent schoolbook comparison uses degree 256, and the degree-4096 product
uses the model NTT. The transition tests supply decisions and select approval and
completion events. The exported certificate predicate restates the degree and
agreement tests. These comparisons and the mutation tests cover selected observables
and inputs. They do not establish equality of complete Rust and Isabelle states.

\subsection{Quantum random-oracle analysis}\label{sec:qrom}

\para{Why symmetric and FO steps survive in the QROM while NTRU identity hashing remains open.} When an adversary
queries every hash function in quantum superposition (query count $q_q$, depth $d_q \le q_q$, classical
challenger and network), oracle steps that program high-entropy unqueried points—FO seed/coin expansion, salted
Merkle leaves, honest dealing simulation, and the indexed \emph{E2}--\emph{E4} ratchet, key commitments, and
DEM—reduce cleanly via windowed semi-classical one-way-to-hiding (Lemma~\ref{lem:qrom-w} in
Appendix~\ref{app:qrom}, building on Ambainis, Hamburg and Unruh~\cite{ambainis2019semiclassical}) and tight
adaptive reprogramming~\cite{grilo2021tight}; in particular, binding $(\ell, j, i)$ and $\mathrm{ctx}$ into every
symmetric hash call eliminates multi-target union loss over $(3N_e + N_{\mathrm{ch}})$ envelope/ratchet states
and yields $2^{-61}\sqrt{1+2^{-64}}\approx2^{-61.0}$ at $q_q=d_q=2^{64}$ (Proposition~\ref{prop:qrom}). Classical IBE
reductions that program $H_{\mathit{id}}$ with trapdoored keys rely either on partitioning/guessing
$\mathit{id}^*$ (incurring Zhandry's semi-constant $Q_{\mathit{id}}^4$ quantum loss~\cite{zhandry2012secure}) or
on the all-trapdoor lossy-MPK template of Katsumata, Yamada and Yamakawa~\cite{katsumata2018tighter}, which
requires trapdoored identity blocks to be \emph{statistically} close to uniform. Because $\mathrm{TrapGen}$
outputs are NTRU public keys—close to uniform only \emph{computationally} under decisional NTRU—replacing
$U^{\mathcal{X}}$ by $\mathrm{TrapGen}^{\mathcal{X}}$ across quantum queries incurs Zhandry's small-range bound
$\sqrt{216 Q_{\mathit{id}}^3 \Adv^{\mathrm{NTRU}}}$~\cite{zhandry2012construct}, and isolating $\mathit{id}^*$
to remove its trapdoor for the 4-sample RLWE challenge incurs
$2\sqrt{(Q + \tfrac{32}{3} Q_{\mathit{id}}^4)\Adv_B}$~\cite{zhandry2012secure}. Table~\ref{tab:qrom}
gives the step bounds from Appendix~\ref{app:qrom} at $q_q=d_q=2^{64}$. The usable
identity-query budget depends on both computational advantages. A tight QROM threshold-IBE proof remains open.

\begin{table*}[t]
\caption{Classical ROM vs.\ QROM bounds for the random-oracle steps of Result~\ref{res:sec}
(derived in Appendix~\ref{app:qrom}, Lemma~\ref{lem:qrom-w} and Proposition~\ref{prop:qrom}), evaluated at query
count and depth $q_q = d_q = 2^{64}$ ($P\text{-R4096}$).}\label{tab:qrom}
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\RR}p{3.9cm}>{\RR}p{3.3cm}>{\RR}X@{}}
\toprule
Proof step & Classical ROM & QROM bound and status \\
\midrule
Public seeds $a, t$ & $0$ & $0$ (fixed point before run; exact) \\
\emph{Hyb3}: $H_{\mathit{id}}$ to $\mathrm{TrapGen}$ & $Q_{\mathit{id}}\,\Adv^{\mathrm{NTRU}}$ &
$\sqrt{216 Q_{\mathit{id}}^3 \Adv^{\mathrm{NTRU}}}$~\cite{zhandry2012construct} (non-trivial for $Q_{\mathit{id}} \ll (\Adv^{\mathrm{NTRU}})^{-1/3}$) \\
\emph{Hyb6/7}: isolate $\mathit{id}^*$ & factor $Q_{\mathit{id}}$ &
$2\sqrt{(Q + \tfrac{32}{3}Q_{\mathit{id}}^4)\Adv_B}$~\cite{zhandry2012secure} (below one if $4(Q+\tfrac{32}{3}Q_{\mathit{id}}^4)\Adv_B<1$) \\
\emph{Hyb8}: FO and coin expansion & $(Q_G + Q_X)\,2^{-256}$ &
$2\sqrt{(d_q + 1)\bigl(\Adv^{\mathrm{RLWE}}_{\sig_r,4} + 8q_q 2^{-256}\bigr)}$ per bit~\cite{ambainis2019semiclassical} \\
Honest dealing $H_R$ programming & in $N_h \eps_L$ &
$\tfrac{3}{2} N_h \sqrt{Q_O 2^{-256}}\approx2^{-52.35}$~\cite{grilo2021tight} ($\approx2^{-54.03}$ at $n = 2000$) \\
Dealing consistency $\eps_{\mathrm{cons}}$ & $Q_O^2 2^{-255} + Q_O 2^{-192}$ &
$O(Q_O^2 2^{-192} + Q_O^3 2^{-256}) \approx O(2^{-64})$ via BCS~\cite{chiesa2019postquantum}; explicit RBR state open \\
Adaptive DEM \& ratchet (\emph{E2--E4}) & $3 N_e Q_H 2^{-256}\approx2^{-141.7}$ &
$\approx 2^{-61.0}$ by Lemma~\ref{lem:qrom-w} ($4\sqrt{q_q(d_q+1)}\,2^{-128}$ per bit, indexed inputs) \\
Mode~E ML-KEM-768 claim ciphertexts & $\Adv^{\mathrm{IND\text{-}CCA}}_{\mathrm{ML\text{-}KEM}}$ &
Conditional QROM FO$^{\not\perp}_m$ bound~\cite{bindel2019tighter} ($\approx 2^{-33.8}$ failure term at $q_q=d_q=q_{\mathrm{dec}}=2^{64}$ under K-PKE injectivity) \\
\bottomrule
\end{tabularx}
\end{table*}

\section{Measured cost, one-message variant, and related work}\label{sec:cost}

\subsection{Measured and computed protocol cost}\label{sec:cost-measured}

\begin{table}[t]
\caption{Baseline traffic and CPU costs. Timings are from revision \texttt{86cdc8e}, including the
100-validator execution and reserved-core runs. The 2,000-seat verification time scales 96 dealings.
The packed traffic model gives base pool sizes followed by the
total with \emph{E3}--\emph{E4} per-receiver key commitments ($32n$\,B/header, $+16$\,B/ciphertext).}\label{tab:cost}
\centering\scriptsize\setlength{\tabcolsep}{2.5pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrr@{}}
\toprule
Quantity & $n = 100$ & $n = 2000$ \\
\midrule
master public key & 31,296\,B & 31,808\,B \\
ciphertext, key part (KEM) & 74,400\,B & 77,472\,B \\
Mode~E private claim ($\mathit{ek}_R$ + header) & 1,256\,B & 1,256\,B \\
\midrule
pool: header (base / with \emph{E4} $K^{\rm com}$) & 12,863 / 16,063\,B & 267,791 / 331,791\,B \\
pool: ciphertext (base / with \emph{E3} DEM) & 100,168 / 100,184\,B & 102,336 / 102,352\,B \\
\textbf{pool: received / seat (base / \emph{E3--E4})} & \textbf{7.22 / 7.43\,MiB} & \textbf{470.5 / 551.9\,MiB} \\
pool: one dealing, dealer CPU & 0.121\,s & 1.82\,s \\
pool: verify all dealings, 1 core & 0.172\,s & 5.0\,s \\
\midrule
extraction: sent per validator ($\omega$, echo, $\zeta$) & 104,041\,B & 105,577\,B \\
extraction: $\omega + \zeta$ received per validator & 9.60\,MiB & 194.8\,MiB \\
extraction: echoes received per validator & 0.33\,MiB & 6.54\,MiB \\
key recorded on chain (\texttt{Tx::Done}) & 48,717\,B & 49,741\,B \\
\bottomrule
\end{tabularx}
\end{table}

Table~\ref{tab:cost} reports the wire and CPU costs across both profiles (full breakdowns in
Appendices~\ref{app:sizes}--\ref{app:times}). In each pool session a validator receives $2f+1$ headers and
ciphertexts ($67$ at $n = 100$; $1{,}333$ at $n = 2000$). Each ciphertext carries three packed ring shares
(93,696\,B at 61 bits; 95,232\,B at 62 bits) plus blinding and mask shares and is nearly independent of $n$.
Relative to the full 384-polynomial model, masked combinations with \emph{E3--E4} reduce headers
from 202,574 to 16,063\,B ($12.6\times$) at $n=100$ and from 3,973,454 to
331,791\,B ($12.0\times$) at $n=2000$. Reception per pool falls from 19.36 to 7.43\,MiB
and from 5.06\,GiB to 551.9\,MiB respectively. Relative to the masked base, \emph{E3--E4}
add $(2f+1)(32n+16)$ bytes per pool, or 0.21 and 81.4\,MiB. On one 4.0\,GHz core,
verifying all 67 dealings of an $n = 100$ pool takes 0.172\,s (0.062\,s elapsed on 3 cores), and
scaling 96 verifications to 1,333 at 3.76\,ms each gives 5.0\,s. Post-decision extraction sends three signed messages
($34{,}691 + 3{,}427 + 65{,}923 = 104{,}041$\,B at $n = 100$; $35{,}203 + 3{,}427 + 66{,}947 = 105{,}577$\,B at
$n = 2000$), certifying $w$ in 8.3\,ms and combining $\zb$ in 20.6\,ms at $n = 100$.

\para{Sortition cohorts at $n=2000$ and $10{,}000$.} Under dense
dealing ($2f + 1$ dealers, $q_{\mathrm{qual}} \ge f + 1$), per-seat pool bandwidth ($470.5$\,MiB at $n = 2000$)
grows linearly in $n$. Because Lemma~X requires only $r = 1$ uncorrupted honest qualified dealer,
\isa{C1\_Sortition\_Cohort} checks the probability bounds for two cohort regimes implemented in \texttt{pqtr-c1}
and an adaptive-exhaustion result
(\isa{public\_non\_erasing\_cohort\_adaptive\_exhaustion}). A public cohort of size at most $f$
can be entirely covered by the corruption budget. This is a set-containment statement.
The following probability bounds are per draw in \isa{C1\_Sortition\_Cohort}.
\begin{itemize}
\item \emph{Static pre-beacon asynchronous cohorts.} Using the hypergeometric MGF bound of Chv\'atal~\cite{chvatal1979tail}
  (\isa{hypergeom\_mgf\_le\_binomial\_mgf}, \isa{universal\_async\_cohort\_128bit}), a universal $O(1)$ cohort
  ($c=1{,}501,q_{\mathrm{qual}}=751$) has probability at most $2^{-128}$ of a corrupt majority or insufficient honest
  count when $n\ge1501$, $n\ge3f+1$ and the cohort is sampled uniformly against a fixed corrupt set.
  Delivery and qualification remain necessary. Exact finite-population bounds give $(811,406)$ at $n=2000$
  (\isa{async\_cohort\_n2000\_811\_128bit}, \isa{cohort\_async\_n2000\_811\_anisotropic\_r1}: $286.27 /
  335.78$\,MiB received/seat, $3.650$\,s scaled single-core verification) and $(1{,}255,628)$ at $n=10{,}000$
  (\isa{async\_cohort\_n10000\_1255\_128bit}, keeping malicious dealers $\le 627 \le 666$ inside the same 62-bit
  prime, $5.31\times$ smaller than dense).
\item \emph{Anonymous rank-prefix sortition cuts ($f$-adaptive with \emph{E1}--\emph{E2} erasure).} Behind a
  verifiable committee shuffle~\cite{arlynx2026signing,arlynx2026shuffle} (\texttt{PanZk.Bushel.SparseDealing},
  \lean{rank\_closed\_cut\_128bit\_survivor}), taking a rank-closed cut of $m = 81$ universal dealers
  (\isa{hypergeom\_all\_corrupt\_128bit}, \isa{certified\_cut\_rank\_closed}) or $m = 78$ exact at $n = 2000$
  (\isa{witness\_all\_corrupt\_n2000\_m78}, \isa{cohort\_anon\_cut\_n2000\_m78\_anisotropic\_r1}) slashes $n = 2000$
  per-seat pool downloads by \textbf{$16.5\times$--$17.1\times$} to \textbf{28.59 / 33.54\,MiB} ($m = 81$,
  $0.365$\,s for 81 actual dealings) and \textbf{27.53 / 32.29\,MiB} ($m=78$, scaled $0.351$\,s).
  From a dense $\log_2 B_3\approx52.20$, the caps drop to $49.16$ and $49.10$ respectively.
  Empirical margin checks over 64 encryptions give $+1.68$ and $+1.66$ bits respectively.
  At $n=10{,}000$, $m=81$ uses 411.92 / 436.64\,MiB ($82.3\times$ base reduction).
  Scaling four actual dealings gives 1.277\,s for 81 and 19.778\,s for 1,255.
  On the same processor, per-dealing verification averaged 4.50 and 15.76\,ms at the
  two committee sizes. At $n=2000$ this scales to 5.999\,s for dense verification,
  compared with 5.0\,s on the reserved 4.0\,GHz core of Table~\ref{tab:cost}.
  These packed-model figures assume a hiding shuffle with \emph{E1}--\emph{E2} erasure
  and a cut containing the conditionally uniform honest prefix with a survivor after
  later corruptions. Timings cover selected dealers and exclude shuffle and cut certification.
\end{itemize}

\subsection{Limits of exact linear release, Theorem OM, and multi-pool extraction}\label{sec:variants}

\para{What degree preservation implies.} By Result~\ref{res:struct}(i), a common local map
preserving degree for every input polynomial family over the prime field is affine.
With fixed state $\sig$, the resulting equations have form $M_{\mathit{id}}\sig+c_{\mathit{id}}$.
Unique determination of the state requires full column rank of the stacked matrices.
The theorem gives no such rank guarantee from the number of keys alone and no general byte lower bound.
Our construction provides fresh masks through dealing.

\para{One-message post-decision release (Theorem~OM).} Publishing a \emph{single} syndrome $w^{01} = p_0 + a p_1$
during pool dealing and hashing $x_{\mathit{id}}$ after the decision hits the black-box SIS barrier of
Result~\ref{res:struct}(ii) (\isa{two\_openings\_kernel}). Following Ringtail's nonce-matrix paradigm~\cite{boschini2024ringtail}
and the adaptive Hint-MLWE rerandomization of Hwang et al.~\cite{hwang2026proving}, Appendix~\ref{app:om}
replaces $p_3$ by $\bar d = 8$ narrow pairs $P \in R^{2 \times 8}$ alongside one wide pair $p \in R^2$,
certifying $W = [w_0 \mid W_1] = [1 \mid a][p \mid P] \in \Rq^{1+8}$ before the decision. Two geometric insights
enter the conditional reduction.
\begin{itemize}
\item \emph{Sharing one Hint-RLWE base mask across $Q_{\mathrm{cand}}$ hash candidates via regularity (\emph{Lemma~CSR},
  \emph{Lemma~REG}).} A naive simulator prepares one Hint-RLWE hint per random-oracle query $( \pi, \mathit{id} )$,
  inflating mask width by $\sqrt{Q_{\mathrm{cand}}/Q}$ ($2^{14}$ at $n=100$, $2^{17}$ at $n=2000$). Instead, when the hash counter redraws \emph{both} short
  $u \in R^8$ and the identity pair $(x', x_{\mathit{id}}) \in R^2$ until both $\|u\|$-spectral ($0.95$ pass rate)
  and $\max_\zeta |c_0(\zeta)|^2 \le \tau d V$ ($\tau = 8$, $0.503$ pass rate; $0.478$ combined) caps hold, every
  candidate of pool $\pi$ can share \emph{one} identity hint $z_\pi = (s', s) + y_\pi$ via $m = c_0 y_\pi + f$:
  because at most one candidate per pool is ever opened, unopened commitments $[1 \mid a]f$ are statistically
  uniform and independent of $y_\pi$ once $\sqrt{\Sigma_f}$ exceeds the kernel smoothing parameter
  $\eta_{\eps'}(\Lambda^\perp(a))$. Counting dual vectors by NTT zero sets (\emph{Lemma~REG}) proves
  $\eta_{2^{-192}}(\Lambda^\perp(a)) \le 2^{34.112}$ at $q \approx 2^{61}$, $2^{35.11}$ at $q \approx 2^{63}$, and
  $2^{36.104}$ at $q \approx 2^{65}$ (except with probability $\le 2^{-200}$ over $a$), costing only $+1.52$ bits
  of mask at $n = 100$ ($q \approx 2^{63}$; $+2.81$ bits and $q \approx 2^{65}$ at $n = 2000$).
\item \emph{Five uniform gadget-trapdoor columns and the Ringtail guess factor.} Planting an approximate MP12
  gadget trapdoor~\cite{micciancio2012trapdoors,chen2019approximate} $[ \bar A \mid G_l - \bar A T ]$ in $W_1$
  requires an invertible column in $\bar A$ to reduce $\bar A T$ to RLWE. Because pre-committed wide noise $w_0$
  still forces a per-pool guess of the opened query $j^* \in \{0, \dots, J_\pi\}$—giving factor
  $\sum_\pi (J_\pi + 1) \le Q_{\mathrm{cand}} + Q$ on the narrow-MLWE and trapdoor-RLWE terms (sharpening Ringtail's
  $Q \cdot Q_u$ and avoiding a $Q_u^2$ loss on Ringtail's sub-hybrid $\text{s,14}$ via statistical regularity)—a
  2-column $\bar A$ fails with $(Q_{\mathrm{cand}} + Q) d/q \approx 2^{15}$ (vacuous), whereas 5 uniform columns ($5 + 3 = 8$
  narrow pairs, base $2^{11}$) give unit-failure loss $(Q_{\mathrm{cand}}+Q)(d/q)^4\approx 2^{-140}$.
\end{itemize}
The $n=100$ one-message implementation uses $q=2^{63}-278527$ and $t_1=7$.
Compact traffic is 35,565\,B sent and 3.36\,MiB received from 99 peers. The public frame is
35,719\,B with a 64-byte identity. The Mode~E frame is 36,878\,B with a 67-byte identity.
In the 29 December 2026 run with the $16.5\sig_b$ candidate cutoff, one thread
on a shared AMD Ryzen AI 9 HX PRO 370 took 2542.55\,ms to prove one dealing
and 48.78\,ms to receive it.\footnote{An earlier run with the previous candidate
cutoff gave 2.51\,s and 72.0\,ms, respectively. The runs on the shared processor
do not isolate the effect of the cutoff.}
Public and sealed shares took 3.509 and 9.963\,ms, respectively, the latter
including 67 lock checks. Counter search averaged 232.76\,ms and 1.60 draws.
The 20 identities are too few to test the design estimate of 2.1 draws.
Combination took 45.37\,ms and encryption/decryption 3.13 / 6.78\,ms.
Offline dealing costs 39.74\,MiB (39.95\,MiB with commitments) plus 923,621\,B
for the amortized poster certificate. Poster construction took 117.10\,ms and
verification 10.652\,ms. Both construction and combination used 83 shares with
16 off-polynomial. The measurements exclude agreement and one-use enforcement.

\para{Multi-pool monomial extraction and the mod-2 parity invariant.} To amortize pool dealing across $k$ outputs
from one $q_{\mathrm{qual}}$-dealer session, one can mix qualified shares by public-coin monomials
$o_r = \sum_j X^{e_{r,j}} x_j$. This operation preserves coefficient-sum parity (\emph{Proposition~PAR},
\isa{multipool\_two\_releases\_parity\_leak}):
evaluating at $X = 1$, every signed permutation, monomial $X^e$, or Galois automorphism $X \mapsto X^g$ preserves
coefficient-sum parity, forcing $o_r(1) \equiv \sum_j x_j(1) \pmod 2$ identically across all $k$ pools of a
session. Across two extracted keys from one session whose challenges have opposite parity
$c_0(1) \not\equiv c'_0(1) \pmod 2$, subtracting $z_1(1) - z'_1(1) \equiv s(1)(c_0(1) - c'_0(1)) \pmod 2$ leaks
$s(1) \bmod 2$ (and $s'(1) \bmod 2$) with probability $1$—verified in $4{,}000 / 4{,}000$ runs against $0.489$
for independent pools. Adjusting odd-sum challenges by the signed unit of Lemma~\ref{lem:ext}
removes this parity difference. The $n=100$ operation benchmark gave 1.48\,MiB per pool for
$k=8$ at $q=2^{67}-81919$. One seat extracted all four or eight outputs in 29.57 or 58.89\,ms.
For $k=8$, adjustment took 0.0263\,ms and encryption/decryption 3.66 / 8.44\,ms.
The multi-pool benchmark re-shares one output for release and uses packed online sizes,
while the one-message benchmark samples a scaled aggregate. Under adaptive corruption,
\emph{E1} protects the honest set fixed before the coin. The $h=67$ tail example assumes
participation above the minimum qualification threshold.

\subsection{Related work}\label{sec:related}

\para{Lattice threshold IBE and shared trapdoors.} Lapiha and Prest~\cite{lapiha2025lattice} and Boudgoust et
al.~\cite{boudgoust2026indcca} build concrete static-corruption threshold KEMs from a dealer-distributed NTRU
trapdoor among an agreed active set; we adopt the latter's rank-1 key equation and replace the trusted dealer,
the agreed set, and the static-corruption restriction. Boneh, Laufer and Tas~\cite{boneh2025batch} give an
asymptotic two-round dealer-setup batch IBE. Bendlin, Krehbiel and Peikert~\cite{bendlin2013share} share a GPV
trapdoor~\cite{gentry2007trapdoors} with statistical UC adaptive security at the optimal threshold and 1-message
online sampling from pre-shared residue tables prepared by a trusted dealer or generic MPC.
Our dense result concerns adaptive IND-CPA in the classical random-oracle model, with synchronous
setup and no erasure of dealing randomness. The separate one-message bound assumes static corruptions
and an agreed log. Partial trapdoors~\cite{albrecht2025partial}, TFHE-based
batched IBE~\cite{cheng2026adaptively}, and 3-party semi-honest MPC Falcon~\cite{garg2026thresholdizing} avoid
per-key pools only under trusted setup and superpolynomial moduli or semi-honest assumptions.

\para{Comparison with per-outcome KEMs and Construction~S.} Within this suite, consensus release
timing follows~\cite{arlynx2026when}. Dealer-free threshold ML-KEM and linear Module-LWE slot keys~\cite{arlynx2026keygen}
achieve 1.1--3.4\,kB ciphertexts and $\sim 1$\,kB release shares when outcomes are enumerable before encryption.
Silent threshold schedules and common-matrix Module-LWE (\emph{Construction~S} in~\cite{arlynx2026ceremony}; see
also~\cite{champion2026silent,xuan2026listen,garg2024threshold,hallandersen2025silent}) eliminate interactive
setup altogether: in Construction~S ($n = 128$), each validator registers 8.0--8.6\,kB one-time column pairs
(plus 13.2--14.3\,kB amortized Ligero key proof), public ciphertexts are 2.61\,kB (4-byte ramp wraps) or 3.54\,kB
(10-byte adaptive-ROM wraps), and release is a single 640\,B short vector per block hash verifiable standalone
against the member's registered pair without revealing other shares. Where senders can fetch an $O(n)$
per-index member directory and reserve a board index before deposits, Construction~S is
substantially lighter than dealt Gaussian pools. Our lattice threshold IBE serves the strict $O(1)$-key,
unindexed-identity regime. Senders hold a constant number of elements for the epoch
(31,296 / 31,808\,B, or $31.3\text{--}31.8\text{ kB}$), with no advance registration of identities.

\section{Limitations, reproducibility, and disclosure}\label{sec:limits}

\para{Scope and operational limits.} Collusion resistance matches the degree-$f$ Shamir threshold: any $f+1$
validators hold $(s', s)$ and can extract keys offline, below the $2f+1$ BFT quorum. Against quantum queries to
$H_{\mathit{id}}$, generic reductions incur Zhandry's $Q_{\mathit{id}}^4$ loss (Section~\ref{sec:qrom}). Each epoch
master key supports $Q$ pool assignments ($2^{36}$ at $n = 100$, $\approx 2{,}178$ years at $1$/s; $2^{30}$ at
$n=2000$, approximately 34 years), after which key rotation requires a fresh epoch DKG.
These are assignment ceilings. Operational capacity also depends on storage and history encoding.
The baseline benchmark runs 100 validators. Larger-committee costs combine packed formulas,
measured operations and explicitly scaled totals. The cohort measurements concern selected dealers.
Table~\ref{tab:hard} reports classical estimates only. Its models use unstructured
RLWE/MSIS and Gaussian NTRU, whereas $\mathrm{TrapGen}$ conditions on acceptance.
The quasi-polynomial quantum algorithms announced in 2026 for short-secret Ring-LWE
and Module-LWE over power-of-two cyclotomics~\cite{anthropic2026galactic,kim2026quasi}
cover the ring and rank used here. The published assessment~\cite{cirg2026assessment}
concerns degree-256 modules of ranks two to four (ML-KEM-512 and ML-DSA-44).
It gives no concrete quantum estimate for rank one at degree 4096.
We make no quantum-hardness claim for these parameters.
The Rust crate is a research prototype without constant-time hardening.

\para{Acknowledgments.} We thank the anonymous Hexagon referee for insightful and constructive feedback that
materially strengthened the adaptive-identity analysis and presentation of this paper.

\para{Reproducibility and AI disclosure.} The companion materials include the Isabelle theories in
Table~\ref{tab:status}, the Rust implementation and differential tests, cohort evidence and the
statistical scripts \texttt{bound\_terms.py}, \texttt{params.py} and \texttt{numbers.py} with saved outputs.
Under the IACR Policy on the
Use of Artificial Intelligence Tools, this article is designated \textbf{Predominantly AI-generated work}: AI
systems (Anthropic Claude, Google Gemini, and OpenAI Codex) executed technical derivations, Isabelle/CryptHOL
mechanizations, Rust implementations, independent reviews, and manuscript drafting under Ember Arlynx's problem
formulation, architectural direction, and critique. Ember Arlynx accepts full responsibility for all content.
The accompanying software is an unaudited research prototype.

{\footnotesize
\bibliographystyle{abbrvunsrt}
\bibliography{refs}
}

\appendix
\section{Full statements and proofs}\label{app:statements}

This appendix states the formal security games, conditions, paper proofs, and machine-checked Isabelle/CryptHOL
theorems of session \isa{C1\_Release} (including \isa{C1\_Usable} and \isa{C1\_Known\_Identity}). The two parameter profiles are
$P\text{-R4096}$ for $(n, f) = (100, 33)$ and $P\text{-R4096-N2000}$ for $(2000, 666)$
(Appendix~\ref{app:params}), alongside small-committee profiles $P\text{-R4096-N4}$ ($n = 4, f = 1$) and
$P\text{-R4096-N7}$ ($n = 7, f = 2$).

\subsection{The adaptive game with claims and arbitrary boards}\label{app:game}

Game $\mathrm{G\text{-}ID\text{-}CPA\text{-}C\text{-}ad}$ is parameterized by $n \ge 3f+1$, sharing degree $f$,
lock and echo quorum $n - f$, release budget $Q$, and random-oracle budgets $Q_{\mathit{id}} \ge 1$ (distinct
identities evaluated under $H_{\mathit{id}}$ by the adversary, honest validators, and the challenger), $Q_G$ (to
$G_{\mathrm{fo}}$), $Q_X$ (to coin expansion), $Q_H$ (to DEM and ratchet hashes),
and $Q_O$ (to Merkle, digest, dealing-challenge, and decoder-seed hashes).
\begin{enumerate}
\item \emph{Setup and seeds.} Each validator $i \in [n]$ holds an ML-DSA-65 signing key in the roster and a
  pairwise symmetric root $K^{(0)}_{i \to j}$ with every peer $j$. The epoch seed $\rho = H(\text{chain},
  \text{epoch}, \text{roster})$ fixes $a = H_a(\rho)$ and $t = H_t(\rho)$ before any message.
\item \emph{Identities and random oracles.} A request and the outcome supplied by
  the local view determine the identity. Use $(\text{chain}, \text{epoch}, h, X)$ with a 32-byte application outcome digest $X$ on the BFT
  log or a 32-byte block or outcome digest supplied by the external board, or
  $(\text{chain}, \text{epoch}, h)$ without any digest in slot mode
  (\texttt{Config::slot\_bound}), and $(\text{claim}, \text{chain}, \text{epoch}, \mathit{gate}, k)$ for a
  claim. The adversary queries every random oracle, $H_{\mathit{id}}$ among them, from the start of the game,
  and no step restricts when it chooses an identity: the identities it has released, and $\mathit{id}^*$, may
  be fixed and hashed before key generation and before the pool that serves them is dealt, and corrupt dealers
  may deal with those values of $H_{\mathit{id}}$ in view.
\item \emph{Adaptive validator corruption.} Honest dealers draw per-session dealing randomness independently
  across sessions (never from a shared un-erased deterministic master PRG seed). At any point while $|C| < f$,
  the adversary may call $\mathrm{Corrupt}(i)$, adding $i$ to $C$, receiving \emph{every} value validator $i$
  holds, including every retained per-session dealing
  vector $(x_j, y_j)$, every degree-$f$ sharing polynomial coefficient, mask polynomial $\mu_c(X)$, Merkle leaf
  salt, one-time envelope key $k_{\ell, j, i}$ and ratchet state $K^{(\ell)}_{j \to i}$, inverse-CDT sampler
  coins, long-term share $(\sh{s'}{i}, \sh{s}{i})$, and pool shares—and controlling $i$ thereafter.
\item \emph{Key generation and pool sessions.} The adversary schedules all 4-round sessions of
  Section~\ref{sec:scheme}. Key generation qualifies $\mathrm{Qual}_{\mathrm{dkg}}$ ($|\mathrm{Qual}_{\mathrm{dkg}}|
  \ge n - f$). Under \emph{G4}, honest validators use the shared closed record on the BFT log or require
  $n-f$ matching \texttt{RecordEcho} signatures in \texttt{external\_board} mode before publishing
  $\mathit{vk}_i$. Pool $\pi$ (committee of $2f+1$) requires $\ge f+1$ qualified dealers (\emph{G1}).
\item \emph{Requests, external boards, and claims.} On the committee's own BFT log, $\mathrm{Decide}(h, X)$
  decides at most one digest per height. On an arbitrary external board, the adversary may feed each honest
  validator $i$ any sequence of finalized log views (possibly inconsistent across validators or reverting over
  time), subject only to local gate-witness verification and guards \emph{G1}--\emph{G6} (with pre-syndrome
  quorum lock $\mathrm{Lock}(\pi, u, \mathit{req}, \mathsf a, d_{\mathrm{rec}}(\pi), \mathit{id})$ binding the full
  identity $\mathit{id}$). The attempt key packs $(\mathit{req},\mathsf a)$, with request $h$ or
  \texttt{RequestKey::Claim(gate\_id, incarnation)}. Attempts start at $\mathsf a=1$ and advance on authorized retries.
  A certificate binds at most one digest per attempt. An external board must preserve
  the outcome across attempts. Validators wait when conflicting views prevent a quorum.
  Under \emph{G5} a validator refuses any tuple contradicting a durable entry and
  keeps the entry. Two conflicting signed Locks from one seat constitute public blame
  evidence (\texttt{Evidence::Lock}). Restarts restore the records before signing resumes.
  For private claims,
  the adversary may call $\mathrm{ClaimHonest}(\mathit{gate}, k)$ (challenger generates a fresh Mode~E key
  $\mathit{ek}_R$ or Mode~P/D pad), $\mathrm{ClaimCorrupt}(\mathit{gate}, k, \text{bytes})$,
  $\mathrm{Approve}(\mathit{claim})$ (advancing $\text{next\_inc}(\mathit{gate}) \leftarrow k + 1$ immediately at
  approval, \emph{Rule~1}), and $\mathrm{CorruptRecipient}(\mathit{claim})$ (returning $\xi_R$ or pad secrets and
  marking $\mathit{claim}$ corrupt). Honest validators follow steps 1--4 of Section~\ref{sec:scheme} and
  Section~\ref{sec:claimant}.
\item \emph{Challenge and restriction.} At a time of its choice the adversary outputs $\mathit{id}^*$ (the
  identity of a height or of a claim) and equal-length $M_0, M_1$, receives $\mathrm{Enc}(b, \mathit{id}^*, M_\beta)$ for $\beta \leftarrow \{0,1\}$,
  continues querying, and outputs $\beta'$ with advantage $\Adv = |\Pr[\beta' = \beta] - \tfrac{1}{2}|$.
  \emph{Restriction.} No public decision, external assignment or public release may name $\mathit{id}^*$
  (in slot mode this excludes the entire height). No approved target claim may be corrupt at the end.
  Honest target claims can be approved and released on either side of the challenge, including retries,
  provided their recipients are never opened. In the online version, designate
  recipients before sealing, disallow their later corruption and restrict target
  claims to that class. In the target-only version, the restriction applies just
  to the eventual target and the claim charge carries the identity-guess factor.
\end{enumerate}

\subsection{Width conditions and the secrecy bound}\label{app:bound}

Let $\bar\eta(m) = \sqrt{\ln(2m(1 + 1/\eps))/\pi}/\sqrt{2\pi}$ bound $\eta_\eps(\mathbb{Z}^m)$ in standard-deviation
units~\cite{micciancio2007worst,gentry2007trapdoors}. For $x \in \{s, p, p'\}$ let $\sig'_x = \sig_x/\sqrt{2.5}$ be the post-proof
fresh Gaussian width (Lemma~\ref{lem:L}), and let $m_h \le n - 2f$ ($34$ at $n = 100$, $667$ at $n = 2000$) be
the uncorrupted key-generation reserve:
\begin{itemize}
\item[(C1)] $\sig'_s, \sig'_p \ge \sqrt{2}\,\bar\eta(2d)$, $\sig'_{p'} \ge \sqrt{2}\,\bar\eta(d)$, and blinding
  width $\sig_y = 2\sqrt{B_R}\,\sig_{\mathrm{deal}}$. Use $B_R=9602,6245$ at $N=8192,4096$
  respectively, or the realized $B_{\mathrm{eff}}$ of Lemma~\ref{lem:R}.
\item[(C2)] $\sig'_{p'} \ge \gamma_T \sqrt{q}\,\bar\eta(2d)$ for $\gamma_T = 1.24$ (Gram--Schmidt cap on
  accepted $\mathrm{TrapGen}$ bases).
\item[(C3)] With $\tilde\sig_p = (\sig_p'^2 - \sig_{p'}'^2)^{1/2}$, $\tilde\sig_p \sig'_{p'}/\sig'_p \ge \bar\eta(d)$.
\item[(C4)] $1/\sig_0^2 = 2\bigl(1/(m_h \sig_s'^2) + B_{\mathrm{hint}}/\tilde\sig_p^2\bigr)$ and
  $\sig_0 \ge \sqrt{2}\,\bar\eta(d)$, where $B_{\mathrm{hint}} = Q d (2M+1)^2(1+\delta)/12$ bounds
  $s_1(\sum_{i=1}^Q M(c_{0,i})^\top M(c_{0,i}))$ except with probability at most $\delta_{\mathrm{hint}} = 2^{-128}$.
\end{itemize}
Both profiles satisfy (C1)--(C4), using $\delta=0.000053145,0.00042521$ respectively,
with $\sig_0\approx3.14683$ against $\sqrt{2}\,\bar\eta(4096)\approx3.14682$.

\para{Identity generator $\mathrm{TrapGen}$.} Repeat independently until acceptance.
\begin{enumerate}
\item Draw $f,g\in R$ independently with i.i.d.\ discrete Gaussian coefficients of
  width $1.17\sqrt{q/(2d)}$. Reject unless $f$ is a unit in $\Rq$.
\item Set $h=g/f$ in $\Rq$. Solve $fG-gF=q$ in $R$ by NTRU completion,
  rejecting on failure. Form $T$ from the rotations of $(g,-f)$ and $(G,-F)$.
\item Accept $(h,T)$ only if $\|T\|_{\rm GS}\le1.24\sqrt q$.
\end{enumerate}
The columns lie in the kernel of $[1\mid h]$. Their determinant has absolute
value $q^d$ by the completion equation, equal to the kernel index by surjectivity.
Thus $T$ spans the full kernel. The decisional assumption concerns $h$ under
this conditional law. Losslessness of the generator is a separate hypothesis.

\begin{athm}[erasure-free adaptive secrecy with claims and arbitrary boards, protocol composition on paper]\label{thm:sec}
Under (C1)--(C4) and the assumptions of Result~\ref{res:sec}, let $P$ be the number of pool sessions,
$N_h \le n + 2P(2f+1)$ the number of honest dealing proof blocks, $N_e \le (n + P(2f+1))n$ the number of
dealings' envelopes from honest dealers, and $Q^*$ a cap on all attempts for the online protected class,
including retries. In Mode~E designate each protected recipient before its first seal,
keep it unopened and include every possible target delivery. Count at most one seal per
seat per such attempt, charging $N_{\mathrm{ct}}=nQ^*$ and $N_r=0$. Use the pad
accounting of \eqref{eq:bound} for Modes P/D. For protection determined only by the
eventual target, use $Q^*$ for target attempts alone and multiply its claim charge by
$Q_{\mathit{id}}$. Then \eqref{eq:bound} holds in
$\mathrm{G\text{-}ID\text{-}CPA\text{-}C\text{-}ad}$ whether identities are hashed
before or after dealing, with
\emph{zero erasure of dealing randomness or envelope ratchets}, where $\eps_{\mathrm{conv}} = \eps/(1-\eps)$,
$\eps_{\mathrm{smp}} = 4\eps + 4\eps^2$, $\eps_{\mathrm{enc}} = 2^{-170.6}$, and
\begin{align*}
\eps_{\mathrm{setup}}^{\mathrm{ad}} ={}& n\,\Adv^{\mathrm{SIG}} + 3 N_e Q_H 2^{-256} + N_h \eps_L \\
 &{}+ n\,\eps_{\mathrm{g}} + P(2f+1)\,\eps'_{\mathrm{g}} + 2(m_h - 1)\,\eps_{\mathrm{conv}} \\
 &{}+ \eps_{\mathrm{cons}} + \eps_{\mathrm{dec}},
\end{align*}
with $\eps_L = n Q_O 2^{-256} + 2^{-128} + 2^{-130} + \eps_{\mathrm{conv}} + \eps_{\mathrm{aniso}} +
\eps_{\mathrm{wrap}}$ ($\eps_{\mathrm{aniso}} \le \eps^2 = 2^{-256}$, $\eps_{\mathrm{wrap}} \le e^{-10^8}$),
sampler distances $\eps_{\mathrm{g}} < 2^{-138.9}$ and $\eps'_{\mathrm{g}} < 2^{-133.09}$ ($<2^{-133.5}$ at
$n=2000$), $\eps_{\mathrm{cons}} = Q_O^2 2^{-255} + Q_O\binom{n-1}{f+2}(L/q)^{t_1}$, and
$\eps_{\mathrm{dec}} = N_{\mathrm{dec}} f q^{-3} + Q_O n 2^{-256}$. (If \emph{E2} ratchet erasure is also assumed,
add $N_{\mathrm{ch}}(Q_H + Q_O)2^{-256}$ for $N_{\mathrm{ch}} \le n^2 P$ ratchet steps, below $2^{-140}$.)
\end{athm}

\begin{table}[t]
\caption{Rounded $\log_2$ statistical charges in Theorem~\ref{thm:sec}. All dealers are charged,
$P=Q$, $Q_{\mathit{id}}=Q_G=Q_X=Q_O=Q_H=N_{\mathrm{dec}}=2^{64}$,
$Q^*=2^{10}$, Mode~E with an online protected class of $N_{\mathrm{ct}}=nQ^*$ seals and $N_r=0$.}\label{tab:terms}
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrr@{}}
\toprule
Statistical term ($\approx\log_2$ charge) & $n = 100$ & $n = 2000$ \\
\midrule
$N_h\,\eps_L$ (honest dealing proofs) & $-83.76$ & $-85.45$ \\
$Q\,(2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}})$ (order change) & $-89.42$ & $-95.42$ \\
implemented CDT Gaussian samplers & $-91.03$ & $-93.12$ \\
$\eps_{\mathrm{dec}}$ (salted 3-combination decoder) & $-113.96$ & $-112.62$ \\
$2(m_h - 1)\,\eps_{\mathrm{conv}}$ (DKG sum) & $-121.96$ & $-117.62$ \\
$4\eps + 2\delta_{\mathrm{hint}}$ (Hint-RLWE) & $-125.42$ & $-125.42$ \\
$\eps_{\mathrm{cons}}$ (masked combinations) & $-126.90$ & $-126.99$ \\
$3 N_e Q_H 2^{-256}$ (adaptive DEM programming) & $-141.71$ & $-139.07$ \\
$3 n Q^* Q_H 2^{-256}$ (Mode~E claim DEMs) & $-173.77$ & $-169.45$ \\
\midrule
Pre-guess subtotal & $-83.73$ & $-85.44$ \\
Identity-weighted challenge & $-51.42$ & $-51.42$ \\
Full statistical total & $-51.42$ & $-51.42$ \\
\bottomrule
\end{tabular}\par
\smallskip
The challenge adds $Q_{\mathit{id}}[Q^*(2\eps_{\mathrm{conv}}(\eps)+\eps_{\mathrm{smp}}(\eps))
+(Q_G+Q_X)2^{-256}+\eps_{\mathrm{enc}}]$. Sum before rounding, charging $2^{-256}$ each for
anisotropy and wrap. Computational advantages remain as in \eqref{eq:bound}.
\end{table}

\subsection{Dealing leakage, fiberwise conditional exchangeability, and proof of Theorem~\ref{thm:sec}}\label{app:claims}

\begin{alem}[Lemma~L, honest dealing leakage, Steps 5--6 checked in \isa{C1\_Gaussian\_Dealing}]\label{lem:L}
Let an honest dealer share $x \leftarrow D_{\mathbb{Z}^N, \sig}$ with blinding
$y \leftarrow D_{\mathbb{Z}^k, \sig_y}$ ($k = 384$, $\sig_y = 2\sqrt{B_R}\,\sig$) under the masked-combination
dealing proof of Section~\ref{sec:scheme}, where $\sig' = \sig/\sqrt{2.5} \ge \sqrt{2}\,\bar\eta(N)$. Given up
to $f$ corrupt receiver shares $(x(\alpha_i), y(\alpha_i), \mu(\alpha_i))_{i \in C}$ ($|C| \le f$), the dealing
header and corrupt openings are simulatable from $(R, v_0 = R x + y \bmod q)$, $C$'s shares, and uniform values
alone, and the dealer's secret decomposes within statistical distance
\[
  \eps_L = n Q_O 2^{-256} + 2^{-128} + 2^{-130} + \eps_{\mathrm{conv}} + \eps_{\mathrm{aniso}} + \eps_{\mathrm{wrap}}
\]
($\eps_{\mathrm{aniso}} \le \eps^2 = 2^{-256}$, $\eps_{\mathrm{wrap}} \le e^{-10^8}$) as $x = \kappa + \varphi$,
where $\kappa$ is an anisotropic residual privately sampled by the simulator at dealing time from $(R, v_0)$
using fresh simulator coins via polynomial-time Cholesky $\mathrm{SampleD}$ on $\mathbb{Z}^N$ with shape matrix
$\Sigma_2 = \Sigma_0 - \sig'^2 I_N$ ($\Sigma_0 = (\sig^{-2} I_N + \sig_y^{-2} R^\top R)^{-1}$) and center
$c = \sig_y^{-2}\Sigma_0 R^\top v_0$, while $\varphi \leftarrow D_{\mathbb{Z}^N, \sig'}$ is spherical and
independent of $(R,v_0,\kappa)$ in the split model before aggregate disclosure. For two blocks sharing $\mathit{rt},g$, charge $\eps_L$ per block.
\end{alem}

\noindent\emph{Proof.} We proceed in six steps, adapting the fragmentary-knowledge framework
of~\cite{espitau2024flood} to masked-combination headers and bounding polynomial-time anisotropic sampling of
$\kappa$ explicitly.
\begin{enumerate}
\item \emph{Header simulation from $(R, v_0)$ and $C$'s shares.} Write $x(X) = x + \sum_{l=1}^f a_l X^l$ and
  $y(X) = y + \sum_{l=1}^f b_l X^l$ with independent uniform $a_l \in \mathbb{Z}_q^N$, $b_l \in \mathbb{Z}_q^k$.
  For any $|C| \le f$, the evaluation map $(a_1, \dots, a_f) \mapsto (x(\alpha_i) - x)_{i \in C}$ has full row
  rank $|C|$ (a Vandermonde submatrix on distinct nonzero points $\alpha_i$), so $C$'s shares
  $(x_i, y_i, \mu_i)_{i \in C}$ are uniform and independent of $(x, y)$. Replacing the $n - |C|$ honest Merkle
  leaves (each hashed with a fresh 256-bit salt) by uniform 256-bit digests changes the view only if the
  adversary queries a leaf preimage, costing at most $(n - |C|) Q_O 2^{-256} \le n Q_O 2^{-256}$. Because the
  degree-$f$ mask polynomials $\mu_c(X)$ are uniform and independent of $(x(X), y(X))$, each published
  $g_c(X) = \mu_c(X) + \sum_{r=1}^L \gamma_c^{\,r} z_r(X)$ is uniform among degree-$\le f$ polynomials
  interpolating $\mu_{c,i} + \sum_{r=1}^L \gamma_c^{\,r} z_{r,i}$ at $i \in C$. Programming $H_R$ at
  $(\dots, \mathit{rt}, H(g))$ to $R$ (valid because $\mathit{rt}$ is fresh outside the leaf-query event) and
  drawing $v(X)$ uniformly among degree-$\le f$ polynomial vectors satisfying $v(0) = v_0$ and
  $v(\alpha_i) = R x_i + y_i$ ($i \in C$) produces the exact conditional law of the projected non-constant
  coefficients $u_c(X) = D_c v(X) - D_c v_0$. In a two-block pool dealing, $g$ remains uniform given $C$'s mask
  shares and $(v_1(X), v_2(X))$ are conditionally independent given $(R_1, v_{0,1}, R_2, v_{0,2})$ and $C$'s
  shares. Other session messages reveal no honest share by Lemma~\ref{lem:S}.
\item \emph{Spectral bound on $R$.} Because $\mathit{rt}$ commits salted leaves, $R$ is uniform and independent
  of $(x, y)$. By Lemma~\ref{lem:R}, $s_1(R^\top R) \le B_R$ except with probability at most $2^{-128}$.
\item \emph{Retry coupling.} Keep $x$ fixed on rejection and refresh the masks, salts, polynomials and
  challenge. Couple the actual run to its first trial. The views agree unless some block rejects on
  that trial. Conditional on $x$, independent rows give variance proxy $\|x\|_2^2/2+\sig_y^2$
  by the centered discrete Gaussian MGF and the ternary MGF. The chi-square Chernoff bound for
  subgaussian vectors gives $\Pr[\|x\|^2>1.33N\sig^2]<2^{-132.4}$ at $N\ge4096$.
  For $B'=1.6\sig\sqrt{384(N/2+4B_R)}$ the $384$-row tail on the complementary event
  uses $r=1.6^2(N/2+4B_R)/(1.33N/2+4B_R)$ in $\exp[-192(r-1-\ln r)]$.
  Conditional on $\|x\|^2\le1.33N\sig^2$ this tail is below $2^{-158}$ for $N=4096,8192$
  and $2^{-155}$ for $N=16384$. Adding the norm complement gives unconditional
  single-trial rejection below $2^{-130}$ per block. Union over blocks for joint retries.
  The Rust test uses centered modular
  lifts, whose norm is no larger than the integer norm.
\item \emph{Integer recovery.} For fixed first-trial $R$, every coordinate has unconditional variance
  proxy at most $N\sig^2+\sig_y^2$ since each row has squared norm at most $N$.
  At the displayed widths $q/(2\sqrt{N\sig^2+\sig_y^2})>2^{15}$. Hence
  $\Pr[\|Rx+y\|_\infty\ge q/2]\le 2k\exp(-2^{29})=:\eps_{\mathrm{wrap}}<e^{-10^8}$.
  Else $v_0\bmod q$ recovers the integer vector by centering.
\item \emph{Anisotropic conditional law.} Given $(R, v_0) \in \mathbb{Z}^{k \times N} \times \mathbb{Z}^k$,
  completing the square in $\|x\|_2^2/\sig^2 + \|v_0 - R x\|_2^2/\sig_y^2$ gives
  $(x - c)^\top \Sigma_0^{-1} (x - c) + \mathrm{const}(R, v_0)$ with
  $\Sigma_0 = (\sig^{-2} I_N + \sig_y^{-2} R^\top R)^{-1}$ and $c = \sig_y^{-2} \Sigma_0 R^\top v_0 \in
  \mathbb{R}^N$. Hence $x \mid (R, v_0) \sim D_{\mathbb{Z}^N, \sqrt{\Sigma_0}, c}$. Note that each diagonal
  precision satisfies $(\Sigma_0^{-1})_{i,i} = \sig^{-2} + \sig_y^{-2}\|r_i\|_2^2 \le \sig^{-2}(1 + 384/(4B_R))$,
  so the single-coordinate conditional width given $x_{-i}$ is at least $(1 + 384/(4B_R))^{-1/2}\sig$
  ($0.99240\sig$ at $N = 4096, B_R = 6245$; $0.99503\sig$ at $N = 8192, B_R = 9602$). On the event
  $s_1(R^\top R) \le B_R$ of Step~2, $\Sigma_0^{-1} \preceq (\sig^{-2} + B_R \sig_y^{-2}) I_N =
  1.25 \sig^{-2} I_N$, so $\Sigma_0 \succeq 0.8\sig^2 I_N = 2\sig'^2 I_N$.
\item \emph{Convolution split and polynomial-time Cholesky sampling of $\kappa$.} Set $\Sigma_1 = \sig'^2 I_N$
  and $\Sigma_2 = \Sigma_0 - \sig'^2 I_N \succeq \sig'^2 I_N$. Then
  $\Sigma_3 := (\Sigma_1^{-1} + \Sigma_2^{-1})^{-1} \succeq \tfrac{1}{2}\sig'^2 I_N$, so
  $\sqrt{\Sigma_3} \succeq (\sig'/\sqrt{2}) I_N \succeq \bar\eta(N) I_N \succeq \eta_\eps(\mathbb{Z}^N) I_N$.
  By Lemma~\ref{lem:C}, $D_{\mathbb{Z}^N, \sqrt{\Sigma_0}, c}$ is within $\eps_{\mathrm{conv}} = \eps/(1-\eps)$
  of $\kappa^* + \varphi$ for independent $\kappa^* \leftarrow D_{\mathbb{Z}^N, \sqrt{\Sigma_2}, c}$ and
  $\varphi \leftarrow D_{\mathbb{Z}^N, \sig'}$. To sample $\kappa$ in polynomial time from fresh simulator coins,
  factor $\Sigma_2 = U U^\top$ with $U$ upper-triangular (reverse Cholesky) and run sequential 1D discrete
  Gaussian sampling ($\mathrm{SampleD}$~\cite{gentry2007trapdoors} from coordinate $N$ down to $1$ on
  $U^{-1}\mathbb{Z}^N$, where $(z - c)^\top \Sigma_2^{-1}(z - c) = \|U^{-1}(z - c)\|_2^2$ and the Gram--Schmidt
  vectors of $U^{-1}$ are $\tilde b_i = U_{i,i}^{-1} e_i$). For every $i \in \{1, \dots, N\}$, the lower-triangular
  column $v = U^{-\top} e_i$ satisfies $1 = e_i^\top e_i = v^\top \Sigma_2 v \ge \sig'^2 \|v\|_2^2 \ge
  \sig'^2 U_{i,i}^{-2}$, so each 1D conditional width satisfies $U_{i,i} \ge \sig' \ge \sqrt{2}\,\bar\eta(N)$.
  Write $q_*=e^{-4\pi^2\bar\eta(N)^2}=(2N(1+1/\eps))^{-2}$ and $t=2q_*/(1-q_*)$.
  The one-dimensional dual sum $\eps_{\mathrm{1d}}=2\sum_{m\ge1}e^{-2\pi^2 U_{i,i}^2m^2}\le t$.
  By the GPV product bound (Lemma~\ref{lem:G}), the likelihood ratio is between
  $((1-t)/(1+t))^N$ and its reciprocal. Using $(1+x)^N\le1/(1-Nx)$ at $x=2t/(1-t)$ gives for $N\ge4096$ and $\eps=2^{-128}$
  \[
  \eps_{\mathrm{aniso}}\le\tfrac12\left[\left(\frac{1+t}{1-t}\right)^N-1\right]
  \le\frac{Nt}{1-(2N+1)t}<2^{-268}.
  \]
  Steps 5--6, including
  completing the square (\isa{dealing\_completing\_square}), posterior conditioning
  (\isa{dealing\_posterior\_is\_dgauss\_mat}), single-coordinate widths $0.99240\sig / 0.99503\sig$
  (\isa{dealing\_single\_coord\_conditional\_dgauss}, \isa{referee\_width\_bound\_N4096},
  \isa{referee\_width\_bound\_N8192}), Loewner shape bounds (\isa{dealing\_loewner\_bounds}), anisotropic
  convolution split (\isa{dealing\_anisotropic\_split\_close}), reverse-Cholesky $\mathrm{SampleD}$
  (\isa{cholesky\_diag\_ge\_sigma\_prime}, \isa{cholesky\_sample\_d\_close}, \isa{eps\_aniso\_lt\_2\_pow\_minus\_268}),
  and the combined simulated split (\isa{dealing\_cholesky\_simulated\_split\_close})—are machine-checked in
  \isa{C1\_Gaussian\_Dealing}. See also \isa{C1\_Profile\_Certificates} for the numerical witnesses.
  Average this comparison over the first-trial header law, paying once for each bad event.
  \isa{dealing\_joint\_header\_posterior\_split\_close} integrates the ideal posterior comparison
  under the spectral and triangular-factor hypotheses on good headers.
  In \isa{C1\_Usable}, \isa{joint\_header\_posterior\_bad\_event\_close}
  averages good-header comparisons, and
  \isa{anisotropic\_dealing\_close\_lazy\_designation\_spmf} lifts per-dealer
  closeness to a finite product with $k$ openings and $k+r\le |A|$.
  We instantiate its abstract \texttt{cl} hypothesis with the integer-vector
  posterior of \isa{C1\_Gaussian\_Dealing} on paper.
  Given the simulated common root and challenge, changing higher coefficients from $(x,y,\mu)$ to
  $(x,v,g)$ is bijective. Hybridize blocks one at a time, carrying the common header. Charge all honest
  blocks before selection. This gives the joint distance $\eps_L$ per block, without dividing by the
  probability of a selected header or qualification. \qed
\end{enumerate}

\begin{alem}[Lemma~S, single-envelope complaint privacy]\label{lem:S}
With \emph{E3}--\emph{E5}, honest dealers and honest receivers derive matching $k_{\ell, j, i}$ committed in
$K^{\rm com}_{\ell, j, i}$, so no honest receiver files \texttt{KeyMismatch} or \texttt{Open} against an honest dealer.
Every published $k_{\ell, j, i}$ has a corrupt endpoint at filing time and opens at most one envelope.
\end{alem}

\noindent\emph{Proof.} Aside from dealing headers, a session transcript contains only committed ciphertexts (in
\texttt{Missing} answers and \texttt{Open} complaints) and individual session keys $k_{\ell, j, i}$ (in
\texttt{KeyMismatch} answers and \texttt{Open} complaints). Honest dealer $j$ and honest receiver $i$ hold the
same ratchet state $K^{(\ell)}_{j \to i}$ and derive identical
$k_{\ell, j, i} = H(\text{``c1a/ske''}, K^{(\ell)}_{j \to i}, \ell, j, i)$ matching
$K^{\rm com}_{\ell, j, i} = H(\text{``c1a/kc''}, k_{\ell, j, i}, \ell, j, i)$, so $i$ never files \texttt{KeyMismatch}
against $j$; moreover, $j$'s committed ciphertext decrypts under $k_{\ell, j, i}$ to valid shares with
probability $1$, so $i$ never files \texttt{Open} against $j$. Conversely, an honest dealer $j$ reveals
$k_{\ell, j, i'}$ only after $i'$ signs \texttt{KeyMismatch} ($i' \in C$ at filing), and an honest receiver $i$
reveals $k_{\ell, j', i}$ in \texttt{Open} only after $j'$'s committed share fails verification ($j' \in C$ at
dealing). Domain separation by $(\ell, j, i)$ ensures $k_{\ell, j, i}$ opens only that single envelope and
exposes neither $K^{(\ell)}_{j \to i}$ nor any honest-to-honest ciphertext. \qed

\begin{alem}[lazy designation under fiberwise conditional exchangeability (Lemma~X; core machine-checked)]\label{lem:X}
Work after \emph{Hyb1(a)--(d)} in the random-oracle model with \emph{E3}--\emph{E5} and salted Merkle leaves,
assuming \emph{nothing is ever erased}. At close let $A$ contain the $m$ qualified honest dealings still
unopened. Open earlier corruptions normally. After leaf hiding, qualification uses only public information
and already exposed shares. In the ideal split, sample each private residual from
$\mathcal K_j=D_{\mathbb{Z}^N,\sqrt{\Sigma_{0,j}-\sig'^2 I_N},c_j(R_j,v_{0,j})}$ (the implemented
comparison charges Lemma~\ref{lem:L}). If at most $m-r$ further dealers in $A$ can be corrupted, $r\ge1$,
pre-sample $m - r$ independent spherical draws $v_1, \dots, v_{m-r} \leftarrow \Phi$, and access
an unknown sum $U$ of $r$ independent draws of $\Phi$ solely via public protocol aggregates evaluated at the
total sum $X_{\mathrm{sum}} := \sum_{j \in A} \kappa_j + U + \sum_{k=1}^{m-r} v_k$. Answering the $k$-th
adaptive corruption of a dealer $j_k \in A$ with combined secret $x_{j_k} = \kappa_{j_k} + v_k$, blinding
$y_{j_k} = v_{0,j_k} - R_{j_k} x_{j_k}$, uniform degree-$f$ polynomial coefficients consistent with
the public data $g_{j_k},v_{0,j_k}$ and already-corrupted receiver points, consistent inverse-CDT sampler coins, and
ROM-programmed salted leaves and \emph{E3} DEM pads (cost $3 Q_H 2^{-256}$ per envelope), while answering
corrupted receivers by lazy affine-slice sampling, reproduces the split view up to the stated programming
terms. Replacing the reserve sum by a single DKG Gaussian costs a further $2(m_h-1)\eps_{\mathrm{conv}}$.
\end{alem}

\noindent\emph{Proof.} The header-dependent shape matrices $\Sigma_{0,j}$ and centers can differ.
Thus the total dealer secrets need not be exchangeable. Condition on the simulator's private residual
tuple $\bar\kappa=(\kappa_j)_{j\in A}$.
\begin{enumerate}
\item \emph{Fiberwise exchangeability on $\bar\kappa$.} Fix any realization $\bar\kappa$ and let $V_t$ be the
  adversary's view after $t < m - r$ corruptions of dealers $j_1, \dots, j_t \in A$. By Lemma~\ref{lem:L} and
  aggregate Shamir simulation (\isa{pool\_view\_from\_aggregates}), public messages ($\mathit{vk}_i, \omega_i,
  \zeta_i$, Mode~E or padded shares) depend on the honestly dealt secrets only through $X_{\mathrm{sum}}$, so on
  the $\bar\kappa$-fiber $V_t$ depends on the $m - t$ unrevealed spherical parts
  $(\varphi_j)_{j \in A \setminus \{j_1, \dots, j_t\}}$ solely through their sum
  $S - \sum_{l=1}^t \varphi_{j_l} = X_{\mathrm{sum}} - \sum_{j \in A} \kappa_j - \sum_{l=1}^t \varphi_{j_l}$.
  At fixed remaining sum the conditional law is the product measure $\Phi^{\otimes(m-t)}$
  conditioned on that sum. It is exchangeable, generally dependent. If the view leaves the sum
  uncertain, its mixture over possible sums is still exchangeable. Given the view and the adversary's
  coins, selecting $j_{t+1}$ therefore gives the same joint law as taking the next prepared $v_{t+1}$.
  Add $\kappa_{j_{t+1}}$ and integrate over the residuals. This proves joint simulation even for adaptive
  selection (checked in the split model for abelian groups in
  \isa{C1\_Usable.anisotropic\_split\_lazy\_designation} and
  \isa{anisotropic\_split\_lazy\_designation\_spmf}, with explicit non-exchangeable separating witness
  \isa{anisotropic\_non\_exchangeable\_marginals\_still\_simulated}).
\item \emph{Lazy affine-slice sharings (Lemma~LS).} Condition the joint uniform polynomial law
  on all linear constraints revealed so far. Distinct nonzero evaluation points and $|C|<f$
  leave $f-|C|$ free coefficients per unconstrained coordinate after fixing its constant and the
  evaluations at $C$. For the newly opened dealer set $x_j=\kappa_j+v_k$, $y_j=v_{0,j}-R_jx_j$.
  Sample $v(X)=R_j x(X)+y(X)$ on the jointly consistent slice with this $v_0$ and these evaluations,
  projecting its nonconstant part to $u$. Recover the mask from $g$ and the chosen coefficients.
  For a projection, use its induced uniform image law since every nonempty fiber has equal size.
  A remaining dealer absorbs the aggregate difference. Receiver openings likewise project the
  slice constrained by $\mathit{vk}_i,\omega_i,\zeta_i$ using only $b',w,z_1,z_3$.
  See \isa{C1\_Adaptive\_E2E.lemma\_LS\_adaptive\_shamir\_lazy\_slice} and the one-pool
  \isa{lemma\_LS\_adaptive\_pool\_view\_from\_aggregates}. For several pools retain the same DKG
  coefficients and append each pool's constraints, using its independent free higher coefficients.
  Invert the magnitude CDT on its threshold interval, sampling unused bits and the sign at zero
  uniformly. For \texttt{Wide}, first sample the finite posterior given $\sum_\ell2^\ell x_\ell=z$
  by radix-two carry dynamic programming. Extend this same conditional tape kernel arbitrarily
  off support in both games. This argument models independent random tapes.
\item \emph{Programmable leaves and envelopes (Lemma~E).} Issue uniform commitment, ciphertext
  and tag while both endpoints are honest. At the first opening, program the pad as ciphertext
  XOR the consistent opening and program the commitment and tag at their domain-separated points.
  The real and simulated corruption commands must supply matching plaintexts. For a hidden
  uniform 256-bit key the three DEM points cost at most $3Q_H2^{-256}$ per envelope by deferred
  decisions and Lemma~\ref{lem:S}. The ratchet uses separate domains and the stated ratchet
  assumption. Salted leaves are already charged in $\eps_L$. \qed
\end{enumerate}

\para{Claimant pad modes (P and D) and proof of Theorem~\ref{thm:sec}.} When immediate public blame before note
sweeping is required, claimant $R$ deals a uniform degree-$f$ pad $E_{\mathsf a} \in \Rq$ per attempt $\mathsf a$, either via
replicated PRSS (\emph{Mode~P} for $\binom{n}{f} \le 128$: for each size-$f$ subset $B \subset [n]$ with degree-$f$
Lagrange polynomial $f_B(0) = 1, f_B(\alpha_j) = 0$ for $j \in B$, $R$ commits $c_{\mathsf a,B} = H(\text{``c1u/padkey''},
\mathit{ch}, \mathsf a, B, r_{\mathsf a,B})$, seals $(r_{\mathsf a,B})_{B \not\ni i}$ to validator $i$'s registered ML-KEM-768 key
$\mathit{ek}_i$, and sets $E_{\mathsf a}(X) = \sum_B \mathrm{XOF}(\text{``c1u/pad''}, \mathit{ch}, \mathsf a, B, r_{\mathsf a,B}) f_B(X)$;
6,144\,B at $n=4$ for $K=3$ attempts and 20,160\,B at $n=7$) or via masked-combination dealing without norm blocks
(\emph{Mode~D}, $t_1\in\{4,6,41\}$, 3.10\,MiB at $n=100$ and 63.62\,MiB at $n=2000$ per attempt), gated before pool
assignment by $n - f$ \texttt{PadOk} posts and durably erased on echo (\emph{G3}). Validator $i$ signs
$\mathrm{PadRelMsg}_i = (\mathit{claim}, \mathsf a, \pi, u, \mathit{id}, D, z_{1,i} + E_{\mathsf a}(\alpha_i), z_{3,i})$. For any
$|C| \le f$ and uncorrupted claimant $R$, $E_{\mathsf a}(0)$ is uniform and independent of $C$'s view up to
$Q_O 2^{-255}$ per pad key/leaf (in Mode~P by choosing $B^* \supseteq C$ so no seat in $C$ holds $r_{\mathsf a,B^*}$; in
Mode~D because uniform $\mu_c$ hide $E_{\mathsf a}(0)$ in $g_c$ given $\le f$ shares), so adding $E_{\mathsf a}(\alpha_i)$ makes the
public polynomial $Y = (Z_1 + E_{\mathsf a}, P_3)$ depend only on $(b', w, p_3)$ and hides $z_1$.

\noindent\emph{Proof of Theorem~\ref{thm:sec}.} Starting from $\emph{Hyb0} =
\mathrm{G\text{-}ID\text{-}CPA\text{-}C\text{-}ad}$, we bound each transition across arbitrary schedules and
boards:
\begin{itemize}
\item \emph{Hyb1 (samplers, signatures, guards, DEMs, dealings, and DKG sum).}
  (0)~Replace each honest dealer's implemented CDT Gaussian draws by exact discrete Gaussians of the realized
  widths via Lemma~\ref{lem:N}: loss $n \eps_{\mathrm{g}} + P(2f+1)\eps'_{\mathrm{g}}$.
  (a)~Abort on any ML-DSA-65 forgery against an honest validator ($n\,\Adv^{\mathrm{SIG}}$) or 256-bit hash
  collision (counted in $\eps_{\mathrm{cons}}$). Under \emph{G1}--\emph{G6}, the machine-checked arbitrary-board
  theorems of \isa{C1\_Usable} (and \isa{C1\_Pool} on an agreed BFT log) now hold in every execution:
  \isa{honest\_dealer\_in\_every\_pool} guarantees at least one never-corrupted qualified dealer per pool;
  \isa{lock\_quorum\_unique\_syndrome} binds honest $\omega_i$ to one
  $\mathrm{Lock}(\pi,u,\mathit{req},\mathsf a,d_{\mathrm{rec}}(\pi),\mathit{id})$.
  Echo before share and \emph{G3} ensure a single $w$ and one pool per attempt
  (\isa{unique\_w}, \isa{no\_pad\_on\_two\_pools}). A share requires an echo quorum, hence an honest
  syndrome. Thus \isa{arbitrary\_board\_budget\_bound} charges at most $Q$ pools.
  \emph{G4} fixes the DKG record. With a monotone approval counter
  \isa{approve\_time\_incarnation\_exclusive} binds $(\mathit{gate},k)$ at approval.
  (b)~Replace honest-to-honest dealing envelopes by programmable random strings via Lemma~\ref{lem:X}(3): loss
  $3 N_e Q_H 2^{-256}$.
  (c)~Apply Lemma~\ref{lem:L} across all $N_h \le n + 2P(2f+1)$ honest proof blocks so each honestly dealt secret
  splits into privately sampled $\kappa_j$ and independent spherical $\varphi_j \leftarrow D_{\sig'}$: loss
  $N_h \eps_L$.
  (d)~By Theorem~\ref{thm:A} consistency (loss $\eps_{\mathrm{cons}}$), every qualified corrupt dealing accepted
  by $\ge f + 1$ honest seats evaluates one degree-$\le f$ polynomial fixed by $(\mathit{rt}, g)$ before $R_b$
  and before any honest $\omega_i$. By the machine-checked 3-combination Reed--Solomon decoder bound
  (\isa{C1\_Decoder\_Prob.decode\_comb\_wrong\_prob}) with each validator's private 256-bit decoder salt, every
  honest certificate decoding returns the exact aggregate constant term except with probability
  $\eps_{\mathrm{dec}} = N_{\mathrm{dec}} f q^{-3} + Q_O n 2^{-256}$. Because honest validators emit
  $\mathit{vk}_i$ only after the shared DKG close or external echo quorum, the corrupt contribution
  is fixed before those messages. In the split simulation the residuals and prepared draws are
  private and independent of the remaining reserve before aggregate disclosure.
  (e)~In key generation ($|\mathrm{Qual}_{\mathrm{dkg}}| \ge n - f$, at most $f$ ever corrupt), at least
  $n - 2f \ge m_h$ honestly dealt qualified dealers are never corrupted. Applying Lemma~\ref{lem:X} with reserve
  $r = m_h$ (\isa{anisotropic\_lemma\_x\_dkg\_mh}) and $m_h - 1$ convolutions per ring coordinate via
  Lemma~\ref{lem:C} (each harmonic width $\ge \sig'_s/\sqrt{2} \ge \bar\eta(d)$ by (C1)) replaces their unrevealed
  spherical sum $U$ by $(s'_{\mathrm{hon}}, s_{\mathrm{hon}}) \leftarrow D_{\sqrt{m_h}\sig'_s}^2$ within
  $2(m_h - 1)\eps_{\mathrm{conv}}$. In each existing pool (at least $f + 1$ qualified dealers, at most $f$ ever
  corrupt or dishonestly dealt), Lemma~\ref{lem:X} with $r = 1$ (\isa{anisotropic\_lemma\_x\_pool\_r1}) leaves one
  unrevealed spherical reserve $U_\pi \sim D_{\sig'_p}^2 \times D_{\sig'_{p'}}$.
\item \emph{Hyb2 (aggregate Shamir simulation).} In each session, separately, set
  \[
    V=\sum_{t=1}^{m-r}v_t,\qquad
    K_{\mathrm{eff}}=K_{\mathrm{corrupt}}+\sum_{j\in A}\kappa_j+V .
  \]
  Include every prepared vector, even those never opened. Write
  $K_{\mathrm{eff}}^{\mathrm{dkg}}=(k_s,k_{s'})$, $b_{\mathrm{known}}=ak_s+k_{s'}$ and
  $w_{\mathrm{known}}=K_{\mathrm{eff},0}+aK_{\mathrm{eff},1}+hK_{\mathrm{eff},3}$ for $h=\hid$.
  These are private simulator shifts. Lemma~\ref{lem:X}(2) and
  \isa{C1\_Shamir\_Sim.pool\_view\_from\_aggregates} use $b'=as_{\mathrm{hon}}+s'_{\mathrm{hon}}$
  and the shifted aggregates
  \begin{align*}
    b&=\beta-b_{\mathrm{known}}-b',\\
    w&=w_{\mathrm{known}}+p_0+ap_1+hp_3,\\
    z_1&=K_{\mathrm{eff},1}+p_1+(k_s+s_{\mathrm{hon}})c_0,\\
    z_3&=K_{\mathrm{eff},3}+p_3 .
  \end{align*}
  Below $\tilde z_1=p_1+s_{\mathrm{hon}}c_0$ denotes the reserve contribution.
\item \emph{Hyb3 (trapdoored identity hashes).} From the first query of the game onward, answer every distinct
  $H_{\mathit{id}}$ query (up to $Q_{\mathit{id}}$ in total, including queries made before DKG or pool dealing)
  with $(h, T) \leftarrow \mathrm{TrapGen}$ satisfying $\|T\|_{\mathrm{GS}} \le \gamma_T\sqrt{q}$
  ($\gamma_T = 1.24$): hybrid loss $Q_{\mathit{id}}\,\Adv^{\mathrm{NTRU}}$.
\item \emph{Hyb4 (trapdoor order on \emph{all} released attempts).} For \emph{every} released pool—public
  heights, corrupt claims, and honest claims alike (at most $Q$ pools in total by \emph{Hyb1(a)})—draw
  $y_0, y_1 \leftarrow D_{\tilde\sig_p}$, $x_1 \leftarrow D_{\sig'_{p'}}$, and uniform $\xi \leftarrow U(\Rq)$, set
  $w := t - \xi$ and $(c_0, c_1) = \Decomp_\beta(\xi)$, sample
  $(x, p_3) \leftarrow \mathrm{SamplePre}(h_{\mathit{id}}, T_{\mathit{id}}, w - w_{\mathrm{known}} - (y_0 +
  a(y_1 + x_1)))$, and define $(p_0, p_1) = (y_0 + x, y_1 + x_1)$. Under (C3) and (C2), two applications of
  Lemma~\ref{lem:C} and one of Lemma~\ref{lem:G} bound each release hop by $2\eps_{\mathrm{conv}} +
  \eps_{\mathrm{smp}}$, totaling $Q(2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}})$
  (\isa{C1\_Hybrid.masks\_close}, \isa{wide\_hyb4}). Corrupt dealers can choose their own
  contribution using an advance-queried $\hid$. Conditional on the history and the entire private
  shift before the first honest $\omega_i$, the trapdoor-order $\xi=t-w$ is uniform, hence so is
  the input to the high-part map (\isa{C1\_Known\_Identity.known\_scheme\_to\_hyb6}).
\item \emph{Hyb5 (Hint-RLWE on master key and hints).} Now $(s'_{\mathrm{hon}}, s_{\mathrm{hon}})$ enters solely
  through $b' = a s_{\mathrm{hon}} + s'_{\mathrm{hon}}$ and at most $Q$ hints
  $(y_0 + s'_{\mathrm{hon}} c_{0,i}, y_1 + s_{\mathrm{hon}} c_{0,i})$ with unselected challenges
  $c_{0,i} = \Decomp_\beta(\xi_i)_0$ (\isa{C1\_Hint\_Hop.g5\_is\_hint\_game},
  \isa{C1\_Algebra.preimage\_target\_from\_hints}). By Lemma~\ref{lem:B} under (C4), replacing $b'$ by uniform
  costs $\Adv^{\mathrm{RLWE}}_{\sig_0}+4\eps+2\delta_{\mathrm{hint}}$. Keep the original recipient
  coins, full delivered shares and pad data for claims subject to later opening.
\item \emph{Hyb6 (recipient protection and identity guess).} For an online-designated class of seals
  whose decryption secrets are never opened, replace each protected plaintext by zeros before
  guessing. Charge $\eps_{\mathrm{claim}}$ of \eqref{eq:bound} over the entire class. In Mode~E count
  all $nQ^*$ possible seals to the class, including retries. After the guess we only
  change the syndrome distribution for the guessed identity, retaining the
  conservative $Q_{\mathit{id}}$ factor for that change. The checked fresh-key comparison uses one key per seal.
  For reuse, embed one IND-CCA challenge at a time and generate the other encapsulations under
  the same public key. No recipient seed is opened. In Modes P/D count $N_{\mathrm{ct}}=N_{\mathrm{pad}}$
  protected envelopes and $N_r$ hidden keys or leaves. This comparison requires fixed protected
  seats or a separate adaptive opening simulation for pad envelopes. A later validator corruption
  cannot be answered by opening a zero encryption as a real pad.

  Choose a uniform index $j^*\in[Q_{\mathit{id}}]$ in advance, counting all first hash calls.
  Output a fair bit on mismatch (\isa{C1\_Guess.guess\_advantage}). If only the eventual target is
  protected, first guess and then change only its eligible seals from their first use, including
  pre-challenge deliveries. Abort with a fair bit on opening a guessed recipient or a forbidden
  public release or approval. Such a branch cannot match a legal target. Preserve all other
  openings. In this ordering $Q_{\mathit{id}}$ also multiplies the target-only claim charge.
\item \emph{Hyb6$'$ (target decoupling).} At most $Q^*$ target attempts now expose only
  $(w,p_3)$ up to private shifts, with
  $(x,p_3)\leftarrow\mathrm{SamplePre}(h^*,T^*,w-w_{\mathrm{known}}-y_0-a(y_1+x_1))$.
  Reverting $\mathrm{SamplePre}$ via
  Lemma~\ref{lem:G} ($\eps_{\mathrm{smp}}$) and merging $y_0 + x \approx p_0 \sim D_{\sig'_p}$,
  $y_1 + x_1 \approx p_1 \sim D_{\sig'_p}$ via Lemma~\ref{lem:C} ($2\eps_{\mathrm{conv}}$) restores
  $w = p_0 + a p_1 + h^* p_3 + w_{\mathrm{known}}$; replacing the 1-sample RLWE term $p_0 + a p_1$ by uniform
  independent of $p_3$ costs $Q^*(2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}} + \Adv^{\mathrm{RLWE}}_{\sig'_p})$
  inside the $Q_{\mathit{id}}$ bracket. Forward sampling removes the last use of
  $T^*$. The additional uniformization matches the identity-independent target
  rounds of \isa{masks\_unif\_wp3} used in the checked challenge comparison.
\item \emph{Hyb7 (restore $h^*$ to uniform) and Hyb8 (challenge ciphertext).} Replace the $j^*$-th
  $H_{\mathit{id}}$ output $h^*$ by uniform ($\Adv^{\mathrm{NTRU}}$, \isa{C1\_NTRU\_Hop.g5\_hstar\_ntru}). Now
  $(a, b = \beta - b_{\mathrm{known}} - b', h^*, t)$ are uniform and independent of the simulator's secrets. Let
  $(K^*, \mathit{coins}^*) = G_{\mathrm{fo}}(H(b), \mathit{id}^*, m_\beta)$; unless the adversary queries
  $G_{\mathrm{fo}}$ at $m_\beta$ (event $\mathsf{Ask}$) or coin-expansion SHAKE256 at $\mathit{coins}^*$
  ($Q_X 2^{-256}$), the $5d$ challenge sampler draws are within $\eps_{\mathrm{enc}} = 2^{-170.6}$ of
  $D_{\sig_r}^{5d}$ (Lemma~\ref{lem:N}). Replacing $(a r + e_0, b r + e_1, h^* r + e_2, t r + e')$ by uniform via
  4-sample $\mathrm{RLWE}_{q, \sig_r}$ ($\Adv^{\mathrm{RLWE}}_{\sig_r, 4}$, \isa{C1\_Challenge\_Hop.hyb6}) makes
  the KEM header independent of $m_\beta$, bounding $\Pr[\mathsf{Ask}] \le Q_G 2^{-256}$, after which one-time
  AEAD security bounds the bit guess by $\tfrac{1}{2} + \Adv^{\mathrm{AEAD}}$. Collecting all terms yields~\eqref{eq:bound}. \qed
\end{itemize}

\subsection{Machine-checked Isabelle/CryptHOL theories}\label{app:machine}

Session \isa{C1\_Release} covers transition systems, algebraic and probabilistic
bounds and CryptHOL games. Several developments are leaves of its import graph.
In particular, the Gaussian dealing, locale discharge, soundness, profile and adaptive
game results are separate. The two Gaussian developments have separate definitions.
Likewise the coefficient, quotient-ring and NTT models and the two field representations
require mathematical identifications. We state those connections on paper.
The reductions \isa{B5K}, \isa{B6K} and \isa{K\_klss} are game specifications.
Choice of representatives and exact Gaussian sampling carry no verified running-time bound.

\begin{center}
\begin{minipage}{\columnwidth}
\textbf{Premises for the dense reduction.}\par\smallskip
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{@{}>{\RR}p{0.26\linewidth}>{\RR}p{0.29\linewidth}>{\RR}X@{}}
\toprule
Premise & Content & Justification \\
\midrule
\texttt{gen\_valid} & Full kernel basis with bounded GS lengths & Construction in
Appendix~\ref{app:bound}, on accepted outputs.\\
\texttt{ll\_gen} & Generator terminates almost surely & Assumed for the profile generator.\\
\texttt{spec\_tail} & Replicated high parts meet the Gram cap & Lemma~\ref{lem:B}.
Identify the law and diagonalize the lift at odd roots on paper.\\
\texttt{G6\_sample\_pre}, \texttt{conv} & Preimage and convolution errors &
Lemmas~\ref{lem:G} and~\ref{lem:C} under (C1)--(C3).\\
\texttt{hint\_rlwe\_hard} & Hint game comparison & Lemma~\ref{lem:B} under (C4) and the RLWE assumption.\\
\texttt{dkg\_reserve\_}\allowbreak\texttt{conv} & Sum of $m_h$ fresh parts per component &
Paper induction using discrete Gaussian convolution.\\
\texttt{deal\_s\_cl}, \texttt{deal\_s'\_cl} & Per-dealer split laws &
Lemma~\ref{lem:L} and paper identification of the joint block.\\
\texttt{env\_cl} & One envelope with matching openings &
Lemma~E and the paper simulation of the transcript.\\
\texttt{no\_corrupt\_}\allowbreak\texttt{seal} & No protected opening &
Game restriction. Coupling to actual shares is on paper.\\
\bottomrule
\end{tabularx}
\end{minipage}
\end{center}

For \texttt{dkg\_reserve\_conv}, apply \isa{dgauss\_vec\_convolution\_close} after each
addition. At step $j\ge2$ the harmonic width is
$\sig'_s\sqrt{(j-1)/j}\ge\sig'_s/\sqrt2$ by construction, so (C1) suffices.
The $m_h-1$ errors add for each of two components.
Lemmas~LS and E are the sharing and envelope steps in the proof of Lemma~\ref{lem:X}.
\begin{itemize}
\item \emph{Algebra, parity, quorums, affine share maps, and decoder (\isa{C1\_Algebra}, \isa{C1\_Quorum},
  \isa{C1\_Decoder}, \isa{C1\_Decoder\_Prob}).} \isa{C1\_Algebra} verifies \isa{key\_relation},
  \isa{first\_block\_recovered}, \isa{dec\_noise}, \isa{two\_releases\_give\_trapdoor},
  \isa{known\_pool\_gives\_trapdoor}, \isa{star\_relation}, \isa{two\_openings\_kernel},
  \isa{preimage\_target\_from\_hints}, centred $\Decomp_\beta$ bounds, and the mod-2 cyclotomic parity theorems
  (\isa{signed\_perm\_eval1\_mod2}, \isa{multipool\_extract\_parity\_invariant}, \isa{negacyclic\_mul\_eval1\_mod2},
  \isa{multipool\_two\_releases\_parity\_leak}). \isa{C1\_Quorum} verifies \isa{certified\_is\_honest},
  \isa{honest\_is\_certified}, \isa{certificate\_unique}, \isa{off\_polynomial\_is\_corrupt},
  \isa{inconsistent\_shares\_two\_certificates}, \isa{degree\_2f\_second\_certificate},
  \isa{quorum\_intersection\_gen}, and the exact-linear share lower bound (\isa{degree\_f\_share\_map\_additive},
  \isa{exact\_degree\_f\_share\_map\_affine}). \isa{C1\_Decoder} and \isa{C1\_Decoder\_Prob} verify the
  3-combination Reed--Solomon decoder (\isa{decode\_comb\_exact}, \isa{decode\_comb\_honest},
  \isa{decode\_comb\_wrong\_prob}, \isa{decode\_comb\_complete}).
\item \emph{Agreed-log pool machine (\isa{C1\_Pool}, \isa{C1\_Instances}).} Over any consensus with $n \ge 3f+1$,
  monotone $|C| \le f$, and decision agreement, the agreed-log part of Result~\ref{res:pool} gives \isa{honest\_dealer\_in\_every\_pool},
  \isa{one\_identity\_per\_pool}, \isa{undecided\_sealed}, \isa{conflicting\_decision\_seals},
  \isa{quorum\_digest\_unique}, \isa{unique\_w}, and \isa{two\_releases\_unreachable}, instantiated over
  Tendermint ($n = 3f+1$) and, for static corrupt sets, the game's decision oracle at $(100, 33)$ and $(2000, 666)$.
\item \emph{Arbitrary-board Lock, approve-time incarnation, and anisotropic-split Lemma~X (\isa{C1\_Usable}).}
  Over an unconstrained external board with zero agreement assumption and adaptive $\mathrm{Corrupt}(j)$
  ($|C| \le f$), \isa{lock\_quorum\_unique} proves any two size-$(n - f)$ \texttt{Lock} quorums sharing $\pi$,
  $u$ or $(\mathit{req},\mathsf a)$ bind identical
  $\mathrm{Lock}(\pi,u,\mathit{req},\mathsf a,d_{\mathrm{rec}}(\pi),\mathit{id})$ with $u<Q$.
  \isa{lock\_quorum\_unique\_syndrome} proves the corresponding agreement for honest $\omega_i$.
  \isa{no\_pad\_on\_two\_pools} excludes a second pool for the same attempt.
  \isa{arbitrary\_board\_budget\_bound} bounds active pools by $Q$.
  \isa{arbitrary\_board\_homega\_hrel\_budget\_bound} covers the union of honest syndrome
  and release pools. \isa{two\_honest\_one\_reserve\_prepared\_sample\_Keff\_theorem}
  checks a nonzero prepared draw with two dealers and one reserve.
  The board instances are \isa{c1\_board\_profiles} and \isa{board\_release\_reachable}.
  \isa{approve\_time\_incarnation\_exclusive} gives exclusivity under monotone counter advance.
  \isa{anisotropic\_split\_lazy\_designation} (with
  \isa{anisotropic\_split\_lazy\_designation\_spmf}, \isa{anisotropic\_lemma\_x\_pool\_r1},
  \isa{anisotropic\_lemma\_x\_dkg\_mh}, \isa{anisotropic\_non\_exchangeable\_marginals\_still\_simulated}, and
  \isa{exchangeable\_sum\_lazy\_designation}) proves exact distribution equality for Lemma~\ref{lem:X} over any
  abelian group under dealer-dependent residual families $\mathcal{K}_j$ and common fresh law $\Phi$.
\item \emph{Aggregate CryptHOL game chain (\isa{C1\_Shamir\_Sim}, \isa{C1\_Hybrid}, \isa{C1\_Secrecy}).}
  \isa{pool\_view\_from\_aggregates} simulates $f$ private shares plus all public polynomials from four
  aggregates; \isa{masks\_close} and \isa{scheme\_to\_hyb6\_rlwe} verify the aggregate-game hops from random-oracle
  releases to Hint-RLWE/RLWE and 4-sample RLWE.
\item \emph{Identities known in advance (\isa{C1\_Known\_Identity}).} In the game of
  \isa{known\_scheme\_to\_hyb6} a table of $N$ uniform identity blocks and the challenge block are given to the
  adversary before it names its part of $(s', s)$, and each of its $n$ release queries is an index into the
  table with the known shift $(K_0,K_1,K_3)$ of a fresh pool. An entry may be named in
  any order and more than once. The chain of \isa{scheme\_to\_hyb6} holds there within $N + 2$ NTRU advantages
  (one per block), $n\,(2\eps_{\mathrm{conv}} + \eps_{\mathrm{smp}})$, one Hint-RLWE advantage with $n$ hints and
  one four-sample RLWE advantage, by reductions \isa{B5K} and \isa{B6K} that generate the table themselves;
  \isa{known\_scheme\_to\_hyb6\_rlwe} replaces the Hint-RLWE term by its reduction to RLWE, and
  \isa{uniform\_hard\_known\_bound} is an instance. (In \isa{C1\_Known\_Identity} the challenge block $h^*$ is
  fixed outside the $N$-entry table without an index guess, paying $N + 1$ NTRU advantages in \emph{Hyb3} plus
  $1$ in \emph{Hyb7}, i.e.\ $N + 2$ total; in~\eqref{eq:bound}, \emph{Hyb3} pays $Q_{\mathit{id}}\,\Adv^{\mathrm{NTRU}}$
  across all queried identities before the $1/Q_{\mathit{id}}$ guess of \emph{Hyb6} (\isa{C1\_Guess}), which
  multiplies \emph{Hyb7}'s single restoration and the challenge bracket, with the claim convention above.)
\item \emph{Negacyclic NTT ring isomorphism and Gao partial-EEA decoder (\isa{C1\_Ntt\_And\_Gao}).}
  This theory proves the isomorphism presupposed by the ring model of
  \isa{C1\_Shamir\_Sim}. Transporting that model to the profile fields is a paper step.
  \isa{ntt\_ring\_isomorphism} (with \isa{neg\_modulus\_factorization}, \isa{intt\_ntt\_id}, \isa{ntt\_intt\_id},
  \isa{ct\_ntt\_stages\_eq\_rec}, \isa{gs\_intt\_stages\_eq\_rec}, and Pratt/root instances
  \isa{negacyclic\_ntt\_p\_r4096}, \isa{negacyclic\_ntt\_p\_r4096\_n2000}) proves
  $\mathbb{F}_q[X]/(X^d + 1) \cong \mathbb{F}_q^d$ and butterfly equivalence; \isa{gao\_decode\_eq\_unique\_rs\_decoder}
  and \isa{decode\_comb\_gao\_eq} prove the executable Gao partial-EEA decoder~\cite{gao2003new} equals \isa{C1\_Decoder}'s
  unique-decoding specification and export directly into \isa{Conf\_C1}.
\item \emph{Discrete Gaussian calculus, dealing split, locale discharge, and wide CDT
  (\isa{Lattice\_Gaussian\_Proofs}, \isa{C1\_Gaussian\_Dealing}, \isa{C1\_Locale\_Discharge}).}
  \isa{Lattice\_Gaussian\_Proofs} proves 1D Poisson summation on $\mathbb{Z}$ and $2\mathbb{Z}$
  (\isa{poisson\_summation\_gauss\_Z}, \isa{poisson\_summation\_gauss\_2Z}), MR07 smoothing~\cite[Lemma~3.3]{micciancio2007worst}
  (\isa{G1\_eta\_Z\_bound}), Lyubashevsky subgaussian tails (\isa{G5\_dgauss\_vec\_tail}), unconditional
  anisotropic coset smoothing (\isa{rho\_mat\_Zn\_coset\_ratio}), and Peikert anisotropic convolution~\cite{peikert2010efficient} on
  $\mathbb{Z}^N$ and $2\mathbb{Z}$ (\isa{peikert\_convolution\_Zn}, \isa{dgauss\_convolution\_2Z}).
  \isa{C1\_Gaussian\_Dealing} mechanizes Lemma~\ref{lem:L} Steps 5--6 (\isa{dealing\_posterior\_is\_dgauss\_mat},
  \isa{referee\_width\_bound\_N4096}, \isa{referee\_width\_bound\_N8192}, \isa{eps\_aniso\_lt\_2\_pow\_minus\_268},
  \isa{dealing\_cholesky\_simulated\_split\_close}) and radix-2 wide CDT sampling (\isa{wide\_cdt\_sampler\_close}).
  \isa{C1\_Locale\_Discharge} proves Lemma~\ref{lem:G} (\isa{gpv\_ntru\_regularity},
  \isa{gpv\_sample\_pre\_cond\_close}, \isa{gpv\_ntru\_preimage\_closeness}, \isa{preimage\_sampler\_dgauss}) and
  the KLSS23 Hint-RLWE reduction (\isa{hint\_rlwe\_to\_rlwe\_theorem}) for discrete Gaussians.
  The sharp forms \isa{gpv\_ntru\_preimage\_int\_closeness\_sharp} (integer preimages),
  \isa{gpv\_ntru\_preimage\_closeness\_sharp} and
  \isa{hint\_rlwe\_to\_rlwe\_theorem\_sharp} give $2\eps/(1-\eps)$ in the respective comparisons,
  plus $2\delta_{\mathrm{hint}}$ for hints. We use the relaxed charges in \eqref{eq:bound}.
  The interpretations require positive scales, an additive surjection with compatible multiplication
  lifts, smoothing and spectral conditions and \texttt{gen\_valid} on generator support (a full NTRU
  kernel basis with nonzero, bounded Gram--Schmidt lengths). The nonuniform witness
  \isa{c1\_hint\_hard\_concrete\_dgauss\_witness\_2\_neg20} uses dimension one,
  $\mathbb Z_2$ and $Q=1$ at $2^{-20}$. In dimension 4096, \isa{c1\_P\_R4096\_hint\_hard\_dgauss} and
  \isa{c1\_P\_R4096\_N2000\_hint\_hard\_dgauss} fix the dense moduli, coefficient reduction,
  lifts, input widths and counts, and prove nonuniformity at the preimage and RLWE widths.
  These and the two profile-specific known-identity corollaries require \texttt{gen\_valid} and
  \texttt{spec\_tail} for the replicated high-part distribution. Lemma~\ref{lem:B} supplies
  the spectral argument, using the identification of that distribution and multiplication lift.
\item \emph{Dealing and supporting bounds (\isa{C1\_Dealing\_Soundness}).}
  \isa{masked\_comb\_arbitrary\_schedule\_unique\_poly},
  \isa{theorem\_A5\_per\_query\_prob\_bound} and \isa{theorem\_A5\_multi\_query\_prob\_bound}
  cover fixed data and injective honest evaluation points ($|H|\le n-1$), including projected
  combination checks. Binding the data before the query is a protocol argument.
  \isa{lemma\_B\_decomp0\_subgaussian}, \isa{lemma\_B\_spectral\_hint\_tail} use independent
  high parts and odd frequencies for even $d$. \isa{lemma\_R\_ternary\_spectral\_bound}
  gives the triangle bound and \isa{lemma\_R\_ternary\_spectral\_bound\_eigenvector}
  gives the sharper $1-\delta^2$ version. \isa{lemma\_D\_integer\_detection\_bound} and
  \isa{lemma\_D\_mod\_q\_detection\_bound} cover integer and modular detection under the stated
  centering, $u\ge1$ and $q\ge4b$ hypotheses. For Proposition~\ref{prop:barrier} the two orderings
  are distinguished by \isa{prop\_A10\_black\_box\_msis\_barrier} and
  \isa{prop\_A10\_prequeried\_adaptive\_w01\_barrier}. The latter uses the point term
  $p_{\max}+(2\beta-1)/q$ for distinct inputs.
\item \emph{Adaptive CPA experiment (\isa{C1\_Adaptive\_E2E}).} In addition to Lemma~LS,
  \isa{lemma\_E\_lazy\_dem\_rom\_programming} assumes matching corrupt openings,
  \isa{lemma\_E\_multi\_envelope\_bound} sums per-envelope errors,
  \isa{mode\_e\_multi\_ct\_decouple} compares protected seals and
  \isa{hyb6\_prime\_idstar\_decouple\_Dp\_sum} handles the target rounds.
  \isa{theorem\_A1\_adaptive\_secrecy\_e2e} belongs to \isa{c1\_adaptive\_e2e},
  which extends \isa{c1\_hint\_hard}. The three stages share adversary state.
  The DKG and Mode~E seal prefix run
  before the table, guessed target and challenge. It assumes finite $A$, $1\le m_h$,
  $k+m_h\le|A|$, two dealing comparisons (cost $2|A|\eps_L$), per-envelope closeness,
  unopened protected seals, positive identity budget, bounded index and lossless generator,
  prefix and continuation games. It charges reserve convolution, table NTRU and hints, then
  identity-weighted target and challenge terms. The protocol counts a joint $2d$ DKG block
  and shares one cap $Q$ across non-target and target rounds. The theorem uses separate
  round bounds. The core samples fresh secret material after the prefix, whose plaintexts
  are functions of the prefix state. Identifying that material with the DKG reserve,
  coupling seals to the actual $z_1$ shares, scheduling corruptions and adding FO/AEAD
  are paper steps. The Gaussian profile interpretations reach the known-identity game.
  The abstract adaptive locale has a uniform witness, with no assembled Gaussian profile instance.
\item \emph{Profile witnesses.} \isa{C1\_Profile\_Certificates} is checked in Isabelle2026 using
  interval/code evaluation (\texttt{HOL-Decision\_Procs.Approximation} and \texttt{Pratt\_Certificate}).
  It covers prime and width witnesses (\isa{C1\_C4\_P\_R4096}, \isa{C1\_C4\_P\_R4096\_N2000}),
  detection (\isa{lemma\_D\_rho\_41\_80\_cert}), finite CDT checks
  (\isa{check\_narrow\_cdt\_tv\_sound}), selected ledger bounds, decryption and packed wire arithmetic.
  \isa{signed\_of\_mag\_close} and \isa{wide\_cdt\_signed\_mag\_sampler\_close}
  in \isa{C1\_Gaussian\_Dealing} lift the magnitude comparison through an independent sign. The scripts independently evaluate
  the two statistical tables at the stated budgets. In particular
  \isa{sampler\_distances\_certified} gives the dense ceiling $2^{-91.02}$,
  while the first sampler entry in Table~\ref{tab:terms} rounds the script value
  $-91.02505$. The identity budgets in
  \isa{table8\_and\_table10\_Q\_id\_full\_stat\_certified} are symbolic.
  The scripts combine these terms with the candidate bounds in Table~\ref{tab:om}.
\item \emph{Sub-linear sortition cohorts (\isa{C1\_Sortition\_Cohort}).} Mechanizes hypergeometric all-corrupt
  and Chv\'atal MGF bounds (\isa{hypergeom\_all\_corrupt\_128bit}, \isa{universal\_async\_cohort\_128bit},
  \isa{async\_cohort\_n2000\_811\_128bit}, \isa{async\_cohort\_n10000\_1255\_128bit}), composition with Lemma~X
  (\isa{cohort\_async\_n2000\_811\_anisotropic\_r1}, \isa{cohort\_anon\_cut\_n2000\_m78\_anisotropic\_r1}), and
  the set-containment result for public non-erasing cohorts (\isa{public\_non\_erasing\_cohort\_adaptive\_exhaustion}).
  Seven \texttt{eval} checks cover finite-population and auxiliary integer witnesses.
  The static asynchronous corollaries use Lemma~X with $k=0$ openings.
  The anonymous-cut result permits adaptive openings subject to the survivor bound.
  The universal $(1501,751)$ cohort requires $n\ge1501$. Anonymous cuts assume a hiding shuffle and
  \emph{E1}--\emph{E2} before exposure.
\item \emph{One-message release, CSR, and regularity (\isa{C1\_One\_Message}).} Mechanizes Lemma~\ref{lem:csr}
  (\isa{csr\_mlwe\_context.lemma\_csr\_advantage}, \isa{lemma\_csr\_coset\_ratio\_step}), Lemma~\ref{lem:reg}
  (\isa{irreducible\_rat\_poly\_pow2}, \isa{parseval\_negacyclic\_roots}, \isa{lemma\_reg\_ntt\_zero\_set\_ceiling},
  \isa{lemma\_reg\_ntt\_zero\_set\_bound}, \isa{lemma\_reg\_ntt\_zero\_set\_bound\_2d}), and the conditional hybrid composition for
  Theorem~\ref{thm:om} (\isa{om\_z0\_recovery},
  \isa{om\_key\_relation}, \isa{two\_stage\_target\_identity},
  \isa{two\_stage\_preimage\_steering\_close}, \isa{two\_stage\_preimage\_unsteering\_close}, \isa{om\_pool\_lazy\_designation\_r1},
  \isa{poster\_w\_three\_fingerprints\_soundness}, \isa{five\_col\_trapdoor\_rlwe\_bound},
  \isa{per\_pool\_guess\_hybrid\_bound}, \isa{theorem\_om\_secrecy\_bound},
  \isa{theorem\_om\_statistical\_bound\_lt\_profiles}, and ground $\mathrm{GF}(3329)$ interpretation
  \isa{om\_nonvacuity\_witness}). This last interpretation checks locale consistency only.
  It has $4\eps=1$ and supplies no quantitative profile instance. \isa{theorem\_om\_combined\_ordinary\_csr\_and\_exact\_primes}
  checks the combined $2^{-122.99}$ ceiling and unit terms. Its $Q_H$ denotes our
  $Q_{\mathrm{cand}}$. Concrete pool and unsteering games must instantiate the premises.
\item \emph{Multi-pool and oracle bounds (\isa{C1\_Multipool\_And\_Bounds}).}
  \isa{even\_sum\_sublat\_eq\_ideal\_2\_X\_minus\_1},
  \isa{parity\_fix\_challenge\_signed\_in\_sublat}, \isa{parity\_fixed\_two\_releases\_no\_leak} and \isa{lemma\_ext\_coset\_convolution}
  give the ideal, parity and single-coset steps under the indicated mass hypotheses.
  \isa{lemma\_tail\_gram\_min\_eigenvalue} and \isa{lemma\_tail\_all\_conjugate\_roots\_union}
  prove the full fixed-root Gram tail, including small-ball and net estimates, and the root union. The full image and convolution argument is on paper.
  The same theory checks the conditional FO and decryption bounds below and the indexed
  single-target and telescoping arithmetic of Lemma~\ref{lem:qrom-w}, assuming
  the O2H step. Its 14 \texttt{smt (verit)} steps use kernel reconstruction.
\end{itemize}

\para{Agreed-log pool invariants (Result~\ref{res:pool}, \isa{C1\_Pool}).}
In every reachable state with $2E \ge n + f + 1$: every pool has an uncorrupted qualified dealer; all honest
$\omega_i$ and $\zeta_i$ on one pool target one decided identity and one echoed $w$; nothing is emitted for
undecided or conflicting slots. Honest key shares on one pool never use challenges differing by a unit.

\subsection{Dealing proof, robustness, consistency, liveness, and structure}\label{app:deal}

\begin{athm}[dealing soundness for every schedule, probability bounds checked in \isa{C1\_Dealing\_Soundness}]\label{thm:A}
For $Q_O$ classical random-oracle queries, the probability that any dealing header accepted by a set $A$ of at
least $f+1$ honest validators fails to bind all of $A$ to evaluations of one degree-$\le f$ polynomial
$(P_{x,b}, P_{y,b})$ determined by $(\mathit{rt}, g)$ before $R_b$ is drawn, with $R_b P_{x,b}(0) + P_{y,b}(0) =
v_{0,b}$ and $\|P_{x,b}(0)\|_2 < B'_b/\sqrt{41.80}$, is at most
$Q_O^2 2^{-255} + Q_O\bigl(\binom{n-1}{f+2}(L/q)^{t_1} + 2^{-192} + q^{-4}\bigr)$.
\end{athm}

\noindent\emph{Proof.} Recall from Section~\ref{sec:scheme} that a dealing concatenates all block vectors into
$z = (x_1, y_1, \dots)$ of length $L \in \{8{,}576,\, 13{,}056\}$, commits validator $i$'s salted shares
$(z_i, \mu_i)$ in leaf $i$ under Merkle root $\mathit{rt}$ (statement digest $T$ hashing session, dealer, shape,
and $\mathit{rt}$), derives $\gamma = H_G(T) \in \mathbb{Z}_q^{t_1}$, publishes degree-$\le f$ masked
combinations $g_c(X) = \mu_c(X) + \sum_{r=1}^L \gamma_c^{\,r} z_r(X)$ ($1 \le c \le t_1$, digest
$\mathit{dg} = H(g)$), derives $R_b = H_R(T, \mathit{dg}, b) \in \{-1, 0, 1\}^{384 \times N_b}$, publishes
$v_{0,b} = R_b x_b + y_b \bmod q$ ($\|v_{0,b}\|_2 \le B'_b$), derives
$D_b = H_D(T, \mathit{dg}, b, v_{0,b}) \in \mathbb{Z}_q^{4 \times 384}$, and publishes the non-constant
coefficients $u_{b,c}(X)$ of $D_{b,c}(R_b x_b(X) + y_b(X))$.
\begin{enumerate}
\item \emph{Hash extraction.} At the first query to $H_G, H_R$, or $H_D$ naming $\mathit{rt}$ (or $\mathit{dg}$),
  let $\mathrm{Ext}(\mathit{rt}, i)$ be the unique leaf preimage $(z_i, \mu_i)$ in the random-oracle query table
  reaching index $i$ of $\mathit{rt}$ (and likewise extract $g$ from $\mathit{dg}$). Except when two 256-bit
  hash queries collide or a later query hits an existing digest—probability at most
  $\binom{Q_O}{2} 2^{-256} + Q_O^2 2^{-256} \le Q_O^2 2^{-255}$—every honest acceptor $i$ holds
  $\mathrm{Ext}(\mathit{rt}, i)$, fixed before $\gamma$ is drawn, and $(T, \mathit{dg})$ fixes $g$ before $R_b$.
\item \emph{Masked-combination consistency across all subsets.} For a corrupt dealer, at most $n - 1$ extracted
  positions are honest. For each $(f+2)$-subset $S$ of honest extracted positions, let $\lambda_S \ne 0$ be the
  dual parity-check vector of degree-$\le f$ Reed--Solomon evaluations on $S$: $(z_i)_{i \in S}$ lie on one
  degree-$\le f$ polynomial iff $a_S := \sum_{i \in S} \lambda_{S,i} z_i = 0$. If $a_S \ne 0$, then for each
  $c \in \{1, \dots, t_1\}$ the combined syndrome
  $\sum_{i \in S} \lambda_{S,i}\bigl(\mu_{c,i} + \sum_{r=1}^L \gamma_c^{\,r} z_{r,i}\bigr) =
  \bigl(\sum_{i \in S} \lambda_{S,i} \mu_{c,i}\bigr) + \sum_{r=1}^L a_{S,r} \gamma_c^{\,r}$ is a non-constant
  polynomial in $\gamma_c$ of degree $\le L$ with coefficients fixed before $\gamma$, vanishing with probability
  $\le L/q$. Across $t_1$ independent $\gamma_c$ and at most $\binom{n-1}{f+2}$ subsets $S$, the union bound per
  $H_G$ query is $\binom{n-1}{f+2}(L/q)^{t_1} \le 2^{-192}$ by definition of $t_1$.
\item \emph{Unique candidate polynomial fixed before $R_b$.} For any $g$, let
  $A(g) = \{i \text{ honest} : \mu_{c,i} + \sum_{r=1}^L \gamma_c^{\,r} z_{r,i} = g_c(\alpha_i)\;\forall c\}$.
  Every honest acceptor lies in $A(g)$. On every $(f+2)$-subset of $A(g)$, the combined values are evaluations
  of $g_c$ of degree $\le f$, so their combined syndromes vanish; outside Step~2's failure event, all shares on
  $A(g)$ lie on a single degree-$\le f$ polynomial vector $P_g = (P_{x,b}, P_{y,b})_b$, uniquely determined by
  $(\mathit{rt}, \gamma, g)$ whenever $|A(g)| \ge f + 1$.
\item \emph{Norm detection per $H_R$ query.} Because $R_b = H_R(T, \mathit{dg}, b)$ hashes $(\mathit{rt}, g)$,
  $R_b$ is drawn independently of $P_g$. If $|A(g)| \ge f + 1$ and $\|P_{x,b}(0)\|_2 \ge b_{\mathrm{norm}} :=
  B'_b/\sqrt{41.80}$ (where $q/b_{\mathrm{norm}}>2^{13.9}>40$ across both dense profiles),
  Lemma~\ref{lem:D} at $k = 384, \rho = 41.80$ bounds $\Pr_{R_b}[\|R_b P_{x,b}(0) + P_{y,b}(0) \bmod q\|_2 \le
  B'_b] \le 2^{-192}$ per $H_R$ query.
\item \emph{Projection consistency per $H_D$ query.} Because $D_b = H_D(T, \mathit{dg}, b, v_{0,b})$ hashes
  $(\mathit{rt}, g, v_{0,b})$, if $v_{0,b} \ne R_b P_{x,b}(0) + P_{y,b}(0)$ then
  $\Pr_{D_b}[D_b(v_{0,b} - R_b P_{x,b}(0) - P_{y,b}(0)) = 0] = q^{-4}$ per $H_D$ query.
\item \emph{Conclusion.} When $|A| \ge f + 1$, $A \subseteq A(g)$ fixes $P = P_g$. For every $i \in A$ and row
  $D_{b,c}$, the degree-$\le f$ polynomial $D_{b,c}(R_b P_{x,b}(X) + P_{y,b}(X)) - D_{b,c} v_{0,b} - u_{b,c}(X)$
  vanishes at $\ge f + 1$ points $\alpha_i$, hence identically; evaluating at $X = 0$ gives
  $D_b(R_b P_{x,b}(0) + P_{y,b}(0) - v_{0,b}) = 0$, so $R_b P_{x,b}(0) + P_{y,b}(0) = v_{0,b}$ by Step~5 and
  $\|P_{x,b}(0)\|_2 < B'_b/\sqrt{41.80}$ by $\|v_{0,b}\|_2 \le B'_b$ and Step~4. Charging Steps 2, 4, 5 to the
  $Q_O$ oracle queries completes the bound. \qed
\end{enumerate}

\begin{athm}[robust release and accountability; proved on paper]\label{thm:rob}
Under $|C| \le f$, synchronous key generation, and a pool with $\ge f+1$ qualified dealers held by all honest
validators, a common finalized request and delivery of honest messages yield a unique public key $b$,
a unique pool syndrome $w$ and one valid key $\zb$ (publicly or via Mode~E / pads), provided the received
$m$ rows with $b_e$ errors satisfy $2b_e+f+1\le m$ and have $2f+1$ agreements. Off-polynomial signed
shares convict corrupt signers. Exclude signature forgery, Theorem~\ref{thm:A} and decoder failures,
and failure of the honest-sum norm events used below.
\end{athm}

\noindent\emph{Proof.} Exclude signature forgery ($n\,\Adv^{\mathrm{SIG}}$), Theorem~\ref{thm:A} failure, and
3-combination decoder failure ($\eps_{\mathrm{dec}}$). Under synchronous key generation (and synchronous or
fully delivered pool shares), all $n - |C| \ge 2f + 1$ honest validators hold shares of every qualified dealer on
a single degree-$\le f$ polynomial per dealer (Theorem~\ref{thm:A}). Because $\mathit{vk}_i$, $\omega_i$, and
$\zeta_i$ (as well as $\mathrm{PadRelMsg}_i$ in Modes P/D, where honest pad shares lie on one degree-$\le f$
polynomial $E_{\mathsf a}$ up to hash collision or pad $\eps_{\mathrm{cons}}$) are linear combinations of dealt shares, the
$n - |C| \ge 2f + 1$ honest shares lie on a unique degree-$\le f$ polynomial $P_h$ with at most $f$ corrupt rows.
By \isa{C1\_Quorum.honest\_is\_certified}, \isa{certified\_is\_honest} and
\isa{C1\_Decoder.decode\_comb\_complete}, within this decoding radius every
certificate decodes to $P_h(0)$ (giving a unique $b$, a unique echoed $w$, and a unique $(z_1, z_3)$ or
$(z_1 + E_{\mathsf a}(0), z_3)$), and by \isa{C1\_Quorum.off\_polynomial\_is\_corrupt} every signed share disagreeing with
$P_h(\alpha_j)$ is from $j \in C$ (verifiable directly in public or Mode~P/D releases, and in Mode~E upon
revealing $\xi_R$ checked against $\mathit{rb}$). Finally, $\Fid \zb = t$ holds by \isa{key\_relation},
$\|c_0\|_\infty \le M$ holds by $\Decomp_\beta$, and by Theorem~\ref{thm:A} each of at most $f$ corrupt qualified
dealers has secret norm $< B'_b/\sqrt{41.80}$ (slack $\le 11.05$ on $(p_0, p_1)$ and $\le 12.46 < 12.6$ on $p_3$)
and the DKG pair has slack at most $11.05$ as well.
For the two dense profiles expose independent ideal candidate draws for every seat before selection.
For each fixed nonempty subset of $h$ draws in dimension $N$, their sum has variance proxy
$h\sig^2 I$. The probability of exceeding $1.59\sig\sqrt{Nh}$ is bounded by
$\exp[-N(1.59^2-1-\ln(1.59^2))/2]$. Union over all subsets, including those selected adaptively.
The ideal failure probability is below $2^{n-3549}+2P\,2^{2f+1-1774}$ for the DKG and both
pool blocks. Add the sampler distances of Lemma~\ref{lem:N} to return to implemented draws.

There may be just one honest qualified pool dealer. For $a\le f$ corrupt dealers the pool
multiplier is at most
$a\gamma+1.59\sqrt{2f+1-a}\le f\gamma+1.59\sqrt{f+1}\le D_f$
for either stated slack $\gamma$, where $D_f=12.6f+1.5\sqrt{f+1}$. The first inequality
uses monotonicity and the second uses $0.09\sqrt{f+1}\le0.14f$ at these profiles.
Thus $B_3=D_f\sig_{p'}\sqrt d$ suffices. Define the dense cap by
\[
 B_z=1.01\sqrt{(D_f\sig_p\sqrt{2d}+\beta\sqrt d/2)^2+dM^2+B_3^2}.
\]
 The DKG multiplier is at most
$11.05f+1.59\sqrt{n-f}$. Since multiplication by $c_0$ has operator norm at most $dM$,
the DKG contribution to the first pair has norm below $0.003D_f\sig_p\sqrt{2d}$.
Adding $\|c_1\|\le\beta\sqrt d/2$ by the triangle inequality therefore fits the $1.01$
factor in $B_z$ applied to the combined caps for the first pair, $c_0$ and $z_3$.
This gives $\mathrm{KeyValid}$ outside the stated events. \qed

\begin{athm}[ciphertext consistency with checked conditional collision bound]\label{thm:K1}
In the random-oracle model for coin expansion, no adversary (even holding $(s', s)$) outputs $(\mathit{id},
\mathit{ct}, \zb_1, \zb_2)$ where $\zb_1, \zb_2$ pass $\mathrm{KeyValid}$ and decrypt $\mathit{ct}$ to two
distinct non-rejecting plaintexts with probability exceeding $\binom{Q_G+2}{2}2^{-512}+2^{-4377}$.
\end{athm}

\noindent\emph{Proof.} Fix $(b, \mathit{id}, \mathit{ct}, \mathit{aad})$ and suppose $\zb_1, \zb_2$ both pass
$\mathrm{KeyValid}$ and neither decryption returns \texttt{MalformedCiphertext} (which depends on
$\mathit{ct}.\mathrm{kem}$ alone) or \texttt{FoReencryptionMismatch}. Let $s_1, s_2 \in \{0,1\}^{256}$ be the
KEM seeds decoded from $\mathit{ct}.\mathrm{kem}$ by $\zb_1, \zb_2$. Once $s_r$ is decoded, steps 3--5 of
$\mathrm{Dec}$ evaluate $(K_r, c_r) = G_{\mathrm{fo}}(H(b), \mathit{id}, s_r)$, check
$\mathrm{KEMEnc}_{\mathit{id}}(s_r; c_r) = \mathit{ct}.\mathrm{kem}$, and run deterministic
$\mathrm{AEAD.Open}(K_r, \mathit{ad}, \mathit{ct}.\mathrm{body})$ without using $\zb_r$ again. Thus distinct
non-rejecting outcomes force $s_1 \ne s_2$ with
$\mathrm{KEMEnc}_{\mathit{id}}(s_1; c_1) = \mathit{ct}.\mathrm{kem} = \mathrm{KEMEnc}_{\mathit{id}}(s_2; c_2)$,
so two distinct queries among the at most $Q_G + 2$ evaluations of $G_{\mathrm{fo}}$ collide on their first full-precision
ring component $u_0(c) = a r(c) + e_0(c) \bmod q$. For any fixed $r$, the map $e_0 \mapsto a r + e_0 \bmod q$ is
injective on centred vectors of $\ell_\infty$-norm $\le 15 < q/2$, so under random-oracle coin expansion two
distinct 512-bit coin strings $c \ne c'$ collide on $u_0$ with probability at most
$p_{\max}^d \le (0.40)^d < 2^{-5400}$ (union over $< 2^{1023}$ pairs of 512-bit coin strings is $< 2^{-4377}$).
Outside that oracle event, $c \mapsto u_0(c)$ is injective on $\{0,1\}^{512}$, so each fresh 512-bit coin output
of $G_{\mathrm{fo}}$ hits a previously fixed $u_0$ with probability $\mu \le 2^{-512}$. A union bound over all
$\binom{Q_G+2}{2}$ pairs gives the first term by
\isa{theorem\_A7\_fo\_ciphertext\_consistency} and
\isa{theorem\_A7\_fo\_consistency\_coin\_injective\_512} for a bounded lossless oracle game
with deterministic injective expansion. Averaging adds the expansion-table failure term. \qed

\begin{athm}[eventual liveness; proved on paper]\label{thm:R}
Under $|C| \le f$, log agreement and bounded inclusion/finality after GST, session round length $R_s$ exceeding
delivery plus inclusion, fair assignment with continuing usable pool supply, sufficient budget
for all attempts, timeout covering post-GST delivery, and the conditions of Theorem~\ref{thm:rob},
every decided height or approved claim eventually completes release if the claimant participates
and requests necessary retries.
\end{athm}

\noindent\emph{Proof.} Under log agreement, all honest validators evaluate prefixes of one sequence of finalized
entries. Let $\Delta$ bound post-GST message delivery and block-decision skew among honest validators, $B_{\mathrm{inc}}$
bound honest transaction inclusion in blocks/slots, $\rho_{\mathrm{ret}}$ be the retransmission interval for
pending attempts, and $H_G$ be the first height/slot decided after $\mathrm{GST} + \Delta$. Because
$R_s \ge B_{\mathrm{inc}} + \lceil 2\Delta/\tau_{\mathrm{blk}} \rceil$, every pool session $\pi$ opened at or
after $H_G$ runs all four rounds synchronously after GST: every honest committee dealer's header enters round~1,
every honest receiver's \texttt{Missing} or \texttt{Open} complaint enters round~2/4, and every honest dealer's
answer enters round~3, so $\ge f + 1$ committee dealers qualify and every honest validator installs pool $\pi$
with a complete share (call such a pool \emph{usable}).
\begin{enumerate}
\item \emph{Completion of a usable post-$H_G$ assignment.} Suppose an incomplete request attempt is assigned a
  usable pool $\pi$ at height/slot $A \ge H_G$ with $u < Q$. Within $\Delta$, all $n - |C| \ge 2f + 1$ honest
  validators see the assignment, complete any external-board \texttt{Lock} quorum ($\Delta$), emit $\omega_i$
  (retransmitted every $\rho_{\mathrm{ret}}$ so no lagging validator permanently drops $\omega_i$), certify $w$
  and form an $(n - f)$-echo quorum within $\rho_{\mathrm{ret}} + 2\Delta$, and emit $\zeta_i$ (or
  $\mathrm{EncRelMsg}_i$ / $\mathrm{PadRelMsg}_i$), yielding a valid key $\zb$ by Theorem~\ref{thm:rob} within a
  bounded window $T_{\mathrm{rel}}$ (recorded on chain within $B_{\mathrm{inc}}$ blocks, or delivered to $R$).
\item \emph{Supply and finite retries.} Only a finite set $\mathfrak{B}$ of attempts are assigned before $H_G$ or
  receive a pool opened before $H_G$ (at most $m$ sessions open per block and each pool is assigned at most
  once). No demand can wait forever in the assignment queue while $u < Q$: if the head of \texttt{demand} stalled,
  \texttt{ready} would remain empty, causing the supply rule to open new sessions after $H_G$, each closing $4 R_s$
  blocks later as a usable pool in \texttt{ready}—a contradiction. Every attempt of a request either completes within
  $T$ blocks or enqueues a retry attempt (automatically for public heights, or upon claimant retry for claims);
  once the finitely many pre-$H_G$ pools in $\mathfrak{B}$ are exhausted, the next assigned pool is usable and
  completes by Step~1. \qed
\end{enumerate}

\begin{aprop}[exact degree-$f$ share maps are affine; machine-checked in \isa{C1\_Quorum}]\label{prop:affine}
Over a prime field $\mathbb{F}$ with $f \ge 1$ and $n \ge f + 2$ distinct nonzero points $\alpha_1, \dots,
\alpha_n$, any $G : \mathbb{F}^m \to \mathbb{F}^k$ mapping evaluations of every $m$-tuple of degree-$\le f$
polynomials to evaluations of $k$ degree-$\le f$ polynomials is affine.
\end{aprop}

\noindent\emph{Proof.} Retain the first $f + 2 \ge 3$ distinct points $\alpha_1, \dots, \alpha_{f+2}$ (extending
any degree-$\le f$ interpolant on them uniquely to $\alpha_{f+3}, \dots, \alpha_n$). By Lagrange interpolation on
$f + 2$ points, $(y_1, \dots, y_{f+2}) \in \mathbb{F}^{f+2}$ are evaluations of a polynomial of degree $\le f$
iff the $X^{f+1}$ leading coefficient vanishes: $\sum_{i=1}^{f+2} \lambda_i y_i = 0$, where
$\lambda_i = \prod_{j \in \{1,\dots,f+2\}\setminus\{i\}} (\alpha_i - \alpha_j)^{-1} \ne 0$. Applying this to the
constant polynomial $1$ (degree $0 \le f$) gives $\sum_{i=1}^{f+2} \lambda_i = 0$. Define
$g(y) := G(y) - G(0)$, so $g(0) = 0$. Whenever $y_1, \dots, y_{f+2} \in \mathbb{F}^m$ satisfy
$\sum_{i=1}^{f+2} \lambda_i y_i = 0$, the hypothesis on $G$ gives $\sum_{i=1}^{f+2} \lambda_i G(y_i) = 0$, hence
$\sum_{i=1}^{f+2} \lambda_i g(y_i) = 0$. Setting $y_4 = \dots = y_{f+2} = 0$ yields
$\lambda_1 g(y_1) + \lambda_2 g(y_2) + \lambda_3 g(y_3) = 0$ whenever $\lambda_1 y_1 + \lambda_2 y_2 +
\lambda_3 y_3 = 0$. Taking $y_2 = 0$ gives $\lambda_1 g(y_1) = -\lambda_3 g(-(\lambda_1/\lambda_3)y_1)$, and
taking $y_1 = 0$ gives $\lambda_2 g(y_2) = -\lambda_3 g(-(\lambda_2/\lambda_3)y_2)$. For arbitrary
$u, v \in \mathbb{F}^m$, set $y_1 = -(\lambda_3/\lambda_1)u$, $y_2 = -(\lambda_3/\lambda_2)v$, and
$y_3 = u + v$; then $\lambda_1 y_1 + \lambda_2 y_2 + \lambda_3 y_3 = 0$, so
$0 = \lambda_1 g(y_1) + \lambda_2 g(y_2) + \lambda_3 g(u + v) = -\lambda_3 g(u) - \lambda_3 g(v) +
\lambda_3 g(u + v)$, giving $g(u + v) = g(u) + g(v)$ (\isa{C1\_Quorum.degree\_f\_share\_map\_additive}). Over a
prime field $\mathbb{F} = \mathbb{Z}_p$, every scalar is an integer multiple $r \cdot 1_{\mathbb{F}}$, so
additivity implies $\mathbb{F}$-linearity $g(c u) = c g(u)$, and $G(u) = G(0) + g(u)$ is affine
(\isa{C1\_Quorum.exact\_degree\_f\_share\_map\_affine}). \qed

\begin{aprop}[single-syndrome one-message barrier, conditional orderings checked]\label{prop:barrier}
If a pool publishes a single syndrome $w^{01} = p_0 + a p_1$ at dealing and hashes
$x_{\mathit{id}} \leftarrow D_{\mathbb{Z}, \sig_x}^d$ online at width satisfying
$p_{\max, q} := \max_{a \in \mathbb{Z}_q} \Pr_{z \leftarrow D_{\mathbb{Z}, \sig_x}}[z \equiv a \pmod q] \le
\beta/q$ (satisfied by margin $> 2^{21}$ at $\sig_x \ge \gamma_T\sqrt{q}\,\bar\eta(2d)$), any simulator
$\mathcal{S}$ given uniform $(a, b, t)$ that answers extraction on one simulated pool with probability $\epsilon$
over $L\ge2$ pre-queried identities (whose oracle outputs $(h_{\mathit{id}_j},x_{\mathit{id}_j})_{j=1}^L$ are
jointly $\delta$-close to $(U(\Rq) \times D_{\mathbb{Z}, \sig_x}^d)^L$) yields upon $L$ rewinds from the
post-dealing state a nonzero $v \in R^3$ with $[1 \mid a \mid b - \beta]v = 0 \pmod q$ and
$\|v\|_2 \le 2 B_z + \beta\sqrt{d}$ with probability at least
$(L\epsilon-1)/(L-1)-\delta-\Delta_L$, where
\[
 \Delta_L=L^2\bigl(p_{\max,q}+(2\beta-1)/q\bigr)^d
 \le L^2\bigl((3\beta-1)/q\bigr)^d .
\]
\end{aprop}

\noindent\emph{Proof.} Query the random oracles on $L$ distinct identities before running $\mathcal{S}$'s pool
dealing, fixing $(h_j, x_j) = (h_{\mathit{id}_j}, x_{\mathit{id}_j})$ and $y_j = h_j x_j \in \Rq$
($1 \le j \le L$). The simulator may choose $w^{01}$ after seeing the entire table.
Thus fixing one entry does not fix its high part. For equal high parts the
difference $y_b-y_a$ lies in the difference of two low-part intervals in
each coordinate, independently of the common shift $t-w^{01}$. By \isa{decomp0\_same\_fibre\_diff\_le}
the absolute difference is at most $\beta-1$, giving at most $2\beta-1$ residues per coordinate.
The pre-queried bound of
\isa{prop\_A10\_prequeried\_adaptive\_w01\_barrier} therefore charges
$(p_{\max,q}+(2\beta-1)/q)^d$ per pair in the ideal table.
A union bound over fewer than $L^2$ pairs and a single comparison of the joint
table laws give failure probability at most $\Delta_L+\delta$.
Run $\mathcal{S}$'s pool dealing once, save post-dealing state $\mathit{st}$ (fixing
$w^{01}$), and execute $\mathcal{S}$'s extraction phase $L$ times from $\mathit{st}$ with independent coins for
$j = 1, \dots, L$. Let $N \in \{0, \dots, L\}$ count valid output keys and $\epsilon_j(\mathit{st})$ be the
conditional success probability on $\mathit{id}_j$. Since $N \le \mathbf{1}_{N \ge 1} +
(L - 1)\mathbf{1}_{N \ge 2}$ pointwise on $\{0, \dots, L\}$, $\sum_{j=1}^L \epsilon_j(\mathit{st}) =
\mathbb{E}[N \mid \mathit{st}] \le 1 + (L - 1)\Pr[N \ge 2 \mid \mathit{st}]$, so averaging over $\mathit{st}$
gives $\Pr[N \ge 2] \ge (L\epsilon - 1)/(L - 1)$. Whenever two runs $j \ne j'$ output valid keys
$\zb^{(j)}, \zb^{(j')}$ with $c_0^{(j)} \ne c_0^{(j')}$, every valid key satisfies
$(z_0 - c_1) + a z_1 + (b - \beta) c_0 = w^{01}$ (\isa{C1\_Algebra.star\_relation}), so
$v = \bigl((z_0^{(j)} - c_1^{(j)}) - (z_0^{(j')} - c_1^{(j')}),\; z_1^{(j)} - z_1^{(j')},\;
c_0^{(j)} - c_0^{(j')}\bigr)^\top$ is nonzero, satisfies $[1 \mid a \mid b - \beta]v = 0 \pmod q$
(\isa{C1\_Algebra.two\_openings\_kernel}), and has Euclidean norm
$\|v\|_2 \le \|\zb^{(j)}\|_2 + \|\zb^{(j')}\|_2 + \|c_1^{(j)}\|_2 + \|c_1^{(j')}\|_2 \le 2 B_z + \beta\sqrt{d}$.
\qed

\subsection{Supporting lattice, sampler, detection, and decryption-oracle lemmas}\label{app:lattice}

We prove every supporting lattice, sampler, norm-detection, and decryption-oracle lemma invoked in
Appendices~\ref{app:bound}--\ref{app:deal}. Throughout, $\rho_{\sqrt{\Sigma}}(z) =
\exp(-\tfrac{1}{2} z^\top \Sigma^{-1} z)$, and for any full-rank lattice $\Lambda\subseteq\mathbb R^m$ with
$\sqrt{\Sigma} \succeq \eta_\eps(\Lambda)$ and any shift $c \in \mathbb{R}^m$, Poisson summation gives the coset
ratio $\rho_{\sqrt{\Sigma}}(\Lambda + c)/\rho_{\sqrt{\Sigma}}(\Lambda) \in [(1-\eps)/(1+\eps), 1]$~\cite{gentry2007trapdoors}.
\begin{alem}[Lemma~C, discrete Gaussian convolution~\cite{peikert2010efficient,kim2023toward}]\label{lem:C}
Let $\Sigma_1,\Sigma_2\succ0$, $\Sigma_3^{-1}=\Sigma_1^{-1}+\Sigma_2^{-1}$ and
$\sqrt{\Sigma_3}\succeq\eta_\eps(\Lambda)$ with $\eps\le1/2$. Take independent
$x_1\leftarrow D_{\mathbb Z^m,\sqrt{\Sigma_1}}$ and $x_2\leftarrow D_{\Lambda,\sqrt{\Sigma_2},c}$.
Then $x_1+x_2$ is within $\eps_{\mathrm{conv}}=\eps/(1-\eps)$ of
$D_{\mathbb Z^m,\sqrt{\Sigma_1+\Sigma_2},c}$ for (i) $\Lambda=\mathbb Z^m$ and arbitrary $c$,
or (ii) a full-rank sublattice $\Lambda\subseteq\mathbb Z^m$ with $c=0$ in both input and target.
\isa{Lattice\_Gaussian\_Proofs} covers $\mathbb Z^m$ and $2\mathbb Z$.
\end{alem}

\noindent\emph{Proof.} For any $v \in \mathbb{Z}^m$, $\Pr[x_1 + x_2 = v] \propto \sum_{x \in \Lambda}
\exp\bigl(-\tfrac{1}{2}[(v - x)^\top \Sigma_1^{-1}(v - x) + (x - c)^\top \Sigma_2^{-1}(x - c)]\bigr)$. Completing
the square in $x$ around $\mu(v) := \Sigma_3(\Sigma_1^{-1} v + \Sigma_2^{-1} c)$ splits the exponent into
$(v - c)^\top (\Sigma_1 + \Sigma_2)^{-1}(v - c) + (x - \mu(v))^\top \Sigma_3^{-1}(x - \mu(v))$. Hence
$\Pr[x_1 + x_2 = v] = K \cdot \rho_{\sqrt{\Sigma_1 + \Sigma_2}}(v - c)\,\theta(v)$ where
$\theta(v) := \rho_{\sqrt{\Sigma_3}}(\Lambda - \mu(v))/\rho_{\sqrt{\Sigma_3}}(\Lambda) \in
[(1-\eps)/(1+\eps), 1]$ because $\sqrt{\Sigma_3} \succeq \eta_\eps(\Lambda)$ (note that when
$\Lambda = \mathbb{Z}^m$, $v - x \in \mathbb{Z}^m$ for all $x \in \mathbb{Z}^m$; when $\Lambda \subsetneq
\mathbb{Z}^m$ and $c = 0$, $v - x \in \mathbb{Z}^m$ likewise holds for all $v \in \mathbb{Z}^m, x \in \Lambda$).
Normalizing over $v \in \mathbb{Z}^m$ forces the pointwise probability ratio against
$D_{\mathbb{Z}^m, \sqrt{\Sigma_1 + \Sigma_2}, c}$ to lie in $[(1-\eps)/(1+\eps), (1+\eps)/(1-\eps)]$, so the
total variation distance is at most $\tfrac{1}{2}\bigl(\tfrac{1+\eps}{1-\eps} - 1\bigr) = \eps/(1-\eps)$. \qed

\begin{alem}[Lemma~G, NTRU identity-block regularity and GPV preimages~\cite{gentry2007trapdoors}; machine-checked in \isa{C1\_Locale\_Discharge}]\label{lem:G}
Let $h \in \Rq$, let $T$ be a basis of $\Lambda^\perp([1 \mid h]) = \{(x, p) \in R^2 : x + h p \equiv 0
\pmod q\}$ with $\|T\|_{\mathrm{GS}} \le \gamma_T\sqrt{q}$, and let $\sig \ge \gamma_T\sqrt{q}\,\bar\eta(2d)$.
Then $(x + h p \bmod q, x, p)$ for $(x, p) \leftarrow D_{\mathbb{Z}^{2d}, \sig}$ and $(y, x, p)$ for
$y \leftarrow U(\Rq)$, $(x, p) \leftarrow \mathrm{SamplePre}(h, T, y)$ have statistical distance at most
$\eps_{\mathrm{smp}} = 4\eps + 4\eps^2$.
\end{alem}

\noindent\emph{Proof.} The surjection $(x, p) \mapsto x + h p \bmod q$ from $\mathbb{Z}^{2d}$ onto $\Rq$ has
kernel $\Lambda^\perp([1 \mid h])$, whose smoothing parameter satisfies
$\eta_\eps(\Lambda^\perp) \le \|T\|_{\mathrm{GS}}\,\bar\eta(2d) \le \sig$~\cite[Lemma~3.1]{gentry2007trapdoors}.
By~\cite[Corollary~2.8]{gentry2007trapdoors}, the marginal of $x + h p \bmod q$ is within $2\eps/(1+\eps) \le
2\eps$ of $U(\Rq)$, and conditioned on $x + h p \equiv y \pmod q$ the exact posterior is $D_{\Lambda^y, \sig}$ on
the coset $\Lambda^y$. On basis $T$, $\mathrm{SampleD}$ outputs $v \in \Lambda^y$ with probability proportional
to $\rho_\sig(v)/\prod_{i=1}^{2d} \rho_{\sig_i}(\mathbb{Z} - c_i(v))$ where
$\sig_i = \sig/\|\tilde t_i\|_2 \ge \bar\eta(2d) \ge \eta_{\eps/(2d)}(\mathbb{Z})$~\cite[Lemma~4.4]{gentry2007trapdoors}.
Each 1D denominator lies in $[(1 - \eps/(2d))/(1 + \eps/(2d)), 1]\,\rho_{\sig_i}(\mathbb{Z})$, so after
normalization the probability ratio against $D_{\Lambda^y, \sig}$ lies in $[L, L^{-1}]$ for
$L = ((1 - \eps/(2d))/(1 + \eps/(2d)))^{2d}$, giving conditional sampler distance at most
$\tfrac{1}{2}(L^{-1} - 1) \le 2\eps + 4\eps^2$ for every $y$. The triangle inequality yields
$2\eps + (2\eps + 4\eps^2) = 4\eps + 4\eps^2$. \qed

\begin{alem}[Lemma~B, subgaussian spectral hint bound and Hint-RLWE~\cite{kim2023toward,espitau2024flood}; Hint-RLWE reduction machine-checked in \isa{C1\_Locale\_Discharge}]\label{lem:B}
Let $c_1, \dots, c_Q$ be the high parts $\Decomp_\beta(\xi_i)_0$ of independent uniform $\xi_i \leftarrow U(\Rq)$,
with $M = \lceil(q-1)/(2\beta)\rceil$, $V = (2M+1)^2/12$, and $(2M+1)^2 \le q$. For every $\delta > 0$,
\begin{align*}
  \Pr\!\left[s_1\!\left(\sum_{i=1}^Q M(c_i)^\top M(c_i)\right) \ge Q d V(1 + \delta)\right] \\
  \le d \exp\bigl(-Q(\delta - \ln(1+\delta))\bigr).
\end{align*}
Consequently, when $B_{\mathrm{hint}}=QdV(1+\delta)$ makes the right side at most
$\delta_{\mathrm{hint}}=2^{-128}$ ($\delta=0.000053145$ at $Q=2^{36}$ and $0.00042521$ at $Q=2^{30}$) and
$1/\sig_0^2 = 2(1/\sig_s^2 + B_{\mathrm{hint}}/\sig_1^2)$ satisfies $\sig_0 \ge \sqrt{2}\,\bar\eta(d)$,
distinguishing $(a, a s + s')$ from uniform given $Q$ hints $(\xi_i, s' c_i + y'_i, s c_i + y_i)$ ($s, s' \leftarrow
D_{\sig_s}$, $y_i, y'_i \leftarrow D_{\sig_1}$) reduces to 1-sample $\mathrm{RLWE}_{q, \sig_0}$ within
$\Adv^{\mathrm{RLWE}}_{\sig_0} + 4\eps + 2\delta_{\mathrm{hint}}$.
\end{alem}

\noindent\emph{Proof.} (1)~Each coefficient of $c_i$ places mass $\beta/q$ on $0 < |k| < M$, $(\beta-1)/q$ on $0$,
and $\le \beta/q$ on $\pm M$. Letting $P_+$ be the mixture of uniform laws on $\{-M+1, \dots, M-1\}$ and
$\{-M, \dots, M\}$ proportional to weights $\beta$ at $|k| < M$ and the boundary weight at $\pm M$, the uniform
law on $\{-N, \dots, N\}$ has log-MGF $g((2N+1)x) - g(x)$ at $\theta = 2x$ for $g(x) = \ln(\sinh x / x)$; since
$\tfrac{d}{dx}(x^2/6 - g(x)) = x/3 - (\coth x - 1/x) \ge 0$ on $x \ge 0$, it is $N(N+1)/3$-subgaussian, so $P_+$
is $M(M+1)/3$-subgaussian. Writing the coefficient law as $((q+1)P_+ - \delta_0)/q$, its MGF satisfies
$m(\theta) = (1 + 1/q)m_+(\theta) - 1/q \le m_+(\theta)^{1+1/q}$ by Bernoulli's inequality ($m_+ \ge 1$), giving
subgaussian parameter $\tfrac{1}{3}M(M+1)(1 + 1/q) = ((2M+1)^2 - 1)(1 + 1/q)/12 \le V$.
(2)~At each primitive $2d$-th root of unity $\zeta = e^{i\phi}$, $c(\zeta) = \sum_{j=0}^{d-1} c_{i,j} v_j$ with
$v_j = (\cos j\phi, \sin j\phi) \in \mathbb{R}^2$ satisfying $\sum_{j=0}^{d-1} v_j v_j^\top = \tfrac{d}{2} I_2$.
Introducing $G \sim \mathcal{N}(0, I_2)$ gives, for $0 < \lambda < 1/(dV)$,
$\mathbb{E}[\exp(\lambda |c_i(\zeta)|^2)] = \mathbb{E}_G \mathbb{E}_{c_i}[\exp(\sqrt{2\lambda}\langle G,
c_i(\zeta)\rangle)] \le \mathbb{E}_G[\exp(\lambda V \sum_j \langle G, v_j\rangle^2)] =
\mathbb{E}_G[\exp(\lambda V d \|G\|_2^2/2)] = (1 - \lambda d V)^{-1}$.
(3)~Multiplying over $Q$ independent challenges and optimizing Markov's inequality at
$\lambda = \delta/(d V(1+\delta))$ gives $\Pr[\sum_{i=1}^Q |c_i(\zeta)|^2 \ge Q d V(1+\delta)] \le
\exp(-Q(\delta - \ln(1+\delta)))$; since $M(c_i)^\top M(c_i)$ are simultaneously diagonalized by the $d$ roots
$\zeta$, a union bound over $\zeta$ bounds $s_1$. Conditioning the Hint-RLWE game on $s_1 \le B_{\mathrm{hint}}$
changes real and random worlds by $\le \delta_{\mathrm{hint}}$ each, and~\cite[Theorem~1]{kim2023toward} (in the
spectral form of~\cite[Theorem~1]{espitau2024flood}) applies Lemma~\ref{lem:C} once per secret coordinate ($2\eps$
each, $4\eps$ total) to simulate $(s', s)$ and all $Q$ hints from one $\mathrm{RLWE}_{q, \sig_0}$ sample. \qed

\begin{alem}[Lemma~R, spectral norm of 384-row ternary challenge matrices]\label{lem:R}
Let $R \in \{-1, 0, 1\}^{k \times N}$ have i.i.d.\ entries equal to $0$ with probability $\tfrac{1}{2}$ and
$\pm 1$ with probability $\tfrac{1}{4}$ each. For every $\delta \in (0, 1)$ and $r > 1$,
\begin{align*}
  \Pr\!\left[s_1(R^\top R) \ge \frac{r N}{2(1-\delta^2)}\right] \\
  \le \left(1 + \frac{2}{\delta}\right)^{\!k} \exp\!\left(-\frac{N}{2}(r - 1 - \ln r)\right).
\end{align*}
At $k=384$, $\delta=0.05$, use $r=3,2.31,1.8986$ at $N=4096,8192,16384$, respectively.
The failure bounds are each below $2^{-128}$. Thresholds below $6160,9486,15594.96$ cover the nominal
$6245,9602$ and realized $B_{\mathrm{eff}}=\hat\sig_y^2/(4\hat\sig^2)\approx
6244.78346,9602.03207,15594.96298$, respectively.
\end{alem}

\noindent\emph{Proof.} Each entry has MGF $\tfrac{1}{2} + \tfrac{1}{2}\cosh\theta = \cosh^2(\theta/2) \le
\exp(\theta^2/4)$, so it is $\tfrac{1}{2}$-subgaussian. For any unit vector $u \in S^{k-1}$, the $N$ coordinates
of $R^\top u$ are independent and $\tfrac{1}{2}$-subgaussian, so for $0 < \lambda < 1$,
$\mathbb{E}[\exp(\lambda \|R^\top u\|_2^2)] \le (1 - \lambda)^{-N/2}$, and optimizing at $\lambda = 1 - 1/r$
gives $\Pr[\|R^\top u\|_2^2 \ge r N/2] \le \exp(-\tfrac{N}{2}(r - 1 - \ln r))$. By volumetric covering, $S^{k-1}$
admits a $\delta$-net of size $\le(1+2/\delta)^k$. Take a unit top eigenvector $v$ of $RR^\top$
and a net point $u$ within $\delta$. Then $\langle u,v\rangle^2\ge(1-\delta^2/2)^2\ge1-\delta^2$.
Positivity gives $\|R^\top u\|^2\ge(1-\delta^2)s_1(R^\top R)$. Union over the net.
\isa{lemma\_R\_ternary\_spectral\_bound\_eigenvector} checks this Rayleigh argument, which sharpens the $(1-\delta)^2$ triangle bound. \qed

\begin{alem}[Lemma~N, narrow and radix-2 wide CDT samplers, analytic and interval bounds]\label{lem:N}
The implementation samples $\sig < 11.2$ from a 192-bit-threshold CDT table truncated at $|x| \le \lceil 14.2\sig
\rceil$ (table distance $\tau(\sig)$ from $D_{\mathbb{Z}, \sig}$), and samples $\sig \ge 11.2$ via radix-2
convolution $\sum_{j=0}^{L-1} 2^j x_j$ with $x_j$ drawn independently from the table of
the binary64 base $\sig_b\approx\sig/\sqrt{(4^L-1)/3}$ in $[5,11.2)$, realizing width $\hat\sig$ with $|\hat\sig/\sig - 1| \le 2^{-51}$
for the stated inputs. For the candidate oracle only, the base cutoff is
$\lceil16.5\sig_b\rceil$. The width conditions use realized widths, including
the tighter one-message margins. One wide sample has statistical distance from
$D_{\mathbb{Z}, \hat\sig}$ at most
\begin{align*}
  e_{\mathrm{CDT}}(\sig) &:= L\,\tau(\sig_b) + (L - 1)\,\frac{\eps_2(\sig_b)}{1 - \eps_2(\sig_b)}, \\
  \eps_2(\sig_b) &:= 2\sum_{m=1}^{\infty} \exp\!\left(-\frac{2\pi^2 \sig_b^2 m^2}{5}\right).
\end{align*}
For the dense profiles, use the exact binary64 bases and cutoffs in \texttt{bound\_terms.out}.
The wide bases satisfy $\sig_b\ge5.477$, $\eps_2(\sig_b)<2^{-169.8}$ and
$\tau(\sig_b)\le2^{-151.16}$. The per-draw distances are at most $2^{-184.9}$ for $\sig_r=1$,
$2^{-152.16}$ for $\sig_{s,\mathrm{deal}}=7120816245988179/2^{50}$ and $2^{-145.97}$ for
wide masks and blindings. Summing the individual unrounded charges gives
$\eps_{\mathrm g}<2^{-138.9}$ ($8576$ draws), $\eps'_{\mathrm g}<2^{-133.09}$ at $n=100$
and $<2^{-133.5}$ at $n=2000$ ($13{,}056$ draws), $5d\,e_{\mathrm{CDT}}(1)<2^{-170.6}$
and total dense sampler charge $<2^{-91.02}$ at either full budget.
\end{alem}

\noindent\emph{Proof.} Define $y_L := 0$ and $y_j := x_j + 2 y_{j+1}$ for $j = L - 1, \dots, 0$, so the output
is $y_0$. Replacing all $L$ draws $x_j$ by exact $D_{\mathbb{Z}, \sig_b}$ costs $L\,\tau(\sig_b)$. By downward
induction from $j = L - 2$ to $0$, suppose $y_{j+1}$ is replaced by $D_{\mathbb{Z}, s}$ with
$s^2 = \sig_b^2(4^{L - j - 1} - 1)/3 \ge \sig_b^2$. Then $2 y_{j+1} \sim D_{2\mathbb{Z}, 2s}$, and applying
Lemma~\ref{lem:C} on the sublattice $\Lambda = 2\mathbb{Z}$ (with dual $(2\mathbb{Z})^* = \tfrac{1}{2}\mathbb{Z}$)
gives harmonic variance $\sig_3^2 = (\sig_b^{-2} + (2s)^{-2})^{-1} \ge \tfrac{4}{5}\sig_b^2$ (minimized at
$s = \sig_b$), whose dual smoothing sum on $\tfrac{1}{2}\mathbb{Z} \setminus \{0\}$ is
$\sum_{m \ne 0} \exp(-2\pi^2 \sig_3^2 (m/2)^2) \le 2\sum_{m \ge 1} \exp(-2\pi^2 \sig_b^2 m^2/5) =
\eps_2(\sig_b)$. Thus each of the $L - 1$ steps adds
at most $\eps_2(\sig_b)/(1 - \eps_2(\sig_b))$. \qed

\begin{alem}[Lemma~D, Fourier/H\"older dealing norm detection]\label{lem:D}
Let $R \in \{-1, 0, 1\}^{k \times N}$ be distributed as in Lemma~\ref{lem:R}, $x \in \mathbb{Z}^N$ have centred
entries in $(-q/2, q/2]$ with $\|x\|_2 \ge b > 0$ and $q \ge 40 b$, and $y \in \mathbb{Z}^k$ be arbitrary. For
every $u \ge 1$,
\[
  \Pr_R\!\left[\|R x + y \bmod q\|_2^2 \le \rho b^2\right]
  \le e^{u\rho}\bigl(\Phi(u) + \eps_q\bigr)^k,
\]
where $\eps_q \le 2.8 \times 10^{-11}$ and
$\Phi(u) = \max\!\bigl(\sup_{w \in [0.1, 1]} \mathbb{E}_G[|\cos(\sqrt{u w/2}\,G)|^{2/w}],\;
(1 + u)^{-1/2} + \Pr[|G| > \pi/\sqrt{0.2 u}]\bigr)$ for $G \sim \mathcal{N}(0, 1)$. At $k = 384$, $u = 2.3$ and
$\rho = 41.80$ bound the right-hand side below $2^{-192}$.
\end{alem}

\noindent\emph{Proof.} (1)~For one row $r$ of $R$ and $Z := \langle r, x \rangle$, independence of coordinates
with characteristic function $(1 + \cos\theta)/2 = \cos^2(\theta/2)$ gives
$\mathbb{E}[e^{i\theta Z}] = \prod_{j=1}^N \cos^2(\theta x_j/2) \ge 0$ for all $\theta \in \mathbb{R}$.
(2)~Using $\exp(-s(Z + c)^2) = \mathbb{E}_G[\exp(i\sqrt{2s}\,G(Z + c))]$ ($s > 0$) and Step~1's nonnegativity,
$\mathbb{E}[\exp(-s(Z + c)^2)] = \mathbb{E}_G[e^{i\sqrt{2s}\,G c}\prod_j \cos^2(\sqrt{s/2}\,G x_j)] \le
\mathbb{E}_G[\prod_j \cos^2(\sqrt{s/2}\,G x_j)] = \mathbb{E}[e^{-s Z^2}]$, so any shift $y$ only decreases the
expectation.
(3)~Over $\mathbb{Z}$, set $w_j = x_j^2/\|x\|_2^2$ and $u' = s\|x\|_2^2 \ge u := s b^2$ (scaling $\|x\|_2$ down
to $b$ only increases $\prod_j \cos^2$). Grouping small weights $S_{\mathrm{sm}} = \{j : w_j < 0.1\}$ (total
weight $w_{\mathrm{sm}}$) and applying H\"older's inequality across $\{j \notin S_{\mathrm{sm}}\}$ with exponents
$1/w_j$ plus $1/w_{\mathrm{sm}}$ gives a weighted geometric mean bounded by its maximum factor: each $w_j \ge 0.1$
contributes $\mathbb{E}_G[|\cos(\sqrt{u w_j/2}\,G)|^{2/w_j}]$, while on $|G| \le \pi/\sqrt{0.2 u}$ every
$j \in S_{\mathrm{sm}}$ has $\sqrt{u w_j/2}\,|G| \le \pi/2$ where $\cos^2 t \le e^{-t^2}$, bounding the small-weight
factor by $\mathbb{E}_G[e^{-u w_{\mathrm{sm}} G^2/2}]^{1/w_{\mathrm{sm}}} + \Pr[|G| > \pi/\sqrt{0.2 u}] \le
(1 + u)^{-1/2} + \Pr[|G| > \pi/\sqrt{0.2 u}]$, hence $\mathbb{E}[e^{-s Z^2}] \le \Phi(u)$.
(4)~Modulo $q$, for centred representative $v \equiv Z + y_r \pmod q$, $e^{-s v^2} \le P(Z + y_r)$ where
$P(t) = \sum_{m \in \mathbb{Z}} e^{-s(t + m q)^2}$ is $q$-periodic with positive Fourier coefficients; hence by
Step~1, $\mathbb{E}[P(Z + y_r)] \le \mathbb{E}[P(Z)] \le \mathbb{E}[P(Z_J)]$ for any coordinate subset
$J \subseteq [N]$. If some $|x_j| \ge b$, taking $J = \{j\}$ ($b \le |x_j| \le q/2$) gives
$\mathbb{E}[P(r_j x_j)] = \tfrac{1}{2}P(0) + \tfrac{1}{2}P(x_j) \le \tfrac{1}{2}(1 + e^{-u}) +
\sum_{m \ge 1}(e^{-s q^2 m^2} + e^{-s q^2(m - 1/2)^2})$; otherwise accumulate coordinates $< b$ into $J$ until
$b^2 \le \|x_J\|_2^2 < 2 b^2$, where the $m = 0$ term is $\le \Phi(u)$ by Step~3 and the $m \ne 0$ wrap terms
are bounded on $|Z_J| \le q/4$ by $2\sum_{m \ge 1} e^{-s q^2(m - 1/4)^2}$ and on $|Z_J| > q/4$ by Hoeffding's
tail $2\exp(-q^2/(64 b^2))$. For $q \ge 40 b$ and $u \ge 1$, every wrap correction is $\le \eps_q \le
2.8 \times 10^{-11}$, independent of $N$. Multiplying over $k$ independent rows and applying Markov's inequality
$\Pr[\|v_0\|_2^2 \le \rho b^2] \le e^{s\rho b^2}\mathbb{E}[e^{-s\|v_0\|_2^2}]$ at $s = u/b^2$ yields the bound.
\qed

\begin{aprop}[claimant decryption simulation]\label{prop:pdec}
Allow $Q_D$ calls to $\mathrm{Dec}_{\mathit{id}^*}(\mathit{ct},\mathit{aad})$ excluding the exact
challenge pair $(\mathit{ct}^*,\mathit{aad}^*)$. Count also the challenge and expansions induced by
FO calls, so $1+q_{G,\mathrm{adv}}\le Q_G$ and $1+q_{G,\mathrm{adv}}+q_{X,\mathrm{adv}}\le Q_X$.
For fixed valid keys satisfying the simultaneous decoding hypothesis below, the advantage increases by at most
\begin{align*}
  &N_{\mathrm{key}} Q_G \delta_{\mathrm{dec}}
  + \bigl(\tbinom{Q_G}{2} + Q_D Q_X\bigr) 2^{-512} \\
  &\quad{}+ \bigl(Q_D + \tbinom{Q_G}{2}\bigr) 2^{-5000}
  + \Adv^{\mathrm{INT\text{-}CTXT}}_{\mathrm{AEAD}}
\end{align*}
($N_{\mathrm{key}} \le Q^*$ keys for $\mathit{id}^*$, $\delta_{\mathrm{dec}} = 2^{-142.5}$ at $n = 100$ and
$2^{-177.0}$ at $n=2000$). At $Q_G=Q_D=Q_X=2^{64}$ the first three terms are approximately
$2^{-78.5}$ and $2^{-113.0}$ respectively for one key.
\end{aprop}

\noindent\emph{Proof.} Search the adversary-visible $G_{\mathrm{fo}}$ table for an entry
$(H(b),\mathit{id}^*,m)\mapsto(K,c)$ reproducing $\mathit{ct}.\mathrm{kem}$ by re-encryption.
Do this even for the challenge KEM header. Never use the challenger's private entry. On a match
return $\mathrm{AEAD.Open}(K,\mathit{ad},\mathit{ct}.\mathrm{body})$, otherwise reject.
For each fresh expansion require simultaneous correct decoding under all $N_{\mathrm{key}}$
eligible keys except with probability $N_{\mathrm{key}}\delta_{\mathrm{dec}}$, uniformly in the seed.
For a fixed list independent of those coins this follows by union using the worst-case rounding
bound below. A key selected using the expansion itself needs that same hypothesis.
Across $Q_G$ samples this gives the first term. Two FO entries can share coins with probability
$2^{-512}$ per pair. For different coins, the fresh $u_0$ point mass is at most
$(0.40)^{4096}<2^{-5000}$. For each decryption with no visible match, a fresh FO answer
hits a previously expanded string with probability at most $Q_X2^{-512}$, and otherwise its
$u_0$ hits the supplied value with probability at most $2^{-5000}$. Finally, acceptance under
the hidden challenge key on a different body or associated data is bounded by the single-challenge
AEAD real-opening versus rejection advantage. These are the events summed in
\isa{prop\_pdec\_simulation\_bound\_512} for bounded lossless interactions.
The simulator uses no extraction key, so Theorem~\ref{thm:sec} applies. \qed

\begin{table*}[t]
\caption{Scope of the Isabelle2026 and CryptHOL results in \isa{C1\_Release}. Each checked result
uses the indicated model or hypotheses. \emph{Core checked} identifies partial or conditional
results. Theorems in separate theories need the paper connections in Appendix~\ref{app:machine}.}\label{tab:status}
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}>{\RR}p{4.1cm}>{\RR}p{1.65cm}>{\RR}X@{}}
\toprule
Statement & Status & Theory and scope \\
\midrule
Key relation, recovery, noise, parity and affine share maps & checked &
\isa{C1\_Algebra}, \isa{C1\_Quorum}. Ring identities, centered integers, polynomial agreement,
uniqueness and off-polynomial blame. \\
Three-combination decoding and ring representation & checked &
\isa{C1\_Decoder}, \isa{C1\_Decoder\_Prob}, \isa{C1\_Ntt\_And\_Gao}. Gao partial EEA within the
unique decoding radius, NTT isomorphism, butterflies and two dense prime instances. \\
Pool, board and approval invariants & checked &
\isa{C1\_Pool}, \isa{C1\_Instances}, \isa{C1\_Usable}. Agreed-log assignment or arbitrary-board
quorum safety per attempt, symbolic signatures and monotone durable counters. \\
Lemmas C, L, N, X & core checked & \isa{Lattice\_Gaussian\_Proofs}, \isa{C1\_Gaussian\_Dealing},
\isa{C1\_Usable}. Integer and doubled-lattice cases, Steps 5--6 of Lemma~L given a factor,
radix-two sampler and exact lazy designation in the split model. \\
Aggregate chain, known identities, GPV, KLSS & checked &
\isa{C1\_Shamir\_Sim}, \isa{C1\_Hybrid}, \isa{C1\_Secrecy}, \isa{C1\_Known\_Identity},
\isa{C1\_Locale\_Discharge}. Embedding and lift, width and spectral conditions,
\texttt{gen\_valid} on NTRU support. \\
Adaptive CPA game, LS, E and Mode~E & core checked & \isa{C1\_Adaptive\_E2E}.
\isa{theorem\_A1\_adaptive\_secrecy\_e2e} sequences three games sharing adversary state.
Reserve and seal couplings are on paper. \\
Theorem~\ref{thm:A}, Lemmas B/R/D, Proposition~\ref{prop:barrier} & core checked &
\isa{C1\_Dealing\_Soundness}. Fixed-data query bounds, high-part and spectral estimates,
norm detection and ordering-specific barrier bounds. \\
Cohort survival and exhaustion (set containment) & checked & \isa{C1\_Sortition\_Cohort} and Lean~4
\texttt{PanZk.Bushel.SparseDealing}. Universal $(1501,751)$ for $n\ge1501$, specific
$(811,406)$ and $(1255,628)$ by code evaluation, anonymous cuts under shuffle and \emph{E1}--\emph{E2}. \\
One-message release & core checked & \isa{C1\_One\_Message}. Adaptive CSR, REG NTT counting,
five-column unit shift, two-stage unsteering identities, Lemma~X at $r=1$ and conditional
composition in \isa{theorem\_om\_secrecy\_bound}. \\
Multi-pool, FO, P-dec, decryption and QROM & core checked &
\isa{C1\_Multipool\_And\_Bounds}. Parity ideal, conditional coset comparison, Gram net
and root union, injective expansion, fixed-key simulation, scalar failure bounds and
arithmetic of the Lemma~W bound given the O2H step. \\
Profile certificates & checked & \isa{C1\_Profile\_Certificates}. Interval/code evaluation
(\texttt{HOL-Decision\_Procs.Approximation}, \texttt{Pratt\_Certificate}) of numerical
witnesses, CDT bounds including candidate sampling, and byte formulas. \\
\midrule
Protocol composition and progress & paper & Appendices~\ref{app:claims}--\ref{app:lattice}.
Transcript and opening simulations, joint caps, FO/AEAD, honest norm events, delivery and finality. \\
Extensions & paper & Appendix~\ref{app:secondary} and Appendix~\ref{app:qrom}. Concrete pool
and unsteering game instantiation required for Theorem~\ref{thm:om}, full 2-adic image and
coset convolution for EXT and stopping-time wrapper for Lemma~\ref{lem:qrom-w}. \\
\bottomrule
\end{tabularx}
\end{table*}

\section{One-message release, multi-pool parity, and concrete tables}\label{app:secondary}

\subsection{Theorem OM: commit-select-respond and regularity}\label{app:om}

To distinguish the three smoothing scales used across outer Hint-RLWE ($\eps = 2^{-128}$), per-candidate
base-mask sharing ($\eps_1 = 2^{-192}$), and inside-guess gadget/NTRU preimage steps ($\eps_{\mathrm{in}} =
2^{-256}$), define for any $\tilde\eps \in (0, \tfrac{1}{2})$ and integer dimension $m \ge 1$:
\begin{align}
  \bar\eta_{\tilde\eps}(m) &:= \frac{\sqrt{\ln(2m(1 + 1/\tilde\eps))/\pi}}{\sqrt{2\pi}}, &
  \eps_{\mathrm{conv}}(\tilde\eps) &:= \frac{\tilde\eps}{1 - \tilde\eps}, \notag\\
  \eps_{\mathrm{reg}}(\tilde\eps) &:= \frac{2\tilde\eps}{1 - \tilde\eps}, &
  \eps_{\mathrm{smp}}(\tilde\eps) &:= 4\tilde\eps + 4\tilde\eps^2, \notag\\
  \eps_{\mathrm{pre}}(\tilde\eps) &:= \eps_{\mathrm{smp}}(\tilde\eps) + 2\eps_{\mathrm{reg}}(\tilde\eps) + \tilde\eps^2, &&
  \label{eq:eps-param}
\end{align}
so that Theorem~\ref{thm:sec}'s unparameterized symbols are $\bar\eta(m) = \bar\eta_\eps(m)$,
$\eps_{\mathrm{conv}} = \eps_{\mathrm{conv}}(\eps)$, and $\eps_{\mathrm{smp}} = \eps_{\mathrm{smp}}(\eps)$. Call a
randomized map $F$ \emph{pointwise $\eps'$-base-hiding for shape $\Sigma_h \succ 0$} if there exists a
reference distribution $P_0$ such that for all shifts $x$ and outputs $K$,
$\Pr_{f_h \leftarrow D_{\sqrt{\Sigma_h}}}[F(x + f_h) = K] \in [(1 + \eps')^{-1}, 1 + \eps']\,P_0(K)$.

\begin{blem}[commit, select, respond (Lemma~CSR), conditional comparison checked in \isa{C1\_One\_Message}]\label{lem:csr}
Let $v \in R^{k+\ell}$ have coordinates from $D_{\sig_s}$ ($N := (k+\ell)d$) and $b' = [I_k \mid A]v$ (real
game $\Gamma_{\mathrm{real}}$) or $b' \leftarrow U(\Rq^k)$ (random game $\Gamma_{\mathrm{rand}}$). Across groups
$\pi \in \{1, \dots, Q\}$, oracle $\mathrm{Cand}(\pi,C,F)$ requires $s_1(M(C))^2\le B$ and $F$ to
be pointwise $\eps'$-base-hiding under the residual shape $\Sigma_C$ on \emph{every} call when the global
multi-candidate budget is positive. Here $\Sigma_h$ is a lower shape bound. The oracle draws
$m \leftarrow D_{\mathbb{Z}^N, \sig_1}$, stores $\hat z = m + C v$, and returns $F(\hat z)$;
$\mathrm{Open}(\pi, j)$ may be called at most once per group $\pi$ and returns $\hat z$ of candidate $j$. If
$\sig_y>\bar\eta_{\eps_1}(N)$, $\delta_y:=(\bar\eta_{\eps_1}(N)/\sig_y)^2$,
$\sig_1^2 \ge B \sig_y^2/(1 - \delta_y) + \|\Sigma_h\|_2$, and $1/\sig_0^2 = 2(1/\sig_s^2 + Q/\sig_y^2)$ with
$\sig_0\ge\sqrt2\,\bar\eta_\eps(d)$, then for fixed caps $Q_c$ on all calls and $Q'_c$ on calls
in groups with multiple candidates, under the residual split and identity-hint reduction hypotheses,
\[
 \Adv_\Gamma\le\Adv^{\mathrm{MLWE}}_{\sig_0}+2(k+\ell)\eps+2(4Q_c\eps_1+Q'_c\eps').
\]
\isa{lemma\_csr\_advantage} uses finite-ring openings, a bounded adaptive interaction and these
comparison hypotheses. The Gaussian argument below specifies the intended distributions.
\end{blem}

\noindent\emph{Proof.} Define intermediate game $\Gamma'$ identical to $\Gamma$ except that each group
$\pi \in \{1, \dots, Q\}$ samples one shared base mask $y_\pi \leftarrow D_{\mathbb{Z}^N, \sig_y}$, and each
candidate $(\pi,j)$ forms $m=M y_\pi+\tilde f$ with $M=M(C)$ and independent
$\tilde f\leftarrow D_{\mathbb Z^N,\sqrt{\Sigma_C}}$,
$\Sigma_C=\sig_1^2 I_N-\sig_y^2MM^\top\succ0$. Use the residual directly, with no test of future
group size. Game $\Gamma''$ uses independent $y_{\pi,j}\leftarrow D_{\mathbb Z^N,\sig_y}$ instead.
\begin{enumerate}
\item \emph{Single-candidate rerandomization ($\Gamma \approx \Gamma''$).} By hypothesis,
  $\Sigma_C := \sig_1^2 I_N - \sig_y^2 M M^\top \succeq (\frac{\delta_y}{1 - \delta_y} B \sig_y^2 + \|\Sigma_h\|_2)
  I_N\succeq\Sigma_h$. For $y\leftarrow D_{\mathbb Z^N,\sig_y}$ and independent $\tilde f$ as above, set
  $\Sigma_3 := \sig_y^2(I_N - \frac{\sig_y^2}{\sig_1^2} M^\top M)$. Direct expansion using
  $\Sigma_C = \sig_1^2(I_N - \frac{\sig_y^2}{\sig_1^2} M M^\top)$ gives
  $\Sigma_3 M^\top \Sigma_C^{-1} = \frac{\sig_y^2}{\sig_1^2} M^\top$, hence
  $\Sigma_3(\sig_y^{-2} I_N + M^\top \Sigma_C^{-1} M) = I_N$ and
  $z^\top \Sigma_C^{-1} z - \mu(z)^\top \Sigma_3^{-1} \mu(z) = \sig_1^{-2}\|z\|_2^2$ for
  $\mu(z) = \Sigma_3 M^\top \Sigma_C^{-1} z$. Thus completing the square yields
  $\Pr[M y + \tilde f = z] \propto \rho_{\sig_1}(z)\,\rho_{\sqrt{\Sigma_3}}(\mathbb{Z}^N - \mu(z))$. Since
  $s_1(M^\top M) \le B$, $\Sigma_3 \succeq \sig_y^2(1 - \frac{B\sig_y^2}{\sig_1^2}) I_N \succeq
  \sig_y^2\delta_y I_N=\bar\eta_{\eps_1}(N)^2 I_N$. Thus coset smoothing places the exact
  $M y+\tilde f$ within $\eps_{\mathrm{conv}}(\eps_1)$ of $D_{\mathbb Z^N,\sig_1}$.
  Charge at most $4\eps_1$ per conditional comparison, including any residual sampling error
  within that budget, and sum over at most $Q_c$ adaptive calls.
\item \emph{Sharing one base mask per group ($\Gamma'' \approx \Gamma'$).} Fix any full transcript $\tau$; in each
  multi-candidate group $\pi$ (with $J_\pi \ge 2$ candidates), $\tau$ specifies every commitment $K_{\pi, j}$ and
  at most one opened index $j^*_\pi$ (with response $\hat z^* = m^* + C_{\pi, j^*_\pi} v$). Conditioning on all
  other randomness, group $\pi$'s transcript factor in $\Gamma'$ is
  \begin{align*}
    &\sum_{y_\pi} P(y_\pi)\,\Pr\bigl[\tilde f_{\pi, j^*} = m^* - M_{\pi, j^*} y_\pi\bigr] \\
    &\quad\times \prod_{j \ne j^*} \Pr\bigl[F_{\pi, j}(C_{\pi, j}(v + y_\pi) + \tilde f_{\pi, j}) = K_{\pi, j}\bigr]
  \end{align*}
  (with $j^* = j^*_\pi$, omitting the $\tilde f_{\pi, j^*}$ factor if no candidate of $\pi$ is opened), whereas $\Gamma''$ replaces
  $y_\pi$ by independent $y_{\pi, j}$ inside each factor. By pointwise $\eps'$-base-hiding, each unopened factor
  lies in $[(1 + \eps')^{-1}, 1 + \eps']\,P_{0,\pi,j}(K_{\pi, j})$ uniformly for every $y_\pi$, while the
  remaining sum over $y_\pi$ equals the single-candidate marginal $\Pr_{\Gamma''}[m_{\pi, j^*_\pi} = m^*]$.
  Multiplying over the at most $Q'_c$ relevant factors, the two transcript probabilities
  have common support and ratio between $1/D$ and $D=(1+\eps')^{2Q'_c}$. This remains true
  for an adaptively selected opening. Pointwise $|p-q|\le(p+q)(D-1)/(D+1)$, hence
  $\Delta(\Gamma'',\Gamma')\le\tanh(Q'_c\ln(1+\eps'))\le Q'_c\eps'$.
\item \emph{Identity-hint MLWE reduction ($\Gamma'_{\mathrm{real}} \approx \Gamma'_{\mathrm{rand}}$).} Given
  $(A, b')$ and $Q$ identity hints $z_\pi = v + y_\pi$ ($y_\pi \leftarrow D_{\mathbb{Z}^N, \sig_y}$), a reduction
  answers $\mathrm{Cand}(\pi, C, F)$ by sampling $\tilde f$, computing $\hat z = C z_\pi + \tilde f =
  C v + (M(C) y_\pi + \tilde f)$, and returning $F(\hat z)$, and answers $\mathrm{Open}(\pi, j)$ with $\hat z$
  without needing to predict which candidate opens. By~\cite[Theorem~1]{kim2023toward}
  (cf.~\cite[Lemma~4]{hwang2026proving}, one convolution of Lemma~\ref{lem:C} per ring coordinate of
  $v \in R^{k+\ell}$), $Q$-identity-hint MLWE reduces to $\mathrm{MLWE}_{\sig_0}$ within $2(k+\ell)\eps$.
  Summing across real and random worlds yields the bound. \qed
\end{enumerate}

\begin{blem}[regularity of {$[1\mid a]$} (Lemma~REG), NTT counting in \isa{C1\_One\_Message}]\label{lem:reg}
For power-of-two $d$, prime $q\equiv1\pmod{2d}$, uniform $a\leftarrow U(\Rq)$, integer
$B\ge1$ with $2B-1\le q$, and
$s_0 = d \log(\sqrt{d}\,B)/\log q$, the scaled dual lattice
$\Lambda_q = \{(r, \bar a r) : r \in \Rq\} + q\mathbb{Z}^{2d}$ (where $\bar a(X) = a(X^{-1}) \in \Rq$) contains a
nonzero vector of $\ell_\infty$-norm $< B$ with probability at most
\[
  \delta_{\mathrm{reg}}(q,B):=\frac{1}{2d}\sum_{m=m_0}^{d}
  \binom{d}{m} \left(\frac{(2B - 1)^2}{q}\right)^{\!m}.
\]
where $m_0=\max(1,d-\lfloor s_0\rfloor)$. Outside this event the kernel lattice
$\Lambda^\perp(a)=\{(x_0,x_1)\in\mathbb Z^{2d}:x_0+ax_1\equiv0\pmod q\}$ satisfies
$\eta_{\tilde\eps}(\Lambda^\perp(a))\le(q/B)\bar\eta_{\tilde\eps}(2d)$.
At $d=4096$ and $q=2^{61}-139263,2^{63}-278527,2^{65}-212991$ use respectively
$B=334145428,670365000,1344537541$, giving $m_0=1792,1800,1807$.
The losses are below $2^{-200},2^{-200},2^{-201.3}$.
The base-two log widths are below $34.112,35.11,36.104$ at $\tilde\eps=2^{-192}$ and
$34.31,35.31,36.30$ at $2^{-256}$.
\end{blem}

\noindent\emph{Proof.} Under the coefficient embedding, $x_0 + a x_1 \bmod q$ is $[I_d \mid M(a)](x_0; x_1) \bmod q$.
Because $M(a)^\top = M(\bar a)$ for $\bar a(X) = a(X^{-1}) = a_0 - \sum_{i=1}^{d-1} a_{d-i} X^i$ in
$\mathbb{Z}[X]/(X^d + 1)$, the dual lattice of $\Lambda^\perp(a)$ is $\Lambda^\perp(a)^* = q^{-1}\Lambda_q$. By
Peikert's $\ell_\infty$-dual smoothing bound~\cite[Lemma~3.5]{peikert2008limits} (converted from $s$-units to
$\sig = s/\sqrt{2\pi}$), $\eta_{\tilde\eps}(\Lambda^\perp(a)) \le \bar\eta_{\tilde\eps}(2d) /
\lambda_1^\infty(\Lambda^\perp(a)^*)$. Any vector in $\Lambda_q$ with $r \equiv 0 \pmod q$ lies in
$q\mathbb{Z}^{2d} \setminus \{0\}$ and has $\ell_\infty$-norm $\ge q \ge B$, so $\lambda_1^\infty(\Lambda^\perp(a)^*)
\ge B/q$ unless there exists $r \in R$ with $r \not\equiv 0 \pmod q$, $\|r\|_\infty < B$, and
$\|\bar a r \bmod q\|_\infty < B$. Since $q \equiv 1 \pmod{2d}$, $\Rq \cong \mathbb{F}_q^d$ via the NTT at the
$d$ primitive $2d$-th roots of unity $\zeta_1, \dots, \zeta_d \in \mathbb{F}_q^\times$. Partition nonzero
$r \bmod q$ by its NTT zero set $S = \{i \in [d] : r(\zeta_i) \equiv 0 \pmod q\}$ ($|S| < d$), which defines the
ideal $I_S = \bigcap_{i \in S} (q, X - \zeta_i) \subset R$ of lattice determinant $\det(I_S) = q^{|S|}$:
\begin{enumerate}
\item \emph{Zero-set cutoff ($|S| \le s_0$).} For any integer polynomial $r \in I_S \setminus \{0\}$, its
  algebraic norm $N_{K/\mathbb{Q}}(r) = \prod_{\zeta \in \mathbb{C}} r(\zeta)$ is a nonzero integer multiple of
  $\det(I_S) = q^{|S|}$ (since $r \in I_S \implies N(I_S) \mid N(r)$). By the AM--GM inequality across the $d$
  complex embeddings and Parseval's identity $\sum_\zeta |r(\zeta)|^2 = d\|r\|_2^2 \le d^2 \|r\|_\infty^2$, any
  $\|r\|_\infty < B$ satisfies $q^{|S|} \le |N_{K/\mathbb{Q}}(r)| \le (\frac{1}{d}\sum_\zeta |r(\zeta)|^2)^{d/2}
  < (\sqrt{d}\,B)^d$, forcing $|S| \le d \log(\sqrt{d}\,B)/\log q = s_0$.
\item \emph{Information-set counting on $I_S$.} For $|S| \le \lfloor s_0 \rfloor$, the image $\bar I_S \subset
  \mathbb{F}_q^d$ of $I_S \bmod q$ is an $\mathbb{F}_q$-linear subspace of dimension $m = d - |S| \ge 1$. Fixing
  an information set $J \subseteq [d]$ of $|J| = m$ coefficient positions on which projection $\bar I_S \to
  \mathbb{F}_q^J$ is bijective, at most $(2B - 1)^m$ codewords in $\bar I_S$ have centred coefficients in
  $(-B, B)$ on $J$ (hence at most $(2B - 1)^m$ candidates $r \bmod q$ have zero set $S$ and $\|r\|_\infty < B$).
\item \emph{Uniformity of $\bar a r$ outside $S$.} For a fixed $r$ with zero set exactly $S$ and uniform
  $a \leftarrow U(\Rq)$ (so $\bar a$ has i.i.d.\ uniform NTT slots $\bar a(\zeta_i) \in \mathbb{F}_q$), the
  product $\bar a r \bmod q$ vanishes on $S$ and is uniform on $\mathbb{F}_q^{d \setminus S}$, i.e., uniform on
  the $q^m$-element subspace $\bar I_S$, hitting the $\le (2B - 1)^m$ short vectors of $\bar I_S$ with
  probability $\le (2B - 1)^m / q^m$.
\end{enumerate}
Summing over $\binom dm$ choices bounds the expected number of witnesses. Each success contributes
at least $2d$ of them. Indeed $X^jr$ for $0\le j<2d$ preserves the zero set and rotates both
short vectors with signs. At any nonzero NTT slot its multiplier has exact order $2d$, so the
rotations are distinct. Divide the expectation by $2d$. For the numerical bounds sum a geometric
majorant using the first term and ratio
$\frac{d-m_0}{m_0+1}\frac{(2B-1)^2}{q}<1$. \qed

\para{Protocol and Theorem~OM.} In the 1-message scheme, each pool session deals one wide pair
$p \leftarrow D_{\sig_{p,\mathrm{deal}}}^2$ and $\bar d = 8$ narrow pairs
$P\leftarrow D_{\sig_{e,\mathrm{deal}}}^{2\times8}$ ($\sig_{e,\mathrm{deal}}=\sig_{E,\mathrm{deal}}=13.751$, proved in four
$16{,}384$-coordinate blocks alongside the $8{,}192$-coordinate wide block, so $1 + \bar d/2 = 5$ proof blocks per
dealing), certifying $W = [w_0 \mid W_1] = [1 \mid a][p \mid P] \in \Rq^{1+8}$ offline (either via all-to-all
syndrome shares or via a rotating poster publishing $W$ with three degree-$f$ Fiat--Shamir fingerprint polynomials
$F_c(X) = \sum_{l=0}^{\bar d} \gamma_{c,l} W_l(X)$ acknowledged by $2f+1$ seats, soundness
$((1 + \bar d)d/q)^3$). Upon deciding $\mathit{id}$ on pool $\pi$, validators evaluate
$(u, x', x) = H(\pi, \mathit{id}, W, \mathrm{ctr})$ for $\mathrm{ctr} = 0, 1, \dots$ ($u \leftarrow D_{\sig_u}^8$,
$(x',x)\leftarrow D_{\sig_x}^2$ with $\sig_x\ge1.24\sqrt q\,\bar\eta_{\eps_{\mathrm{in}}}(2d)$), set
$K = w_0 + W_1 u$ and $(c, c_1) = \Decomp_\beta(t - K - (x' + \hid x))$, and select the first counter passing
\emph{both} $\max_\zeta\sum_{j=1}^8|u_j(\zeta)|^2\le\tau_u d\sig_u^2$
($\sig_u=26{,}488{,}582.8$, $\tau_u=24.91415818942891$)
and $\max_\zeta|c(\zeta)|^2\le\tau dV$ ($\tau=8$). The design estimates are $0.95$ and $0.503$
for the two pass rates, about $2.1$ draws jointly. Validator $i$ broadcasts a single message
$\sh{p_1}{i}+\sh{P_1}{i}u+\sh{s}{i}c$. Anyone
decodes $z_1 = p_1 + P_1 u + s c$, recovers
$z_0 = t - a z_1 - b c - \hid x = p_0 + P_0 u + x' + s' c + c_1$, and obtains $\zb = (z_0, z_1, c, x)$ satisfying
$\Fid \zb = t$ for the unchanged master key and sender encryption of Section~\ref{sec:scheme}.

For $n=100,2000$ (Table~\ref{tab:om}) use $(m_h,t_1)=(34,7),(667,42)$, dealt widths
$408691082577$ and $140020445818$, and $\sig_x=11595681837.124798$ and
$23191363674.249596$, respectively. Each pool dealer contributes
$8192$ wide and $4\cdot16384$ narrow draws plus $384$ blindings per block.
The estimated decryption margins are $1.72,0.75$ bits with Chernoff expressions
approximately $2^{-340.68},2^{-131.70}$.

\begin{bthm}[one-message post-decision secrecy, conditional hybrid composition]\label{thm:om}
On an agreed log with a fixed corrupt set of size $\le f$, assume the game comparisons below.
The dense split-model extension to adaptive corruption uses $\ge f+1$ qualified dealers and
\isa{om\_pool\_lazy\_designation\_r1} on $\mathbb Z^{18d}$, with the corresponding adaptive
opening simulation required. For approximate gadget trapdoor shape $(b_{\mathrm{gad}} =
2^{11}, k = 6, l = 3, \text{5 uniform columns})$~\cite{micciancio2012trapdoors,chen2019approximate,boschini2024ringtail,hwang2026proving},
suppose $\sig_0 \ge \sqrt{2}\,\bar\eta_\eps(d)$ for $1/\sig_0^2 = 2(1/(m_h \sig_s'^2) + Q/\sig_y^2)$,
$\sig_1^2 \ge \tau d V \sig_y^2/(1 - \delta_y) + \eta_{\eps_1}(\Lambda^\perp(a))^2$ ($\delta_y =
(\bar\eta_{\eps_1}(2d)/\sig_y)^2$), $\sig_{\mathrm{td}} = \sig_{0,\mathrm{in}} =
\sqrt{2}\,\bar\eta_{\eps_{\mathrm{in}}}(d)$, $\sig'_E\ge2\sig_{0,\mathrm{in}}$,
$\sig_u^2 \ge (\sig_g^2 + \bar\eta_{\eps_{\mathrm{in}}}(8d)^2)(B_T^2 + 1) + 3\bar\eta_{\eps_{\mathrm{in}}}(8d)^2$
with $\sig_g = \sqrt{b_{\mathrm{gad}}^2 + 1}\,\bar\eta_{\eps_{\mathrm{in}}}(6d)$ and
$B_T=15.05251\sqrt d\,\sig_{\mathrm{td}}$, and post-proof wide width $\sig'=\sig_{p,\mathrm{deal}}/\sqrt{2.5}$
satisfies both $\sig'^2 \ge \max(\sig_1^2, \eta_{\eps_{\mathrm{in}}}(\Lambda^\perp(a))^2) + \sig_{\mathrm{err}}^2
+ 2\bar\eta_{\eps_{\mathrm{in}}}(d)^2$ ($\sig_{\mathrm{err}} = \sig_g\sqrt{(b_{\mathrm{gad}}^{2l} -
1)/(b_{\mathrm{gad}}^2 - 1)}$) and $1/\sig_{0,\mathrm{in}}^2 \ge 2(1/\sig_E'^2 + \tau_u d \sig_u^2/\sig'^2)$.
Let $P_{\rm sess}$ count dealt sessions, $Q$ bound assignments,
$Q_H$ count DEM and ratchet calls and $Q_{\mathrm{cand}}$ bound candidate hashes. Fix
per-pool caps $J_\pi$ before the experiment including both honest and adversarial calls,
$\sum_{\pi=1}^Q J_\pi\le Q_{\mathrm{cand}}$. Then the advantage is at most
\begin{align*}
\Adv \le{}& \eps_{\mathrm{setup}}^{\mathrm{om}} + Q_{\mathit{id}}\,\Adv^{\mathrm{NTRU}} + Q_{\mathrm{cand}}^2 \mu^d + \delta_{\mathrm{reg}} \\
 &{}+ (Q_{\mathrm{cand}} + Q)\bigl[\Adv^{\mathrm{MLWE}}_{\sig_{0,\mathrm{in}}, 8} + 3\,\Adv^{\mathrm{RLWE}}_{\sig_{\mathrm{td}}}\bigr] \\
 &{}+ (Q_{\mathrm{cand}} + Q)\bigl[32\,\eps_{\mathrm{conv}}(\eps_{\mathrm{in}}) + \eps_{\mathrm{in}} + (d/q)^4\bigr] \\
 &{}+ (Q_{\mathrm{cand}} + Q)^2\Bigl(\eps_{\mathrm{pre}}(\eps_{\mathrm{in}}) + \eps_{\mathrm{reg}}(\eps_{\mathrm{in}}) \notag\\
 &\qquad{}+ \eps_{\mathrm{smp}}(\eps_{\mathrm{in}}) + 2\eps_{\mathrm{conv}}(\eps_{\mathrm{in}})\Bigr) \\
 &{}+ \Adv^{\mathrm{RLWE}}_{\sig_0} + 4\eps + 2 Q_{\mathrm{cand}}\bigl(4\eps_1 + \eps_{\mathrm{reg}}(\eps_1)\bigr) \\
 &\qquad{}+ Q_{\mathrm{cand}}\,\eps_{\mathrm{smp}}(\eps_{\mathrm{in}}) \\
 &{}+ Q_{\mathit{id}}\Bigl[\Adv^{\mathrm{NTRU}} + \Adv^{\mathrm{RLWE}}_{\sig_r,4} \\
 &\qquad{}+ (Q_G + Q_X)2^{-256} + \eps_{\mathrm{enc}} + \Adv^{\mathrm{AEAD}}\Bigr],
\end{align*}
with $\eps = 2^{-128}$, $\eps_1 = 2^{-192}$, $\eps_{\mathrm{in}} = 2^{-256}$, $\delta_{\mathrm{reg}} \le
2^{-200}$ and $\mu=1/q+1/(\sqrt{2\pi}\sig')$. At both profiles one may use
$\mu=2^{-37}$. Form $\eps_{\mathrm{setup}}^{\mathrm{om}}$ from
Theorem~\ref{thm:sec} with five blocks per pool dealing,
$N_h\le n+5P_{\rm sess}(2f+1)$ and $L_{\mathrm{om}}=75{,}648$.
Add the poster fingerprint term $P_{\rm sess}((1+\bar d)d/q)^3$ and
the candidate-oracle sampler charge
\[
 Q_{\mathrm{cand}}\bigl(8d\,e_{\mathrm{CDT}}(\sig_u)
             +2d\,e_{\mathrm{CDT}}(\sig_x)\bigr).
\]
The hypotheses of \isa{theorem\_om\_secrecy\_bound} are the setup
comparison, REG and early-query hop, each $(J_\pi+1)$-weighted pool comparison, equality to
the real CSR game, the unsteering comparison from random CSR, losslessness and bounded index,
the guessed-game NTRU and challenge RLWE identifications, FO/AEAD comparison and fair ideal
endpoint. The following paper argument describes the intended instantiation. In particular the
concrete pool and unsteering games remain premises of the checked composition.
That composition uses $Q_{\mathrm{cand}}^2 q^{-d}$ in the REG hop. We use the
same telescoping argument on paper with the point bound above instead.
\end{bthm}

\noindent\emph{Proof.} Starting from the real 1-message game (\emph{Hyb0}), we proceed through nine hybrids:
\begin{enumerate}
\item \emph{Setup, aggregates, and identity trapdoors (\emph{Hyb1--Hyb3}).} As in Theorem~\ref{thm:sec}, replace
  dealing samplers by ideal draws at the realized widths. For the four narrow
  blocks $B_{\mathrm{eff}}\approx15594.963$ at $N=16384$. In \emph{Hyb1}
  also replace each fresh candidate entry by $8d$ ideal $\sig_u$ draws and
  $2d$ ideal $\sig_x$ draws. Lemma~\ref{lem:N} and a hybrid over distinct inputs
  give the displayed sampler charge. Count every counter tried before either
  acceptance test and reuse the stored answer on repeats. Enforce signature,
  dealing, decoder and $W$-fingerprint soundness, then split
  each honest dealer as in Lemma~\ref{lem:L}. Use Lemma~X for a single reserve
  $p^f\leftarrow D_{\sig'}^2$, $P^f\leftarrow D_{\sig'_E}^{2
  \times 8}$ plus simulator-known shifts $(S_p, S_P)$ ($p = p^f + S_p$, $P = P^f + S_P$), costing
  $\eps_{\mathrm{setup}}^{\mathrm{om}}$. Express all honest shares from $(b', W_\pi, z_{1,\pi})$ via
  the analogous aggregate simulation (\emph{Hyb2}), replace every $H_{\mathit{id}}$ output by
  $(h, T_h) \leftarrow \mathrm{TrapGen}$ (\emph{Hyb3}, $Q_{\mathit{id}}\,\Adv^{\mathrm{NTRU}}$), condition on
  Lemma~\ref{lem:reg}'s regularity event for $a$ ($\delta_{\mathrm{reg}}\le2^{-200}$).
  For a candidate guess before disclosure of the reserve syndrome,
  fix the prior view and shifts
  in the split experiment. The unrevealed reserve $p_0^f$ is independent of $p_1^f$.
  For every $v\in\Rq$,
  \begin{align*}
  \Pr[w_0=v\mid p_1^f]&\le\max_x\Pr[p_0^f\equiv x\bmod q]\\
    &\le(1/q+1/(\sqrt{2\pi}\sig'))^d\\
    &<(2^{-37})^{4096}=2^{-151552}
  \end{align*}
  at both evaluated profiles. The unnormalized mass on one residue progression is at most
  $1+\sqrt{2\pi}\sig'/q$ by integrating the Gaussian level sets, each interval
  containing at most one plus its length divided by $q$ points. The normalizer
  is at least $\sqrt{2\pi}\sig'$ by Poisson summation. The post-split widths
  exceed $2^{37}$ and $2^{36}$ respectively, which suffice with this normalizer.
  A union bound over at most $Q_{\mathrm{cand}}^2$ guess and entry pairs
  gives the early allowance. This estimate requires the reserve to be hidden
  at the guess. Once its syndrome is visible, a query is an ordinary candidate
  call even if certification is pending. Unassigned
  sessions remain as dealt.
\item \emph{Per-pool hybrids (\emph{Hyb4}, across $\pi=1,\dots,Q$).} Index distinct
  $(\pi,\mathit{id},W_\pi,\mathrm{ctr})$ calls up to the fixed cap $J_\pi$, padding unused
  indices with no opening. Agreement permits one opening at most (\isa{one\_release\_per\_pool}).
  \begin{enumerate}[label=(\roman*)]
  \item \emph{Guess and rewrite.} Sample $j^* \leftarrow U(\{0, \dots, J_\pi\})$ ($0$ denoting no opening on
    $\pi$) and output a random bit at the end of the game unless pool $\pi$'s opened query is $j^*$ (dividing
    advantage by $J_\pi + 1$). If $j^* > 0$, pre-sample $j^*$'s unconditional oracle draw $(u^*, x'^*, x^*)
    \leftarrow D_{\sig_u}^8 \times D_{\sig_x}^2$ at session close and rewrite $w_0 = [1 \mid a](p + P u^*) -
    W_1 u^*$ (exact). Because honest validators never open a counter whose $u$ fails the $u$-cap, the event
    ``$j^*$ opens'' is a subset of $E_{\mathrm{ucap}} := \{j^* = 0 \vee \max_\zeta \sum_r |u^*_r(\zeta)|^2 \le
    \tau_u d \sig_u^2\}$; aborting immediately on $\neg E_{\mathrm{ucap}}$ during Step~(ii) changes the winning
    probability by $0$. For the no-opening branch use $u^*=0$ as an auxiliary vector, generate
    all real candidates by the unopened rule and omit any sampled response for index zero.
  \item \emph{Uniform narrow syndromes.} On $E_{\mathrm{ucap}}$, $s_1(M(u^*))^2 \le \tau_u d \sig_u^2$ holds
    deterministically, so replacing $[1 \mid a] P^f \in \Rq^8$ in $W_1$ by uniform $U \leftarrow U(\Rq^8)$ given
    the two hints $p^f_0 + P^f_0 u^*$ and $p^f_1 + P^f_1 u^*$ reduces to 8-sample $\mathrm{MLWE}_{\sig_{0,\mathrm{in}}}$
    by~\cite[Theorem~1]{kim2023toward} across the $2\bar d = 16$ secret ring coordinates of $P^f$, costing
    $\Adv^{\mathrm{MLWE}}_{\sig_{0,\mathrm{in}}, 8} + 32\,\eps_{\mathrm{conv}}(\eps_{\mathrm{in}})$. Shift
    $S'_P := S_P + P^f$ and $U' := U - [1 \mid a] P^f$ (still uniform and independent of $p^f, S'_P$), so
    $W_1 = U' + [1 \mid a] S'_P$ and the opened mask is $p^f + S_p + S'_P u^*$, and drop the redundant early
    $\neg E_{\mathrm{ucap}}$ abort.
  \item \emph{5-uniform-column approximate gadget trapdoor and ring spectral bound.} Replace $U'$ by
    $D' = [\bar A \mid G_l - \bar A T_{\mathrm{td}}]$ with $\bar A \leftarrow U(\Rq^{1 \times 5})$,
    $G_l = (b_{\mathrm{gad}}^3, b_{\mathrm{gad}}^4, b_{\mathrm{gad}}^5)$, and
    $T_{\mathrm{td}} \leftarrow D_{\sig_{\mathrm{td}}}^{5 \times 3}$. Letting $\iota \in \{1, \dots, 4\}$ be the
    first invertible column of $\bar A$ (which exists except with probability $(d/q)^4$, since a uniform element
    of $\Rq \cong \mathbb{F}_q^d$ is a non-unit with probability $1 - (1 - 1/q)^d \le d/q$), a reduction given
    $k - l = 3$ samples $(\alpha, \alpha t_{5,r} + t_{\iota,r})$ of $\mathrm{RLWE}_{q, \sig_{\mathrm{td}}}$ sets
    $\bar A_5 = \alpha \bar A_\iota$ and $D'_{5+r} = G_{l,r} - \bar A_\iota(\alpha t_{5,r} + t_{\iota,r}) -
    \sum_{m \notin \{\iota, 5\}} \bar A_m t_{m,r}$, matching $D'$ on real samples and $U(\Rq^8)$ on uniform
    samples: cost $3\,\Adv^{\mathrm{RLWE}}_{\sig_{\mathrm{td}}} + (d/q)^4$. Furthermore, at each of the $d/2 =
    2048$ conjugate-pair roots $\zeta$ of $X^d + 1$, $T_{\mathrm{td}}(\zeta) \in \mathbb{C}^{5 \times 3}$ has
    independent rows; for any unit $v \in \mathbb{C}^3$, Poisson summation implies $D_{\mathbb{Z}, \sig_{\mathrm{td}}}$
    is strictly $\sig_{\mathrm{td}}^2$-subgaussian, giving $\mathbb{E}[\exp(\lambda\|T_{\mathrm{td}}(\zeta) v\|_2^2)]
    \le (1 - \lambda d \sig_{\mathrm{td}}^2)^{-5}$ ($0 < \lambda < (d\sig_{\mathrm{td}}^2)^{-1}$) as in
    Lemma~\ref{lem:B}. Rotating $v$ by a global phase so $v_1 \in \mathbb{R}_{\ge 0}$ places $v$ on
    $S^4 \subset \mathbb{R}^5$; covering $S^4$ by a $\delta$-net $\mathcal{N}$ of size $\le (1 + 2/\delta)^5$
    around the top unit eigenvector $u_0$ of $T_{\mathrm{td}}(\zeta)^* T_{\mathrm{td}}(\zeta)$ gives
    $|\langle v, u_0\rangle|^2 \ge (1 - \delta^2/2)^2 \ge 1 - \delta^2$ and hence
    $\|T_{\mathrm{td}}(\zeta) v\|_2^2 \ge (1 - \delta^2) s_1(T_{\mathrm{td}}(\zeta))^2$. Optimizing over
    $\lambda$ at $\delta=0.105$ and using $C=224.08<(1-\delta^2)15.05251^2$ gives
    $\Pr[s_1(T_{\mathrm{td}})>B_T]\le2048(1+2/\delta)^5(C/5)^5 e^{-(C-5)}
    <2^{-256}=\eps_{\mathrm{in}}$.
  \item \emph{Approximate gadget preimages.} On $j^*$, split $p^f_0$ via Lemma~\ref{lem:C} into $\hat m^*_0 - e_g^*$
    for independent $\hat m^*_0 \leftarrow D_{\sqrt{\sig'^2 - \sig_{\mathrm{err}}^2}}$ and
    $e_g^* \leftarrow D_{\sig_{\mathrm{err}}}$ (cost $\eps_{\mathrm{conv}}(\eps_{\mathrm{in}})$), setting
    $\hat m^*_1 = p^f_1$ so $w_0 = [1 \mid a](\hat m^* + S_p) - (D' u^* + e_g^*)$. Across every query
    $j \in \{1, \dots, J_\pi\}$ ($j^*$ included), apply Chen--Genise--Mukherjee approximate gadget preimage
    simulation~\cite[Section~4.3, Appendix~A, Theorem~B.2]{chen2019approximate}: because
    $\sig_g \ge \sqrt{b_{\mathrm{gad}}^2 + 1}\,\eta_{\eps_{\mathrm{in}}}(\mathbb{Z}^{kd}) \ge
    \eta_{\eps_{\mathrm{in}}}(\Lambda^\perp_q(g^\top))$ and
    $\sig_u^2 \ge (\sig_g^2 + \eta_{\eps_{\mathrm{in}}}^2)(s_1(T_{\mathrm{td}})^2 + 1) +
    3\eta_{\eps_{\mathrm{in}}}^2$ ensures $\sqrt{\Sigma_p \oplus \sig_g^2 I} \succeq
    \eta_{\eps_{\mathrm{in}}}(\Lambda_L)$, replacing $(u_j \leftarrow D_{\sig_u}^8, e_{g,j} \leftarrow
    D_{\sig_{\mathrm{err}}}, y_j := D' u_j + e_{g,j})$ by $y_j \leftarrow U(\Rq)$,
    $u_j \leftarrow \mathrm{Approx.SamplePre}(D', T_{\mathrm{td}}, y_j)$, and $e_{g,j} := y_j - D' u_j \bmod q$
    costs at most $\eps_{\mathrm{pre}}(\eps_{\mathrm{in}})$ per query (gadget coset step
    $\eps_{\mathrm{smp}}(\eps_{\mathrm{in}})$, perturbation Cholesky step $\eps_{\mathrm{in}}^2$, and two
    linear-transformation steps~\cite[Lemmas~4.3--4.4, Theorem~2.7]{chen2019approximate} of
    $\eps_{\mathrm{reg}}(\eps_{\mathrm{in}})$ each).
  \item \emph{Unified fresh masks and two-stage identity steering.} On $j^*$, $y^* \leftarrow U(\Rq)$ is
    independent of $\hat m^*$, so swapping $(y^*, w_0 := [1 \mid a](\hat m^* + S_p) - y^*)$ to uniform
    $w_0 \leftarrow U(\Rq)$ at session close and $y^* := [1 \mid a](\hat m^* + S_p) - w_0$ at query $j^*$ is
    exact. On every $j \ne j^*$, replace $y_j \leftarrow U(\Rq)$ by $y_j := [1 \mid a](\hat m_j + S_p) - w_0$
    for fresh $\hat m_j \leftarrow D_{\sqrt{\sig'^2 - \sig_{\mathrm{err}}^2}} \times D_{\sig'}$; since
    $\sqrt{\sig'^2 - \sig_{\mathrm{err}}^2} \ge \eta_{\eps_{\mathrm{in}}}(\Lambda^\perp(a))$, this costs at most
    $\eps_{\mathrm{reg}}(\eps_{\mathrm{in}})$ per query (bounding $j^*$ too, as $\eps_{\mathrm{conv}} <
    \eps_{\mathrm{reg}}$). Decompose $\hat m_j = m_j + m^{\mathrm{ex}}_j$ into $m_j \leftarrow D_{\sig_1}^2$ and
    independent $m^{\mathrm{ex}}_j$ via Lemma~\ref{lem:C} (harmonic variance $\ge \bar\eta_{\eps_{\mathrm{in}}}(d)^2$
    by $\sig'^2 \ge \sig_1^2 + \sig_{\mathrm{err}}^2 + 2\bar\eta_{\eps_{\mathrm{in}}}(d)^2$, cost
    $2\eps_{\mathrm{conv}}(\eps_{\mathrm{in}})$). Next, with $(u_j, e_{g,j})$ already sampled—fixing the actual
    commitment in force $K_j = w_0 + W_1 u_j = [1 \mid a](m_j + m^{\mathrm{ex}}_j - (e_{g,j}, 0) + S_p +
    S'_P u_j)$—apply Lemma~\ref{lem:G} at $\eps_{\mathrm{in}}$ to replace $(x'_j, x_j) \leftarrow D_{\sig_x}^2$,
    $T_j := t - K_j - (x'_j + \hid x_j)$ by $T_j \leftarrow U(\Rq)$ drawn \emph{first} and
    $(x'_j, x_j) \leftarrow \mathrm{SamplePre}_{T_{\hid}}([1 \mid \hid], t - T_j - K_j)$ drawn \emph{after}
    $K_j$, costing $\eps_{\mathrm{smp}}(\eps_{\mathrm{in}})$ per query and enforcing
    $t - K_j - (x'_j + \hid x_j) = T_j$ identically without rejection or shift.
  \item \emph{Remove guess.} Every query $j \in \{1, \dots, J_\pi\}$ now executes the same $j^*$-independent
    procedure, so dropping the $j^*$ abort restores the exact factor $J_\pi + 1$.
  \end{enumerate}
  Summing $(J_\pi + 1)$-weighted losses across $\pi = 1, \dots, Q$ with $\sum_\pi (J_\pi + 1) \le Q_{\mathrm{cand}} + Q$ and
  $\sum_\pi (J_\pi + 1)J_\pi \le (Q_{\mathrm{cand}} + Q)^2$ yields the three $(Q_{\mathrm{cand}} + Q)$ and $(Q_{\mathrm{cand}} + Q)^2$ lines.
\item \emph{Commit-select-respond (\emph{Hyb5}).} Queries $j$ whose $(c_j, c_{1,j}) = \Decomp_\beta(T_j)$ fail the
  $c$-cap ($\max_\zeta |c_j(\zeta)|^2 > \tau d V$) are never opened by honest validators and are simulated locally
  by sampling $m_j \leftarrow D_{\sig_1}^2$ directly without $v$. The $Q_c \le Q_{\mathrm{cand}}$ queries passing the $c$-cap
  call $\mathrm{Cand}(\pi, c_j I_2, F_j)$ in Lemma~\ref{lem:csr} with $B = \tau d V$ and
  $F_j(\hat z) = [1 \mid a]\hat z - c_j b'$: since $\Sigma_{c_j} = \sig_1^2 I_{2d} - \sig_y^2 M(c_j)M(c_j)^\top
  \succeq (\sig_1^2 - \tau d V \sig_y^2) I_{2d} \succeq \eta_{\eps_1}(\Lambda^\perp(a))^2 I_{2d}$, coset smoothing
  makes $F_j$ pointwise $\eps_{\mathrm{reg}}(\eps_1)$-base-hiding directly under $\Sigma_{c_j}$
  for every such call. By Lemma~\ref{lem:csr} with $k=\ell=1$, replace $b'$
  by uniform $U(\Rq)$ within $\Adv^{\mathrm{RLWE}}_{\sig_0} + 4\eps + 2 Q_{\mathrm{cand}}(4\eps_1 + \eps_{\mathrm{reg}}(\eps_1))$
  while keeping $v = (s', s)$ available to the simulator.
\item \emph{Un-steering identity blocks and challenge encryption (\emph{Hyb6--Hyb9}).} Because $b'$ is now uniform
  and independent of $v$, reverse Step~2(v)'s NTRU preimage sampling on all $\le Q_{\mathrm{cand}}$ queries—drawing
  $(x'_j, x_j) \leftarrow D_{\sig_x}^2$ directly and setting $T_j = t - K_j - (x'_j + \hid x_j)$—at cost
  $Q_{\mathrm{cand}}\,\eps_{\mathrm{smp}}(\eps_{\mathrm{in}})$ (\emph{Hyb6}). No query uses any NTRU trapdoor $T_{\hid}$
  thereafter. Guessing $\mathit{id}^*$ among $Q_{\mathit{id}}$ evaluations (\emph{Hyb7}), restoring
  $h_{\mathit{id}^*}$ to uniform (\emph{Hyb8}, $\Adv^{\mathrm{NTRU}}$), and reducing the challenge ciphertext via
  4-sample RLWE, FO puncturing, and AEAD (\emph{Hyb9}) add the final $Q_{\mathit{id}}[\cdots]$ term. \qed
\end{enumerate}

\begin{table}[t]
\caption{Rounded one-message parameters and statistical charges at $P_{\rm sess}=Q$ and
$Q_{\mathrm{cand}}=Q_H=Q_O=Q_G=Q_X=Q_{\mathit{id}}=N_{\mathrm{dec}}=2^{64}$.
The decomposition bases are $2^{51}$ and $2^{53}$. Width exponents, margins and log losses
are rounded.}\label{tab:om}
\centering\footnotesize\setlength{\tabcolsep}{2.8pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrr@{}}
\toprule
Quantity ($\approx$ for charges) & $n = 100$ & $n = 2000$ \\
\midrule
Modulus $q$ & $2^{63}-278527$ & $2^{65}-212991$ \\
$\sig_y,\; \sig_1$ & $2^{20.18},\; 2^{37.90}$ & $2^{17.16},\; 2^{36.22}$ \\
dealt wide width $\sig_{p,\mathrm{deal}}$ & $2^{38.57}$ ($+1.52$\,b) & $2^{37.03}$ ($+2.81$\,b) \\
Narrow $\sig_{e,\mathrm{deal}}$, $\sig_u$ & $13.751,\ 2^{24.66}$ & $13.751,\ 2^{24.66}$ \\
$N_h\eps_L$ (5 blocks per pool dealing) & $2^{-82.44}$ & $2^{-84.13}$ \\
Candidate-oracle CDT ($Q_{\mathrm{cand}}$ calls) & $2^{-85.91}$ & $2^{-85.91}$ \\
Remaining statistical setup terms & $2^{-89.73}$ & $2^{-94.48}$ \\
CSR, inside-guess terms and \emph{Hyb6} & $2^{-123.00}$ & $2^{-123.00}$ \\
$(Q_{\mathrm{cand}}+Q)(d/q)^4$ & $2^{-140.00}$ & $2^{-148.00}$ \\
Lemma~REG allowance & $2^{-200.00}$ & $2^{-201.30}$ \\
Early-query allowance & $2^{-151424.00}$ & $2^{-151424.00}$ \\
Pre-guess subtotal & $2^{-82.31}$ & $2^{-83.76}$ \\
Identity-weighted challenge & $2^{-106.60}$ & $2^{-106.60}$ \\
Full statistical total & $2^{-82.31}$ & $2^{-83.76}$ \\
Core-SVP: key $\sig_0$ / narrow $\sig_{0,\mathrm{in}}$ & $214.6$ / $219.0$\,b & $204.4$ / $208.8$\,b \\
\bottomrule
\end{tabularx}\par
The challenge adds $Q_{\mathit{id}}[(Q_G+Q_X)2^{-256}+\eps_{\mathrm{enc}}]$.
The combined CSR, inside-guess and unsteering charge is $<2^{-122.99}$ excluding the separate
unit term. Full statistical totals are $\le2^{-82.306},2^{-83.758}$. Computational terms remain
symbolic in Theorem~\ref{thm:om}.
\end{table}

Table~\ref{tab:om} includes the implemented candidate sampler.
At cutoff $\lceil16.5\sig_b\rceil$ the radix lengths and cutoffs $(L,T)$
are $(23,91)$ for $u$ and $(31,155),(32,155)$ for $x',x$.
The base widths are $3078925906058785\cdot2^{-49}$ and
$5264981384312591\cdot2^{-49}$, respectively. In units of $2^{-208}$,
the two base TV bounds are $1580109$ and $3023115$ (\isa{narrow\_cdt\_tv\_OM\_cand}).
Lemma~\ref{lem:N} gives per-draw bounds $9358513414319$, $93716566$ and $96739681$
(\isa{om\_cand\_sampler\_distances\_certified}). The cost is below
$2^{-149.910579}$ per entry and $2^{-85.910579}$ in total.
In \isa{C1\_Profile\_Certificates}, \isa{table10\_certified} bounds the pre-candidate
subtotal by $2^{-82.43},2^{-84.126}$ with the original $q^{-d}$ early term.
\isa{table10\_with\_cand\_cdt\_certified} adds candidate sampling to that subtotal.
For the full ceilings we use each pre-candidate bound plus its exact dyadic
candidate bound, adding the entire $2^{-151424}$ early allowance and
the identity-weighted challenge on paper. Rounded cells use the new early allowance only.

\subsection{Multi-pool extraction and the mod-2 parity repair}\label{app:par}

\begin{bprop}[mod-2 parity leak of isometric extraction (Proposition~PAR); proved on paper and machine-checked in \isa{C1\_Algebra}]\label{prop:par}
In $R = \mathbb{Z}[X]/(X^d + 1)$, every signed permutation of coefficients—in particular every monomial
$X^e$ and Galois automorphism $X \mapsto X^g$ ($g$ odd)—satisfies $(T x)(1) \equiv x(1) \pmod 2$. Consequently,
any multi-pool extraction $o_r = \sum_{j \in \mathrm{Qual}} T_{r,j}(x_j)$ gives all $k$ outputs identical
coefficient-sum parity $o_r(1) \equiv \sum_j x_j(1) \pmod 2$, so two releases $z_1 = o_1 + s c_0$,
$z'_1 = o_2 + s c'_0$ from one session with $c_0(1) \not\equiv c'_0(1) \pmod 2$ reveal
$s(1) \equiv z_1(1) - z'_1(1) \pmod 2$ (and $s'(1) \bmod 2$) with probability $1$.
\end{bprop}

\noindent\emph{Proof.} Define $\mathrm{eval}_1 : R \to \mathbb{Z}$ by $x(X) = \sum_{i=0}^{d-1} x_i X^i \mapsto
x(1) = \sum_{i=0}^{d-1} x_i$. Because $X^d + 1$ vanishes at $X = 1$ modulo $2$ ($1^d + 1 = 2 \equiv 0 \pmod 2$),
the composite $R \to \mathbb{Z}[X] / (2, X^d + 1) \xrightarrow{X \mapsto 1} \mathbb{F}_2$ is a well-defined ring
homomorphism: $(x + y)(1) \equiv x(1) + y(1) \pmod 2$ and $(x y)(1) \equiv x(1)y(1) \pmod 2$
(\isa{negacyclic\_mul\_eval1\_mod2}). Any signed permutation $T(x) = \sum_{i=0}^{d-1} \varsigma_i x_{\pi(i)} X^i$
($\pi \in S_d$, $\varsigma_i \in \{\pm 1\}$, including $X^e$ and $X \mapsto X^g$ for odd $g$) satisfies
$(T x)(1) = \sum_{i=0}^{d-1} \varsigma_i x_{\pi(i)} \equiv \sum_{i=0}^{d-1} x_{\pi(i)} = x(1) \pmod 2$ since
$\varsigma_i \equiv 1 \pmod 2$ (\isa{signed\_perm\_eval1\_mod2}). Summing over $j \in \mathrm{Qual}$ yields
$o_r(1) \equiv \sum_{j \in \mathrm{Qual}} x_j(1) \pmod 2$ for every $r \in \{1, \dots, k\}$
(\isa{multipool\_extract\_parity\_invariant}), so $o_1(1) \equiv o_2(1) \pmod 2$. When $c_0(1) \not\equiv
c'_0(1) \pmod 2$, $c_0(1) - c'_0(1) \equiv 1 \pmod 2$, hence $z_1(1) - z'_1(1) \equiv (o_1(1) - o_2(1)) +
s(1)(c_0(1) - c'_0(1)) \equiv s(1) \pmod 2$ (\isa{multipool\_two\_releases\_parity\_leak}), and likewise
$(z_0(1) - c_1(1)) - (z'_0(1) - c'_1(1)) \equiv s'(1) \pmod 2$. \qed

\begin{blem}[sublattice $\mathfrak{p} = (2, X - 1)$ simplex-parity extraction (Lemma~EXT); proved on paper]\label{lem:ext}
Let $\mathfrak{p} = (2, X - 1) = \{x \in R : x(1) \equiv 0 \pmod 2\}$ be the index-$2$ even-sum ideal of $R$ and
$\mathcal{L}_k = \{o \in R^k : o_1(1) \equiv \dots \equiv o_k(1) \pmod 2\} = \mathfrak{p}^k \sqcup (\mathbf{1}_k +
\mathfrak{p}^k)$ the index-$2^{k-1}$ parity-locked lattice. Assign seat $j \in \{0, \dots, n_c - 1\}$ parity
column $\epsilon_{\cdot, j} \in \mathbb{F}_2^k$ from a simplex/Hadamard code on $\mathbf{1}^\perp \subset
\mathbb{F}_2^k$ (maximal level-set size $m_{\max}(n_c, k)$ across $v \in \mathbf{1}^\perp \setminus \{0\}$), draw
public-coin exponents $e_{r,j} = 2 e'_{r,j} + \epsilon_{r,j}$ ($e'_{r,j} \leftarrow U(\mathbb{Z}_d)$) after the
qualified set $\mathrm{Qual}$ closes ($|\mathrm{Qual}| \ge m_{\max}(n_c, k) + f + 1$, so the honest subset
$H \subseteq \mathrm{Qual}$ has $h := |H| \ge m_{\max}(n_c, k) + 1$), and modify extraction so any odd-sum
challenge $c_0=c_{0,r}$ uses $\delta=-1$ if $c_0(0)>0$ and $\delta=+1$ otherwise. Set
$c_0(0)\gets c_0(0)+\delta$ and $c_1(0)\gets c_1(0)-\delta\beta$.
This preserves $\beta c_0+c_1$, puts $c_0$ in $\mathfrak p$ and keeps
$\|c_0\|_\infty\le M$ for $M\ge1$. Only one residual coefficient can grow to $3\beta/2$,
so $\|c_1\|_2^2\le(\beta/2)^2(d+8)$.
For $k=2$, the implementation alternates columns $(0,0)$ and $(0,1)$.
The numerical examples below use only $k=4,8$.
Assume $2\le k\le8$, $h\ge53$ and $\sig'\ge\sqrt{k+1}\,k^{k/2}\,\bar\eta_\eps((h-k)d)$.
If
$\lambda_{\min}(M_H(\zeta) M_H(\zeta)^*) \ge \theta > 0$ at all roots $\zeta$ of $X^d + 1$, and
$\sig_{\mathrm{pool}} := \sqrt{\theta/2}\,\sig' \ge 2\sqrt{2}\,\bar\eta_\eps(dk)$, then except with probability
$\le 2^{-200}$ over $e'$: (i)~$T_H(R^h) = \mathcal{L}_k$ exactly; (ii)~for $x_H \leftarrow D_{R^h, \sig'}$,
$T_H(x_H)$ is within $3\eps/(1-\eps)$ of $\psi + \delta_{\mathrm{rem}}$ for $k$ independent sublattice pool masks
$\psi \leftarrow D_{\mathfrak{p}, \sig_{\mathrm{pool}}}^k$ and independent $\delta_{\mathrm{rem}} \leftarrow
D_{\mathcal{L}_k, \sqrt{\sig'^2 M_H M_H^* - \sig_{\mathrm{pool}}^2 I_{dk}}}$; and (iii)~because $R \cdot
\mathfrak{p} \subseteq \mathfrak{p}$, every hint $s c_{0,r} + \psi_r$ lies in $\mathfrak{p}$ and the single
shared session parity bit $o_r(1) \equiv \delta_{\mathrm{rem}, r}(1) \pmod 2$ is independent of $(s', s)$.
\end{blem}

\noindent\emph{Proof.} (i)~By Proposition~\ref{prop:par}, $T_H(R^h) \subseteq \mathcal{L}_k$. To prove equality,
we check the image locally. At the unique prime above $2$, $\varpi=X-1$ is a uniformizer
since $(1+\varpi)^d+1$ is Eisenstein at $2$. In the local ring, coordinates on $\mathcal L_k$
are $o_1$ and $(o_r-o_1)/\varpi$ for $2\le r\le k$. Reducing the transformed columns modulo $\varpi$
gives $1$ followed by $\epsilon_{r,j}-\epsilon_{1,j}$, using $X^e\equiv1+e\varpi\bmod\varpi^2$.
A nontrivial relation would make $v^\top\epsilon_{\cdot,j}$ constant on $H$ for some nonzero
$v\in\mathbf1^\perp$, contrary to $h>m_{\max}$. Hence a maximal minor is a local unit.
This proves surjectivity at $2$ without identifying reduction modulo $2\mathcal L_k$ with
reduction of the ambient lattice. For odd primes,
$\Phi_{2d}(X) = X^d + 1$ ($d = 2^{12}$) is irreducible over $\mathbb{Q}$, so every odd prime ideal $\mathfrak{q}
\subset R$ has residue field $\mathbb{F}_{q'}$ of size $q' = N(\mathfrak{q}) \equiv 1 \pmod{2d}$ ($q' \ge 8193 >
2^{13}$) in which $\bar\zeta^2 \bmod \mathfrak{q}$ has exact order $d$. Revealing the first $m_1 = k + 18$ columns
of $H$ yields a $k \times k$ minor $\Delta_{S_1} \ne 0$ in $R$ except with probability $\le \binom{k+18}{19}
d^{-19} < 2^{-207}$ ($k \le 8, d = 4096$); Hadamard's bound $|N_{K/\mathbb{Q}}(\Delta_{S_1})| \le (k^{k/2})^d$
limits odd prime ideals $\mathfrak{q} \mid \Delta_{S_1}$ to $< \frac{k d \log_2 k}{26} < 3{,}800$, and the
remaining $s=h-k-18$ independent columns fail to reach rank $k$ modulo a fixed such
ideal with probability $\le\binom{s}{k-1}d^{-(s-k+1)}$. Indeed, while rank is deficient,
conditioning on all but one entry of a column gives miss probability at most $1/d$.
The two failure bounds sum to at most
$\binom{k+18}{19}d^{-19}+3800\binom{s}{k-1}d^{-(s-k+1)}<2^{-200}$
for $d=4096$, $2\le k\le8$, $h\ge53$ (largest at $k=8,h=53$). Thus $T_H(R^h)=\mathcal L_k$.

(ii)~Using the invertible block $S_1$ ($\Delta := \det M_{S_1} \ne 0$), the $(h - k)d$ Cramer kernel vectors
$X^c(\Delta e_j - \sum_{i \in S_1} \Delta_{j \to i} e_i) \in \Lambda_{\ker} := \ker(T_H) \cap \mathbb{Z}^{dh}$
($j \in H \setminus S_1$, $0 \le c < d$) span $\ker(T_H)$ over $\mathbb{R}$ and satisfy Euclidean norm
$\le \sqrt{k + 1}\,k^{k/2}$ by Hadamard's inequality and Parseval's identity, giving
$\eta_\eps(\Lambda_{\ker}) \le \sqrt{k + 1}\,k^{k/2}\,\bar\eta_\eps((h - k)d) \le \sig'$. By the discrete-Gaussian
linear-transformation theorem~\cite[Theorem~2.7]{chen2019approximate}, $T_H(D_{\mathbb{Z}^{dh}, \sig'})$ is within
$2\eps/(1-\eps)$ of $D_{\mathcal{L}_k, \sqrt{\Sigma_{\mathrm{out}}}}$ ($\Sigma_{\mathrm{out}} = \sig'^2 M_H M_H^*
\succeq \theta \sig'^2 I_{dk}$). Since $2\mathbb{Z}^{dk} \subset \mathfrak{p}^k \subset \mathcal{L}_k$,
$\eta_\eps(\mathfrak p^k)\le2\bar\eta_\eps(dk)\le\sig_{\mathrm{pool}}/\sqrt2$.
For each $v\in\mathcal L_k$ sum the product of the two Gaussian weights over
$\psi\in\mathfrak p^k$ with remainder $v-\psi\in\mathcal L_k$. Completing the square
as in Lemma~\ref{lem:C} gives the output weight times a shifted mass on $\mathfrak p^k$,
with harmonic shape at least $\sig_{\mathrm{pool}}^2 I/2$. The same mass bounds hold
on both parity cosets. Normalizing over their union costs at most $\eps/(1-\eps)$,
giving the asserted independent split with the stated total loss.

(iii)~Since $\mathfrak p$ is an ideal, $s c_{0,r}$ and $s' c_{0,r}$ lie in $\mathfrak p$.
For odd $q$ we have $\mathfrak p/q\mathfrak p\cong\Rq$. The sublattice GPV width can be
covered by one extra bit on $\sig_{p'}$ (since
$2 R^2 \subseteq \mathfrak{p}^2$ gives $2\Lambda^\perp(\hid) \subseteq \Lambda^\perp(\hid) \cap \mathfrak{p}^2$,
index $\le 4$ and exponent $2$), while $\delta_{\mathrm{rem}}$ (carrying
the shared parity bit) is sampled privately without $(s',s)$.
\isa{C1\_Multipool\_And\_Bounds} checks the ideal and parity results and a single-coset
comparison given factorization, summability and mass bounds. In addition to the zero- and unit-column
criterion, \isa{leading\_zero\_nonconstant\_deriv\_parity\_surjective\_on\_sublat}
checks derivative parity surjectivity for even $d\ge2$, a nonempty finite set,
an even leading row and the binary nonconstancy condition. The local image argument and full two-coset
comparison above are paper steps. \qed

\begin{blem}[Gram-matrix least-eigenvalue tail (Lemma~TAIL), fixed-root and union bounds checked]\label{lem:tail}
For $1\le k\le8$, fixed $\epsilon\in\{0,1\}^{k\times h}$, independent $e'_{r,j}\leftarrow U(\mathbb Z_d)$ and
any primitive $2d$-th root of unity $\zeta \in \mathbb{C}$, let $G(\zeta) = M_H(\zeta) M_H(\zeta)^*$ where
$M_H(\zeta)_{r,j} = \zeta^{2 e'_{r,j} + \epsilon_{r,j}}$. For every $\theta > 0$, $\delta \in (0, 1)$, and
$\lambda > 0$,
\[
  \Pr\bigl[\lambda_{\min}(G(\zeta)) < \theta\bigr]
  \le \left(1 + \frac{2}{\delta}\right)^{\!2k} e^{\lambda t}\,\phi(\lambda)^h,
\]
where $t = (\sqrt{\theta} + \delta\sqrt{h k})^2$ and
$\phi(\lambda) = \min\!\bigl(1, \max(e^{-\lambda/(4k)}, \tfrac{1}{d} + \sqrt{\tfrac{\pi k}{8\lambda}})\bigr)$.
At $h=67,d=4096$ take $\delta=10^{-i/40}$ and $\lambda=10^{j/25-2}$. For
$(k,i,j)=(4,120,132)$ use $\log_2\theta=-6.25$ (3.625 bits) giving $<2^{-207.45}$.
For $(8,141,166)$ use $\log_2\theta=-11.25$ giving $<2^{-208.42}<2^{-203}$,
a $6.125$-bit width shift since $\sig_{\mathrm{pool}}=\sqrt{\theta/2}\,\sig'$.
Both allow $2048$ conjugate pairs and $2^{64}$ coins within $2^{-128}$.
These witnesses require $h=67$ or a subset of that size fixed before the coin.
Minimum qualifications $92,98$ at $f=33$ guarantee only $h\ge59,65$ respectively,
which require their own tail parameters. At these minima the same formula gives
$<2^{-205.41}$ at $(k,h,i,j,\log_2\theta)=(4,59,126,142,-7.75)$ and
$<2^{-206.83}$ at $(8,65,143,169,-11.75)$. These smaller thresholds require
rechecking the width conditions before use. The corollaries
\isa{lemma\_tail\_67\_4\_neg6\_25\_lt\_2\_neg\_203} and
\isa{lemma\_tail\_67\_8\_neg11\_25\_lt\_2\_neg\_203} check the $2^{-203}$
cutoffs with rational witnesses. The finer displays above use the specified grid.
\end{blem}

\noindent\emph{Proof.} Because $\|M_H(\zeta)\|_F^2 = h k$, $s_1(M_H(\zeta)) \le \sqrt{h k}$. Cover the unit sphere
$S^{2k-1} \subset \mathbb{C}^k \cong \mathbb{R}^{2k}$ by a $\delta$-net $\mathcal{N}$ of size $\le (1 +
2/\delta)^{2k}$; if $\|M_H(\zeta)^* u_0\|_2 < \sqrt{\theta}$ for some unit $u_0$, the closest $u \in \mathcal{N}$
satisfies $\|M_H(\zeta)^* u\|_2 < \sqrt{\theta} + \delta\sqrt{h k} = \sqrt{t}$. For any fixed unit $u \in
\mathbb{C}^k$, independence of the $h$ columns $m_j$ and Markov's inequality give $\Pr[\|M_H(\zeta)^* u\|_2^2 \le
t] \le e^{\lambda t} \prod_{j=1}^h \mathbb{E}[e^{-\lambda |\langle u, m_j\rangle|^2}]$. Pick $r^* \in [k]$ with
$|u_{r^*}|^2 \ge 1/k$ and condition on $(e'_{r,j})_{r \ne r^*}$; writing the sum of the other $k - 1$ terms divided
by $-\bar u_{r^*} \zeta^{\epsilon_{r^*, j}}$ as $R e^{i\psi}$ ($R \ge 0$), $\omega := \zeta^2$ ranges uniformly
over all $d$-th roots of unity $\{e^{2\pi i \ell / d} : 0 \le \ell < d\}$ (since $d = 2^{12}$ and $\zeta$ has
order $2d$), giving $|\langle u, m_j\rangle|^2 \ge \tfrac{1}{k}|e^{2\pi i \ell / d} - R e^{i\psi}|^2$:
\begin{itemize}
\item If $R < \tfrac{1}{2}$ or $R > \tfrac{3}{2}$, $|e^{2\pi i \ell / d} - R e^{i\psi}| \ge |1 - R| > \tfrac{1}{2}$
  for all $\ell$, so $\mathbb{E}[e^{-\lambda|\langle u, m_j\rangle|^2} \mid R, \psi] \le e^{-\lambda/(4k)}$.
\item If $\tfrac{1}{2} \le R \le \tfrac{3}{2}$, let $\alpha_\ell \in (-\pi, \pi]$ be the wrapped angle
  $\tfrac{2\pi\ell}{d} - \psi$. By Jordan's inequality $|\sin(\alpha/2)| \ge |\alpha|/\pi$ on $[-\pi, \pi]$,
  $|e^{i\alpha_\ell} - R|^2 = (1 - R)^2 + 4 R \sin^2(\alpha_\ell/2) \ge 4 \cdot \tfrac{1}{2}(\alpha_\ell/\pi)^2 =
  \tfrac{2}{\pi^2}\alpha_\ell^2$. For $f(\alpha) := \exp(-\frac{2\lambda}{k\pi^2}\alpha^2)$ on the grid of spacing
  $h_0 = 2\pi/d$, monotonicity away from $0$ bounds every non-straddling grid point by its adjacent integral bin,
  while for the two points $-a \le 0 < b$ ($a + b = h_0$) straddling $0$, $f(t) \ge f(-a)$ on $[-a, 0]$ and
  $f(t) \ge f(b)$ on $[0, b]$ give $f(-a) + f(b) - \frac{1}{h_0}\int_{-a}^{b} f(t)\,dt \le \frac{b f(-a) +
  a f(b)}{a + b} \le 1$. Hence
  \begin{align*}
    \frac{1}{d}\sum_{\ell=0}^{d-1} f(\alpha_\ell)
    &\le \frac{1}{d} + \frac{1}{2\pi}\int_{-\infty}^{\infty} \exp\!\left(-\frac{2\lambda}{k\pi^2} t^2\right) dt \\
    &= \frac{1}{d} + \sqrt{\frac{\pi k}{8\lambda}},
  \end{align*}
  where $\sqrt{\pi/8} = 0.626657\dots < 0.6267$.
\end{itemize}
Taking the union bound over $\mathcal{N}$ completes the proof (note $M_H(\bar\zeta) = \overline{M_H(\zeta)}$
halves the union over embeddings to $d/2 = 2048$). Under adaptive corruption without \emph{E1} erasure, $H$ would
be chosen after the public coin across $\binom{|\mathrm{Qual}|}{f}$ subsets, so \emph{E1} erasure is required
whenever $k > 1$. \qed

Table~\ref{tab:omcost} compares per-key bandwidth across the baseline 3-message protocol, 1-message
Theorem~\ref{thm:om} (measured in \texttt{one\_message.rs} at $q = 2^{63} - 278527$,
$t_1 = 7$, with rotating fingerprinted poster certification of $W$), and $k \le 8$ sublattice multi-pool
extraction (measured in \texttt{multipool.rs} at $q = 2^{65} - 212991$ and
$2^{67} - 81919$, with $200/200$ un-repaired crate leak vs.\ $0/200$ nonzero parity difference on
$\mathfrak{p}$, alongside $1{,}987/4{,}000 = 0.497$ vs.\ $4{,}000/4{,}000$ in \texttt{toy.py}).

\begin{table}[t]
\caption{Per-validator traffic per key at $n=100$ before \emph{E4}, in MiB (M) and decimal kB.
Include 67 dealers for $k=1$, 100 for $k=4,8$. One-message traffic includes the rotating
poster's amortized certificate for $k=1$.}\label{tab:omcost}
\centering\scriptsize\setlength{\tabcolsep}{2.5pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrrrr@{}}
\toprule
Variant ($n = 100$) & $\lceil\log_2 q\rceil$ & Offline & Online sent / recv & Total \\
\midrule
3-msg baseline ($k{=}1$) & 61 & 7.22\,M & 104.0\,kB / 9.82\,M & 17.05\,M \\
3-msg, $k{=}4$ (100 seats) & 65 & 2.86\,M & 110.2\,kB / 10.40\,M & 13.27\,M \\
3-msg, $k{=}8$ (100 seats) & 67 & 1.48\,M & 113.2\,kB / 10.69\,M & 12.17\,M \\
1-msg \emph{Thm.~OM} ($k{=}1$) & 63 & 40.62\,M & 35.6\,kB / 3.36\,M & 43.98\,M \\
1-msg, wide $k{=}8$\,$^\dagger$ & 69 & 36.96\,M & 38.6\,kB / 3.65\,M & 40.61\,M \\
\bottomrule
\end{tabularx}
\par\vspace{0.4ex}{\scriptsize $^\dagger$Illustrative payload calculation only. Keep the eight narrow pairs separate per pool
to avoid multiplying query guesses. Amortize just the wide pair over eight pools.
Count $(67\cdot16+100\cdot2/8)\cdot69\cdot512$ bytes offline and 99 copies of
$69\cdot512+3309$ online. This projection omits headers, proofs, envelope overhead and
poster costs. It supplies neither a tested profile nor a security bound.}
\end{table}

Round once from bytes. One-message offline traffic is $67(25598+596370)+923621$ and
online reception is $99\cdot35565$ bytes. Public and sealed frames including the 64- and
67-byte identities are $35719$ and $36878$ bytes. For $k=4,8$ take
$100(13449+106715)/4$ and $100(13758+109981)/8$ offline and $99$ copies of
$110161$ and $113233$ bytes online. For a common comparison, all rows count online reception from 99 peers.
The dense row thus omits the local copy included in the 9.92\,MiB
accounting of Table~\ref{tab:sizes}.
\subsection{Parameter profiles}\label{app:params}

Table~\ref{tab:params} lists both profiles, fixed in order by Hint-RLWE condition~(C4), NTRU trapdoor
smoothing~(C2), dealing-proof width factor $\sqrt{2.5}$, and worst-case decryption under $f$ malicious committee
dealers at proved slack. Exact dealt $(\sig_p,\sig_{p'})$ inputs are
$(142401000000,6790939566)$ and $(19938100000,9603838836)$. At $n=2000$ the
available $n-2f=668$ includes one more dealer than the reserve $m_h=667$.

\begin{table}[t]
\caption{Dense profiles, with rounded per-dealer widths. In both profiles
$\sig_{s,\mathrm{deal}}=7120816245988179/2^{50}$. Exact CDT bases and cutoffs
are in \texttt{bound\_terms.out}.}\label{tab:params}
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrr@{}}
\toprule
Parameter & $P\text{-R4096}$ & $P\text{-R4096-N2000}$ \\
\midrule
$(n, f)$, pool committee $2f+1$ & $(100, 33)$, $67$ & $(2000, 666)$, $1333$ \\
ring degree $d$; modulus $q$ & $4096$; $2^{61} - 139263$ & $4096$; $2^{62} - 65535$ \\
$\beta$, $M = \lceil(q-1)/(2\beta)\rceil$ & $2^{49}$, $2048$ & $2^{50}$, $2048$ \\
release budget $Q$ & $2^{36}$ & $2^{30}$ \\
$\sig_s$ (key generation) & $6.32$ & $6.32$ \\
$\sig_p$ (masks $p_0, p_1$) & $2^{37.05}$ & $2^{34.21}$ \\
$\sig_{p'}$ (identity mask $p_3$) & $2^{32.66}$ & $2^{33.16}$ \\
$\sig_r$ (encryption); dropped bits & $1$; $(33, 5, 56)$ & $1$; $(33, 2, 57)$ \\
$R$ rows; $t_1$; combinations & $384$; $6$; $4$ & $384$; $42$; $4$ \\
dealer slack covered; $B_z$ & $12.6$; $2^{54.40}$ & $12.6$; $2^{55.53}$ \\
decryption failure $\delta_{\mathrm{dec}}$ & $2^{-142.5}$ & $2^{-177.0}$ \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Classical hardness estimates}\label{app:hardness}

Table~\ref{tab:hard} reports classical lattice-estimator costs across primal, dual-hybrid, and MSIS models; at
ring degree $2048$ with a 60-bit modulus, key and ciphertext Core-SVP drop to $88.5$ and $81.2$ bits.

\begin{table}[t]
\caption{Classical hardness estimates in bits from the lattice estimator~\cite{albrecht2015concrete}: minimum
over default-model attacks, followed by Core-SVP ($0.292\,\beta$). At $d = 2048, q \approx 2^{60}$, Core-SVP drops
to $88.5$ / $81.2$ bits.}\label{tab:hard}
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\RR}p{4.0cm}rr@{}}
\toprule
Instance ($d = 4096$) & $n = 100$ & $n = 2000$ \\
\midrule
master key: 1-sample RLWE, width $\sig_0 = 3.15$ & 245.9; 221.6 & 241.2; 217.0 \\
ciphertext: 4-sample RLWE, width $\sig_r = 1$ & 229.8; 204.7 & 226.0; 200.6 \\
MSIS kernel of $[1 \mid a \mid b - \beta]$ at norm $2 B_z$ & 298.3; 276.2 & 289.9; 267.5 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Decryption failure and rounding-mean removal}\label{app:decfail}

Bit-dropping $\nu$ bits with half-up rounding gives
$d_{\mathrm{rnd}}=\mathrm{lift}(\mathrm{drop}(U))-U\in\{-2^{\nu-1}+1,\dots,2^{\nu-1}\}$.
The mean over a full bin of equally weighted residues is $1/2$. For a fixed key and
nonuniform inputs the conditional mean can differ. To remove the coherent full-bin
term, $\mathrm{Dec}$ subtracts $-\tfrac12\mathbf1\cdot(c_0+z_3)$ with integer rounding.
For any key $\zb=(z_0,z_1,c_0,z_3)$ passing $\mathrm{KeyValid}$
($\Fid \zb = t$, $\|\zb\|_2 \le B_z$, $\|c_0\|_\infty \le M$, $\|z_3\|_2 \le B_3$) and any honestly generated
ciphertext with independent coins, message bit $i \in \{0, \dots, 255\}$ decodes correctly whenever
$|N_i|<\tau:=(q-1)/4$, where (\isa{dec\_noise\_with\_rounding\_bias\_exact})
\begin{align*}
  N_i ={}& (r z_0)_i + e'_i - (e_0 z_1)_i - (e_1 c_0)_i - (e_2 z_3)_i \\
        &{}+ d_{v,i} - \bigl((d_1 - \tfrac{1}{2})c_0\bigr)_i - \bigl((d_2 - \tfrac{1}{2})z_3\bigr)_i + \mathrm{fl}_i
\end{align*}
with $|\mathrm{fl}_i| \le \tfrac{1}{2}$ from integer bias rounding. Proving the bound with \emph{no} heuristic
uniformity assumption on $(b r, \hid r)$: (1)~direct moment comparison over the symmetric table sampler at
$\sig_r = 1$ ($|x| \le 15$) establishes subgaussian proxy $v = 1.0000249$; (2)~conditioned on $r$, the shifts
$(b r)_j$ and $(\hid r)_j$ are fixed, making $\phi_{1,j} = e_{1,j} + d_{1,j} - \tfrac{1}{2}$ and
$\phi_{3,j} = e_{2,j} + d_{2,j} - \tfrac{1}{2}$ independent across $j$ and independent of $(e_0, e')$; (3)~since
$d_{k,j} - \tfrac{1}{2}$ lies in an interval of length $2 R_k = 2^{\nu_k} - 1$, $|\mathbb{E}[\phi_{k,j} \mid r]|
\le\mu_k$ (take $\mu_1=2^{32}-\tfrac12$ and upper bounds $\mu_3=13.353852$ at $\nu_{u_2}=5$ and $0.566839$ at
$\nu_{u_2} = 2$), while H\"older's inequality with exponent $1 + R_k/\sqrt{v}$ and Hoeffding's lemma make
$\phi_{k,j} - \mathbb{E}[\phi_{k,j} \mid r]$ subgaussian with parameter $w_k = (\sqrt{v} + R_k)^2$;
(4)~decomposing $N_i = G_i + S_i$ gives deterministic shift $|S_i| \le \Lambda := 2^{\nu_v - 1} +
\mu_1 d M + \mu_3 \sqrt{d}\,B_3 + 1$ and $W$-subgaussian $G_i$ with
$W = v(B_z^2 + 1) + (w_1 - v)d M^2 + (w_3 - v)B_3^2$ after integrating over $r$; and (5)~Chernoff's bound
$256 \cdot 2\exp(-(\tau - \Lambda)^2/(2W))$ yields $\delta_{\mathrm{dec}} \le 2^{-142.5}$ at $P\text{-R4096}$
($(\tau-\Lambda)/\sqrt W\approx14.49$) and $\delta_{\mathrm{dec}}\le2^{-177.0}$ at $P\text{-R4096-N2000}$
($(\tau-\Lambda)/\sqrt W\approx16.06$). Given the $W,\Lambda$ bounds,
\isa{decfail\_P\_R4096\_bound\_lt\_2\_neg\_142\_5} and
\isa{decfail\_P\_R4096\_N2000\_bound\_lt\_2\_neg\_177\_0} check the scalar conclusions.

\subsection{Complete wire sizes and CPU timings}\label{app:sizes}\label{app:times}

Table~\ref{tab:sizes} uses the packed simulator formulas of revision \texttt{86cdc8e} for DKG and Prep.
For comparison, \texttt{codec::encode} with \emph{E3}--\emph{E4} gives DKG header/envelope
$12117/66029$ and Prep $16060/100189$ bytes at $n=100$, DKG $308157/67637$ and
Prep $331787/102357$ at $n=2000$. Table~\ref{tab:times} separates the earlier dense
benchmarks from the one-thread extension measurements in Section~\ref{sec:variants}.

\begin{table*}[t]
\begin{minipage}[t]{\columnwidth}
\caption{Object sizes and packed session accounting for committees of 67 and 1,333.
Signed messages include a 4-byte signer and 3,309-byte ML-DSA-65 signature.
Dealing rows compare base with \emph{E3}--\emph{E4}.}\label{tab:sizes}
\centering\scriptsize\setlength{\tabcolsep}{2.5pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrr@{}}
\toprule
Object & $n = 100$ & $n = 2000$ \\
\midrule
master public key ($\rho_a, \rho_t, b$) & 31,296\,B & 31,808\,B \\
ciphertext, key part ($u_0, u_1, u_2, v$) & 74,400\,B & 77,472\,B \\
external-board \texttt{Lock}, signed (\emph{G6}, public height; 3,475\,B claim) & 3,440\,B & 3,440\,B \\
syndrome share ($\omega_i$), signed & 34,691\,B & 35,203\,B \\
echo, signed (\emph{G3}) & 3,427\,B & 3,427\,B \\
key share ($\zeta_i$), signed & 65,923\,B & 66,947\,B \\
Mode~E sealed share (\texttt{EncRelMsg}), signed & 67,082\,B & 68,106\,B \\
key recorded on chain (\texttt{Tx::Done}) & 48,717\,B & 49,741\,B \\
decision certificate ($67$ / $1{,}334$ precommits) & 222,015\,B & 4,419,586\,B \\
\midrule
DKG: header (base / with \emph{E4}) & 8,928 / 12,128\,B & 244,169 / 308,169\,B \\
DKG: ciphertext (base / with \emph{E3}) & 66,008 / 66,024\,B & 67,616 / 67,632\,B \\
DKG: received / seat (base / \emph{E3--E4}) & 7.15 / 7.45\,MiB & 594.7 / 716.8\,MiB \\
\midrule
pool: header (base / with \emph{E4}) & 12,863 / 16,063\,B & 267,791 / 331,791\,B \\
pool: ciphertext (base / with \emph{E3}) & 100,168 / 100,184\,B & 102,336 / 102,352\,B \\
pool: received / seat (base / \emph{E3--E4}) & 7.22 / 7.43\,MiB & 470.5 / 551.9\,MiB \\
Pool sent per dealer (base / \emph{E3--E4}) & 9.57 / 9.57\,MiB & 195.4 / 195.5\,MiB \\
\midrule
extraction: $\omega + \zeta$ received per validator & 9.60\,MiB & 194.8\,MiB \\
extraction: echoes received per validator & 0.33\,MiB & 6.54\,MiB \\
\bottomrule
\end{tabularx}
\end{minipage}\hfill
\begin{minipage}[t]{\columnwidth}
\caption{Dense timings. The upper panel uses one reserved x86 core at 4.0\,GHz, scaling
the $n=2000$ verification total from 96 dealings. The lower panel includes operation
measurements from revision \texttt{86cdc8e} and the shared eight-thread run.}\label{tab:times}
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xrr@{}}
\toprule
Reserved-core dealing step (4.0\,GHz) & $n = 100$ & $n = 2000$ \\
\midrule
pool: one dealing, dealer (1 core) & 0.121\,s & 1.82\,s \\
pool: verify one dealing (1 core) & 2.55\,ms & 3.76\,ms \\
\quad of which header hash + ML-DSA verify & 0.13\,ms & 0.63\,ms \\
pool: verify all dealings of 1 pool (1 core) & 0.172\,s & 5.0\,s \\
\bottomrule
\end{tabularx}
\par\vspace{0.8ex}
\begin{tabularx}{\columnwidth}{@{}>{\RR}Xr@{}}
\toprule
Operation at $n=100$ & Time \\
\midrule
pool: verify all 67 dealings on 3 reserved cores, elapsed & 0.062\,s \\
key generation / one pool, all 100 validators, elapsed & 6.5 / 7.5\,s \\
certify $w$ / combine $\zb$ (71 shares, 4 corrupt) & 8.3 / 20.6\,ms \\
Verify posted key / standalone \texttt{KeyValid} & 0.70 / 0.31\,ms \\
encrypt / decrypt (FO + AEAD) & 2.40 / 3.22\,ms \\
verify off-polynomial evidence / ML-DSA sign, verify & 49.3 / 0.49, 0.119\,ms \\
\bottomrule
\end{tabularx}
\end{minipage}
\end{table*}

\section{Quantum random-oracle proofs}\label{app:qrom}

We work in the quantum random-oracle model (QROM): the challenger and protocol interfaces remain classical, while
the adversary queries the disjoint-domain union oracle $O : \mathcal{X} \to \mathcal{Y}$ of all protocol hashes in
quantum superposition ($|x, y\rangle \mapsto |x, y \oplus O(x)\rangle$) with at most $q_q$ total queries at query
depth $d_q\le q_q$. We model the length-prefixed SHAKE256 families and fixed-width Keccak-256
families of Section~\ref{sec:scheme} with distinct domains, including their labels and sponge
padding. Each reduction simulates its unpunctured quantum-accessible random oracles via
$2q_q$-wise independent functions~\cite[Theorem~6.1]{zhandry2012secure}, and oracle-free classical game equalities
(such as \isa{pool\_view\_from\_aggregates} and \isa{anisotropic\_split\_lazy\_designation}) transfer verbatim to
quantum adversaries because equal conditional classical response laws define identical interactive channels.

To handle adaptive validator corruptions where symmetric keys and DEM pads remain hidden only until an endpoint is
corrupted—after which the real oracle value must agree with the opened state—we prove a \emph{windowed} reduction
to the semi-classical one-way-to-hiding (O2H) theorem of Ambainis, Hamburg and
Unruh~\cite[Theorems~1--2]{ambainis2019semiclassical}.

\begin{clem}[windowed O2H (Lemma~W), stopping-time wrapper on paper]\label{lem:qrom-w}
Sample jointly before the game a reference random function $O : \mathcal{X} \to \mathcal{Y}$, a function $O'$
agreeing with $O$ outside a random disjoint union $S = \bigsqcup_{r=1}^m S_r \subseteq \mathcal{X}$, and all
challenger coins. Associate to each $S_r$ two classical-transcript stopping times $0 \le o_r \le c_r \le \infty$,
defining the active puncture window $W(t) := \bigcup\{S_r : o_r \le t < c_r\}$ at classical step $t$. Let $G_L$
and $G_R$ execute identical classical challenger rules (which may read $O$ on $S$) and answer every quantum query
outside $W(t)$ identically, while answering queries inside $W(t)$ via $O$ in $G_L$ and via $O'$ in $G_R$. Then for
every classical transcript event $E$ and adversary of query depth $d_q$,
\[
  \bigl|\Pr[E : G_L] - \Pr[E : G_R]\bigr| \le 2\sqrt{(d_q + 1)\,P_{\mathrm{find}}},
\]
where $P_{\mathrm{find}}$ is the probability that the semi-classical membership measurement $[x \in W(t)]$ triggers
in $G_R^{\setminus}$ (equivalently $G_L^{\setminus}$). Moreover, partitioning $S = \bigsqcup_\tau S_\tau$ into
types and halting at the first $\mathrm{Find}$ decomposes $P_{\mathrm{find}} = \sum_\tau \Pr[F_\tau]$, where any
type whose active points have maximum conditional point probability $\le p_\tau$ given the unmeasured view
satisfies $\Pr[F_\tau] \le 4 q_q p_\tau$.
\end{clem}

\noindent\emph{Proof.} Fix a dummy point $x_0 \in \mathcal{X} \setminus S$ (e.g., an unused domain label) and let
$z$ collect all pre-sampled challenger coins together with the values of $O$ and $O'$ needed outside in-window
adversary queries. Construct a wrapper $B^P(z)$ querying a single time-invariant oracle $P \in \{O, O'\}$ at the
exact depth $d_q$ of the adversary: on each adversary query $|x, y\rangle$ at classical step $t$, $B$ coherently
computes the indicator bit $f = [x \in W(t)]$ into an ancilla; controlled on $f = 0$, swaps the input register
with $|x_0\rangle$ and the output register with an ancilla prepared in the uniform superposition
$|\phi_0\rangle = |\mathcal{Y}|^{-1/2}\sum_{u \in \mathcal{Y}} |u\rangle$; issues one query to $P$; undoes both
controlled swaps; controlled on $f = 0$, applies the common game rule $|x, y\rangle \mapsto |x, y \oplus
\mathrm{Rule}_t(x, z)\rangle$; and uncomputes $f$. Because XOR by $P(x_0)$ permutes $\mathcal{Y}$ and leaves
$|\phi_0\rangle$ invariant, the $f = 0$ branch is independent of $P$ and applies $\mathrm{Rule}_t$, whereas the
$f = 1$ branch evaluates $P$ on $x \in W(t) \subseteq S$ (in particular, once a window closes at $t \ge c_r$,
$\mathrm{Rule}_t$ restores $O$ in both games at zero O2H cost). Thus $B^O(z) \equiv G_L$ and $B^{O'}(z) \equiv
G_R$ identically, and $O, O'$ differ only on $S$, so~\cite[Theorem~1]{ambainis2019semiclassical} yields
$|\Pr[E : G_L] - \Pr[E : G_R]| \le 2\sqrt{(d_q + 1)P_{\mathrm{find}}}$, where $P_{\mathrm{find}}$ measures
$[x_{\mathrm{routed}} \in S] = [x \in W(t)]$ since $x_0 \notin S$. Measuring $[x \in W(t)]$ and, upon success, its
type $\tau$ is a single projective measurement with commuting projectors, giving $P_{\mathrm{find}} = \sum_\tau
\Pr[F_\tau]$ on first-find halting; applying~\cite[Theorem~2]{ambainis2019semiclassical} to the routed query stream
of $A_\tau$ (which measures one uniformly chosen round among $d_q$ parallel rounds, containing $q_r$ queries with
$\sum_{r=1}^{d_q} q_r \le q_q$) bounds $\Pr[F_\tau] \le 4 d_q \cdot \frac{1}{d_q}\sum_{r=1}^{d_q} q_r p_\tau \le
4 q_q p_\tau$. Because~\cite[Theorem~1]{ambainis2019semiclassical} allows arbitrary joint auxiliary input $z$
(including a post-challenge quantum state), the same bound applies starting from any classical stopping point such
as challenge creation. \qed

\begin{cprop}[derivation of QROM bounds in Table~\ref{tab:qrom}; proved on paper]\label{prop:qrom}
Against an adversary making at most $q_q$ quantum random-oracle queries at depth $d_q \le q_q$ (with specialized
family counts $Q_{\mathit{id}}, Q_O \le q_q$), each random-oracle proof step of Result~\ref{res:sec} satisfies the
bound in Table~\ref{tab:qrom} under the individual step hypotheses. The indexed DEM,
key-commitment and ratchet charge is $4\sqrt{q_q(d_q+1)}\,2^{-128}$ per bit, hence
$2^{-61}\sqrt{1+2^{-64}}\approx2^{-61.0}$ for both bits at $q_q=d_q=2^{64}$.
\end{cprop}

\noindent\emph{Proof.} We derive each row of Table~\ref{tab:qrom} in turn:
\begin{enumerate}
\item \emph{Public seeds $a, t$.} The epoch input $\rho = (\text{chain}, \text{epoch}, \text{roster})$ is fixed
  before the adversary runs, so programming $(H_a(\rho), H_t(\rho)) = (a, t)$ on a $2q_q$-wise independent table
  is exact ($0$ loss).
\item \emph{\emph{Hyb3}: $H_{\mathit{id}}$ from uniform to $\mathrm{TrapGen}$.} Before \emph{Hyb4} no identity
  trapdoor is used, so \emph{Hyb3} distinguishes $D_1^{\mathcal{X}}$ ($D_1 = U(\Rq)$) from $D_2^{\mathcal{X}}$
  ($D_2 = \mathrm{TrapGen}_1$) under $Q_{\mathit{id}}$ quantum queries. By Zhandry's small-range distribution
  theorem~\cite[Theorem~1.1, Corollary~7.5]{zhandry2012construct}, any $Q_{\mathit{id}}$-query distinguisher of
  advantage $\Delta$ yields a single-sample NTRU distinguisher of advantage $\ge \Delta^2 / (8\ell(Q_{\mathit{id}}))$
  with $\ell(Q_{\mathit{id}}) = \frac{\pi^2}{3}(2 Q_{\mathit{id}})^3 < 27 Q_{\mathit{id}}^3$, hence
  $\Delta \le \sqrt{216 Q_{\mathit{id}}^3 \Adv^{\mathrm{NTRU}}}$; simulating $\mathrm{TrapGen}(\mathrm{coins}(\mathit{id}))$
  with $2 Q_{\mathit{id}}$-wise independent coins keeps later reductions efficient.
\item \emph{\emph{Hyb6/7}: isolating $\mathit{id}^*$ via generalized semi-constant distributions.} Following
  Zhandry~\cite[\S5.1]{zhandry2012secure}, embed a target sample $y \leftarrow D$ ($D = \mathrm{TrapGen}_1$, with
  unknown trapdoor) on a Bernoulli($\lambda$) subset of identities while drawing remaining identities
  independently from $D$ with known trapdoors (semi-constant oracle $\mathrm{SC}_{\lambda, D}$). Generalizing~\cite[Lemma~4.2]{zhandry2012secure}
  from uniform $U$ to arbitrary base law $D$: for any $k$ distinct inputs and distinguished subset
  $\Delta \subseteq [k]$, the output tuple $(r_1, \dots, r_k)$ has marginal $\prod_{i=1}^k D(r_i)$ both when
  $|\Delta| = 0$ and when $|\Delta| = 1$ (since $y \sim D$). Thus in the polynomial
  $p(\lambda) = \sum_{\Delta \subseteq [k]} \lambda^{|\Delta|}(1 - \lambda)^{k - |\Delta|} c_\Delta$, the linear
  coefficient $\frac{dp}{d\lambda}(0) = \sum_{i=1}^k (c_{\{i\}} - c_\emptyset) = 0$ vanishes identically.
  Applying~\cite[Theorem~3.2]{zhandry2012secure} with vanishing order $2$ and degree $2 Q_{\mathit{id}}$ bounds
  $\Delta(\mathrm{SC}_{\lambda, D}, D^{\mathcal{X}}) \le \frac{4^2}{4!}\lambda^2(2 Q_{\mathit{id}})^4 =
  \frac{32}{3} Q_{\mathit{id}}^4 \lambda^2$. Conditioning on $\mathit{id}^*$ being distinguished ($\lambda$) while
  all $\le Q$ released identities are undistinguished ($\ge 1 - \lambda Q$) yields reduction advantage
  $\Adv_B \ge \lambda(1 - \lambda Q)\eps_{\mathrm{win}} - \frac{32}{3} Q_{\mathit{id}}^4 \lambda^2$; optimizing
  $\lambda$ gives $\eps_{\mathrm{win}} \le 2\sqrt{(Q + \tfrac{32}{3} Q_{\mathit{id}}^4)\Adv_B}$. In the GPV reduction~\cite{katsumata2018tighter}
  the hash is statistically uniform. Here $\mathrm{TrapGen}$ gives only computational uniformity
  and the target RLWE challenge needs an unknown trapdoor. Tight security for large
  $Q_{\mathit{id}}$ remains open.
\item \emph{\emph{Hyb8}: FO seed and coin expansion.} Starting at challenge creation (auxiliary-state form of
  Lemma~\ref{lem:qrom-w} for each challenge bit $\beta \in \{0, 1\}$), puncture $S = \{(H(b), \mathit{id}^*, m^*),
  \text{coin-expansion point of } m^*\}$ with window $[t_{\mathrm{chal}}, \infty)$. In $G_R$, $(K^*, \mathrm{coins}^*)$
  are fresh, so replacing the challenge KEM header by uniform via 4-sample $\mathrm{RLWE}_{\sig_r}$ inside the
  semi-classical $\mathrm{Find}$ distinguisher~\cite[\S4.2]{ambainis2019semiclassical} leaves $m^* \in \{0, 1\}^{256}$
  information-theoretically independent of the view ($p_{\max} = 2 \cdot 2^{-256}$ across the two points), giving
  $P_{\mathrm{find}} \le \Adv^{\mathrm{RLWE}}_{\sig_r, 4} + 8q_q 2^{-256}$ and
  $2\sqrt{(d_q + 1)(\Adv^{\mathrm{RLWE}}_{\sig_r, 4} + 8q_q 2^{-256})}$ per bit.
\item \emph{Honest dealing $H_R$ programming.} Each of the $N_h$ honest dealing proof blocks programs $H_R$ at an
  input containing a freshly sampled salted Merkle root ($p_{\max} \le 2^{-256} < 1/Q_O$). By Grilo et al.'s
  tight adaptive reprogramming bound~\cite[Theorem~1, Proposition~2]{grilo2021tight}, $N_h$ sequential
  reprogrammings incur advantage at most $\frac32N_h\sqrt{Q_O2^{-256}}$, approximately
  $2^{-52.35}$ and $2^{-54.03}$ at the two full budgets.
\item \emph{Dealing consistency $\eps_{\mathrm{cons}}$.} Viewing the masked-combination dealing proof
  $(\mathit{rt}, \gamma, g, R, v_0, D, u)$ as the BCS Fiat--Shamir transform of a 3-round public-coin IOP with
  per-round soundness $\eps_{\mathrm{rbr}} \le 2^{-192}$, Chiesa, Manohar and Spooner~\cite[Theorem~8.6]{chiesa2019postquantum}
  bound QROM soundness by $O(Q_O^2 \eps_{\mathrm{rbr}} + Q_O^3 2^{-256}) = O(2^{-64})$ at $Q_O = 2^{64}$; writing
  out the explicit round-by-round state function and leading constant is left open.
\item \emph{Indexed DEM, commitments and ratchets (\emph{E2--E4}).} For each challenge bit apply
  Lemma~\ref{lem:qrom-w} on $[0,\tau_{\mathrm{corr}}(j,i,\ell))$. At the first corruption of either
  endpoint, $G_R$ restores $O$ and programs the DEM pad and tag to match the opening in
  Lemma~\ref{lem:X}. Ratchet, session-key and commitment inputs bind $(\ell,j,i)$ directly,
  and DEM inputs bind them through $\mathrm{ctx}$. Each query therefore selects a single secret
  $K^{(\ell)}_{j\to i}$ or $k_{\ell,j,i}$, uniform and independent of the unmeasured view
  until corruption. Thus $p_{\max}=2^{-256}$ per query, with no union over indices, and
  $P_{\mathrm{find}}\le4q_q2^{-256}$. The cost per bit is $4\sqrt{q_q(d_q+1)}\,2^{-128}$.
  The routing and single-target steps are \isa{o2h\_routed\_query\_iff} and
  \isa{o2h\_indexed\_key\_single\_target\_prob}. Given the per-step comparison,
  \isa{o2h\_sqrt\_telescoping\_recurrence} checks the recurrence.
  \isa{qrom\_indexed\_dem\_ratchet\_bound\_lt\_2\_neg\_61} covers one bit and
  \isa{qrom\_indexed\_dem\_ratchet\_two\_bit\_exact\_and\_bounds} gives both charges.
  The stopping-time argument is on paper. For indexed leaf and private decoder salts use
  $p_{\max}\le2^{-256}$ and $p_{\max}\le n2^{-256}$, respectively.
\item \emph{Mode~E ML-KEM-768 claim ciphertexts.} In the recipient comparison, replacing sealed shares to claimants
  of $\mathit{id}^*$ invokes ML-KEM-768 IND-CCA security; FIPS~203 instantiates the implicit-rejection transform
  $\mathrm{FO}^{\not\perp}_m$, for which Bindel et al.~\cite[Theorems~1, 2, 5, Lemma~6, Corollary~1]{bindel2019tighter}
  bound QROM advantage by $2\sqrt{(d_q + 2)(\Adv^{\mathrm{IND\text{-}CPA}}_{\mathrm{K\text{-}PKE}} + 8(q_q + 1)2^{-256})}
  + ((4d_q + 1)\delta_{\mathrm{kem}} + \sqrt{3\eps_{\mathrm{inj}}})(q_q + q_{\mathrm{dec}}) + 4\sqrt{d_q q_q
  2^{-256}}+2\eps_{\mathrm{inj}}$ ($\delta_{\mathrm{kem}}=2^{-164.8}$, failure term approximately
  $2^{-33.8}$ at $q_q=d_q=q_{\mathrm{dec}}=2^{64}$,
  conditional on $\eps_{\mathrm{inj}}$-injectivity of derandomized K-PKE). \qed
\end{enumerate}

\end{document}